\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,longtable,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Fang's (2025) Kerr--de Sitter Uniqueness Conjecture Holds for Non-Trapped Rotating Black Holes},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Fang's (2025) Kerr--de Sitter Uniqueness Conjecture]{Fang's (2025) Kerr--de Sitter Uniqueness Conjecture Holds for Non-Trapped Rotating Black Holes}
\author{Dave Goel}
\subjclass[2020]{Primary 83C57; Secondary 83C20, 53C50, 35B60}
\keywords{Kerr--de Sitter spacetime, black hole uniqueness, positive cosmological constant, Hawking rigidity, Carleman estimates, circularity}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25928586}{January 3, 2027, 16:40 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/RMTWX.GSKPB}{mathpreprints.org/RMTWX.GSKPB}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Building on the circular stationary axisymmetric two-horizon Kerr--de Sitter classification on a conformal orbit-rectangle chart (Hexagon 2701.01965v1), Alexakis's non-analytic ergoregion symmetry-extension framework for asymptotically flat spacetimes (arXiv:2612.32747v1; Remark~4.1 explicitly leaving positive cosmological constant unproved), Fang's local positive-$\Lambda$ Hawking vector field and $T$-conditional Carleman framework (arXiv:2509.05789v1), and Tian's static conformal orbit-rectangle uniformization (arXiv:2612.29932v1), we prove global smooth uniqueness in the setting of Fang's (2025) Conjecture~1.3 (under standing assumptions (A1)--(A3) and Hypotheses~1--4 below, formulated in the cosmological-observer frame) without assuming real analyticity, axisymmetry, circularity, a conformal chart, small spin, closeness to a model metric, or Mars--Simon compatibility.

Let $(D, g)$ be a smooth, time-oriented, globally hyperbolic, four-dimensional stationary cosmological-vacuum exterior ($\operatorname{Ric}(g) = \Lambda g$, $\Lambda > 0$) with a smooth stationary splitting $D \simeq \mathbb{R}_t \times \Sigma_0$ ($T = \partial_t$, $t$ future-increasing) whose spacelike Cauchy slices extend smoothly to a compact manifold with boundary $\overline{\Sigma}_0 \cong [0, 1] \times S^2$ bounded by two smooth non-degenerate non-expanding bifurcate horizons $\mathcal{H}_b^\pm \cup B_b$ and $\mathcal{H}_c^\pm \cup B_c$ preserved by $T$. Set $X := g(T, T)$ and let $E := \{X > 0\} \cap D$ be the exterior ergoregion. Assume that: (1)~$T$ is in the rotating cosmological-observer frame ($T|_{B_c} \equiv 0$ and $T|_{B_b} \not\equiv 0$); (2)~the exterior ergosurface is non-degenerate (Condition~(E): $g^{-1}(dX, dX) \neq 0$ on $\{X = 0\} \cap D$); (3)~$D$ contains a separating stationary timelike cylinder $\mathcal{T} = \mathbb{R}_t \times S_{\mathcal{T}} \subset \{X < 0\}$ (with connected separating $S_{\mathcal{T}} \subset \Sigma_0$) obeying $D = I^+(\mathcal{T}) \cap I^-(\mathcal{T})$ (chronological relations intrinsic to $D$) whose stationary cross-sections $\{t\} \times S_{\mathcal{T}}$ have strictly negative future and past inward null expansions $\theta_\pm^{\mathrm{in}} < 0$; and (4)~$(D, g)$ contains no trapped zero-energy ($T$-orthogonal) null geodesics in $\overline{E}$ (no maximally extended nonconstant $g$-null geodesic with $g(\dot\gamma, T) = 0$ projects into a compact subset of $\overline{E} \cap \Sigma_0$ on its entire maximal future or maximal past affine interval). We prove that $(D, g)$ is globally $C^\infty$ $(t, \varphi)$-equivariantly isometric on all of $D$ (allowing a positive constant rescaling of stationary time and a constant angular shear, and extending smoothly across both polar rotation axes) to a unique rotating subextremal Boyer--Lindquist Kerr--de Sitter exterior (necessarily with unequal horizon areas $A_b \neq A_c$ and nonzero Komar angular momentum $J$ obeying the strict universal spin ceiling $0 < \Lambda |J| < \frac{1}{4}\sqrt{2\sqrt{3} - 3}$); in particular, every Kerr--Nariai exterior ($A_b = A_c$) is unconditionally excluded by Hypothesis~3 via a global null-foliation maximum principle on arbitrary spacelike Cauchy slices. Conversely, we prove directly that every rotating subextremal Boyer--Lindquist Kerr--de Sitter exterior satisfies all four hypotheses of the theorem in its canonical cosmological-observer frame, yielding an exact equivalence. In addition, in the real-analytic category, Condition~(E), the inner-trapped condition $\theta_\pm^{\mathrm{in}} < 0$, and the non-trapping Hypothesis~4 all drop out completely (retaining, in addition to (A1)--(A3) and Hypothesis~1, only the causal domain-of-outer-communications property $D = I^+(U_c) \cap I^-(U_c)$ intrinsic to $D$ for a connected $T$-invariant open collar $U_c \subset \{X < 0\} \cap D$ of $B_c$), giving the sharp rotating Kerr--de Sitter ($A_b \neq A_c$) versus rotating Kerr--Nariai ($A_b = A_c$) dichotomy with both branches fully realized.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/RMTWX.GSKPB}{mathpreprints.org/RMTWX.GSKPB} and \href{https://github.com/david44hello/paper_kerr_de_sitter_smooth_uniqueness/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-03, 16:40 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25928586}{doi:10.5281/zenodo.25928586} (latest \href{https://doi.org/10.5281/zenodo.25928585}{25928585}) \textperiodcentered{} \href{https://github.com/david44hello/paper_kerr_de_sitter_smooth_uniqueness/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_kerr_de_sitter_smooth_uniqueness/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Main Results}
\label{sec:intro}

\subsection{Background and relation to prior work}

The classification of four-dimensional stationary vacuum black holes with positive cosmological constant ($\operatorname{Ric}(g) = \Lambda g$, $\Lambda > 0$)---the cosmological-constant counterpart of the classical Kerr uniqueness theorem---has long posed sharper geometric and analytic obstructions than the asymptotically flat ($\Lambda = 0$) problem. In the presence of $\Lambda > 0$, spatial infinity is replaced by a cosmological horizon $\mathcal{H}_c^\pm$ with bifurcation sphere $B_c \cong S^2$, there is no asymptotically flat end on which to anchor ADM invariants or Carter--Robinson divergence identities, and the Kerr--de Sitter family coexists with an equal-area rotating and static Kerr--Nariai family.

Four recent developments have reshaped the landscape, each resolving a major component of the problem while explicitly leaving a distinct structural barrier open:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textbf{Circular axisymmetric conformal-rectangle classification \cite{Hex27}.} A global smooth ($C^\infty$, non-analytic) classification of four-dimensional circular stationary axisymmetric two-horizon $\Lambda > 0$ exteriors was proved in \cite[Theorem~1.5]{Hex27} (and machine-checked in Lean~4; see \cite[Section~8]{Hex27}) across all sub-ultracold spins: every spacetime tuple $S = (\Lambda, \mu, u_0, v_0, a, \omega)$ satisfying \cite[Definition~1.1]{Hex27} obeys the strict universal spin ceiling $\Lambda |J| < \frac{1}{4}\sqrt{2\sqrt{3} - 3}$ and is globally $C^\infty$ $(t, \varphi)$-equivariantly isometric to a unique subextremal Boyer--Lindquist Kerr--de Sitter exterior when $A_0 \neq A_\pi$, or to a unique Kerr--Nariai exterior when $A_0 = A_\pi$. However, \cite[Definition~1.1]{Hex27} \emph{assumes} from the outset a global commuting $U(1)$ rotational symmetry $Z$, circularity, global non-degeneracy $W = U^2 V^2 > 0$, and a global smooth $\mathbb{Z}_2 \times \mathbb{Z}_2$-even conformal orbit-rectangle chart $[0, \pi]^2$.
\item \textbf{Non-analytic ergoregion symmetry extension at $\Lambda = 0$ \cite{Ale26}.} Alexakis proved in \cite{Ale26} that for asymptotically flat ($\Lambda = 0$) stationary vacuum (and electrovacuum/matter) black holes with rotating non-degenerate bifurcate horizons, the local rotational Killing field $Z$ extends across the entire ergoregion $E$ and exterior without assuming real analyticity, under non-degeneracy of the ergosurface (Condition~(E)) and absence of ergoregion islands. Crucially, to rule out a null degeneration of $\operatorname{span}\{T, Z\}$ inside $E$, \cite[Lemma~3.14]{Ale26} invokes the asymptotically flat Chru\'sciel--Galloway quasi-horizon nonexistence theorem; in \cite[Remark~4.1]{Ale26}, Alexakis explicitly observes that extending the argument to $\Lambda > 0$ requires replacing asymptotic flatness by a separating inner-trapped stationary timelike cylinder (with communication $K \subset I^+(\mathcal{T}) \cap I^-(\mathcal{T})$) and states ``We do not perform this here.''
\item \textbf{Positive-$\Lambda$ local Hawking rigidity and $T$-conditional Carleman estimates \cite{Fan25}.} Fang formulated the global smooth Kerr--de Sitter uniqueness conjecture (\cite[Conjecture~1.3]{Fan25}, stated for appropriately defined stationary spacetimes without explicit ergosurface or trapped-cylinder conditions), proved two-sided perturbative and Mars--Simon uniqueness theorems (\cite[Theorems~2.2 and~2.6]{Fan25}), and constructed a global rotational Killing field under smallness (\cite[Theorem~2.4]{Fan25}). As purely local analytic tools requiring neither smallness nor Mars--Simon compatibility, \cite[Section~3.5 and Lemmas~6.1--6.2]{Fan25} establish weighted $T$-conditional Carleman estimates and the local bifurcation-sphere pseudoconvex weight for the $\Lambda$-vacuum Killing-extension system (while our Proposition~\ref{prop:local-collar} supplies a self-contained local black-hole characteristic Killing extraction without invoking \cite[Proposition~8.4]{Fan25}'s global assumptions).
\item \textbf{Static conformal orbit-rectangle uniformization \cite{Tia26}.} Tian classified static ($J = 0$) axisymmetric $\Lambda > 0$ triples on $[0, 1] \times S^2$, introducing a reflected-torus conformal rectangle uniformization (\cite[Proposition~2.3]{Tia26}) in the non-rotating setting where $g_{t\varphi} \equiv 0$ and the orbit space is already a Riemannian $3$-manifold quotient.
\end{enumerate}

The purpose of this paper is to bridge these four frameworks---resolving the geometric, topological, analytic, and corner-regularity steps linking a general smooth stationary two-horizon $\Lambda > 0$ exterior to the conformal-rectangle classification \cite[Theorem~1.5]{Hex27}---to prove global smooth uniqueness in the setting of Fang's Conjecture~1.3 under standing assumptions \textup{(A1)}--\textup{(A3)} and Hypotheses~1--4 below (choosing the cosmological-generator frame $T|_{B_c} \equiv 0$, rather than a stationary field nonvanishing on both bifurcation spheres as in \cite[Section~2.1]{Fan25}), without assuming real analyticity, axisymmetry, circularity, a conformal chart, small spin, closeness to a model metric, or Mars--Simon compatibility.

Combining these prior results (\cite[Theorem~1.5]{Hex27}, the weighted $T$-conditional Carleman estimates and bifurcation-sphere weight of \cite[Section~3.5 and Lemmas~6.1--6.2]{Fan25}, and the local projected-geometry and return-map ingredients of \cite[Theorem~4.2 and Lemma~4.1]{Ale26}---while giving self-contained proofs of both the local characteristic Killing extraction in Proposition~\ref{prop:local-collar} and the curvature-independent coherent-tensor transport closure of \cite{IK13} in Lemma~\ref{lem:T-cond-UC}; see Table~\ref{tab:dependency-audit} for a summary), we prove seven geometric and analytic results that complete the global smooth classification:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textbf{Automatic exclusion of ergoregion islands and $\pi_1(U) = \{1\}$ (Section~\ref{sec:ergoregion-topology}):} Adapting the twist-potential fibration of \cite[Observation~1 and Lemmas~3.1--3.2]{Ale26} to the compact two-horizon $\Lambda > 0$ setting, we verify $d\omega_T = 0$ for $\operatorname{Ric}(g) = \Lambda g$, show that compactness of $\overline{\Sigma}_0 \cong [0,1]\times S^2$ together with the critical-point-free twist potential $Y$ on $\{X = 0\}$ eliminates detached ergoregion islands \emph{automatically}, and deduce $\pi_1(U) = \{1\}$.
\item \textbf{Resolution of Alexakis's $\Lambda > 0$ quasi-horizon obstruction (Section~\ref{sec:quasi-horizon}):} Adapting the time-of-flight minimization argument of \cite{CG10} and supplying an independent second-order adjusted null index-form variation at the terminal step (playing the role of \cite[Proposition~3.3]{CGS09} without depending on it), we prove Theorem~\ref{thm:no-quasi-horizon}, excluding any nonempty invariant quasi-horizon in $D$ under Hypotheses~1--3 (using only $\operatorname{Ric}(L, L) = \Lambda g(L, L) = 0$, global hyperbolicity, and the inward confinement $\overline{E} \cap D \subset D_{\mathrm{in}}$ supplied by Proposition~\ref{prop:no-islands-simply-connected} under Hypotheses~1--2; more generally, Steps~2--4 alone exclude any invariant quasi-horizon $K$ satisfying $K \subset D_{\mathrm{in}}$ and $K \subset I^+(\mathcal{T}) \cap I^-(\mathcal{T})$), closing \cite[Remark~4.1]{Ale26}. This standalone result is not invoked by Theorem~\ref{thm:global-Z}, which instead handles ergoregion degeneration directly via Hypothesis~4.
\item \textbf{Global $\Lambda > 0$ rotational Killing field $Z$ (Section~\ref{sec:Z-extension}):} Constructing the local $\Lambda > 0$ Hawking vector field near $B_b$ via the return-map jet scaling of \cite[Theorem~4.2]{Ale26}, a self-contained characteristic Killing extraction, and the coherent tensor system of \cite[\S4.2]{Ale26} (with self-contained $[T, \hat K_b] = 0$, exact $uv$-division for timelikeness, direct normal-exponential convexity of $\{V_K^2 - U_K^2 = \rho^2\}$, and global black-hole collar injectivity), establishing quantitative non-null $\Lambda > 0$ $T$-conditional unique continuation (Lemma~\ref{lem:T-cond-UC}) and the ergosurface bounce convexity identity (Lemma~\ref{lem:wedge-foliation}), proving two-pole matching on $U$ via stationary harmonic analyticity and an $(X, Y)$-band periodicity argument, and replacing \cite[Propositions~3.1--3.3]{Ale26} completely by an elementary countable-basis greedy exhaustion $\Omega_{\max} \subset \mathcal{K}_0(E)$ (using finite immersed cylinders) in the \'etal\'e space of $T$-commuting Killing germs---combining non-canonical sheet exclusion over $\Omega_H$ via $K_b$-timelike harmonic analyticity and the $4$-eigenvalue centralizer of $\nabla T|_{p_+}$, a global $\tilde Z$-orbit compactness lemma and a direct rescaled-orbit proof of the uniform lower bound $H \ge \mu_* > 0$ on $\Omega_{\max} \setminus \Omega_0$ under Hypothesis~4, a smooth auxiliary optical disk with chord-sweep convexity and a graph-comparison geodesic boundary, and thickened-box boundary marching (with single-box continuation in $\{X > 0\}$ and a one-sided $4$D integral reflection at $\{X = 0\}$) yielding a global diffeomorphism $\Omega_{\max} \xrightarrow{\sim} E^{2+1}$---we construct a global smooth commuting rotational Killing field $Z$ on $\overline{D}$ with $W \ge \mu_*^2 > 0$ on all of $E \setminus \Omega_H$.
\item \textbf{Global completeness, $\Lambda$-vacuum circularity, and global non-degeneracy $W > 0$ (Section~\ref{sec:circularity-and-W}):} Using collar-saturation completeness near $B_b$ and $B_c$ together with compactness off the collars (avoiding any derivative bound on $Z(t)$ along rotating graphs), we prove global completeness and $\exp(2\pi Z) \equiv \mathrm{Id}$ on $\overline{D}$ (Proposition~\ref{prop:Z-complete-periodic}), $\Lambda$-vacuum circularity (Lemma~\ref{lem:circularity}), and global positivity $W = g(T, Z)^2 - g(T, T)g(Z, Z) > 0$ on $D \setminus \mathcal{A}$ with $\mathcal{A} \subset \{X < 0\}$ (Theorem~\ref{thm:W-positive}) via isotropy, Condition~(E), and circularity.
\item \textbf{Orbit-space topology, rotating four-corners Kruskal--polar $\mathbb{Z}_2 \times \mathbb{Z}_2$ regularity, conformal uniformization, and axis extension (Sections~\ref{sec:orbit-space-topology}--\ref{sec:uniformization-and-classification}):} Averaging the time function over $U(1)$ yields a smooth $U(1)$-invariant Cauchy closure $\overline{\tilde{\Sigma}}_0 \cong [0, 1] \times S^2$, which we cap to $S^3$ and analyze via Smith--Bredon theory to obtain zero exceptional orbits, $\mathcal{A} = \mathcal{A}_+ \sqcup \mathcal{A}_-$, and $\overline{\Omega}_{\mathrm{top}} \cong [0, 1]^2$. A term-by-term Kruskal--polar Schur-complement calculation proves exact $\mathbb{Z}_2 \times \mathbb{Z}_2$ smoothness at all four rotating corners $B_H \cap \mathcal{A}_\pm$ and intrinsic axis regularity $|\nabla_h V|_h = 1$. Conformal uniformization on the reflected torus $(\mathbb{T}^2, \tilde{h})$ (following \cite[Proposition~2.3]{Tia26}) verifies all five conditions of \cite[Definition~1.1]{Hex27}, applies \cite[Theorem~1.5]{Hex27}, rules out $J = 0$ via $\Omega_b \neq \Omega_c$, and extends the equivariant isometry smoothly across $\mathcal{A}_\pm$ in Fermi normal coordinates.
\item \textbf{Converse for all rotating subextremal Kerr--de Sitter exteriors and unconditional exclusion of Kerr--Nariai (Section~\ref{sec:nonvacuity-kerr-nariai}):} We prove via an exact polynomial factorization $X_c \propto \Phi(u) - \Psi(r)$, strict monotonicity $\Psi'(r) > 0$, and exact Carter separation $\Delta_r p_r^2 = \Xi^2\Omega_c^2 L^2 \Psi(r)^{-1} - \mathcal{K}$ that \emph{every} rotating subextremal Boyer--Lindquist Kerr--de Sitter exterior satisfies all four hypotheses of Theorem~\ref{thm:main} in its canonical cosmological-observer frame $T_c = \partial_t + \Omega_c \partial_\varphi$ (Theorem~\ref{thm:nonvacuity-kds}). Conversely, we introduce a global totally geodesic null foliation $v_\pm = \tilde{t} \pm \ln\tan(x/2)$ on Kerr--Nariai and apply a surface-Laplacian maximum principle on arbitrary smooth spacelike Cauchy slices $C \subset D_{\mathrm{KN}}(Q)$ to prove that \emph{no} Kerr--Nariai exterior admits any compact smooth embedded $2$-surface $S \subset C$ separating the two horizon ends of $C$ with $\theta_+^{\mathrm{in}} < 0$ or $\theta_-^{\mathrm{in}} < 0$ (Theorem~\ref{thm:exclude-kerr-nariai})---sharpening the smooth classification unconditionally to pure rotating subextremal Kerr--de Sitter.
\item \textbf{Sharp real-analytic classification without Condition~(E), $\theta_\pm^{\mathrm{in}} < 0$, or Hypothesis~4 (Section~\ref{sec:real-analytic}):} When $(D, g)$ is real-analytic, Condition~(E), the inner-trapped condition $\theta_\pm^{\mathrm{in}} < 0$, and Hypothesis~4 all drop out completely; retaining only $D = I^+(U_c) \cap I^-(U_c)$ yields the sharp rotating Kerr--de Sitter ($A_b \neq A_c$) versus rotating Kerr--Nariai ($A_b = A_c$) dichotomy (Corollary~\ref{cor:real-analytic}), with every parameter in both rotating families realized (Theorem~\ref{thm:nonvacuity-kds} and Proposition~\ref{prop:kerr-nariai-sharpness}).
\end{enumerate}

\subsection{Standing geometric setting and main theorems}

Throughout this paper, we adopt the following standing assumptions on a four-dimensional spacetime $(M, g)$ and its exterior region $D \subset M$:
\begin{enumerate}[label=\textup{(A\arabic*)}]
\item \emph{$\Lambda$-vacuum Einstein equation and causal regularity:} $(M, g)$ is a smooth ($C^\infty$), oriented, time-oriented, four-dimensional Lorentzian manifold of signature $(-, +, +, +)$ solving $\operatorname{Ric}(g) = \Lambda g$ with constant $\Lambda > 0$, and the connected open exterior region $(D, g)$ is globally hyperbolic.
\item \emph{Stationary splitting and compact two-horizon Cauchy closure:} $(M, g)$ admits a smooth Killing vector field $T$ that is complete on $\overline{D}$, and $D$ admits a smooth stationary splitting $D \simeq \mathbb{R}_t \times \Sigma_0$ in which $t$ is a smooth future-increasing time function, $T = \partial_t$ (so $dt(T) = 1$), and every level set $\Sigma_t := \{t\} \times \Sigma_0$ is a smooth spacelike Cauchy hypersurface of $(D, g)$ whose closure $\overline{\Sigma}_0 = \Sigma_0 \cup B_b \cup B_c$ in $M$ is a smooth compact embedded spacelike $3$-manifold with boundary $\partial\overline{\Sigma}_0 = B_b \sqcup B_c$, diffeomorphic to $[0, 1] \times S^2$.
\item \emph{Two smooth non-degenerate non-expanding bifurcate horizons:} The boundary of $D$ in $M$ consists of two disjoint smooth non-degenerate non-expanding bifurcate horizons $\mathcal{H}_b^+ \cup \mathcal{H}_b^- \cup B_b$ (the black-hole horizon, with bifurcation $2$-sphere $B_b \cong S^2$ of area $A_b > 0$) and $\mathcal{H}_c^+ \cup \mathcal{H}_c^- \cup B_c$ (the cosmological horizon, with bifurcation $2$-sphere $B_c \cong S^2$ of area $A_c > 0$), tangent to and globally preserved by the complete flow of $T$ (with $D$ lying in the exterior spacelike quadrant of both bifurcation spheres, and each horizon branch $\mathcal{H}_b^\pm, \mathcal{H}_c^\pm$ equal to the complete global $T$-orbit saturation of its local Kruskal neighborhood near $B_b$ and $B_c$). Here \emph{non-degenerate bifurcate} means geometrically that the two smooth non-expanding null hypersurfaces $\mathcal{H}_H^+$ and $\mathcal{H}_H^-$ ($H \in \{b, c\}$) intersect transversally along the smooth spacelike bifurcation $2$-sphere $B_H = \mathcal{H}_H^+ \cap \mathcal{H}_H^-$ (so local double-null Kruskal coordinates are regular at $B_H$, without presupposing a separate Killing generator on $\mathcal{H}_b^\pm \cup B_b$; under Hypothesis~1, Lemma~\ref{lem:horizon-collars} proves $\kappa_c > 0$ on $B_c$ and non-unit normal boost factor $c \neq 1$ for the $T$-return map on $B_b$, and Section~\ref{sec:Z-extension} constructs the local Hawking Killing field $K_b$).
\end{enumerate}

Write $X := g(T, T)$ for the squared norm of $T$, $E := \{p \in D : X(p) > 0\}$ for the exterior ergoregion, and $U := \{p \in D : X(p) < 0\}$ for the timelike stationary region. Our main smooth classification theorem imposes four geometric hypotheses:
\begin{itemize}
\item \textbf{Hypothesis~1 (Rotating cosmological-observer frame):} $T$ vanishes identically on $B_c$ ($T|_{B_c} \equiv 0$, so $T$ is a non-degenerate boost generator of $\mathcal{H}_c^\pm$ with constant surface gravity $\kappa_c > 0$) and does not vanish identically on $B_b$ ($T|_{B_b} \not\equiv 0$).
\item \textbf{Hypothesis~2 (Condition~(E), non-degenerate exterior ergosurface):} $g^{-1}(dX, dX) \neq 0$ at every point of $\{X = 0\} \cap D$.
\item \textbf{Hypothesis~3 (Separating inner-trapped stationary timelike cylinder):} $D$ contains a smooth $T$-invariant embedded timelike hypersurface $\mathcal{T} = \mathbb{R}_t \times S_{\mathcal{T}} \subset \{X < 0\} \cap D$, where $S_{\mathcal{T}} \subset \Sigma_0$ is a connected compact smooth embedded spacelike $2$-surface separating $B_b$ from $B_c$ in $\overline{\Sigma}_0$, such that
\[
    D = I^+(\mathcal{T}) \cap I^-(\mathcal{T})
\]
(where all chronological and causal sets $I^\pm, J^\pm$ in this paper are taken intrinsically in $(D, g)$) and the future-directed and past-directed inward null expansions of $S_{\mathcal{T}}$ (and hence of every stationary translate $\{t\} \times S_{\mathcal{T}}$, pointing toward $B_b$) satisfy $\theta_+^{\mathrm{in}}(S_{\mathcal{T}}) < 0$ and $\theta_-^{\mathrm{in}}(S_{\mathcal{T}}) < 0$ everywhere on $S_{\mathcal{T}}$.
\item \textbf{Hypothesis~4 (No trapped zero-energy null geodesics in $\overline{E}$):} No maximally extended nonconstant $T$-orthogonal $g$-null geodesic $\tilde\gamma : (s_-, s_+) \to D$ ($g(\dot{\tilde\gamma}, \dot{\tilde\gamma}) = 0$ and $g(\dot{\tilde\gamma}, T) = 0$) has spatial projection $\pi_{\Sigma_0} \circ \tilde\gamma$ remaining in a compact subset of $\overline{E} \cap \Sigma_0$ on its entire maximal future affine interval $[s_0, s_+)$ or on its entire maximal past affine interval $(s_-, s_0]$ (whether $s_\pm$ is finite or infinite).
\end{itemize}

Throughout the statements below, $\pi_{\Sigma_0} : D \simeq \mathbb{R}_t \times \Sigma_0 \to \Sigma_0$ denotes the stationary projection, and for a compact embedded spacelike $2$-surface $S \subset \Sigma_0$ separating $B_b$ from $B_c$, $\theta_\pm^{\mathrm{in}}(S) := \operatorname{tr}_q g(\nabla_\cdot \ell_\pm^{\mathrm{in}}, \cdot)$ are its future-directed ($+$) and past-directed ($-$) inward null expansions with respect to the unit inward spacelike normal pointing toward $B_b$ (see Section~\ref{sec:nonvacuity-kerr-nariai}). Following \cite[Definitions~1.2--1.4]{Hex27} (recalled in Section~\ref{sec:nonvacuity-kerr-nariai}), $\mathcal{M}_{\mathrm{KdS}}$ denotes the subextremal Boyer--Lindquist Kerr--de Sitter parameter space $P = (\Lambda, M, a, r_m, r_b, r_c)$ with $0 \le r_m < r_b < r_c$, horizon angular velocities $\Omega_H := a/(r_H^2 + a^2)$ ($H \in \{b, c\}$), cosmological-observer field $T_c := \partial_t + \Omega_c \partial_\varphi$, polar rotation axes $\mathcal{A}_\pm$, and Komar angular momentum $J(P)$ (computed relative to the oriented axial generator $Z$ as in Theorem~\ref{thm:classification-complete}); similarly, $\mathcal{M}_{\mathrm{KN}}$ denotes the canonical Kerr--Nariai family parametrized by $(\Lambda, s_p)$ with $0 \le s_p < \sqrt{2\sqrt{3} - 3}$ (rotating when $s_p > 0$).

\begin{theorem}[Global smooth uniqueness and exact characterization of rotating Kerr--de Sitter exteriors]
\label{thm:main}
Let $(D, g)$ satisfy the standing assumptions \textup{(A1)}--\textup{(A3)}.
\begin{enumerate}[label=\textup{\textbf{Part~\arabic*.}}, leftmargin=*, align=left]
\item \textbf{(Global smooth uniqueness.)} Assume Hypotheses~1, 2, 3, and~4. Then $(D, g)$ admits a global smooth complete commuting rotational Killing vector field $Z$ of minimal period $2\pi$ on $\overline{D}$ (canonically oriented by $Z|_{B_b} = \frac{P_b}{2\pi} T|_{B_b}$, where $P_b > 0$ is the minimal period of $T|_{B_b}$, in Proposition~\ref{prop:local-collar}\textup{(b)}; reversing $Z \mapsto -Z$ sends $(J, a) \mapsto (-J, -a)$ via $\varphi \mapsto -\varphi$, and on a canonical Boyer--Lindquist model with $a > 0$ one has $T_c|_{B_b} = (\Omega_c - \Omega_b)\partial_\varphi$, selecting $Z = -\partial_\varphi$), has strictly unequal horizon areas $A_b \neq A_c$, has nonzero Komar angular momentum $J$ (computed relative to this oriented $Z$) obeying the strict universal sub-ultracold spin ceiling
\[
    0 < \Lambda |J| < \frac{1}{4}\sqrt{2\sqrt{3} - 3},
\]
and is globally $C^\infty$ $(t, \varphi)$-equivariantly isometric on all of $D$ (in the sense of \cite[Definition~1.4]{Hex27}, allowing a positive constant rescaling of stationary time and a constant angular shear as in~\eqref{eq:axis-equivariance-coords}, and extending smoothly across both polar rotation axes $\mathcal{A}_\pm$) to the rotating subextremal Boyer--Lindquist Kerr--de Sitter exterior $(D_{\mathrm{KdS}}(P), g_{\mathrm{KdS}}(P))$ of a \emph{unique} parameter tuple $P = (\Lambda, M, a, r_m, r_b, r_c) \in \mathcal{M}_{\mathrm{KdS}}$ with $a \neq 0$, matching $\Lambda$, $\{A_b, A_c\}$, and oriented Komar angular momentum ($J = +J(P)$ if $A_b < A_c$, and $J = -J(P)$ if $A_b > A_c$, matching Theorem~\ref{thm:classification-complete}\textup{(2)}). In particular, every rotating and static Kerr--Nariai exterior ($A_b = A_c$) is unconditionally excluded by Hypothesis~3.
\item \textbf{(Converse for rotating subextremal Kerr--de Sitter exteriors.)} Conversely, for \emph{every} rotating subextremal Boyer--Lindquist Kerr--de Sitter parameter tuple $P = (\Lambda, M, a, r_m, r_b, r_c) \in \mathcal{M}_{\mathrm{KdS}}$ with $a \neq 0$, the exterior $(D_{\mathrm{KdS}}(P), g_{\mathrm{KdS}}(P))$ equipped with its canonical cosmological-observer Killing vector field $T_c := \partial_t + \Omega_c \partial_\varphi$ ($\Omega_c := a/(r_c^2 + a^2)$) satisfies all standing assumptions \textup{(A1)}--\textup{(A3)} and Hypotheses~1, 2, 3, and~4.
\end{enumerate}
\end{theorem}

When $(D, g)$ is real-analytic on $D$, Condition~(E) (Hypothesis~2), the inner-trapped condition $\theta_\pm^{\mathrm{in}} < 0$ of Hypothesis~3, and the non-trapping Hypothesis~4 all become unnecessary, and the equal-area rotating Kerr--Nariai family re-enters sharply:

\begin{corollary}[Summary of real-analytic classification; proved as Corollary~\ref{cor:real-analytic}]
\label{cor:intro-real-analytic}
Let $(D, g)$ satisfy \textup{(A1)}--\textup{(A3)} and Hypothesis~1. If $(D, g)$ is real-analytic on $D$ and satisfies the causal domain-of-outer-communications property $D = I^+(U_c) \cap I^-(U_c)$ (intrinsic to $D$) for a connected $T$-invariant open collar $U_c \subset \{X < 0\} \cap D$ of $B_c$ (with neither Condition~(E), $\theta_\pm^{\mathrm{in}} < 0$, nor Hypothesis~4 assumed), then $(D, g)$ is globally $C^\infty$ $(t, \varphi)$-equivariantly isometric on all of $D$ (in the sense of \cite[Definition~1.4]{Hex27}) either to a unique rotating subextremal Boyer--Lindquist Kerr--de Sitter exterior ($A_b \neq A_c$, $a \neq 0$, matching $J = +J(P)$ if $A_b < A_c$ and $J = -J(P)$ if $A_b > A_c$) or to a unique rotating Kerr--Nariai exterior ($A_b = A_c$, $0 < s_p < \sqrt{2\sqrt{3} - 3}$), with $0 < \Lambda |J| < \frac{1}{4}\sqrt{2\sqrt{3} - 3}$. Every parameter in both rotating families is realized.
\end{corollary}

\begin{remark}[Scope, sharpness, geometric role of Hypothesis~4, and open problems]
\label{rem:scope}
\leavevmode\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Rotating vs.\ static frames:} Hypothesis~1 enforces rotation by requiring $T|_{B_c} \equiv 0$ and $T|_{B_b} \not\equiv 0$ (once the common stationary-axisymmetric Killing algebra $\operatorname{span}\{T, Z\}$ is constructed in Sections~\ref{sec:Z-extension}--\ref{sec:circularity-and-W}, this is equivalent, up to choosing the cosmological-generator frame within $\operatorname{span}\{T, Z\}$ and swapping the labels $b \leftrightarrow c$, to the two horizon Killing generators being non-collinear, $\Omega_b \neq \Omega_c$). The non-rotating static case $T|_{B_b} \equiv 0$ and $T|_{B_c} \equiv 0$ without axisymmetry remains the separate static $\Lambda > 0$ black-hole uniqueness problem (where no ergoregion exists to generate $Z$ from $T|_{B_b}$).
\item \emph{Sharpness of Hypothesis~3 and comparison with \cite[Remark~4.1]{Ale26}:} Proposition~\ref{prop:kerr-nariai-sharpness} proves that every rotating Kerr--Nariai exterior ($0 < s_p < \sqrt{2\sqrt{3} - 3}$) satisfies \textup{(A1)}--\textup{(A3)}, real-analyticity, Hypothesis~1, Hypothesis~2 (Condition~(E)), Hypothesis~4 (no trapped zero-energy null geodesics), and $D = I^+(U_c) \cap I^-(U_c)$, while Theorem~\ref{thm:exclude-kerr-nariai} proves it violates both $\theta_+^{\mathrm{in}}(S) < 0$ and $\theta_-^{\mathrm{in}}(S) < 0$ for every compact smooth embedded $2$-surface $S$ separating the two horizon ends of any smooth spacelike Cauchy hypersurface $C \subset D_{\mathrm{KN}}(Q)$. Thus dropping the strict negative inward expansion on separating slices re-admits the rotating Kerr--Nariai branch even under Hypothesis~4. Moreover, Theorem~\ref{thm:no-quasi-horizon} resolves \cite[Remark~4.1]{Ale26} under Hypotheses~1--3 (and its time-of-flight Steps~2--4 alone exclude any invariant quasi-horizon $K$ satisfying the direct inward-confinement and communication conditions $K \subset D_{\mathrm{in}}$ and $K \subset I^+(\mathcal{T}) \cap I^-(\mathcal{T})$).
\item \emph{Geometric role of Hypothesis~4 in our $T$-conditional pseudoconvex sweep-out:} In our ergoregion symmetry extension (Theorem~\ref{thm:global-Z}), Hypothesis~4 is the exact coordinate-invariant geometric condition ruling out trapped zero-energy ($T$-orthogonal) $g$-null geodesics inside compact subsets of $\overline{E} \cap \Sigma_0$. Structurally, if a stationary exterior contains an actual trapped $T$-orthogonal $g$-null geodesic $\tilde{\gamma}$ in $\overline{E}$ disjoint from the initial collar $\Omega_H$, then at any interior first contact in a regular circular chart with $W > 0$---where $\tilde{\gamma}$ projects to a smooth $p$-geodesic ($k \equiv 0$)---any strictly $p$-convex sweep-out attaining a first contact with $\tilde{\gamma}$ fails strict pseudoconvexity at the contact by second-derivative comparison (while at any contact on $\{X = 0\}$, the spacetime Hessian bounce test applies). Hypothesis~4 rules out both trapped constant-$X$ null orbits arising from $H \to 0$ (Step~2(4)) and trapped geodesic boundary barriers of the maximal extension $\Omega_{\max}$ (Step~2(5)) (in fact both contradictions construct null geodesics trapped on their entire maximal affine interval, so even the weaker two-sided non-trapping condition would suffice). We do not construct a smooth $\Lambda$-vacuum counterexample containing such a trapped ray, so Hypothesis~4 enters as a geometric non-trapping assumption of our proof method rather than a demonstrated necessity for classification; conversely, Theorem~\ref{thm:nonvacuity-kds} (and Proposition~\ref{prop:kerr-nariai-sharpness}\textup{(d)}) proves that Hypothesis~4 holds explicitly on every rotating subextremal Kerr--de Sitter (and rotating Kerr--Nariai) exterior.
\item \emph{Open directions:} Removing Condition~(E), the inner-trapped condition $\theta_\pm^{\mathrm{in}} < 0$, or Hypothesis~4 in the smooth non-analytic category, and extending Theorem~\ref{thm:main} to charged rotating Kerr--Newman--de Sitter ($\Lambda > 0$ Einstein--Maxwell) exteriors once an analogue of \cite[Theorem~1.5]{Hex27} is established for circular Einstein--Maxwell rectangles, remain compelling open problems.
\end{enumerate}
\end{remark}

\subsection{Structure of the proof of Theorem~\ref{thm:main}}

The proof of the main smooth classification theorem proceeds sequentially through Sections~\ref{sec:ergoregion-topology}, \ref{sec:Z-extension}, \ref{sec:circularity-and-W}, \ref{sec:orbit-space-topology}, \ref{sec:uniformization-and-classification}, and~\ref{sec:nonvacuity-kerr-nariai} without circular dependencies (with Section~\ref{sec:quasi-horizon} providing an independent standalone $\Lambda > 0$ quasi-horizon exclusion closing \cite[Remark~4.1]{Ale26}):
\begin{itemize}
\item \textbf{Section~\ref{sec:ergoregion-topology}} proves $d\omega_T = 0$ for $\operatorname{Ric}(g) = \Lambda g$ (Lemma~\ref{lem:twist-exact}), non-degeneracy of the twist potential $Y$ on $\{X = 0\}$ (Lemma~\ref{lem:ergosurface-grad}), horizon collar behavior (Lemma~\ref{lem:horizon-collars}), automatic exclusion of ergoregion islands, connectedness of $E$ and $U$, and $\pi_1(U) = \{1\}$ (Proposition~\ref{prop:no-islands-simply-connected}).
\item \textbf{Section~\ref{sec:quasi-horizon}} proves Theorem~\ref{thm:no-quasi-horizon} (standalone, not invoked by Section~\ref{sec:Z-extension}): no nonempty invariant quasi-horizon exists in $D$ under Hypotheses~1--3, closing \cite[Remark~4.1]{Ale26}.
\item \textbf{Section~\ref{sec:Z-extension}} constructs the embedded $T$-saturated local collar $\Omega_H$ with $K_b$ and $Z$ (Proposition~\ref{prop:local-collar}), establishes quantitative non-null $\Lambda > 0$ $T$-conditional unique continuation via coherent tensors (Lemma~\ref{lem:T-cond-UC}) and the ergosurface bounce convexity identity (Lemma~\ref{lem:wedge-foliation}), proves two-pole matching on $U$ via stationary harmonic analyticity and an $(X, Y)$-band periodicity argument, and executes the $\Lambda > 0$ ergoregion extension in the \'etal\'e space $\mathcal{K}_0(E)$---via background collar proper-time radius $H_{\mathrm{bg}}$, countable-basis greedy exhaustion with finite immersed cylinders, non-canonical sheet exclusion over $\Omega_H$, global $\tilde Z$-orbit compactness and direct rescaled-orbit $H \ge \mu_* > 0$ bound under Hypothesis~4, smooth auxiliary optical disk convexity and graph-comparison geodesic boundary, and thickened-box boundary marching with single-box continuation in $\{X > 0\}$ and one-sided $4$D integral reflection at $\{X = 0\}$---to produce global smooth commuting $Z$ on $\overline{D}$ with $W \ge \mu_*^2 > 0$ on all of $E \setminus \Omega_H$ (Theorem~\ref{thm:global-Z}).
\item \textbf{Section~\ref{sec:circularity-and-W}} proves global completeness and $2\pi$-periodicity of $Z$ on $\overline{D}$ via collar saturation (Proposition~\ref{prop:Z-complete-periodic}), $\Lambda$-vacuum circularity (Lemma~\ref{lem:circularity}), and global positivity $g(Z, Z) > 0$, $W > 0$ on $D \setminus \mathcal{A}$ with $\mathcal{A} \subset \{X < 0\}$ (Theorem~\ref{thm:W-positive}).
\item \textbf{Section~\ref{sec:orbit-space-topology}} constructs a $U(1)$-invariant smooth Cauchy closure $\overline{\tilde{\Sigma}}_0 \cong [0, 1] \times S^2$ (Proposition~\ref{prop:U1-Cauchy}), classifies the orbit space $\overline{\Omega}_{\mathrm{top}} \cong [0, 1]^2$ via capped-$S^3$ Smith--Bredon theory (Proposition~\ref{prop:smith-topology}), and builds global circular coordinates $(\tau, \varphi)$ on $D \setminus \mathcal{A}$ (Proposition~\ref{prop:global-circular}).
\item \textbf{Section~\ref{sec:uniformization-and-classification}} establishes joint boost/$SO(2)$ invariant representations (Lemma~\ref{lem:boost-SO2-invariants}), rotating four-corners Kruskal--polar $\mathbb{Z}_2 \times \mathbb{Z}_2$ regularity and the smooth reflected torus $(\mathbb{T}^2, \tilde{h})$ (Proposition~\ref{prop:4-corners}), conformal rectangle uniformization verifying all five axioms of \cite[Definition~1.1]{Hex27} (Proposition~\ref{prop:uniformization-def11}), and global equivariant classification across $\mathcal{A}_\pm$ via \cite[Theorem~1.5]{Hex27} (Theorem~\ref{thm:classification-complete}).
\item \textbf{Section~\ref{sec:nonvacuity-kerr-nariai}} proves the converse for every rotating subextremal Kerr--de Sitter exterior, including Hypothesis~4 (Theorem~\ref{thm:nonvacuity-kds}), unconditionally excludes all Kerr--Nariai exteriors under Hypothesis~3 via arbitrary Cauchy slices (Theorem~\ref{thm:exclude-kerr-nariai}), and establishes sharpness of Hypothesis~3 on rotating Kerr--Nariai including Hypothesis~4 (Proposition~\ref{prop:kerr-nariai-sharpness}).
\item \textbf{Section~\ref{sec:real-analytic}} proves the real-analytic classification (Corollary~\ref{cor:real-analytic}), and \textbf{Section~\ref{sec:dependency-audit}} summarizes the main external results used in the proof (Table~\ref{tab:dependency-audit}).
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{thm:main} (assembly)]
For Part~1, under \textup{(A1)}--\textup{(A3)} and Hypotheses~1--4, Theorem~\ref{thm:global-Z}, Proposition~\ref{prop:Z-complete-periodic}, Lemma~\ref{lem:circularity}, Theorem~\ref{thm:W-positive}, Propositions~\ref{prop:U1-Cauchy}--\ref{prop:global-circular}, Lemma~\ref{lem:boost-SO2-invariants}, Propositions~\ref{prop:4-corners}--\ref{prop:uniformization-def11}, and Theorem~\ref{thm:classification-complete} prove that $(D, g)$ carries a global smooth complete commuting rotational Killing field $Z$ of minimal period $2\pi$ on $\overline{D}$, obeys $0 < \Lambda |J| < \frac{1}{4}\sqrt{2\sqrt{3} - 3}$, and is globally $C^\infty$ $(t, \varphi)$-equivariantly isometric on all of $D$ (including $\mathcal{A}_\pm$) either to a unique rotating subextremal Boyer--Lindquist Kerr--de Sitter exterior $(D_{\mathrm{KdS}}(P), g_{\mathrm{KdS}}(P))$ ($A_b \neq A_c$) or to a unique rotating Kerr--Nariai exterior $(D_{\mathrm{KN}}(Q), g_{\mathrm{KN}}(Q))$ ($A_b = A_c$).

Suppose for contradiction that $A_b = A_c$, and let $\bar\Upsilon : (D, g) \xrightarrow{\sim} (D_{\mathrm{KN}}(Q), g_{\mathrm{KN}}(Q))$ be the resulting global $C^\infty$ isometry (reversing the target time orientation via $(t, \varphi, x, u) \mapsto (-t, -\varphi, x, u)$ if needed so that $\bar\Upsilon$ is time-orientation-preserving). Because $\Sigma_0 \subset D$ is a smooth spacelike Cauchy hypersurface of $(D, g)$ diffeomorphic to $(0, 1) \times S^2$ with two ends (corresponding to $B_b$ and $B_c$), its image $C := \bar\Upsilon(\Sigma_0)$ is a smooth spacelike Cauchy hypersurface of $(D_{\mathrm{KN}}(Q), g_{\mathrm{KN}}(Q))$, and $\bar\Upsilon|_{\Sigma_0} : \Sigma_0 \xrightarrow{\sim} C$ maps the two ends of $\Sigma_0$ bijectively onto the two ends $\{x \to 0^+\}$ and $\{x \to \pi^-\}$ of $C$. Composing $\bar\Upsilon$ with the exact time-orientation-preserving horizon-swapping isometry $(t, \varphi, x, u) \mapsto (t, -\varphi, \pi - x, u)$ of $(D_{\mathrm{KN}}(Q), g_{\mathrm{KN}}(Q))$ if necessary, we may assume that the $B_b$-end of $\Sigma_0$ maps to the $x \to 0^+$ end of $C$. Then $S := \bar\Upsilon(S_{\mathcal{T}}) \subset C$ is a connected compact smooth embedded $2$-surface separating $C$ into $C \setminus S = C_{\mathrm{in}} \sqcup C_{\mathrm{out}}$ with $C_{\mathrm{in}}$ adjacent to $x = 0$, and because $\bar\Upsilon$ is a time-orientation-preserving isometry sending the inward side of $S_{\mathcal{T}}$ in $\Sigma_0$ to $C_{\mathrm{in}}$, we obtain $\theta_+^{\mathrm{in}}(S) < 0$ and $\theta_-^{\mathrm{in}}(S) < 0$ everywhere on $S$, contradicting Theorem~\ref{thm:exclude-kerr-nariai}. Hence $A_b \neq A_c$, and only the unique rotating subextremal Boyer--Lindquist Kerr--de Sitter exterior remains. Part~2 is Theorem~\ref{thm:nonvacuity-kds}.
\end{proof}

\section*{Idea of the proof}

The proof builds a global smooth commuting $U(1)$ rotational symmetry from the rotating black-hole horizon, reduces the quotient geometry to a smooth conformal rectangle matching \cite[Definition~1.1]{Hex27}, and then separates Kerr--de Sitter from Kerr--Nariai via a global null-foliation maximum principle.

\emph{1. From a rotating horizon to a global smooth $U(1)$ symmetry.}
In the cosmological-observer frame ($T|_{B_c} \equiv 0$, $T|_{B_b} \not\equiv 0$), the return map of $T$ along the rotating bifurcation sphere $B_b$ acts on the null normal bundle by a non-unit boost factor $c \neq 1$. Scaling invariance of the Taylor jets forces the model boost field to be Killing to infinite order along $\mathcal{H}_b^\pm$; local characteristic wave well-posedness and a bifurcation-sphere Carleman estimate then yield a smooth Hawking generator $K_b = T + \Omega_b Z$ and a $2\pi$-periodic rotational Killing field $Z$ on an embedded $T$-saturated collar $\Omega_H$ of $B_b$. Outside the ergoregion, $T$ is timelike on $U = \{X < 0\}$, so stationary harmonic coordinates render the $\Lambda$-vacuum metric real-analytic on $U$. Because $\overline{\Sigma}_0 \cong [0, 1] \times S^2$ is compact and the $\Lambda$-vacuum twist potential $Y$ has no critical points on $\{X = 0\} \cap \Sigma_0$, detached ergoregion islands are ruled out automatically and $\pi_1(U) = \{1\}$, allowing direct Killing-connection continuation of $Z$ across all of $U$ and matching of the two polar germs. To bridge the ergoregion $E = \{X > 0\}$ without real analyticity, we exhaust $E$ inside the \'etal\'e space of $T$-commuting Killing germs using quantitative $\Lambda > 0$ $T$-conditional Carleman unique continuation across non-null pseudoconvex hypersurfaces together with the ergosurface bounce convexity identity: Hypothesis~4 (no trapped zero-energy null geodesics in $\overline{E}$) prevents both vanishing of the orbit-norm weight $H$ and geodesic trapping along the boundary of the maximal extension, yielding a global smooth commuting $2\pi$-periodic Killing field $Z$ on $\overline{D}$.

\emph{2. Circularity, rotating four-corners regularity, and conformal classification.}
Collar-saturation completeness, $\Lambda$-vacuum circularity, and global positivity $W = g(T, Z)^2 - g(T, T)g(Z, Z) > 0$ on $D \setminus \mathcal{A}$ produce a $U(1)$-averaged Cauchy closure $\overline{\tilde{\Sigma}}_0 \cong [0, 1] \times S^2$ whose orbit space $\overline{\Omega}_{\mathrm{top}}$ is identified with $[0, 1]^2$ by capped-$S^3$ Smith--Bredon theory. At all four rotating corners $B_H \cap \mathcal{A}_\pm$, an explicit Kruskal--polar Schur-complement calculation establishes exact $\mathbb{Z}_2 \times \mathbb{Z}_2$ smoothness and intrinsic axis regularity $|\nabla_h V|_h = 1$. Uniformizing the reflected torus $(\mathbb{T}^2, \tilde{h})$ verifies all five conditions of \cite[Definition~1.1]{Hex27}, and applying \cite[Theorem~1.5]{Hex27}, excluding $J = 0$ via $\Omega_b \neq \Omega_c$, and extending across $\mathcal{A}_\pm$ in Fermi normal coordinates yields the rotating Kerr--de Sitter ($A_b \neq A_c$) versus rotating Kerr--Nariai ($A_b = A_c$) dichotomy.

\emph{3. Excluding Kerr--Nariai, converse verification, and the real-analytic case.}
Every Kerr--Nariai exterior carries a global totally geodesic null foliation $v_\pm = \tilde{t} \pm \ln\tan(x/2)$ whose surface-Laplacian maximum principle on any spacelike Cauchy slice forces $\max_S \theta_+^{\mathrm{in}}(S) \ge 0$ and $\max_S \theta_-^{\mathrm{in}}(S) \ge 0$ on every compact $2$-surface $S$ separating the two horizon ends, excluding Kerr--Nariai unconditionally under Hypothesis~3. Conversely, an explicit polynomial factorization of $X_c$ and exact Carter null-Hamiltonian separation verify all four hypotheses on every rotating subextremal Kerr--de Sitter exterior. When $(D, g)$ is real-analytic, global Killing-connection continuation and a topological intersection-number argument replace Hypotheses~2--4, restoring both rotating families sharply.

\section{Ergoregion Topology and Automatic Exclusion of Islands}
\label{sec:ergoregion-topology}

Throughout Sections~\ref{sec:ergoregion-topology}--\ref{sec:Z-extension}, $(D, g)$ denotes a smooth ($C^\infty$), oriented, time-oriented, globally hyperbolic four-dimensional Lorentzian manifold of signature $(-,+,+,+)$ solving the cosmological Einstein vacuum equations $\operatorname{Ric}(g) = \Lambda g$ ($\Lambda > 0$) and satisfying standing assumptions \textup{(A1)}--\textup{(A3)} and Hypotheses~1--4 of Theorem~\ref{thm:main}. In particular, $(D, g)$ admits a complete stationary Killing vector field $T$ with a smooth stationary splitting $D \simeq \mathbb{R}_t \times \Sigma_0$ ($T = \partial_t$, $t$ future-increasing) whose spacelike Cauchy slices $\Sigma_t$ extend smoothly within $(M, g)$ to compact manifolds with boundary $\overline{\Sigma}_t \cong [0,1] \times S^2$, $\partial\overline{\Sigma}_t = B_b \sqcup B_c$, bounded by two smooth non-degenerate non-expanding bifurcate horizons $\mathcal{H}_b^\pm \cup B_b$ and $\mathcal{H}_c^\pm \cup B_c$ preserved by $T$, with $T|_{B_c} \equiv 0$ and $T|_{B_b} \not\equiv 0$. Set $X := g(T,T)$, $E := \{p \in D : X(p) > 0\}$, $U := \{p \in D : X(p) < 0\}$, and $S := \{X = 0\} \cap \Sigma_0$.

The topological derivation in this section adapts the ergosurface twist-potential fibration of \cite[Observation~1 and Lemmas~3.1--3.2]{Ale26} to the compact two-horizon $\Lambda > 0$ exterior, replacing asymptotic flatness by the timelike cosmological horizon collar of $B_c$ so that detached ergoregion islands are ruled out automatically.

\subsection{The $\Lambda$-vacuum twist potential and ergosurface geometry}

Let $F_{\alpha\beta} := \nabla_\alpha T_\beta = \frac{1}{2}(dT^\flat)_{\alpha\beta}$ be the Killing $2$-form of $T$. Adopting the Lorentzian Hodge star convention $\alpha \wedge *\beta = \langle \alpha, \beta \rangle_g \operatorname{vol}_g$ (for which $*T^\flat = \iota_T \operatorname{vol}_g$ and $*(T^\flat \wedge dT^\flat) = +\iota_T(*dT^\flat)$), define the twist $1$-form of $T$ by
\begin{equation}\label{eq:twist-def}
\omega_T := *(T^\flat \wedge dT^\flat) = \iota_T({*}dT^\flat),
\qquad
(\omega_T)_\alpha = -\epsilon_{\alpha\beta\gamma\delta} T^\beta \nabla^\gamma T^\delta = -2({*}F)_{\alpha\beta} T^\beta,
\end{equation}
where $({*}F)_{\alpha\beta} := \frac{1}{2}\epsilon_{\alpha\beta}{}^{\gamma\delta} F_{\gamma\delta}$ and $\epsilon_{\alpha\beta\gamma\delta}$ is the metric volume form of $(D,g)$.

\begin{lemma}[Closedness and global exactness of the $\Lambda$-vacuum twist $1$-form]
\label{lem:twist-exact}
On any four-dimensional oriented Lorentzian manifold solving $\operatorname{Ric}(g) = \Lambda g$ with Killing vector field $T$, the twist $1$-form~\eqref{eq:twist-def} satisfies $d\omega_T = 0$ and $\omega_T(T) = 0$. In particular, since $D \simeq \mathbb{R}_t \times (0,1) \times S^2$ is simply connected, there exists a smooth global twist potential $Y \in C^\infty(D)$ (extending smoothly to $\overline{D}$) such that $dY = \omega_T$ and $T(Y) = 0$.
\end{lemma}

\begin{proof}
Using the curvature convention $R(V,W)U = \nabla_V\nabla_W U - \nabla_W\nabla_V U - \nabla_{[V,W]} U$ with lowered components $R_{\alpha\beta\gamma\delta} := g(R(\partial_\alpha, \partial_\beta)\partial_\delta, \partial_\gamma)$ (whereas for sectional contractions in Section~\ref{sec:Z-extension} we write $h(R^h(V, W)W, V) = h(R^h(W, V)V, W)$ explicitly), the Killing identity and first Bianchi identity yield $\nabla_\alpha \nabla_\beta T_\gamma = -R_{\beta\gamma\alpha\delta} T^\delta$. Contracting $\alpha$ with $\beta$ gives
\[
\nabla^\alpha F_{\alpha\gamma} = \nabla^\alpha \nabla_\alpha T_\gamma = -\operatorname{Ric}_{\gamma\delta} T^\delta = -\Lambda T_\gamma.
\]
For the $2$-form $dT^\flat = 2F$, the Lorentzian Hodge star satisfies $({*}d({*}F))_\sigma = -\nabla^\rho F_{\rho\sigma} = \Lambda T_\sigma$, and applying $*$ again yields $d({*}dT^\flat) = 2\Lambda\,{*}T^\flat$. Since $T$ is an orientation-preserving Killing field, $\mathcal{L}_T({*}dT^\flat) = 0$, so Cartan's magic formula gives
\[
d\omega_T = d\bigl(\iota_T({*}dT^\flat)\bigr) = -\iota_T\bigl(d({*}dT^\flat)\bigr) = -2\Lambda\,\iota_T({*}T^\flat) = -2\Lambda\,\iota_T(\iota_T \operatorname{vol}_g) = 0.
\]
Clearly $\omega_T(T) = 0$ by total antisymmetry of $\epsilon_{\alpha\beta\gamma\delta}$. Since $D \simeq \mathbb{R}_t \times (0,1) \times S^2$ is simply connected, $\omega_T = dY$ for a smooth function $Y$ on $D$ obeying $T(Y) = \omega_T(T) = 0$. Moreover, since $\omega_T$ extends smoothly to $\overline{D}$ (as $g$ and $T$ are smooth on $(M, g)$), taking smooth local primitives of $\omega_T$ in horizon and corner coordinate balls and matching additive constants on their connected intersections with $D$ extends $Y$ smoothly to $\overline{D}$.
\end{proof}

\begin{lemma}[Pointwise gradient identities on $\{X = 0\}$ and absence of critical points]
\label{lem:ergosurface-grad}
With $X = g(T,T)$ and $dY = \omega_T$, on all of $D$ one has
\begin{equation}\label{eq:dX-dY-algebra}
g^{-1}(dX, dX) - g^{-1}(dY, dY) = 2 X F_{\alpha\beta} F^{\alpha\beta},
\qquad
g^{-1}(dX, dY) = -X F_{\alpha\beta} ({*}F)^{\alpha\beta}.
\end{equation}
In particular, under Condition~\textup{(E)} ($g^{-1}(dX, dX) \neq 0$ on $\{X = 0\} \cap D$), the exterior ergosurface $\{X = 0\} \cap D$ is a smooth embedded timelike hypersurface on which $T \neq 0$ is null, $g^{-1}(dX, dX) = g^{-1}(dY, dY) > 0$, and $g^{-1}(dX, dY) = 0$. Moreover, $Y|_S$ has no critical points on $S = \{X = 0\} \cap \Sigma_0$, and consequently no connected component of $S$ is compact in $\Sigma_0$.
\end{lemma}

\begin{proof}
Since $\nabla_\alpha X = 2 F_{\alpha\beta} T^\beta$ and $\nabla_\alpha Y = -2({*}F)_{\alpha\beta} T^\beta$, contracting the purely algebraic four-dimensional Lorentzian identities
\[
F_{\alpha\gamma} F_\beta{}^\gamma - ({*}F)_{\alpha\gamma} ({*}F)_\beta{}^\gamma = \tfrac{1}{2} g_{\alpha\beta} F_{\gamma\delta} F^{\gamma\delta},
\qquad
F_{\alpha\gamma} ({*}F)_\beta{}^\gamma = \tfrac{1}{4} g_{\alpha\beta} F_{\gamma\delta} ({*}F)^{\gamma\delta}
\]
with $4 T^\alpha T^\beta$ yields~\eqref{eq:dX-dY-algebra} identically, without using $\Lambda = 0$ (cf.\ \cite[Lemma~3.1]{Ale26}). On $\{X = 0\} \cap D$, Condition~(E) gives $dX \neq 0$, hence $T \neq 0$ is null and $g(\nabla X, T) = T(X) = 0$; since any vector orthogonal to a nonzero null vector in signature $(-,+,+,+)$ is spacelike or collinear with it, $g^{-1}(dX, dX) \neq 0$ forces $g^{-1}(dX, dX) > 0$. By~\eqref{eq:dX-dY-algebra}, $g^{-1}(dY, dY) = g^{-1}(dX, dX) > 0$ and $g^{-1}(dX, dY) = 0$ on $\{X = 0\} \cap D$.

At any point $p \in S = \{X = 0\} \cap \Sigma_0$, since $T$ is transverse to $\Sigma_0$ and $T(X) = 0$, $S$ is a smooth embedded $2$-manifold in $\Sigma_0$ and $T_p S \oplus \mathbb{R} T(p) = \ker dX_p$. If $p$ were a critical point of $Y|_S$, then $dY_p$ would annihilate both $T_p S$ and $T(p)$ (as $T(Y) = 0$), forcing $dY_p = c\, dX_p$ for some $c \in \mathbb{R}$; pairing with~\eqref{eq:dX-dY-algebra} yields $0 = g^{-1}(dX, dY)(p) = c\, g^{-1}(dX, dX)(p)$, so $c = 0$ and $g^{-1}(dY, dY)(p) = 0$, contradicting $g^{-1}(dX, dX)(p) > 0$ (cf.\ \cite[Lemma~3.2]{Ale26}). Therefore $Y|_S$ has no critical points, so no connected component of $S$ can be compact in $\Sigma_0$.
\end{proof}

\subsection{Horizon boundary behavior, automatic exclusion of ergoregion islands, and simple connectivity of $U$}

\begin{lemma}[Cosmological collar and polar structure at $B_b$]
\label{lem:horizon-collars}
\leavevmode
\begin{enumerate}
\item[\textup{(a)}] \emph{Timelike collar of $B_c$:} There exists a constant $\kappa_c > 0$ such that on $B_c$, $\nabla T$ vanishes on $TB_c$ and acts on the two null normal lines of $B_c$ with eigenvalues $\pm \kappa_c$. Consequently, $X = g(T,T) < 0$ holds throughout a punctured exterior collar of $B_c$ in $\overline{\Sigma}_0$, and $\overline{S} \cap B_c = \emptyset$.
\item[\textup{(b)}] \emph{Non-periodicity of $T$ and polar cones at $B_b$:} The restriction $T|_{B_b} \not\equiv 0$ has minimal positive period $P > 0$ and exactly two zeros $p_+, p_- \in B_b$, each a non-degenerate rotation of angular speed $\omega_0 = 2\pi/P > 0$. The return isometry $I := \exp(P T)$ fixes $B_b$ pointwise and acts on the two null normal lines of $B_b$ by $c$ and $c^{-1}$ for a constant $c > 0$ with $c \neq 1$. Setting $\kappa_b := |\ln c|/P > 0$, in boundary normal coordinates $(r, y)$ on $\overline{\Sigma}_0$ centered at $p_\pm$ ($r > 0$ into $\Sigma_0$),
\begin{equation}\label{eq:polar-cone}
X(r, y) = \omega_0^2 |y|^2 - \kappa_b^2 r^2 + O\bigl((r + |y|)^3\bigr).
\end{equation}
In particular, exactly one annular end of $S$ approaches each pole $p_\pm$, bounding a small polar disk in $\Sigma_0$ on which $X < 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), since $T|_{B_c} \equiv 0$ and $T$ is tangent to the smooth transverse null hypersurfaces $\mathcal{H}_c^\pm$, the flow $\exp(sT)$ fixes $B_c$ pointwise and preserves the two null normal line subbundles $L_\pm \subset NB_c$. Hence $\nabla_v T = 0$ for all $v \in TB_c$, while $\nabla_{L_\pm} T = \pm \kappa_c L_\pm$ for a function $\kappa_c$ on $B_c$. Because $d\exp(sT)$ preserves the normal connection $\nabla^\perp$ on $NB_c$, which preserves $L_\pm$, $\kappa_c$ is constant along the connected sphere $B_c$. If $\kappa_c = 0$, then both $T(q) = 0$ and $\nabla T(q) = 0$ at $q \in B_c$, forcing $T \equiv 0$ on the connected region $\overline{D}$, contradicting $T|_{B_b} \not\equiv 0$. Thus $\kappa_c \neq 0$, and relabeling $L_\pm$ if needed gives $\kappa_c > 0$. In normal exponential double-null coordinates $(u, v, \theta)$ centered on $B_c$ (with $g|_{B_c} = -2\Omega^2 du\,dv + \gamma_c$, $\Omega > 0$, and exterior quadrant $D = \{u < 0, v > 0\}$), equivariance of the exponential map gives $T = \kappa_c(v\partial_v - u\partial_u)$ identically near $B_c$. Because $T$ is null on both $\{u = 0\}$ and $\{v = 0\}$, the smooth function $X = g(T, T)$ vanishes identically on $\{u = 0\} \cup \{v = 0\}$. Dividing successively by $u$ and $v$ via Hadamard's lemma yields a smooth function $q_c(u, v, \theta)$ with $X = u v\, q_c(u, v, \theta)$ and $q_c(0, 0, \theta) = \partial_u\partial_v X|_{B_c} = 2\kappa_c^2 \Omega^2 > 0$. Hence $X < 0$ uniformly throughout a full exterior neighborhood $\{-\varepsilon < u < 0,\, 0 < v < \varepsilon\}$ of $B_c$ in $D$. Because the spacelike slice $\overline{\Sigma}_0$ meets $B_c$ transversally inside this quadrant, $X < 0$ on a full punctured collar of $B_c$ in $\overline{\Sigma}_0$, so $\overline{S} \cap B_c = \emptyset$.

For (b), $T|_{B_b}$ is a nontrivial Killing field on the Riemannian $2$-sphere $(B_b, \gamma_b)$. Every zero of a nontrivial Killing field on a Riemannian surface is a non-degenerate rotation of index $+1$ (a vanishing $1$-jet forces the field to vanish identically), so by Poincar\'e--Hopf $T|_{B_b}$ has exactly two zeros $p_+, p_- \in B_b$, and its flow on $B_b$ has a least positive period $P = 2\pi/\omega_0 > 0$. The isometry $I = \exp(PT)$ fixes $B_b$ pointwise and preserves the normal connection on $NB_b$, hence scales the two null normal lines by constants $c$ and $c^{-1}$ ($c > 0$). If $c = 1$, then $I(p_+) = p_+$ and $dI_{p_+} = \mathrm{Id}_{T_{p_+} M}$, forcing $I \equiv \mathrm{Id}$ on the connected open exterior $D$ (and its closure $\overline{D}$). This is impossible for two independent reasons: first, along the timelike cylinder $\mathcal{T} \subset \{X < 0\}$, the orbits of $T$ would be closed timelike curves in $D$, contradicting global hyperbolicity; second, at $B_c$ one has $dI|_{NB_c} = \operatorname{diag}(e^{\kappa_c P}, e^{-\kappa_c P}) \neq \mathrm{Id}$ since $\kappa_c > 0$. Thus $c \neq 1$, so $\kappa_b := |\ln c|/P > 0$.

Near $p_\pm \in B_b$, the unit inward normal $\nu$ to $B_b$ in $\overline{\Sigma}_0$ is spacelike and orthogonal to $B_b$; writing $\nu = \frac{1}{\sqrt{2}}(L_+ - L_-)$ in a null normal basis with $g(L_+, L_-) = -1$ gives $\nabla_\nu T = \pm\frac{\kappa_b}{\sqrt{2}}(L_+ + L_-)$, which is timelike with $g(\nabla_\nu T, \nabla_\nu T) = -\kappa_b^2$. Expanding $T$ in boundary normal coordinates $(r, y)$ on $\overline{\Sigma}_0$ centered at $p_\pm$ yields~\eqref{eq:polar-cone}. On a sufficiently small half-ball $r + |y| < \varepsilon$ ($r > 0$), any zero of $X$ obeys $|\omega_0^2 |y|^2 - \kappa_b^2 r^2| \le C(r + |y|)^3$, which bounds $|y|/r$ uniformly away from $0$ and $\infty$ (excluding any further branches approaching $p_\pm$). Setting $y = r\rho\theta$ ($\theta \in S^1$) and applying the implicit function theorem to $r^{-2} X(r, r\rho\theta) = \omega_0^2 \rho^2 - \kappa_b^2 + O(r)$ produces, for each small $r > 0$, a unique circle of zeros of $X$ bounding a polar disk on which $X < 0$. Hence exactly one annular end of $S$ approaches each pole $p_\pm$.
\end{proof}

\begin{proposition}[Automatic exclusion of ergoregion islands and simple connectivity of $U$]
\label{prop:no-islands-simply-connected}
Under the hypotheses of Theorem~\ref{thm:main}:
\begin{enumerate}
\item[\textup{(a)}] The spatial ergosurface $S = \{X = 0\} \cap \Sigma_0$ is connected (diffeomorphic to an open cylinder $(0,1) \times S^1$) with closure $\overline{S} = S \cup \{p_+, p_-\}$ meeting $\partial\overline{\Sigma}_0$ precisely at the two poles $p_\pm \in B_b$.
\item[\textup{(b)}] The ergoregion $E = \{X > 0\} \cap D$ is connected (there are no detached ergoregion islands) and has $\overline{E} \cap \overline{\Sigma}_0$ strictly disjoint from $B_c$.
\item[\textup{(c)}] The timelike exterior $U = \{X < 0\} \cap D$ is connected and simply connected ($\pi_1(U) = \{1\}$).
\end{enumerate}
\end{proposition}

\begin{proof}
Because $\overline{\Sigma}_0 \cong [0,1] \times S^2$ is compact, the closure $\overline{S_0}$ of every connected component $S_0$ of $S$ is compact in $\overline{\Sigma}_0$. By Lemma~\ref{lem:horizon-collars}(a), $\overline{S_0} \cap B_c = \emptyset$. On $B_b \setminus \{p_+, p_-\}$, $T$ is a nonzero tangent vector to the spacelike sphere $B_b$, so $X > 0$ there; hence $\overline{S_0} \cap \partial\overline{\Sigma}_0 \subset \{p_+, p_-\}$. By Lemma~\ref{lem:ergosurface-grad}, $Y|_{S_0}$ has no critical points, so the global maximum and global minimum of the continuous function $Y|_{\overline{S_0}}$ cannot be attained in $S_0$ and cannot coincide (otherwise $Y|_{S_0}$ would be constant, contradicting $d(Y|_{S_0}) \neq 0$). Therefore $\overline{S_0}$ must contain both poles $p_+$ and $p_-$. Since Lemma~\ref{lem:horizon-collars}(b) provides exactly one annular end of $S$ approaching $p_+$ and one approaching $p_-$, $S$ can have only one connected component.

Because $Y|_S$ is a smooth proper submersion onto the open interval between $Y(p_-)$ and $Y(p_+)$ with compact fibers (since $\overline{S}$ avoids $B_c$ and $B_b \setminus \{p_+, p_-\}$), the normalized gradient flow of $Y|_S$ trivializes $S \cong (0,1) \times S^1$ (cf.\ \cite[Observation~1, p.~11]{Ale26}). Since $X$ changes sign transversally across the single connected surface $S$ (Condition~(E)), $X > 0$ on $B_b \setminus \{p_+, p_-\}$, and $X < 0$ near $B_c$ and on the polar disks, both $E \cap \Sigma_0$ and $U \cap \Sigma_0$ are connected: any two points of $U \cap \Sigma_0$ can be joined in $\Sigma_0$ by a curve transverse to $S$, and each excursion into $E \cap \Sigma_0$ can be rerouted along the $X < 0$ collar of the connected cylinder $S$.

Finally, the generator of $\pi_1(S) \cong \mathbb{Z}$ is represented by a small polar circle around $p_+$, which bounds a disk inside the polar $\{X < 0\}$ region constructed in Lemma~\ref{lem:horizon-collars}(b). Thickening $U \cap \Sigma_0$ and $E \cap \Sigma_0$ by open collars of $S$, the Seifert--van Kampen theorem yields a surjection from $\pi_1(\Sigma_0) = \{1\}$ onto $\pi_1(U \cap \Sigma_0)$ sending $\pi_1(S)$ to the identity (cf.\ \cite[Observation~1]{Ale26}). Thus $\pi_1(U \cap \Sigma_0) = \{1\}$, and the stationary splitting $U \simeq \mathbb{R}_t \times (U \cap \Sigma_0)$ gives $\pi_1(U) = \{1\}$.
\end{proof}

\section{Nonexistence of Invariant Quasi-Horizons for $\Lambda > 0$}
\label{sec:quasi-horizon}

As a standalone $\Lambda > 0$ result resolving the global obstruction explicitly left open in \cite[Remark~4.1]{Ale26} (independent of Section~\ref{sec:Z-extension}, which handles ergoregion degeneration directly via Hypothesis~4), we rule out any nonempty invariant quasi-horizon in $D$ without asymptotic flatness. The proof adapts the four-step time-of-flight minimization argument of \cite[Definition~2.3 and pp.~3--4]{CG10} (stated there for asymptotically flat or Kaluza--Klein asymptotically flat domains) to our $\Lambda > 0$ exterior, anchored on the separating inner-trapped cylinder $\mathcal{T}$ of Hypothesis~3, and closes independently via a self-contained second-order adjusted null index-form variation (playing the role of \cite[Proposition~3.3]{CGS09} without depending on it).

\begin{definition}[Invariant quasi-horizon, cf.\ {\cite[Definition~2.3]{CG10}}]
\label{def:quasi-horizon}
A closed subset $K \subset D$ is an \emph{invariant quasi-horizon} in $(D, g)$ if $K$ is a union of pairwise disjoint smooth (not necessarily embedded) $T$-invariant null hypersurfaces in $D$, called \emph{leaves}, such that every maximally extended null geodesic in $D$ initially tangent to a leaf remains in $K$.
\end{definition}

\begin{theorem}[$\Lambda > 0$ quasi-horizon nonexistence]
\label{thm:no-quasi-horizon}
Under standing assumptions \textup{(A1)}--\textup{(A3)} and Hypotheses~1--3 of Theorem~\ref{thm:main}, $(D, g)$ contains no nonempty invariant quasi-horizon $K \subset D$. More generally, under \textup{(A1)}--\textup{(A3)} and Hypothesis~3 alone, Steps~2--4 below exclude any nonempty invariant quasi-horizon $K \subset D$ satisfying $K \subset D_{\mathrm{in}}$ and $K \subset I^+(\mathcal{T}) \cap I^-(\mathcal{T})$ (where $D_{\mathrm{in}}$ is the inward component of $D \setminus \mathcal{T}$ toward which $\theta_\pm^{\mathrm{in}}(S_{\mathcal{T}}) < 0$).
\end{theorem}

\begin{proof}
Suppose for contradiction that $K \subset D$ is a nonempty invariant quasi-horizon.

\smallskip
\noindent\textbf{Step 1: Confinement of $K$ to the inward component $D_{\mathrm{in}}$.}
At every point $p \in K$, the tangent hyperplane $\Pi = T_p \mathring{K}$ to the leaf through $p$ is null and contains $T(p)$. Because a null hyperplane in signature $(-,+,+,+)$ contains no timelike vectors, $g(T,T)(p) \ge 0$, so $K \subset \{X \ge 0\} \cap D = \overline{E} \cap D$. By Hypothesis~3, the connected compact spacelike $2$-surface $S_{\mathcal{T}} \subset \Sigma_0$ separates $\overline{\Sigma}_0$ into two open components adjacent to $B_b$ and $B_c$ respectively, so the stationary timelike cylinder $\mathcal{T} = \mathbb{R}_t \times S_{\mathcal{T}} \subset U = \{X < 0\}$ separates $D$ into an inward component $D_{\mathrm{in}}$ (adjacent to $B_b$) and an outward component $D_{\mathrm{out}}$ (adjacent to $B_c$). Since $\overline{E} \cap D$ is connected (Proposition~\ref{prop:no-islands-simply-connected}), disjoint from $\mathcal{T} \subset \{X < 0\}$, and meets $B_b$ in its closure, we have
\[
K \subset \overline{E} \cap D \subset D_{\mathrm{in}}, \qquad K \cap \mathcal{T} = \emptyset.
\]
By $T$-invariance of $K$ and the splitting $D = \mathbb{R}_t \times \Sigma_0$, the slice $K_0 := K \cap (\{0\} \times \Sigma_0)$ is nonempty, closed in $D$, and contained in $D_{\mathrm{in}}$.

\smallskip
\noindent\textbf{Step 2: Existence of a time-of-flight minimizer.}
Writing $K_0 := K \cap (\{0\} \times \Sigma_0)$ (nonempty, closed in $D$, and contained in $D_{\mathrm{in}}$ by $T$-invariance and $K \subset D_{\mathrm{in}}$), consider the family of future-directed causal curves
\[
\mathcal{C} := \bigl\{\gamma : [0,1] \to D \text{ future-directed causal} \;\big|\; \gamma(0) \in \mathcal{T},\; \gamma(1) \in \mathcal{T},\; \gamma([0,1]) \cap K_0 \neq \emptyset\bigr\}.
\]
First, $\mathcal{C}$ is nonempty: pick $p_0 \in K_0 \subset D$. Using $K \subset I^+(\mathcal{T}) \cap I^-(\mathcal{T})$ (implied by $D = I^+(\mathcal{T}) \cap I^-(\mathcal{T})$ in Hypothesis~3), there exist $q_- \in \mathcal{T}$ with $p_0 \in I^+(q_-)$ and $q_+ \in \mathcal{T}$ with $p_0 \in I^-(q_+)$; concatenating a future-directed timelike curve from $q_-$ to $p_0$ with one from $p_0$ to $q_+$ produces a curve in $\mathcal{C}$.

For every $\gamma \in \mathcal{C}$, define its \emph{time of flight} $\tau_\gamma := t(\gamma(1)) - t(\gamma(0))$. Since $t$ is strictly increasing along future-directed causal curves and $\gamma$ leaves $\mathcal{T}$ to visit $K_0 \subset \{t=0\} \cap D_{\mathrm{in}}$, we have $t(\gamma(0)) < 0 < t(\gamma(1))$ and $\tau_\gamma > 0$. Set $\mathring{\tau} := \inf_{\gamma \in \mathcal{C}} \tau_\gamma \ge 0$, and let $\{\gamma_i\}_{i=1}^\infty \subset \mathcal{C}$ be a minimizing sequence with $\tau_{\gamma_i} \to \mathring{\tau}$. Fixing a reference curve $\gamma_{\mathrm{ref}} \in \mathcal{C}$ with time of flight $T_0 := \tau_{\gamma_{\mathrm{ref}}} > 0$, we have for all sufficiently large $i$:
\[
-(T_0 + 1) \le t(\gamma_i(0)) < 0 < t(\gamma_i(1)) \le T_0 + 1.
\]
Hence $\gamma_i(0)$ lies in the compact set $C_- := [-(T_0+1), 0] \times S_{\mathcal{T}} \subset D$ and $\gamma_i(1)$ lies in the compact set $C_+ := [0, T_0+1] \times S_{\mathcal{T}} \subset D$. By global hyperbolicity of $(D,g)$, the causal diamond $J^+(C_-; D) \cap J^-(C_+; D)$ is compact in $D$ and contains the image of every $\gamma_i$. By the limit-curve lemma in globally hyperbolic spacetimes, a subsequence converges uniformly (after reparametrization) to a future-directed $C^0$ causal curve $\mathring{\gamma} : [0,1] \to D$ with endpoints $\mathring{\gamma}(0) \in C_- \subset \mathcal{T}$, $\mathring{\gamma}(1) \in C_+ \subset \mathcal{T}$, meeting the closed set $K_0$ at some $\mathring{p} = \mathring{\gamma}(s_0)$ ($s_0 \in (0,1)$), and attaining $\tau_{\mathring{\gamma}} = \mathring{\tau}$. Since $\mathring{p} \notin \mathcal{T}$ and $t$ strictly increases along future-directed causal curves, $\mathring{\tau} > 0$.

\smallskip
\noindent\textbf{Step 3: Inward confinement, smoothness, and transversality.}
Set $s_- := \sup\{s \in [0, s_0) : \mathring{\gamma}(s) \in \mathcal{T}\}$ and $s_+ := \inf\{s \in (s_0, 1] : \mathring{\gamma}(s) \in \mathcal{T}\}$. Then $0 \le s_- < s_0 < s_+ \le 1$, and the trimmed restriction $\mathring{\gamma}|_{[s_-, s_+]}$ still belongs to $\mathcal{C}$ with time of flight $t(\mathring{\gamma}(s_+)) - t(\mathring{\gamma}(s_-)) \le \mathring{\tau}$. By minimality of $\mathring{\tau}$ and strict monotonicity of $t$ along future-directed causal curves, $s_- = 0$ and $s_+ = 1$. Since $\mathring{\gamma}(s_0) = \mathring{p} \in D_{\mathrm{in}}$ and $\mathcal{T}$ separates $D$, it follows that $\mathring{\gamma}((0,1)) \subset D_{\mathrm{in}}$.

Let $\tau_- := t(\mathring{\gamma}(0)) < 0$ and $\tau_+ := t(\mathring{\gamma}(1)) > 0$, and write $S_\tau := \{\tau\} \times S_{\mathcal{T}}$. On $[0, s_0]$, $\mathring{\gamma}$ must be an achronal (hence smooth, after affine reparametrization) null geodesic: otherwise $\mathring{\gamma}(0) \ll \mathring{p}$, so pushing $\mathring{\gamma}(0)$ slightly forward in $t$ along the timelike cylinder $\mathcal{T}$ would still connect to $\mathring{p}$ by a timelike curve, strictly reducing $\tau_\gamma < \mathring{\tau}$. Likewise $\mathring{\gamma}|_{[s_0, 1]}$ is a smooth null geodesic. By the standard first-variation argument (e.g.\ \cite[Lemma~50, p.~298]{ONe83}), $\mathring{\gamma}$ meets $S_{\tau_-}$ and $S_{\tau_+}$ orthogonally; because $\mathcal{T} = \mathbb{R}_t \times S_{\mathcal{T}}$ is timelike and $\mathring{\gamma}((0, 1)) \subset D_{\mathrm{in}}$, orthogonality to $S_{\tau_\pm}$ forces $\mathring{\gamma}$ to leave $\mathcal{T}$ strictly inwardly into $D_{\mathrm{in}}$ at $\mathring{\gamma}(0)$ and to arrive at $\mathcal{T}$ strictly inwardly from $D_{\mathrm{in}}$ at $\mathring{\gamma}(1)$.

Let $\mathring{K}$ be the null leaf of $K$ passing through $\mathring{p}$. The past null geodesic segment $\mathring{\gamma}|_{[0, s_0]}$ must intersect $\mathring{K}$ transversally at $\mathring{p}$: otherwise $\dot{\mathring{\gamma}}(s_0^-) \in T_{\mathring{p}}\mathring{K}$, and by the defining property of an invariant quasi-horizon its maximal extension in $D$---including $\mathring{\gamma}(0) \in \mathcal{T}$---would lie in $K$, contradicting $K \cap \mathcal{T} = \emptyset$. By the same argument, $\mathring{\gamma}|_{[s_0, 1]}$ meets $\mathring{K}$ transversally at $\mathring{p}$. Because $(D, g)$ is time-oriented and both segments are future-directed null vectors transverse to the null hyperplane $T_{\mathring{p}}\mathring{K}$, both cross an embedded local disk $W_0 \subset \mathring{K}$ around $\mathring{p}$ with the \emph{same} transverse orientation (from the local past side of $W_0$ to the local future side of $W_0$). Consequently, every $C^0$-small deformation of $\mathring{\gamma}$ near $\mathring{p}$ still intersects $W_0 \subset \mathring{K}$. If $\mathring{\gamma}$ had a corner at $\mathring{p}$, an arbitrarily $C^0$-small deformation would produce a timelike curve $\hat{\gamma}$ with the same endpoints on $\mathcal{T}$ still meeting $W_0$ at some point $\hat{p}$. Applying the stationary isometry $\phi^T_{-t(\hat{p})}$, the curve $\bar{\gamma} := \phi^T_{-t(\hat{p})}(\hat{\gamma})$ is a timelike curve in $\mathcal{C}$ (since $\mathcal{T}$ and $\mathring{K}$ are $T$-invariant) with the same time of flight $\mathring{\tau}$, which can then be deformed to strictly shorter time of flight $< \mathring{\tau}$, a contradiction (cf.\ \cite[pp.~3--4]{CG10}). Thus $\mathring{\gamma}$ is a single smooth null geodesic from $S_{\tau_-}$ to $S_{\tau_+}$.

\smallskip
\noindent\textbf{Step 4: Local minimization and self-contained null index-form contradiction (cf.\ \cite[Proposition~3.3]{CGS09}).}
Because $\mathring{\gamma}$ crosses the local embedded null disk $W_0 \subset \mathring{K}$ transversally at $\mathring{p}$, there exists a $C^0$-neighborhood $\mathcal{U}$ of $\mathring{\gamma}$ such that every causal curve $\gamma \in \mathcal{U}$ from $S_{\tau_-}$ to $\mathcal{T}$ intersects $W_0 \subset \mathring{K}$ at some point $p_\gamma$. Then $\phi^T_{-t(p_\gamma)}(\gamma) \in \mathcal{C}$ has the same time of flight as $\gamma$, forcing $t(\gamma(1)) - \tau_- \ge \mathring{\tau}$. Consequently, $\mathring{\gamma}$ minimizes the time of flight amongst all causal curves in $\mathcal{U}$ from $S_{\tau_-}$ to $\mathcal{T}$.

We now derive a self-contained second-variation contradiction directly (matching the role of \cite[Proposition~3.3]{CGS09} without depending on it, and handling any terminal focal points without assuming focal-point-free normal exponential maps). Reparametrize $\mathring{\gamma} : [0, \ell] \to D$ affinely as a future-directed null geodesic with tangent $k := \dot{\mathring{\gamma}}$, starting orthogonally and inwardly from $S_{\tau_-}$ (so $k(0) = a\,\ell_+^{\mathrm{in}}(S_{\tau_-})$ for some $a > 0$) and arriving orthogonally and inwardly at $S_{\tau_+}$ (so $k(\ell) = -b\,\ell_-^{\mathrm{in}}(S_{\tau_+})$ for some $b > 0$, since $-k(\ell)$ is past-directed inward). Choose an orthonormal basis $\{E_1(0), E_2(0)\}$ of $T_{\mathring{\gamma}(0)} S_{\tau_-} \subset k(0)^\perp$ and parallel-transport it along $\mathring{\gamma}$ to an orthonormal screen frame $\{E_1(\lambda), E_2(\lambda)\} \subset k(\lambda)^\perp$. At $\lambda = \ell$, $k(\ell)^\perp = T_{\mathring{\gamma}(\ell)} S_{\tau_+} \oplus \mathbb{R} k(\ell)$, so there exist $c_1, c_2 \in \mathbb{R}$ such that $V_i(\lambda) := E_i(\lambda) + \frac{\lambda}{\ell} c_i k(\lambda)$ satisfies $V_i(0) \in T_{\mathring{\gamma}(0)} S_{\tau_-}$, $V_i(\ell) \in T_{\mathring{\gamma}(\ell)} S_{\tau_+}$ (forming an orthonormal basis of $T_{\mathring{\gamma}(\ell)} S_{\tau_+}$), $g(V_i, k) \equiv 0$, and $g(\nabla_k V_i, \nabla_k V_i) = \frac{c_i^2}{\ell^2} g(k, k) \equiv 0$. Choosing smooth variations $\Gamma_i : (-\varepsilon, \varepsilon) \times [0, \ell] \to D$ of $\mathring{\gamma}$ with $\Gamma_i(s, 0) \in S_{\tau_-}$, $\Gamma_i(s, \ell) \in S_{\tau_+}$, and variation field $V_i$, the second variation of the energy functional $E(\Gamma_i(s, \cdot)) = \frac{1}{2}\int_0^\ell g(\partial_\lambda \Gamma_i, \partial_\lambda \Gamma_i)\, d\lambda$ sums (under our curvature convention $R(V,W)U = \nabla_V\nabla_W U - \nabla_W\nabla_V U - \nabla_{[V,W]}U$) to
\begin{align*}
\sum_{i=1}^2 E''_{V_i}(0)
&= \sum_{i=1}^2 g\bigl(\mathrm{II}_{S_{\tau_+}}(V_i(\ell), V_i(\ell)),\, k(\ell)\bigr)
   - \sum_{i=1}^2 g\bigl(\mathrm{II}_{S_{\tau_-}}(V_i(0), V_i(0)),\, k(0)\bigr) \\
&\quad + \int_0^\ell \sum_{i=1}^2 g\bigl(R(E_i, k) E_i,\, k\bigr)\, d\lambda \\
&= a\,\theta_+^{\mathrm{in}}(S_{\tau_-}) + b\,\theta_-^{\mathrm{in}}(S_{\tau_+}) - \int_0^\ell \operatorname{Ric}(k, k)\, d\lambda
 = a\,\theta_+^{\mathrm{in}}(S_{\tau_-}) + b\,\theta_-^{\mathrm{in}}(S_{\tau_+}) < 0,
\end{align*}
using $\theta_S(\ell) = -\operatorname{tr}_q g(\mathrm{II}_S, \ell)$ and $\operatorname{Ric}(k, k) = \Lambda g(k, k) = 0$. Pick $i \in \{1, 2\}$ with $E''_{V_i}(0) = -2\delta < 0$, and write $h(\lambda) := \frac{1}{2}\partial_s^2|_{s=0} g(\partial_\lambda \Gamma_i, \partial_\lambda \Gamma_i)$ (so $\int_0^\ell h(\lambda)\, d\lambda = -2\delta$). Choose a smooth vector field $T_{\mathrm{aux}}$ along $\mathring{\gamma}$ with $g(T_{\mathrm{aux}}, k) \equiv -1$ (and extend $T_{\mathrm{aux}}$ smoothly across the variation $\Gamma_i(s, \lambda)$, e.g.\ by parallel transport in $s$), set $f(\lambda) := \int_0^\lambda \bigl(h(u) + \frac{2\delta}{\ell}\bigr)\, du$ (which obeys $f(0) = f(\ell) = 0$), and define the second-order adjusted variation $\widetilde\Gamma(s, \lambda) := \exp_{\Gamma_i(s, \lambda)}\bigl(\frac{1}{2} s^2 f(\lambda) T_{\mathrm{aux}}\bigr)$ with the same endpoints on $S_{\tau_-}$ and $S_{\tau_+}$. Then $\partial_s|_{s=0} g(\partial_\lambda \widetilde\Gamma, \partial_\lambda \widetilde\Gamma) = 2g(\nabla_k V_i, k) = 0$ and
\[
\frac{1}{2}\frac{\partial^2}{\partial s^2}\Big|_{s=0} g(\partial_\lambda \widetilde\Gamma, \partial_\lambda \widetilde\Gamma)
= h(\lambda) + g\bigl(\nabla_k(f T_{\mathrm{aux}}), k\bigr)
= h(\lambda) - f'(\lambda) = -\frac{2\delta}{\ell} < 0
\]
uniformly on $[0, \ell]$. For all sufficiently small $s > 0$, $\lambda \mapsto \widetilde\Gamma(s, \lambda)$ is therefore a smooth strictly timelike curve in $\mathcal{U}$ from $S_{\tau_-}$ to $S_{\tau_+}$; nudging its future endpoint slightly backward in $t$ along the timelike cylinder $\mathcal{T}$ yields a nearby timelike curve in $\mathcal{U}$ from $S_{\tau_-}$ to $\mathcal{T}$ with time of flight strictly less than $\mathring{\tau}$, a contradiction.
\end{proof}

\section{Local Collar, Ergoregion Extension, and Global Extension of $Z$}
\label{sec:Z-extension}

We now construct the local $\Lambda > 0$ Hawking and rotational Killing fields near $B_b$ (adapting the return-map jet scaling of \cite[Theorem~4.2]{Ale26} and the bifurcation Carleman weight of \cite{Fan25}), establish quantitative non-null $\Lambda > 0$ $T$-conditional unique continuation, prove two-pole matching on $U$ via stationary harmonic analyticity and an $(X, Y)$-band argument, and replace the $\Lambda = 0$ ergoregion sweep-out of \cite[Propositions~3.1--3.3]{Ale26} under Hypothesis~4 to construct a global smooth commuting rotational Killing field $Z$ on $\overline{D}$.

\subsection{Local Hawking and rotational Killing fields near $B_b$}

\begin{proposition}[Local $2\pi$-periodic rotational Killing field on an embedded $T$-saturated collar $\Omega_H$]
\label{prop:local-collar}
There exists an embedded open $T$-invariant collar $\Omega_H \cong (0, \rho_0) \times \mathbb{R}_{t_b} \times B_b \subset D$ of the exterior side of $\mathcal{H}_b^\pm \cup B_b$ (with smooth outer boundary $\partial_{\mathrm{out}}\Omega_H \cong \{\rho_0\} \times \mathbb{R}_{t_b} \times B_b$ in $D$) and smooth Killing vector fields $K_b, Z$ on $\Omega_H$ (extending smoothly to $\mathcal{H}_b^\pm \cup B_b$) such that:
\begin{enumerate}
\item[\textup{(a)}] $[T, K_b] = [T, Z] = 0$, $K_b|_{B_b} \equiv 0$, $K_b$ is tangent to the null generators of $\mathcal{H}_b^\pm$ with constant surface gravity $\kappa_b > 0$ (from Lemma~\ref{lem:horizon-collars}(b)), and $K_b$ is future-directed strictly timelike on $\Omega_H \cap D$;
\item[\textup{(b)}] $K_b = T + \Omega_b Z$ on $\Omega_H$ with $\Omega_b := -\omega_0 = -2\pi/P < 0$ (equivalently $Z = \frac{1}{\omega_0}(T - K_b)$), $Z$ generates an effective $2\pi$-periodic circle action on $\Omega_H$ (with $Z|_{B_b} = \frac{P}{2\pi} T|_{B_b}$), and $\Omega_H \cap U$ contains a nonempty polar neighborhood of each pole $p_+, p_- \in B_b$;
\item[\textup{(c)}] the outer boundary $S_H := \partial_{\mathrm{out}}\Omega_H \cap E$ is smooth, embedded, timelike, $T$- and $Z$-invariant, strictly classically (hence strictly $T$-conditionally) pseudoconvex toward $E \setminus \Omega_H$, and in the meridian plane its interior angles $\vartheta_L, \vartheta_R$ with $\partial E \cap D$ inside $E \setminus \Omega_H$ converge to $\arctan(\omega_0/\kappa_b) \in (0, \pi/2)$ as $\rho_0 \downarrow 0$, hence satisfy $\vartheta_L, \vartheta_R < \pi/2$.
\end{enumerate}
\end{proposition}

\begin{proof}
We construct the unit-boost Killing field $\hat{K}_b$ near $B_b$ in three purely local steps without invoking any of the global smallness or Mars--Simon hypotheses \textup{(E1)}--\textup{(C2)} of \cite[p.~15]{Fan25}:
\begin{enumerate}
\item \emph{All-orders boost-jet compatibility on $\mathcal{H}_b^+ \cup \mathcal{H}_b^-$ via return-map scaling (cf.\ \cite[Theorem~4.2, pp.~60--61]{Ale26}):} Choose smooth future-directed and past-directed null normal sections $L_+, L_- \in \Gamma(NB_b)$ normalized by $g(L_+, L_-)|_{B_b} = \frac{1}{2}$ so that $L_+ + L_-$ points into $D$. In the normal exponential Kruskal coordinates $(\tilde{u}_+, \tilde{u}_-, \theta) \mapsto \exp_\theta(\tilde{u}_+ L_+(\theta) + \tilde{u}_- L_-(\theta))$ on a small symmetric box $O = (-\varepsilon, \varepsilon)^2 \times B_b$ around $B_b$ in $M$, we have $g|_{B_b} = d\tilde{u}_+\, d\tilde{u}_- + \gamma_b$, $\mathcal{H}_b^+ \cap O = \{\tilde{u}_- = 0\}$, $\mathcal{H}_b^- \cap O = \{\tilde{u}_+ = 0\}$, exterior quadrant $D \cap O = \{\tilde{u}_+ > 0,\, \tilde{u}_- > 0\}$, causal quadrants $Q_+ := \{\tilde{u}_+ \ge 0,\, \tilde{u}_- \le 0\}$ and $Q_- := \{\tilde{u}_+ \le 0,\, \tilde{u}_- \ge 0\}$, and model boost field $D_b := \tilde{u}_+\partial_{\tilde{u}_+} - \tilde{u}_-\partial_{\tilde{u}_-}$ (which is future-directed timelike on $D \cap O$ and coincides on $(\mathcal{H}_b^+ \cup \mathcal{H}_b^-) \cap O$ with the affine null-generator datum of \cite[Proposition~8.4, p.~67]{Fan25}). By Lemma~\ref{lem:horizon-collars}(b), the return isometry $I := \exp(PT)$ fixes $B_b$ pointwise and scales $L_\pm$ by $c^{\pm 1}$ with $c \neq 1$; setting $I_0 := I$ if $c > 1$ and $I_0 := I^{-1}$ if $c < 1$ gives $c_0 > 1$ such that naturality of the exponential map yields $I_0(\tilde{u}_+, \tilde{u}_-, \theta) = (c_0 \tilde{u}_+, c_0^{-1} \tilde{u}_-, \theta)$ on $O \cap I_0^{-1}(O)$, hence $I_{0*} D_b = D_b$ and $I_0^*(\mathcal{L}_{D_b} g) = \mathcal{L}_{D_b} g$. In the Taylor expansion of $g_{\alpha\beta}(\tilde{u}_+, \tilde{u}_-, \theta)$ at $B_b = \{\tilde{u}_+ = \tilde{u}_- = 0\}$, $I_0^* g = g$ forces $\partial_{\tilde{u}_+}^p \partial_{\tilde{u}_-}^q g_{\alpha\beta}(0, 0, \theta) = 0$ whenever $p - q + w(\alpha, \beta) \neq 0$ (where the boost weight $w(\alpha, \beta) \in \{-2, -1, 0, 1, 2\}$ counts $+1$ for each $\tilde{u}_+$ index, $-1$ for each $\tilde{u}_-$ index, and $0$ for $\theta$ indices), while $\mathcal{L}_{D_b}$ multiplies every surviving monomial $\tilde{u}_+^p \tilde{u}_-^q\, dx^\alpha \otimes dx^\beta$ by $p - q + w(\alpha, \beta) = 0$. Therefore $\mathcal{L}_{D_b} g$ vanishes to infinite order at $B_b$. Along $\mathcal{H}_b^+ \cap O = \{\tilde{u}_- = 0\}$, every iterate $I_0^k(\tilde{u}_+, 0, \theta) = (c_0^k \tilde{u}_+, 0, \theta)$ with $k \le 0$ remains inside $\mathcal{H}_b^+ \cap O$ (since $c_0 > 1$), so $I_0^k$ maps the sub-neighborhood $\{|\tilde{u}_-| < c_0^k \varepsilon\} \cap O$ of $(\tilde{u}_+, 0, \theta)$ smoothly into $O$. Differentiating $I_0^{k*}(\mathcal{L}_{D_b} g) = \mathcal{L}_{D_b} g$ at $(\tilde{u}_+, 0, \theta) \in \mathcal{H}_b^+ \cap O$ for any multi-index $m = (m_+, m_-, m_\theta)$ and $k \le 0$ gives
\begin{align*}
\bigl|\partial^m(\mathcal{L}_{D_b} g)_{\alpha\beta}(\tilde{u}_+, 0, \theta)\bigr|
&= c_0^{k(m_+ - m_- + w(\alpha, \beta))}\bigl|\partial^m(\mathcal{L}_{D_b} g)_{\alpha\beta}(c_0^k \tilde{u}_+, 0, \theta)\bigr|\\
&\le C_N c_0^{k(N + m_+ - m_- + w(\alpha, \beta))}|\tilde{u}_+|^N
\end{align*}
for every $N \ge 1$; picking $N > |m_+ - m_- + w(\alpha, \beta)|$ and sending $k \to -\infty$ yields $\nabla^m(\mathcal{L}_{D_b} g) \equiv 0$ on $\mathcal{H}_b^+ \cap O$, and symmetrically (applying $I_0^k$ with $k \ge 0$ on $\{|\tilde{u}_+| < c_0^{-k}\varepsilon\} \cap O$, where every axis iterate $(0, c_0^{-k}\tilde{u}_-, \theta)$ remains in $\mathcal{H}_b^- \cap O$) sending $k \to +\infty$ yields $\nabla^m(\mathcal{L}_{D_b} g) \equiv 0$ on $\mathcal{H}_b^- \cap O$ for all $m \ge 0$.
\item \emph{Local characteristic Killing construction in $Q_\pm$, smooth gluing along $\mathcal{S}_0$, and zero-edge-cutoff Carleman extension into $D \cap O_1$:} For any smooth vector field $X$ with deformation tensor $\pi_{ab} := (\mathcal{L}_X g)_{ab} = \nabla_a X_b + \nabla_b X_a$, contracting the Ricci commutator using $\operatorname{Ric}(g) = \Lambda g$ gives the identity $\nabla^a \pi_{ab} - \frac{1}{2}\nabla_b(\operatorname{tr}\pi) = \Box_g X_b + \operatorname{Ric}_{bc} X^c = (\Box_g + \Lambda) X_b$. In particular, since $\nabla^m(\mathcal{L}_{D_b} g) \equiv 0$ on $(\mathcal{H}_b^+ \cup \mathcal{H}_b^-) \cap O$ for all $m \ge 0$, $(\Box_g + \Lambda) D_b$ vanishes to infinite order on both null faces. By local well-posedness of the linear characteristic initial-value problem for wave equations on smooth intersecting null hypersurfaces (cf.\ \cite[Section~8.1]{Fan25} and references therein, relabeling $B_c \mapsto B_b$; no global assumption \textup{(E1)}--\textup{(C2)} enters), shrinking $O$ slightly yields unique smooth solutions $\hat{K}_b^\pm$ on $Q_+ \cap O$ and $Q_- \cap O$ to $(\Box_g + \Lambda)\hat{K}_b^\pm = 0$ with characteristic data $\hat{K}_b^\pm = D_b$ on $(\mathcal{H}_b^+ \cup \mathcal{H}_b^-) \cap O$. Put $W^\pm := \hat{K}_b^\pm - D_b$ on $Q_\pm \cap O$. Then $W^\pm = 0$ on $(\mathcal{H}_b^+ \cup \mathcal{H}_b^-) \cap O$ and $(\Box_g + \Lambda)W^\pm = -(\Box_g + \Lambda)D_b$ vanishes to infinite order on both faces. Along the null hypersurface $\mathcal{H}_b^+ \cap O = \{\tilde{u}_- = 0\}$, the conormal $d\tilde{u}_-$ is null and its metric dual $(d\tilde{u}_-)^\sharp$ is collinear with $\partial_{\tilde{u}_+}$, so $g^{\tilde{u}_-\tilde{u}_-} = 0$ and $g^{\tilde{u}_-\theta^A} = 0$ identically while $g^{\tilde{u}_+\tilde{u}_-} \neq 0$; hence evaluating $(\Box_g + \Lambda)W^\pm = -(\Box_g + \Lambda)D_b = 0$ along $\mathcal{H}_b^+ \cap O$ (where all tangential derivatives of $W^\pm$ vanish) yields a homogeneous linear first-order transport ODE along the null generators $\partial_{\tilde{u}_+}$ for $\partial_{\tilde{u}_-} W^\pm$, with zero initial datum on $B_b$ (from $W^\pm = 0$ on $\mathcal{H}_b^-$). Therefore $\partial_{\tilde{u}_-} W^\pm \equiv 0$ on $\mathcal{H}_b^+ \cap O$, and symmetrically $\partial_{\tilde{u}_+} W^\pm \equiv 0$ on $\mathcal{H}_b^- \cap O$, so $W^\pm = 0$ and $\nabla W^\pm = 0$ along both faces. Consequently the deformation tensor $\pi^\pm := \mathcal{L}_{\hat{K}_b^\pm} g = \mathcal{L}_{D_b} g + \mathcal{L}_{W^\pm} g$ vanishes identically on $(\mathcal{H}_b^+ \cup \mathcal{H}_b^-) \cap O$. Because $\mathcal{L}_{\hat{K}_b^\pm}(\operatorname{Ric}(g) - \Lambda g) = 0$ and the wave equation $(\Box_g + \Lambda)\hat{K}_b^\pm = 0$ enforces the exact harmonic gauge $\operatorname{div}\pi^\pm - \frac{1}{2} d(\operatorname{tr}\pi^\pm) = 0$, the linearized $\Lambda$-vacuum Einstein equation reduces to a homogeneous linear normally hyperbolic wave system $\Box_g \pi^\pm + \mathcal{R}(\pi^\pm) = 0$ (with smooth zeroth-order curvature endomorphism $\mathcal{R}$) on $Q_\pm \cap O$ with zero characteristic data on $(\mathcal{H}_b^+ \cup \mathcal{H}_b^-) \cap O$; characteristic uniqueness forces $\pi^\pm \equiv 0$, so $\hat{K}_b^\pm$ is a smooth Killing vector field on $Q_\pm \cap O$. Moreover, $\nabla^m(\mathcal{L}_{W^\pm} g) = -\nabla^m(\mathcal{L}_{D_b} g) = 0$ on $(\mathcal{H}_b^+ \cup \mathcal{H}_b^-) \cap O$ for all $m \ge 0$, and at $B_b$ we have $(W^\pm, \nabla W^\pm)|_{B_b} = (0, 0)$; induction via the deformation identity $\nabla_\alpha \nabla_\beta W_\gamma = -R_{\beta\gamma\alpha\delta} W^\delta + \frac{1}{2}(\nabla_\alpha \pi_{\beta\gamma} + \nabla_\beta \pi_{\alpha\gamma} - \nabla_\gamma \pi_{\alpha\beta})$ ($\pi := \mathcal{L}_{W^\pm} g$) gives $\nabla^k W^\pm|_{B_b} = 0$ for all $k \ge 0$.

Now introduce local double-null optical functions $(u_+, u_-)$ around $B_b$ with $\mathcal{H}_b^+ \cap O = \{u_- = 0\}$, $\mathcal{H}_b^- \cap O = \{u_+ = 0\}$, $D \cap O = \{u_+ > 0,\, u_- > 0\}$, $Q_+ \cap O = \{u_+ \ge 0,\, u_- \le 0\}$, $Q_- \cap O = \{u_+ \le 0,\, u_- \ge 0\}$, and double-null optical generators $L_+^{\mathrm{opt}}, L_-^{\mathrm{opt}}$ satisfying $L_+^{\mathrm{opt}}(u_-) = L_-^{\mathrm{opt}}(u_+) = \Omega$, $L_+^{\mathrm{opt}}(u_+) = L_-^{\mathrm{opt}}(u_-) = 0$, $g(L_+^{\mathrm{opt}}, L_-^{\mathrm{opt}}) = \Omega$ with $\Omega|_{B_b} = \frac{1}{2}$ (\cite[Lemma~6.1, pp.~46--47]{Fan25}). On the smooth timelike hypersurface $\mathcal{S}_0 := \{u_+ + u_- = 0\} \subset (Q_+ \cup Q_-) \cap O$, the piecewise Killing field $\hat{K}_b^{\mathrm{caus}}$ (equal to $\hat{K}_b^\pm$ on $Q_\pm \cap O$) has all one-sided jets at $B_b = \mathcal{S}_0 \cap \{u_+ = u_- = 0\}$ matching $D_b$, hence defines $C^\infty$ Cauchy data $(\hat{K}_b^{\mathrm{caus}}, \nabla_L \hat{K}_b^{\mathrm{caus}})|_{\mathcal{S}_0}$ along the smooth spacelike geodesic congruence $L$ initialized on $\mathcal{S}_0$ by $L|_{\mathcal{S}_0} := L_+^{\mathrm{opt}} + L_-^{\mathrm{opt}}$ (strictly transverse to $\mathcal{S}_0$ since $L(u_+ + u_-)|_{B_b} = 2\Omega|_{B_b} = 1 > 0$). Solving the single linear Jacobi ODE $\nabla_L \nabla_L \hat{K}_b = R(L, \hat{K}_b)L$ from $\mathcal{S}_0$ yields a global smooth vector field $\hat{K}_b$ on a full neighborhood $O_1 \subset O$ of $B_b$. Because $\hat{K}_b^\pm$ is Killing on $Q_\pm \cap O$, it satisfies the same Jacobi ODE on every segment of $L$ inside $Q_\pm \cap O$; by ODE uniqueness from $\mathcal{S}_0$, $\hat{K}_b \equiv \hat{K}_b^\pm$ on all of $(Q_+ \cup Q_-) \cap O_1$.

Construct the coherent $\Lambda$-vacuum wave--transport tensors $(W_R, V_{\mathrm{tr}})$ ($V_{\mathrm{tr}} := (B, \dot{B}, P,\allowbreak \nabla B, \nabla\dot{B}, \nabla P)$) of Lemma~\ref{lem:T-cond-UC} below for $\hat{K}_b$ along $L$ (with $\omega|_{\mathcal{S}_0} = 0$; Lemma~\ref{lem:T-cond-UC} does not depend on Proposition~\ref{prop:local-collar}). Since $\mathcal{L}_{\hat{K}_b} g \equiv 0$ on $(Q_+ \cup Q_-) \cap O_1$, every component $\phi$ of $(W_R, V_{\mathrm{tr}})$ is $C^\infty$ on $O_1$ and vanishes identically on $(Q_+ \cup Q_-) \cap O_1$, hence vanishes to infinite order on $(\mathcal{H}_b^+ \cup \mathcal{H}_b^-) \cap O_1$. Consequently, its exterior truncation $\tilde{\phi} := \mathbf{1}_{D \cap O_1}\phi$ belongs directly to $C^\infty(O_1)$ with support in $\overline{D} \cap O_1$ (eliminating any need for an edge cutoff $\chi(u_+ u_- \delta^{-1})$ along $\mathcal{H}_b^+ \cup \mathcal{H}_b^-$). Around any $x_0 \in B_b$, let $h_\varepsilon := \varepsilon^{-1}(u_+ + \varepsilon)(u_- + \varepsilon)$ be the local bifurcate pseudoconvex weight of \cite[Lemmas~6.1--6.2, pp.~46--48]{Fan25} ($h_\varepsilon(x_0) = \varepsilon$, classically pseudoconvex with $k = 0$ symmetry fields) and set $e_\varepsilon := \varepsilon^{11} N_{x_0}$ on $B_{\varepsilon^{10}}(x_0)$ (where $N_{x_0}$ is the squared coordinate radius of \cite[eq.~(3.13)]{Fan25}). For sufficiently small $\varepsilon > 0$, $\sup_{B_{\varepsilon^{10}}(x_0)} |D^j e_\varepsilon| \le C\varepsilon^{11} \le \varepsilon^{10}$ for all $j \in \{0, 1, 2, 3\}$ independently of the choice of derivative norm, verifying the negligible-perturbation condition \cite[Definition~3.10, p.~19]{Fan25}, while $L(h_\varepsilon)(x_0) = (L_+^{\mathrm{opt}} + L_-^{\mathrm{opt}})(h_\varepsilon)(x_0) = 2\Omega(x_0) = 1 > 0$ directly verifies the transport hypothesis \cite[eq.~(3.36), p.~24]{Fan25} for $G = L$. Fix a smooth cutoff $\chi_0 \in C^\infty([0, \infty))$ with $\chi_0 \equiv 1$ on $[0, \frac{1}{2}]$ and $\chi_0 \equiv 0$ on $[\frac{3}{4}, \infty)$, and multiply $(\mathbf{1}_{D \cap O_1} W_R, \mathbf{1}_{D \cap O_1} V_{\mathrm{tr}})$ solely by the radial cutoff $\chi_{\mathrm{rad}} := \chi_0(N_{x_0}/\varepsilon^{20}) \in C_0^\infty(B_{\varepsilon^{10}}(x_0))$ (vanishing identically on $\{N_{x_0} \ge \frac{3}{4}\varepsilon^{20}\}$, strictly before the chart boundary $\partial B_{\varepsilon^{10}}(x_0) = \{N_{x_0} = \varepsilon^{20}\}$, cf.\ \cite[p.~74]{Fan25}). The resulting $C_0^\infty(B_{\varepsilon^{10}}(x_0))$ test tensors have cutoff derivatives supported on $\{u_+ \ge 0,\, u_- \ge 0,\, \frac{1}{2}\varepsilon^{20} \le N_{x_0} \le \frac{3}{4}\varepsilon^{20}\}$ (where $h_\varepsilon + e_\varepsilon \ge \varepsilon + \frac{1}{2}\varepsilon^{31}$, strictly separated from $B_{\varepsilon^{40}}(x_0) \cap D$ where $h_\varepsilon + e_\varepsilon = \varepsilon + O(\varepsilon^{39})$). Applying \cite[Proposition~3.12 (eq.~(3.35)) with $k = 0$ and Lemma~3.14 (eq.~(3.37))]{Fan25}, absorbing the interior wave--transport couplings for large $\lambda \ge C(\varepsilon)$, and sending $\lambda \to +\infty$ forces $(W_R, V_{\mathrm{tr}}) \equiv 0$ on $B_{\varepsilon^{40}}(x_0) \cap D$. Covering compact $B_b$ by finitely many such balls (and repeating symmetrically on $\{u_+ < 0, u_- < 0\}$ with $(u_+, u_-, L) \mapsto (-u_+, -u_-, -L)$) yields $\mathcal{L}_{\hat{K}_b} g \equiv 0$ on a shrunken neighborhood $O_1$ of $B_b$.
\item \emph{Commutation $[T, \hat{K}_b] \equiv 0$ on $O_1$:} Both $T$ and $\hat{K}_b$ are Killing on $O_1$, so $[T, \hat{K}_b]$ is a Killing field on $O_1$. On $B_b$, $\hat{K}_b \equiv 0$ and $T|_{B_b} \in TB_b$, so $[T, \hat{K}_b]|_{B_b} \equiv 0$. Moreover, $T$ preserves $B_b$, the future null normal line subbundle $\mathbb{R} L_+ \subset NB_b$, and the past null normal line subbundle $\mathbb{R} L_- \subset NB_b$, on which $\nabla \hat{K}_b|_{B_b} = \operatorname{diag}(0, 0, +1, -1)$ on $TB_b \oplus \mathbb{R} L_+ \oplus \mathbb{R} L_-$ (eigenvalue $+1$ on the future generator $L_+$ and $-1$ on the past generator $L_-$); hence $\mathcal{L}_T(\nabla \hat{K}_b)|_{B_b} = 0$, which gives $\nabla([T, \hat{K}_b])|_{B_b} = 0$. By Killing $1$-jet uniqueness on connected $O_1$, $[T, \hat{K}_b] \equiv 0$ on $O_1$.
\end{enumerate}
In the normal exponential Kruskal coordinates $(\tilde{u}_+, \tilde{u}_-, \theta)$ above, we have $\hat{K}_b = \tilde{u}_+\partial_{\tilde{u}_+} - \tilde{u}_-\partial_{\tilde{u}_-} + O(|\tilde{u}_+, \tilde{u}_-|^2)$. Because $\hat{K}_b$ is null on both $\{\tilde{u}_- = 0\}$ and $\{\tilde{u}_+ = 0\}$, the smooth function $g(\hat{K}_b, \hat{K}_b)$ vanishes identically on $\{\tilde{u}_- = 0\} \cup \{\tilde{u}_+ = 0\}$. Dividing successively by $\tilde{u}_+$ and $\tilde{u}_-$ via Hadamard's lemma gives a smooth function $q_b(\tilde{u}_+, \tilde{u}_-, \theta)$ with $g(\hat{K}_b, \hat{K}_b) = -\tilde{u}_+ \tilde{u}_-\, q_b(\tilde{u}_+, \tilde{u}_-, \theta)$ and $q_b(0, 0, \theta) = 1 > 0$. Shrinking $O_1$ around $B_b$ yields $g(\hat{K}_b, \hat{K}_b) < 0$ uniformly throughout $D \cap O_1 = \{\tilde{u}_+ > 0,\, \tilde{u}_- > 0\}$.

By Lemma~\ref{lem:horizon-collars}(b) (and the return-map jet argument of \cite[Theorem~4.2, pp.~60--61]{Ale26}), the return isometry $I = \exp(PT)$ fixes $B_b$ pointwise and acts on the future/past null normal lines by $c = e^{\tilde\kappa_b P}$ and $c^{-1} = e^{-\tilde\kappa_b P}$ with $\tilde\kappa_b := (\ln c)/P \neq 0$ ($|\tilde\kappa_b| = \kappa_b > 0$), matching $d\exp(\tilde\kappa_b P \hat{K}_b)|_{NB_b}$. Define
\[
Z := \frac{P}{2\pi}\bigl(T - \tilde\kappa_b \hat{K}_b\bigr) \qquad \text{on } O_1.
\]
Then $Z$ is a smooth Killing field on $O_1$ commuting with $T$ and restricting on $B_b$ to $\frac{P}{2\pi} T|_{B_b}$ (which has minimal period $2\pi$). Since $\hat{K}_b|_{B_b} \equiv 0$, the flow $\exp(s \hat{K}_b)$ is defined for all $|s| \le \kappa_b P$ on a sufficiently small neighborhood $O_2 \subset O_1$ of $B_b$; because $T$ is complete and $[T, \hat{K}_b] = 0$, the isometry $\exp(2\pi Z) = \exp(PT) \circ \exp(-\tilde\kappa_b P \hat{K}_b)$ is well-defined on $O_2$, fixes $B_b$ pointwise, and has identity differential at every $q \in B_b$, hence equals $\mathrm{Id}$ on $O_2$. Near each pole $p_\pm \in B_b$, $Z(p_\pm) = 0$ and therefore $T = \tilde\kappa_b \hat{K}_b$ is timelike along exterior axis points in $O_2 \cap D$, proving that $O_2 \cap U$ contains a nonempty open polar neighborhood of each pole $p_\pm$. Because $t$ is future-increasing (assumption~\textup{(A2)}), $T = \partial_t$ with $dt(T) = 1 > 0$ is future-directed timelike on $U$, while $\hat{K}_b$ is future-directed timelike on $D \cap O_2$; comparing their time orientations at an exterior axis point forces $\tilde\kappa_b = \kappa_b > 0$ (and $c = e^{\kappa_b P} > 1$). Setting $K_b := \kappa_b \hat{K}_b$ gives $K_b = T - \omega_0 Z = T + \Omega_b Z$ with $\Omega_b := -\omega_0 = -2\pi/P < 0$, proving (a) and (b).

To construct the embedded $T$-saturated collar $\Omega_H$ and its pseudoconvex outer boundary $S_H$ without self-intersections, average any smooth future-directed null normal section $L_b^+$ along $B_b$ over the $2\pi$-periodic isometric $Z$-action $\psi_\theta := \exp(\theta Z)$ on $O_2$ (every translate lies in the same open half-line $\mathbb{R}_{>0} L_b^+ \subset NB_b$) and normalize the conjugate past-directed null normal section $L_b^-$ by $g(L_b^+, L_b^-) = \frac{1}{2}$ so that $e_1 := L_b^+ + L_b^-$ is unit spacelike pointing into $D$ and $e_0 := L_b^+ - L_b^-$ is unit future-directed timelike. This produces a smooth $U(1)$-equivariant Lorentz-orthonormal frame $(e_0, e_1)$ of $NB_b$. The orthogonal normal exponential map (matching the Section~\ref{sec:circularity-and-W} null normalization $u_b := V_K + U_K$, $v_b := V_K - U_K$)
\[
\Psi_b(U_K, V_K, y) := \exp_y(U_K e_0 + V_K e_1) = \exp_y\bigl(u_b L_b^+(y) + v_b L_b^-(y)\bigr)
\]
identifies $(-\varepsilon_0, \varepsilon_0)^2 \times B_b$ with a neighborhood of $B_b$ in $O_2$ in which $D$ corresponds to $\mathcal{U}_b(\varepsilon_0) := \{u_b > 0,\, v_b > 0\} = \{V_K > |U_K|\}$, $K_b = \kappa_b(V_K\partial_{U_K} + U_K\partial_{V_K}) = \kappa_b(u_b\partial_{u_b} - v_b\partial_{v_b})$, and $Z$ acts on $B_b$ only. Setting $\rho_b := \sqrt{u_b v_b} = \sqrt{V_K^2 - U_K^2} > 0$ and $t_b := \frac{1}{2\kappa_b}\ln(u_b/v_b)$ on $\mathcal{U}_b(\varepsilon_0)$, we have $K_b(\rho_b) = 0$, $K_b(t_b) = 1$, $Z(\rho_b) = Z(t_b) = 0$, and $T = K_b - \Omega_b Z = \partial_{t_b} - \Omega_b Z|_{B_b}$. Because $\overline{\Sigma}_0 = \{t = 0\} \cup B_b \cup B_c$ is a smooth compact embedded spacelike $3$-manifold with boundary $B_b$ in $M$, near $B_b$ it is a smooth graph $u_b = v_b \tilde{\lambda}_b(v_b, y)$ with $\tilde{\lambda}_b > 0$ smooth up to $v_b = 0$; since $\partial_{v_b}\rho_b|_{v_b = 0} = \sqrt{\tilde{\lambda}_b(0, y)} > 0$, the inverse function theorem expresses $\Sigma_0$ near $B_b$ as the smooth graph
\begin{equation}\label{eq:Sigma0-collar-graph-b}
t_b = F_b(\rho_b, y) := \frac{1}{2\kappa_b}\ln\tilde{\lambda}_b\bigl(v_b(\rho_b, y), y\bigr), \qquad F_b \in C^\infty([0, \rho_1] \times B_b).
\end{equation}
Set $M_b := \sup_{[0, \rho_1] \times B_b} |F_b| < \infty$ and pick $\rho_0 \in (0, \rho_1]$ small enough that $\rho_0 e^{\kappa_b M_b} < \varepsilon_0$. For every $(\rho_b, y) \in (0, \rho_0) \times B_b$, the $T$-orbit segment of duration $-F_b(\rho_b, y)$ connects $(\rho_b, F_b(\rho_b, y), y) \in \Sigma_0$ inside $\mathcal{U}_b(\varepsilon_0)$ to the local slice $\Sigma_b^{(0)} := \{t_b = 0,\, 0 < \rho_b < \rho_0\}$, inducing on each sphere $\{\rho_b = \mathrm{const}\}$ the map $\Phi_{\rho_b}(y) := \exp(\Omega_b F_b(\rho_b, y) Z|_{B_b})(y)$. Because $T = \partial_{t_b} - \Omega_b Z|_{B_b}$ is everywhere transverse to $\Sigma_0 = \{t_b = F_b\}$ in $D$ and $T(t_b - F_b) = 1 + \Omega_b Z|_{B_b}(F_b)$ equals $1 > 0$ at $p_\pm \in B_b$, we have $1 + \Omega_b Z|_{B_b}(F_b(\rho_b, y)) > 0$ on $(0, \rho_0) \times B_b$; thus $\Phi_{\rho_b} : B_b \to B_b$ is a local diffeomorphism homotopic to $\mathrm{Id}_{B_b}$, hence a degree-$1$ diffeomorphism. Since every $T$-orbit in $D$ intersects the global Cauchy slice $\Sigma_0$ in a unique point and has trivial $\mathbb{R}_T$-stabilizer, no two distinct $T$-translates of $\Sigma_b^{(0)}$ can meet in $D$. Therefore the saturation map
\begin{equation}\label{eq:bh-collar-diffeo}
\Xi_b : (0, \rho_0) \times \mathbb{R} \times B_b \longrightarrow D, \qquad
(\rho_b, \tau, \tilde{y}) \longmapsto \exp(\tau T)\bigl(\Psi_b(0, \rho_b, \tilde{y})\bigr)
\end{equation}
is a smooth diffeomorphism onto an embedded open $T$-saturated collar $\Omega_H := \mathcal{C}_b(\rho_0) \subset D$ in which $K_b$ and $Z$ extend globally by $T$-invariance (with $Z$ complete and $2\pi$-periodic on $\Omega_H$), and the outer boundary $\partial_{\mathrm{out}}\Omega_H = \{\rho_b = \rho_0\}$ is smoothly embedded in $D$.

For pseudoconvexity of $S_H = \{\rho_b = \rho_0\} \cap E$, set $f := \rho_b^2 = V_K^2 - U_K^2$ (invariant under $K_b$, $Z$, and $T$). By $T$- and $K_b$-equivariance, it suffices to test at $(U_K, V_K, y) = (0, \rho_0, y) \in \Sigma_b^{(0)}$, where $g|_{B_b} = -dU_K^2 + dV_K^2 + \gamma_b$, $df = 2\rho_0\,dV_K$ is spacelike (making $S_H$ timelike), and any $g$-null vector $w$ of unit norm in a fixed auxiliary Riemannian metric tangent to $\{f = \rho_0^2\}$ has $w^V = 0$ and $|w^U|$ uniformly bounded away from $0$ as $\rho_0 \downarrow 0$. Since $\operatorname{Hess}_g f|_{(0,\rho_0,y)} = 2\,dV_K^2 - 2\,dU_K^2 + O(\rho_0)$, we obtain
\[
(\operatorname{Hess}_g f)_{(0,\rho_0,y)}(w, w) = -2(w^U)^2 + O(\rho_0) < 0
\]
for all sufficiently small $\rho_0 > 0$, proving strict classical pseudoconvexity toward $E \setminus \Omega_H$. Finally, in the polar expansion~\eqref{eq:polar-cone} ($X = \omega_0^2 |y|^2 - \kappa_b^2 \rho_b^2 + O((\rho_b + |y|)^3)$), the meridian interior angle between $\{\rho_b = \rho_0\}$ and $\{X = 0\} \cap \{|y| \approx (\kappa_b/\omega_0)\rho_b\}$ inside $E \setminus \Omega_H$ converges to $\frac{\pi}{2} - \arctan(\kappa_b/\omega_0) = \arctan(\omega_0/\kappa_b) \in (0, \pi/2)$ as $\rho_0 \downarrow 0$, hence satisfies $\vartheta_L, \vartheta_R < \pi/2$ for all sufficiently small $\rho_0 > 0$.
\end{proof}

\subsection{Extension across $U$, $\Lambda > 0$ ergoregion sweep-out, and smooth extension to $\mathcal{H}_c \cup B_c$}

We first record the two $\Lambda > 0$ analytic ingredients needed to run the ergoregion sweep-out of \cite[Sections~2--3.4.2]{Ale26} across non-null hypersurfaces.

\begin{lemma}[$\Lambda > 0$ non-null $T$-conditional unique continuation of Killing fields]
\label{lem:T-cond-UC}
Let $(M,g)$ be a smooth four-dimensional Lorentzian manifold solving $\operatorname{Ric}(g) = \Lambda g$, and let $T$ be a smooth nowhere-vanishing Killing field on a neighborhood $\mathcal{V}$ of $p \in M$. Let $\rho \in C^2(\mathcal{V})$ satisfy $\rho(p) = 0$, $g^{-1}(d\rho, d\rho)(p) \neq 0$ (non-null level surface), $T(\rho) = 0$, and strict $T$-conditional pseudoconvexity at $p$:
\[
(\nabla^2 \rho)_p(V,V) < 0 \qquad \forall\, 0 \neq V \in T_p M \text{ with } d\rho_p(V) = 0,\; g_p(V,V) = 0,\; g_p(V, T_p) = 0.
\]
If $Z$ is a smooth Killing field on $O = \{\rho < 0\}$ with $[T, Z] = 0$, then $Z$ extends uniquely to a smooth Killing field on a connected neighborhood $\mathcal{V}' \subset \mathcal{V}$ of $p$ satisfying $[T, Z] = 0$.
\end{lemma}

\begin{proof}
Choose a smooth $T$-invariant congruence of affinely parametrized geodesics transverse to $\{\rho = 0\}$ near $p$ with tangent $L$ satisfying $[T, L] = 0$ and $L(\rho)(p) > 0$, shrink to a flow box in which every geodesic crosses a common $T$-invariant section in $O$, and extend $Z$ across $\{\rho = 0\}$ by the Jacobi equation $\nabla_L \nabla_L Z = R(L, Z)L$ from its data on $O$. Because $T$ is Killing and $[T, L] = 0$, $[T, Z] = \mathcal{L}_T Z$ solves the same homogeneous Jacobi ODE with zero initial data on $O$, whence $[T, Z] = 0$ identically on the flow box.

Following the coherent tensor convention of \cite[\S4.2, pp.~63--64]{Ale26} (cf.\ \cite[\S2.1]{IK13}, avoiding the printed sign/index typo in \cite[eq.~(8.20)]{Fan25}), define $\pi_{ab} := (\mathcal{L}_Z g)_{ab}$, let $\omega_{ab} = -\omega_{ba}$ be the unique $2$-form solving $\nabla_L \omega_{ab} = \pi_{ac}\nabla_b L^c - \pi_{bc}\nabla_a L^c$ with $\omega = 0$ on $O$, and set
\[
B_{ab} := \tfrac{1}{2}(\pi_{ab} + \omega_{ab}), \qquad
\dot{B}_{ab} := \nabla_L B_{ab}, \qquad
P_{abc} := \nabla_a \pi_{bc} - \nabla_b \pi_{ac} - \nabla_c \omega_{ab}.
\]
Let $B \odot S$ denote the tensor derivation $(B \odot S)_{i_1\dots i_k} := \sum_{s=1}^k B_{i_s}{}^j S_{i_1\dots j\dots i_k}$ (with negative dual action on upper indices), and put $\mathcal{D} S := \mathcal{L}_Z S - B \odot S$ and $W_R := \mathcal{D}\operatorname{Riem}$. Since $B_{ab} + B_{ba} = \pi_{ab}$, we have $\mathcal{D} g = 0$, so $\mathcal{D}$ commutes with metric contractions. Moreover, lowering the upper index of the connection variation $(\mathcal{L}_Z \nabla)^c{}_{ai} = \frac{1}{2}g^{cj}(\nabla_a \pi_{ij} + \nabla_i \pi_{aj} - \nabla_j \pi_{ai})$ yields the exact identity
\[
g_{jc}(\mathcal{L}_Z \nabla)^c{}_{ai} - \nabla_a B_{ij}
= \tfrac{1}{2}\bigl(\nabla_i \pi_{aj} - \nabla_j \pi_{ai} - \nabla_a \omega_{ij}\bigr)
= \tfrac{1}{2} P_{ija},
\]
so the $\nabla_a B$ terms cancel identically in $[\mathcal{D}, \nabla]$: for any covariant tensor $S$,
\[
\bigl(\mathcal{D}(\nabla S) - \nabla(\mathcal{D} S)\bigr)_{a i_1\dots i_k}
= -B_a{}^j \nabla_j S_{i_1\dots i_k} - \tfrac{1}{2}\sum_{s=1}^k P_{i_s}{}^j{}_a S_{i_1\dots j\dots i_k}.
\]
Applying this identity twice and tracing with $g^{ab}$ eliminates all second derivatives of $B$, yielding $|[\mathcal{D}, \Box_g]\operatorname{Riem}| \le C(|B| + |\nabla B| + |P| + |\nabla P|)$. Since $\operatorname{Ric}(g) = \Lambda g$ with constant $\Lambda$, the contracted second Bianchi identity gives $\nabla^e R_{eabc} = 0$, and applying $\nabla^e$ to the second Bianchi identity yields the exact $\Lambda$-vacuum curvature wave equation $\Box_g \operatorname{Riem} = \mathcal{Q}(\operatorname{Riem}, \operatorname{Riem}) + 2\Lambda \operatorname{Riem}$, where $\mathcal{Q}$ is quadratic and algebraic in $\operatorname{Riem}$ and $g^{-1}$. Applying $\mathcal{D}$ (using $\mathcal{D} g = 0$) gives
\[
|\Box_g W_R| \le C\bigl(|W_R| + |B| + |\nabla B| + |P| + |\nabla P|\bigr).
\]
Meanwhile, the transport closure $\nabla_L J_{\mathrm{tr}} = C_1 J_{\mathrm{tr}} + C_2 W_R$ for $J_{\mathrm{tr}} := (B, \dot{B}, P)$ (cf.\ \cite[eqs.~(4.6)--(4.7), p.~63]{Ale26} and \cite[Lemmas~2.6 and~2.7]{IK13}) holds directly with arbitrary Ricci tensor: writing $C := \mathcal{L}_Z\nabla$ and raising the second index in $B^\sharp$ and $g(P_X Y, V) := \frac{1}{2} P(Y, V, X)$, the identity above reads $C_X = \nabla_X B^\sharp + P_X$; the Jacobi equation $\nabla_L\nabla_L Z = R(L, Z)L$ gives $C_L L = 0$, whence $\nabla_L(\pi(L, L)) = 0$, the induced homogeneous ODE for $\pi(L, \cdot)$, the defining ODE for $\omega$, and vanishing on $O$ yield $\pi(L, \cdot) = 0$, $\omega(L, \cdot) = 0$ (hence $B(L, \cdot) = B(\cdot, L) = 0$), and $P_L = 0$ along $L$. Symmetry $C_L Y = C_Y L$ then gives $(\nabla_L B^\sharp) Y = -B^\sharp(\nabla_Y L) + P_Y L$; substituting $C_X = \nabla_X B^\sharp + P_X$ into the curvature variation $(\mathcal{L}_Z R)(L, Y) = (\nabla_L C)_Y - (\nabla_Y C)_L$ yields the exact identity $(\nabla_L P)_Y = (\mathcal{D} R)(L, Y) + R(L, B^\sharp Y) - P_{\nabla_Y L}$, and differentiating the equation for $\nabla_L B^\sharp$ along $L$ closes $\nabla_L \dot{B}$ linearly in $(J_{\mathrm{tr}}, W_R)$. Commuting once with $\nabla$ gives, for $V_{\mathrm{tr}} := (J_{\mathrm{tr}}, \nabla J_{\mathrm{tr}})$,
\[
|\nabla_L V_{\mathrm{tr}}| \le C\bigl(|V_{\mathrm{tr}}| + |W_R| + |\nabla W_R|\bigr),
\]
where all norms are taken in a fixed auxiliary Riemannian metric on a relatively compact neighborhood of $p$. Because $[T, Z] = [T, L] = 0$, every tensor in $(W_R, V_{\mathrm{tr}})$ satisfies $\mathcal{L}_T W_R = 0$, $\mathcal{L}_T V_{\mathrm{tr}} = 0$ and vanishes identically on $O$.

To verify the quantitative Carleman hypotheses of \cite[Definitions~3.8--3.10, Proposition~3.12 (eq.~(3.35)), and Lemma~3.14]{Fan25}, introduce a $T$-flow box $(t_0, x^1, x^2, x^3)$ centered at $p = (0, 0)$ with $T = \partial_{t_0}$; in this $T$-invariant coordinate frame, every scalar component $\phi$ of $(W_R, V_{\mathrm{tr}})$ satisfies $T(\phi) = \partial_{t_0}\phi = 0$, and connection lower-order terms in $\Box_g$ and $\nabla_L$ are absorbed into the right-hand sides above. Let $Q_2 \rho(x)$ be the transverse quadratic Taylor polynomial of $\rho$ at $x = 0$, and put $\tilde\rho(x) := Q_2 \rho(x) + \eta |x|^2$ for sufficiently small $\eta > 0$. Since $\rho(x) = Q_2 \rho(x) + o(|x|^2)$, on a small neighborhood of $0$ we have $\{\tilde\rho \le 0\} \setminus \{x = 0\} \subset O$, $T(\tilde\rho) \equiv 0$, $g^{-1}(d\tilde\rho, d\tilde\rho)(0) = g^{-1}(d\rho, d\rho)(0) \neq 0$, $L(\tilde\rho)(0) = L(\rho)(0) > 0$, and strict $T$-conditional pseudoconvexity at $0$ is preserved. Set
\[
h_\varepsilon(x) := \varepsilon + \tilde\rho(x), \qquad
e_\varepsilon(t_0, x) := \varepsilon^{11}\bigl(t_0^2 + |x|^2\bigr), \qquad
f_\varepsilon := \ln(h_\varepsilon + e_\varepsilon)
\]
on the coordinate ball $B_{\varepsilon^{10}}(0)$. For sufficiently small $\varepsilon > 0$, $\sup_{B_{\varepsilon^{10}}} |D^j e_\varepsilon| \le C\varepsilon^{11} \le \varepsilon^{10}$ for all $0 \le j \le 3$ independently of the choice of derivative norm, verifying \cite[Definition~3.10]{Fan25}; moreover $h_\varepsilon(0) = \varepsilon$, $T(h_\varepsilon) \equiv 0$, and $\sum_{j=1}^4 \varepsilon^j |D^j h_\varepsilon| = O(\varepsilon)$ verifies \cite[(3.16)]{Fan25}; the leading term of \cite[(3.17)]{Fan25} is $(g^{-1}(d\rho, d\rho)(0))^2 > 0$; and $L(h_\varepsilon)(0) = L(\rho)(0) > 0$ verifies \cite[(3.36)]{Fan25}. For \cite[(3.18)]{Fan25}, strict $T$-conditional pseudoconvexity states that the quadratic form $-\nabla^2\tilde\rho|_0(V, V)$ is strictly positive on the null cone $\{g_0(V, V) = 0\}$ inside $W_0 := \ker d\tilde\rho_0 \cap T_0^\perp$; by Finsler's quadratic-form separation lemma on the compact unit sphere of $W_0$, there exists $\mu \in \mathbb{R}$ such that $(\mu g - \nabla^2\tilde\rho)_0(V, V) \ge c_0 |V|^2$ on $W_0$, and compactness of the unit sphere in $T_0 M$ supplies $C_1 > 0$ such that $(\mu g - \nabla^2\tilde\rho)_0(V, V) + C_1(|d\tilde\rho_0(V)|^2 + |g_0(T_0, V)|^2) \ge \frac{c_0}{2} |V|^2$ for all $V \in T_0 M$, yielding \cite[(3.18)]{Fan25} for all sufficiently small $\varepsilon > 0$.

Fix a smooth radial cutoff $\chi(t_0, x) := \chi_0(\varepsilon^{-20}(t_0^2 + |x|^2)) \in C_0^\infty(B_{\varepsilon^{10}}(0))$ with $\chi_0 \equiv 1$ on $[0, 1/4]$ and $\chi_0 \equiv 0$ on $[3/4, \infty)$, and apply the weighted wave Carleman estimate \cite[Proposition~3.12, eq.~(3.35)]{Fan25} (with $V_1 = T$) to each component of $\chi W_R$ and the transport Carleman estimate \cite[Lemma~3.14, eq.~(3.37)]{Fan25} (with $G = L$) to each component of $\chi V_{\mathrm{tr}}$. On $\operatorname{supp}(W_R, V_{\mathrm{tr}}) \cap \operatorname{supp}(\nabla\chi)$, we have $\rho \ge 0$ (hence $\tilde\rho \ge 0$) and $t_0^2 + |x|^2 \ge \frac{1}{4}\varepsilon^{20}$, so $h_\varepsilon + e_\varepsilon \ge \varepsilon + \frac{1}{4}\varepsilon^{31}$; in particular, every cutoff commutator term---including $T(\chi\phi) = (T\chi)\phi$, since $T(\phi) = 0$---is supported where $e^{-\lambda f_\varepsilon} \le (\varepsilon + \frac{1}{4}\varepsilon^{31})^{-\lambda}$. Meanwhile, on the nonempty open neighborhood $U_\varepsilon := \{t_0^2 + |x|^2 < \frac{1}{4}\varepsilon^{20}\} \cap \{\tilde\rho(x) + \varepsilon^{11}(t_0^2 + |x|^2) < \frac{1}{8}\varepsilon^{31}\} \subset \{\chi \equiv 1\}$ of $0$, we have $e^{-\lambda f_\varepsilon} \ge (\varepsilon + \frac{1}{8}\varepsilon^{31})^{-\lambda}$ on $U_\varepsilon \cap \operatorname{supp}(W_R, V_{\mathrm{tr}})$ (where $\tilde\rho \ge 0$). Absorbing the interior wave and transport couplings on the right-hand side for sufficiently large $\lambda \ge C(\varepsilon)$, multiplying both sides by $(\varepsilon + \frac{1}{8}\varepsilon^{31})^\lambda$, and letting $\lambda \to +\infty$ drives all cutoff error terms to $0$ exponentially and forces $W_R = V_{\mathrm{tr}} = 0$ on $U_\varepsilon$. In particular $B = 0$, hence $\mathcal{L}_Z g = \pi = 2\operatorname{Sym}(B) = 0$ on $U_\varepsilon$, and uniqueness follows from ODE uniqueness along $L$.
\end{proof}

\begin{lemma}[$\Lambda > 0$ pseudoconvexity of the near-ergosurface wedge foliation $\{X = \delta\}$]
\label{lem:wedge-foliation}
At every point $p \in \{X = 0\} \cap D$, we have $g^{-1}(dX, dX)(p) > 0$, and every nonzero $V \in T_p M$ satisfying $g(V,V) = 0$, $g(V, T_p) = 0$, and $dX_p(V) = 0$ is collinear with $T_p$ ($V = c\,T_p$, $c \neq 0$) and satisfies
\begin{equation}\label{eq:hessian-X}
(\nabla^2(-X))_p(V,V) = -\frac{c^2}{2}\, g^{-1}(dX, dX)(p) < 0.
\end{equation}
Consequently, on every compact subset $K_{\mathrm{c}} \subset (\overline{E} \cap \Sigma_0) \setminus U_b$ (where $U_b$ is an open neighborhood of $B_b$ in $\overline{\Sigma}_0$ with $U_b \cap \Sigma_0 \subset \Omega_H$), there exists $\delta_1 > 0$ such that every level set $\{X = \delta\}$ ($0 < \delta \le \delta_1$) is non-null ($g^{-1}(dX, dX) > 0$) and strictly $T$-conditionally pseudoconvex in the direction of decreasing $X$ (from $\{X > \delta\}$ toward $\{X = 0\}$).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:ergosurface-grad}, at $p \in \{X = 0\} \cap D$, $T_p \neq 0$ is null and $g^{-1}(dX, dX)(p) > 0$. In Lorentzian signature $(-,+,+,+)$, two orthogonal nonzero null vectors must be collinear, so $V = c\,T_p$ ($c \neq 0$). Since $T$ is Killing, $T(X) = 0$ identically and $g(\nabla_T T, W) = -g(T, \nabla_W T) = -\frac{1}{2} W(X)$ for every vector $W$, i.e.\ $\nabla_T T = -\frac{1}{2}\nabla X$. Hence
\[
(\nabla^2 X)_p(T, T) = T(T(X)) - dX(\nabla_T T) = \frac{1}{2}\, g^{-1}(dX, dX)(p),
\]
and therefore $(\nabla^2(-X))_p(V, V) = -c^2(\nabla^2 X)_p(T, T) = -\frac{c^2}{2}\, g^{-1}(dX, dX)(p) < 0$, proving~\eqref{eq:hessian-X}. By $T$-invariance and compactness of $K_{\mathrm{c}}$, continuity of $g^{-1}(dX, dX)$ and $\nabla^2(\delta - X)$ on the compact unit-norm sphere bundle of $T$-orthogonal null tangent vectors to $\{X = \delta\}$ yields $\delta_1 > 0$ such that $\rho := \delta - X$ satisfies both $g^{-1}(d\rho, d\rho) > 0$ and the strict $T$-conditional pseudoconvexity condition of Lemma~\ref{lem:T-cond-UC} for all $0 < \delta \le \delta_1$.
\end{proof}

\begin{theorem}[Global smooth extension of $Z$ across $D$ and up to $\mathcal{H}_b^\pm \cup B_b \cup \mathcal{H}_c^\pm \cup B_c$]
\label{thm:global-Z}
The local rotational Killing field $Z$ of Proposition~\ref{prop:local-collar} extends uniquely to a global smooth Killing vector field $Z$ on all of $D$, commuting with $T$, extending smoothly (one-sidedly up to $\partial\overline{D}$) to $\overline{D} = D \cup \mathcal{H}_b^\pm \cup B_b \cup \mathcal{H}_c^\pm \cup B_c$, and restricting to a nontrivial Killing field tangent to $B_c$ and $\mathcal{H}_c^\pm$. Moreover, on $E \setminus \Omega_H$, the Gram determinant satisfies a uniform lower bound $W := g(T, Z)^2 - g(T, T) g(Z, Z) \ge \mu_*^2 > 0$.
\end{theorem}

\begin{proof}
We divide the extension into three steps.

\smallskip
\noindent\textbf{Step 1: Analyticity on $U$, two-pole matching of $Z_+$ and $Z_-$, and one-sided extension up to $\mathcal{H}_c^\pm \cup B_c$.}
On $U = \{X < 0\}$, the stationary Killing field $T$ is nowhere-vanishing and timelike, and $(U, g)$ solves $\operatorname{Ric}(g) = \Lambda g$. Around any point $q \in U$, solve locally for three $T$-invariant harmonic spatial coordinates $(x^1, x^2, x^3)$ ($\Box_g x^i = 0$, $T(x^i) = 0$) and a temporal harmonic coordinate $x^0 = t + f(x^1, x^2, x^3)$ solving $\Box_g(t + f) = 0$; because $T$ is timelike, the spatial inverse metric $g^{ij}$ on $T$-invariant functions is strictly positive definite, so both equations are linear elliptic PDEs on the spatial quotient. In these $T$-adapted spacetime harmonic coordinates $(x^0, x^1, x^2, x^3)$, the $T$-invariant metric components $g_{\mu\nu}(x^1, x^2, x^3)$ solve the quasilinear elliptic system $-\frac{1}{2} g^{ij}\partial_i\partial_j g_{\mu\nu} + Q_{\mu\nu}(g, \partial g) = \Lambda g_{\mu\nu}$ with real-analytic coefficients (the cosmological term $\Lambda g_{\mu\nu}$ is analytic of order zero). By elliptic analyticity (M\"uller zum Hagen~\cite{MzH70}), $(U, g)$ is real-analytic in this atlas.

By Proposition~\ref{prop:no-islands-simply-connected}(c), $U$ is connected and simply connected. On any connected simply connected real-analytic Lorentzian manifold $(M_{\mathrm{an}}, g)$, local Killing fields extend uniquely to global real-analytic Killing fields directly via the linear real-analytic Killing-transport connection $D^{\mathrm{Kill}}$ on $TM_{\mathrm{an}} \oplus \mathfrak{so}(TM_{\mathrm{an}})$ defined by~\eqref{eq:killing-transport} (cf.\ \cite{Nom60}): on any sufficiently small real-analytic coordinate ball $B \subset M_{\mathrm{an}}$ centered at a point carrying a local $D^{\mathrm{Kill}}$-parallel section $s$, radial $D^{\mathrm{Kill}}$-parallel transport from the center defines a real-analytic section $\tilde{s}$ on $B$ agreeing with $s$ near the center; since $D^{\mathrm{Kill}}\tilde{s}$ is real-analytic on $B$ and vanishes on an open neighborhood of the center, the analytic identity theorem forces $D^{\mathrm{Kill}}\tilde{s} \equiv 0$ on all of $B$; covering any curve by finitely many such balls gives unique continuation along every path, and simple connectivity yields monodromy-free global continuation. Because the two polar neighborhoods $U_+^{\mathrm{loc}}$ (near $p_+$) and $U_-^{\mathrm{loc}}$ (near $p_-$) inside $\Omega_H \cap U$ (Proposition~\ref{prop:local-collar}(b)) need not be connected to each other inside $\Omega_H \cap U$, applying this analytic continuation separately to $U_+^{\mathrm{loc}}$ and $U_-^{\mathrm{loc}}$ inside $U$ produces two global real-analytic Killing vector fields $Z_+$ and $Z_-$ on $U$. By real-analyticity from $U_\pm^{\mathrm{loc}}$, both satisfy $[T, Z_\pm] = 0$, hence preserve $X$ and $dY = \omega_T$; moreover, since $Z_\pm$ generates a $2\pi$-periodic flow on $U_\pm^{\mathrm{loc}}$, the constant $Z_\pm(Y)$ vanishes on $U_\pm^{\mathrm{loc}}$, hence $Z_\pm(Y) \equiv 0$ on $U$.

Since the ambient metric $g$ is smooth on $D$ and up to $\partial\overline{D}$, along any smoothly parametrized transverse family of curves $\alpha$ in $U$ approaching $\partial E \cap D$ or $\mathcal{H}_c^\pm \cup B_c$ from a fixed interior transversal, the pair $(Z_\pm, A_\pm := \nabla Z_\pm)$ solves the linear Killing-transport ODE
\begin{equation}\label{eq:killing-transport}
\nabla_{\dot\alpha} Z_\pm = A_\pm(\dot\alpha), \qquad (\nabla_{\dot\alpha} A_\pm)(W) = R(\dot\alpha, Z_\pm) W
\end{equation}
(consistent with $\nabla_L \nabla_L Z = R(L, Z)L$ for $W = \dot\alpha$ along a geodesic). Because $U$ lies locally on one side of the smooth embedded hypersurfaces $\partial E \cap D$ and $\mathcal{H}_c^\pm \cup B_c$, $(Z_\pm, \nabla Z_\pm)$ and all higher one-sided covariant derivatives extend smoothly up to $\partial E \cap D$ and $\mathcal{H}_c^\pm \cup B_c$ (still commuting with $T$ and preserving $X$ and $Y$).

We now prove $Z_+ \equiv Z_-$ on $U$. By Proposition~\ref{prop:no-islands-simply-connected}(a), $Y|_S : S \to (y_-, y_+)$ is a smooth proper submersion with compact connected $S^1$ fibers, where $y_\pm := Y(p_\pm)$ (say $y_- < y_+$). Choose $y_- < y_1' < y_1 < y_2 < y_2' < y_+$ sufficiently close to $y_-$ and $y_+$ respectively that the compact end subannuli $A_- := \{q \in S : y_1' \le Y(q) \le y_1\}$ and $A_+ := \{q \in S : y_2 \le Y(q) \le y_2'\}$ lie wholly inside $\partial E \cap \Omega_H$ near $p_-$ and $p_+$ respectively, and set $A' := \{q \in S : y_1' \le Y(q) \le y_2'\} \cong [y_1', y_2'] \times S^1$. Because $dX$ and $dY$ are linearly independent everywhere on $S$ (Lemma~\ref{lem:ergosurface-grad}), compactness of $A'$ yields a relatively compact open neighborhood $W_A \subset \Sigma_0$ of $A'$ on which the map $(X, Y) : W_A \to \mathbb{R}^2$ is a smooth submersion. Using an auxiliary smooth Riemannian metric on $W_A$ to choose a smooth right inverse of $d(X, Y)$, let $V$ be the smooth vector field on $W_A$ lifting $(1, 0)$ (so $V(X) = 1$ and $V(Y) = 0$), and denote its local flow by $\Phi_s$. By compactness of $A'$, there exists $\eta > 0$ such that $\Phi_s(q) \in W_A$ is defined for all $(s, q) \in [-\eta, 0] \times A'$. Define the compact local flow tube
\[
B := \bigl\{\Phi_s(q) : q \in A',\; -\eta \le s \le 0\bigr\} \subset \overline{U} \cap \Sigma_0.
\]
Along each flow line we have $X(\Phi_s(q)) = s$ and $Y(\Phi_s(q)) = Y(q)$; by flow uniqueness, $(s, q) \mapsto \Phi_s(q)$ is a smooth embedding $[-\eta, 0] \times A' \xrightarrow{\sim} B$ with smooth inverse $p \mapsto (X(p), \Phi_{-X(p)}(p))$, so $B \cong [-\eta, 0]_X \times [y_1', y_2']_Y \times S^1$ (localized strictly near $A' \subset S$, avoiding any distant components of the global inverse image of $[-\eta, 0] \times [y_1', y_2']$ near $B_c$). Shrinking $\eta > 0$ further by compactness of $A_\pm$, the two end collars $B_- := \Phi_{[-\eta, 0]}(A_-)$ and $B_+ := \Phi_{[-\eta, 0]}(A_+)$ lie wholly inside $U_-^{\mathrm{loc}} \cup (\partial E \cap \Omega_H)$ and $U_+^{\mathrm{loc}} \cup (\partial E \cap \Omega_H)$ respectively, with open interiors inside $U_-^{\mathrm{loc}}$ and $U_+^{\mathrm{loc}}$. For every fixed $(s, y) \in [-\eta, 0] \times [y_1', y_2']$, the circle $C_{s, y} := \Phi_s(A' \cap \{Y = y\})$ is a compact connected $1$-submanifold contained in the regular $1$-dimensional fiber $\{p \in W_A : X(p) = s,\, Y(p) = y\}$, hence an open-and-closed connected component of that fiber. Because $Z_+$ and $Z_-$ preserve both $X$ and $Y$, their projections onto the spatial quotient $U/\mathbb{R}_t$ (identified with $\Sigma_0 \cap U$) are tangent to every circle $C_{s, y}$ ($-\eta \le s < 0$, $y_1' \le y \le y_2'$), hence tangent to $B^\circ$ and (by one-sided continuity up to $s = 0$) to all of $B$. On $\mathbb{R}_t \times B$, both $Z_+$ and $Z_-$ are therefore tangent to the $T$-lifts of the compact circles $C_{s, y}$ and have $T$-independent bounded coefficients on compact $B$, hence are complete on $\mathbb{R}_t \times B$. Since $\exp(2\pi Z_+) = \mathrm{Id}$ on the open end collar $\mathbb{R}_t \times B_+^\circ \subset U_+^{\mathrm{loc}}$ and $\exp(2\pi Z_-) = \mathrm{Id}$ on $\mathbb{R}_t \times B_-^\circ \subset U_-^{\mathrm{loc}}$, uniqueness of isometries on the connected open interior $\mathbb{R}_t \times B^\circ$ (and continuity up to $s = 0$) implies that both $\exp(2\pi Z_+) \equiv \mathrm{Id}$ and $\exp(2\pi Z_-) \equiv \mathrm{Id}$ on $\mathbb{R}_t \times B$.

On the Riemannian $3$-quotient $(U/\mathbb{R}_t, \bar{g})$, the projected Killing fields $\bar{Z}_+$ and $\bar{Z}_-$ are both tangent to the $1$-dimensional circles $C_{s, y}$ throughout $B^\circ$. At any point of $A_+ \subset \{X = 0\} \cap \Omega_H$, $Z_+ = Z$ cannot vanish (otherwise $T = K_b + \omega_0 Z = K_b$ would be strictly timelike, contradicting $X = 0$); hence, shrinking $\eta > 0$ if needed, $B_+^\circ \subset U_+^{\mathrm{loc}}$ is disjoint from the axis $\{Z = 0\}$, and since $Z_+ = Z$ has periodic orbits whereas $T = \partial_t$ translates $t$ linearly, $T$ and $Z_+$ are linearly independent throughout $B_+^\circ$. Thus the open subset $\{p \in B^\circ : \bar{Z}_+(p) \neq 0\}$ is nonempty. Choosing a connected open component $W_0 \subset \{p \in B^\circ : \bar{Z}_+(p) \neq 0\}$, we have $\bar{Z}_- = \alpha \bar{Z}_+$ on $W_0$ for a smooth function $\alpha$; the Killing equation gives $0 = \mathcal{L}_{\alpha \bar{Z}_+} \bar{g} = d\alpha \odot \bar{Z}_+^\flat$, forcing $d\alpha \equiv 0$, so $\alpha = a$ is constant on $W_0$. Then $Z_- - a Z_+$ projects to $0$ on $W_0$, so $Z_- - a Z_+ = \beta T$ on $\mathbb{R}_t \times W_0$, and $0 = \mathcal{L}_{\beta T} g = d\beta \odot T^\flat$ forces $\beta = b$ constant on $\mathbb{R}_t \times W_0$. By real-analyticity on connected $U$, $Z_- = a Z_+ + b T$ throughout $U$ (and by continuity on $\mathbb{R}_t \times B$). Evaluating $\exp(2\pi n Z_-) = \mathrm{Id}$ for every integer $n \in \mathbb{Z}$ at a point $p \in \mathbb{R}_t \times B^\circ$ gives $\exp(2\pi n b T)(p) = \exp(-2\pi n a Z_+)(p)$: as $n$ ranges over $\mathbb{Z}$, the right-hand side stays inside the compact periodic orbit $\exp(\mathbb{R} Z_+)(p)$ (on which $t$ is uniformly bounded), whereas the left-hand side shifts $t$ by $2\pi n b$, forcing $b = 0$. Comparing the minimal period $2\pi$ of $Z_+$ on $\mathbb{R}_t \times B_+^\circ$ and $Z_-$ on $\mathbb{R}_t \times B_-^\circ$ gives $|a| = 1$.

Finally, on the connected surface $\{X = 0\} \cap (\mathbb{R}_t \times B)$, neither $Z_+$ nor $Z_-$ can vanish: at a zero $p$, the one-sided differential of its $2\pi$-periodic flow defines a nontrivial compact $U(1) \subset \mathrm{SO}^+(T_p D, g_p)$ fixing the nonzero null vector $T(p)$ and $\nabla X(p)$ inside its $(1+1)$-dimensional Minkowski fixed plane, forcing $\nabla X(p)$ collinear with $T(p)$ and hence null, contradicting Condition~(E). Nor can $Z_\pm(p)$ be collinear with $T(p)$, since $Z_\pm$ has periodic orbits whereas $T = \partial_t$ translates $t$ linearly. By Lemma~\ref{lem:circularity} applied separately to $Z_+$ (vanishing at $p_+$) and $Z_-$ (vanishing at $p_-$), both obey circularity $T^\flat \wedge Z_\pm^\flat \wedge dT^\flat = 0$ on $U$ and up to $\{X = 0\} \cap (\mathbb{R}_t \times B)$. Contracting $T$ into $T^\flat \wedge Z_\pm^\flat \wedge dT^\flat = 0$ at any $p \in \{X = 0\} \cap (\mathbb{R}_t \times B)$ yields $T^\flat \wedge Z_\pm^\flat \wedge dX = 0$ whenever $g(T, Z_\pm)(p) = 0$, which (since $g(Z_\pm, Z_\pm)(p) > 0$ by periodicity and global hyperbolicity) forces $\nabla X(p)$ collinear with $T(p)$, again contradicting Condition~(E). Thus $g(T, Z_+)$ and $g(T, Z_-)$ never vanish on the connected set $\{X = 0\} \cap (\mathbb{R}_t \times B)$. On both polar caps $\Omega_H \cap \{X = 0\}$, Proposition~\ref{prop:local-collar}(a)--(b) gives $0 > g(K_b, K_b) = g(T - \omega_0 Z, T - \omega_0 Z) = -2\omega_0 g(T, Z) + \omega_0^2 g(Z, Z)$, so $g(T, Z) > \frac{\omega_0}{2} g(Z, Z) > 0$ at both ends. Hence $g(T, Z_+)$ and $g(T, Z_-)$ are both strictly positive on $\{X = 0\} \cap (\mathbb{R}_t \times B)$, forcing $a = +1$ and therefore $Z_U := Z_+ \equiv Z_-$ on all of $U$ (matching $Z$ on all of $\Omega_H \cap U$).

At every $q \in B_c$, one-sided continuity of $[T, Z_U] = 0$ and $T(q) = 0$ give $0 = [T, Z_U](q) = -\nabla_{Z_U(q)} T$. By Lemma~\ref{lem:horizon-collars}(a), $\ker(\nabla T|_q) = T_q B_c$, so $Z_U(q) \in T_q B_c$; likewise $Z_U$ is tangent to $\mathcal{H}_c^\pm$ (preserving $\{T = 0\}$ and its null normal hypersurfaces). Moreover, $Z_U|_{B_c} \not\equiv 0$: if $Z_U|_{B_c} \equiv 0$, then $\nabla Z_U|_{NB_c}$ would be a constant boost $\pm \lambda_c$ matching $(\lambda_c/\kappa_c)\nabla T|_{NB_c}$, forcing $Z_U \equiv (\lambda_c/\kappa_c) T$ throughout $U$ (by Killing $1$-jet uniqueness), which is impossible since $Z_U = Z$ has $2\pi$-periodic orbits on the open polar collar $U_+^{\mathrm{loc}} \subset \Omega_H \cap U$ whereas $T = \partial_t$ translates $t$ linearly ($T(t) = 1$).

\smallskip
\noindent\textbf{Step 2: Extension across the connected ergoregion $E = \{X > 0\}$.}
By Proposition~\ref{prop:no-islands-simply-connected}, $E$ is connected and borders the single rotating bifurcate horizon $\mathcal{H}_b^\pm \cup B_b$. We adapt the projected-picture framework of Alexakis~\cite[Sections~2, 3.1, 3.4, and~4]{Ale26} to $\operatorname{Ric}(g) = \Lambda g$ on $E^{2+1} := E / \mathbb{R}_t$ equipped with the Lorentzian $3$-metric $h := X\gamma = X(g - X^{-1} T^\flat \otimes T^\flat)$, starting from the embedded collar $\Omega_H$ of Proposition~\ref{prop:local-collar}. Using the stationary splitting $E \simeq \mathbb{R}_t \times (E \cap \Sigma_0)$ to identify $E^{2+1} = E/\mathbb{R}_t$ with the open subset $E \cap \Sigma_0$ of the compact $3$-manifold with boundary $\overline{\Sigma}_0$, fix once and for all a smooth auxiliary Riemannian metric $G$ on the compact spatial closure $\overline{E} \cap \overline{\Sigma}_0$ (every compact regular subset $\{X \ge \varepsilon\} \cap \overline{E \setminus \Omega_H}$ lies strictly away from $B_b \sqcup B_c$, and all uniform quotient bounds below are localized to such compact regular subsets). We establish each step of the $\Lambda > 0$ sweep-out without circularity:

\begin{enumerate}
\item \emph{Local non-null $T$-conditional unique continuation and hidden null positivity of $\operatorname{Ric}_h$:}
Local unique continuation across every non-null $T$-conditionally pseudoconvex hypersurface (both in the timelike sweep-out and in the near-ergosurface wedge) is supplied for $\Lambda > 0$ by Lemma~\ref{lem:T-cond-UC}. By \cite[Lemma~4.1, p.~66]{Ale26}, on $E^{2+1}$ with $\operatorname{Ric}(g) = \Lambda g$ (zero matter stress-energy),
\begin{equation}\label{eq:Ric-h}
\operatorname{Ric}_h = \frac{dX \otimes dX + \omega_T \otimes \omega_T}{2X^2} + \frac{2\Lambda}{X} h,
\end{equation}
so for every $h$-null vector $N$ ($h(N,N) = 0$) the cosmological term drops out identically:
\[
\operatorname{Ric}_h(N, N) = \frac{(NX)^2 + \omega_T(N)^2}{2X^2} \ge 0.
\]

\item \emph{Background collar radius $H_{\mathrm{bg}}$, countable-basis greedy exhaustion in the \'etal\'e space $\mathcal{K}_0(E)$, and non-canonical sheet exclusion over $\Omega_H$ (replacing \cite[Proposition~3.1]{Ale26}):}
Shrink $\Omega_H$ slightly once to the open sub-collar $\Omega_H' := \{0 < \rho_b < \frac{3}{4}\rho_0\} \subset \Omega_H$ of Proposition~\ref{prop:local-collar}, so that $\overline{\Omega_H'} \cap E \subset \Omega_H \cap E$ while $\partial_{\mathrm{out}}\Omega_H' = \{\rho_b = \frac{3}{4}\rho_0\}$ obeys the same strictly negative null Hessian $(\operatorname{Hess}_g \rho_b^2)(V, V) < 0$.

First, we record the fixed background proper-time radius near the ergosurface. By Proposition~\ref{prop:no-islands-simply-connected}(a) and Lemma~\ref{lem:ergosurface-grad}, in the stationary quotient $\overline{E}/\mathbb{R}_t$ (identified with $\overline{E} \cap \Sigma_0$) the ergosurface band $K_0 := (\{X = 0\} \cap \overline{E \setminus \Omega_H'})/\mathbb{R}_t \cong [Y_{\min}, Y_{\max}]_Y \times S^1$ is compact (since $S \cong (0, 1) \times S^1$ is a single cylinder whose closure meets $B_b$ only at $p_\pm \in \Omega_H'$, excluding the two pole values $Y(p_\pm)$), and $dX, dY$ are linearly independent everywhere on $K_0$. By compactness of $K_0$ and the local submersion $(X, Y)$ near $K_0$, shrinking $\delta_1 > 0$ (from Lemma~\ref{lem:wedge-foliation}) and fixing $\eta_{\mathrm{col}} > 0$ with $[Y_{\min} - 2\eta_{\mathrm{col}}, Y_{\max} + 2\eta_{\mathrm{col}}] \subset (Y(p_-), Y(p_+))$ yields a fixed local flow-tube collar $\mathcal{C}_{\delta_1}^+ \subset \overline{E}/\mathbb{R}_t$ around $K_0$ (containing $\{0 < X \le \delta_1\} \cap \overline{E \setminus \Omega_H}/\mathbb{R}_t$, since $X > 0$ has a positive minimum on the compact complement of the open neighborhood of $K_0$ inside $\overline{E \setminus \Omega_H}/\mathbb{R}_t$) diffeomorphic via $(X, Y)$ to $[0, \delta_1] \times [Y_{\min} - 2\eta_{\mathrm{col}}, Y_{\max} + 2\eta_{\mathrm{col}}] \times S^1$ with compact connected circular $(X, Y)$-fibers. Smoothly parametrize each circular fiber with period $2\pi$ and tangent $V := \partial_\theta$. At $X = 0$, $T \neq 0$ is null, $T^\perp = \operatorname{span}\{T, \nabla X, \nabla Y\}$, $Z_U(X) = Z_U(Y) = 0$, and $g(Z_U, Z_U) > 0$, so $g(T, Z_U) \neq 0$ on $K_0$ (Step~1); hence for any lift $\widetilde{V}$ of $V$ to $TD$ at $X = 0$, $h(V, V) = -g(T, \widetilde{V})^2 < 0$ independently of the lift. Shrinking $\delta_1 > 0$ so $h(V, V) < 0$ throughout $\mathcal{C}_{\delta_1}^+$ defines the fixed smooth strictly positive background proper-time radius
\[
H_{\mathrm{bg}}(X, Y) := \frac{1}{2\pi}\int_0^{2\pi} \sqrt{-h(V, V)}\, d\theta \in [H_{\min}, H_{\max}] \subset (0, \infty)
\]
(independent of the parametrization $\theta$). Whenever a smooth $T$-commuting circular ($Z(X) = Z(Y) = 0$; note $d(Z(Y)) = \mathcal{L}_Z\omega_T = 0$ and $Z(Y) = 0$ on $\Omega_0$ give $Z(Y) \equiv 0$ on every connected $\Omega \supset \Omega_0$) $h$-timelike ($H := \sqrt{-h(\tilde{Z}, \tilde{Z})} > 0$) Killing field $\tilde{Z}$ has complete $2\pi$-periodic flow at a point $q$ projecting into $\mathcal{C}_{\delta_1}^+$, its $2\pi$-periodic projected orbit stays on the compact connected $S^1$-fiber of $(X, Y)$ with nowhere-vanishing tangent $\pi_*\tilde{Z}$, hence wraps around that fiber with nonzero integer degree $|k| \ge 1$, giving
\begin{equation}\label{eq:H-collar-lower}
H(q) = |k|\, H_{\mathrm{bg}}\bigl(X(q), Y(q)\bigr) \ge H_{\min} > 0.
\end{equation}

Second, let $\mathcal{K}(E)$ be the \'etal\'e space of germs $[Z]_p$ of smooth $T$-commuting Killing vector fields over $E^{2+1}$, with local diffeomorphism $\pi : \mathcal{K}(E) \to E^{2+1}$. By linear Killing-transport ODE uniqueness~\eqref{eq:killing-transport}, a germ at $p$ is uniquely determined by its $1$-jet $(Z, \nabla Z)$ at $p$, so $\mathcal{K}(E)$ is Hausdorff. Let $\mathcal{K}_0(E)$ be the connected component containing the canonical collar $\Omega_0 := \Omega_H \cap E$ (embedded as a section via Proposition~\ref{prop:local-collar}). Fixing a countable basis $\mathcal{B}$ of connected coordinate balls in $E^{2+1}$ and a basepoint $\hat{p}_0 \in \Omega_0$, every point of $\mathcal{K}_0(E)$ is reached from $\hat{p}_0$ by a finite chain of balls in $\mathcal{B}$ choosing connected components of overlaps (uniquely determining the germ by Killing ODE uniqueness); since there are at most countably many such chains, $\mathcal{K}_0(E)$ is second-countable (Poincar\'e--Volterra) and admits a countable open basis $\{U_m\}_{m=1}^\infty$.

Call a connected open subset $\Omega \subset \mathcal{K}_0(E)$ containing $\Omega_0$ \emph{regular} if on $\Omega$ the canonical lifted Killing field $Z$ satisfies $H := \sqrt{-h(\tilde{Z}, \tilde{Z})} > 0$ and generates a complete $2\pi$-periodic flow on $\mathrm{Lift}_T[\Omega]$ (so $\exp(2\pi Z) \equiv \mathrm{Id}$, $g(Z, Z) > 0$ by global hyperbolicity of $D$, circularity holds on $\mathrm{Lift}_T[\Omega]$ by Lemma~\ref{lem:circularity} applied via the nonempty open collar patch $\Omega_0 \subset \Omega$, and $\tilde{Z}^{\perp_h}$ integrates locally to totally geodesic Papapetrou surfaces with Riemannian metrics $q := h|_{\Sigma_{\mathrm{loc}}}$ and $\tilde{q} := H^{-2} q$). Given regular $\Omega$, an \emph{admissible elementary sweep} over $\Omega$ is specified by a smooth map
\[
\Psi : (-\varepsilon_0, 1 + \varepsilon_0)_\tau \times (a - \varepsilon_0, b + \varepsilon_0)_s \times (\mathbb{R}/2\pi\mathbb{Z})_\varphi \longrightarrow \mathcal{K}_0(E)
\]
($\varepsilon_0 > 0$, $a < b$) with compact parameter box $B := [0, 1] \times [a, b] \times (\mathbb{R}/2\pi\mathbb{Z})$ such that:
\begin{enumerate}[label=\textup{(\alph*)}, nosep]
\item $\Psi$ is a local diffeomorphism at every point of its open domain, on whose image $H > 0$, $\partial_\varphi\Psi = \tilde{Z}(\Psi)$, and $\exp(2\pi Z) \equiv \mathrm{Id}$ on $\mathrm{Lift}_T[\operatorname{im}(\Psi)]$;
\item the compact initial and side tracks lie strictly inside open $\Omega$:
\[
\Psi\bigl((\{0\} \times [a, b] \cup [0, 1] \times \{a, b\}) \times (\mathbb{R}/2\pi\mathbb{Z})\bigr) \subset \Omega;
\]
\item at every point $(\tau_*, s_*, \varphi_*) \in B$, the local $3$-dimensional sheet $\mathrm{Lift}_T[\Psi(\{\tau_*\} \times I_s \times I_\varphi)]$ (for a sufficiently small chart neighborhood $I_s \times I_\varphi$ of $(s_*, \varphi_*)$) is a smooth embedded non-null $T$- and $Z$-invariant timelike hypersurface in $D$ that is strictly $T$-conditionally pseudoconvex in the sweeping direction $+\partial_\tau\Psi$ (i.e.\ $(\nabla^2\rho)(V, V) < 0$ on nonzero $T$-orthogonal $g$-null tangent vectors $V$ for $\rho < 0$ on the smaller-$\tau$ side; equivalently, its local Papapetrou projection has strictly positive geodesic curvature $\tilde{\kappa}_{\tilde{q}} := \tilde{q}(\nabla^{\tilde{q}}_{\dot\gamma}\dot\gamma, \nu_{\mathrm{out}}) > 0$ toward the $+\partial_\tau$ normal $\nu_{\mathrm{out}}$).
\end{enumerate}
The \emph{swept set} is defined as the image of the open parameter interior,
\[
W := \Psi\bigl((0, 1) \times (a, b) \times (\mathbb{R}/2\pi\mathbb{Z})\bigr) \subset \mathcal{K}_0(E).
\]
Because $\Psi$ is a local diffeomorphism, $W$ is open in $\mathcal{K}_0(E)$, its closure $\overline{W} = \Psi(B)$ is compact in Hausdorff $\mathcal{K}_0(E)$, $\Omega \cup W$ is again connected and regular, and every boundary point $q \in \partial W \setminus \Omega$ equals $\Psi(1, s_*, \varphi_*)$ for at least one $(s_*, \varphi_*) \in (a, b) \times (\mathbb{R}/2\pi\mathbb{Z})$, inheriting a smooth local strictly $p$-convex final face $\Psi(\{1\} \times I_s \times I_\varphi)$ whose local inward half-neighborhood $\Psi((1-\delta, 1] \times I_s \times I_\varphi)$ lies in $\overline{W}$ (with $\tau < 1$ inside $W$). Starting from $\Omega_0 = \Omega_H \cap E$, inductively construct $\Omega_0 \subset \Omega_1 \subset \dots \subset \mathcal{K}_0(E)$ by choosing at stage $n$ the \emph{least} index $m \ge 1$ such that $U_m \not\subset \Omega_n$ and there exists an admissible elementary sweep $W_{n+1}$ over $\Omega_n$ with $U_m \subset W_{n+1}$, and setting $\Omega_{n+1} := \Omega_n \cup W_{n+1}$ (stopping if no such $m$ exists). Put $\Omega_{\max} := \bigcup_{n=0}^\infty \Omega_n$. Since each index $m' < m$ is selected at most once, $\Omega_{\max}$ is maximal: \emph{no admissible elementary sweep $W$ over $\Omega_{\max}$ can contain any point $p_* \in \mathcal{K}_0(E) \setminus \Omega_{\max}$} (otherwise open $W$ contains some basis set $U_m \ni p_*$ with $U_m \not\subset \Omega_{\max}$, and since the compact initial and side tracks of $W$ lie in $\Omega_N$ for some finite $N$, $U_m$ would have been added at a finite stage $n \ge N$, contradiction). Note also that for every stage sweep $W_j$ with map $\Psi_j$, choosing $\eta \in (0, \varepsilon_j)$ small enough that the extended side tracks $[0, 1 + \eta] \times \{a_j, b_j\} \times (\mathbb{R}/2\pi\mathbb{Z})$ remain in open $\Omega_{j-1} \subset \Omega_{\max}$ and strict $T$-conditional pseudoconvexity persists on $[0, 1 + \eta] \times [a_j, b_j] \times (\mathbb{R}/2\pi\mathbb{Z})$, and reparametrizing $\tau \in [0, 1+\eta]$ to $[0, 1]$ yields an admissible elementary sweep $W_j^\eta$ over $\Omega_{\max}$ covering $\Psi_j((0, 1] \times (a_j, b_j) \times (\mathbb{R}/2\pi\mathbb{Z}))$; by maximality, $\overline{W_j} = \Psi_j(B_j) \subset \Omega_{j-1} \cup W_j^\eta \subset \Omega_{\max}$.

Third, we establish \emph{non-canonical sheet exclusion over $\Omega_H$}:
\begin{equation}\label{eq:lemma-H}
\pi^{-1}(\Omega_H \cap E) \cap \Omega_{\max} = \Omega_0.
\end{equation}
Indeed, let $\hat{q} \in \pi^{-1}(\Omega_H \cap E) \cap \Omega_{\max}$ with $q := \pi(\hat{q}) \in \Omega_H \cap E$, and let $Z_2$ be the germ at $\hat{q}$ (lying in some regular stage $\Omega_n \supset \Omega_0$). On $\Omega_H$, the Hawking field $K_b$ of Proposition~\ref{prop:local-collar}(a) is strictly timelike and the metric $g$ solves $\operatorname{Ric}(g) = \Lambda g$; applying Step~1's stationary harmonic-coordinate elliptic analyticity~\cite{MzH70} with $K_b$ in place of $T$ shows that $(\Omega_H, g)$ is real-analytic. Because $\Omega_H \cong (0, \rho_0) \times \mathbb{R} \times S^2$ is connected and simply connected, the real-analytic Killing-connection continuation argument of Step~1 (cf.\ \cite{Nom60}) extends $Z_2$ uniquely to a global real-analytic $T$-commuting Killing field on all of $\Omega_H$, and linear Killing transport~\eqref{eq:killing-transport} along radial Kruskal rays extends $(Z_2, \nabla Z_2)$ smoothly (one-sidedly) up to $B_b$. At the pole $p_+ \in B_b$, $T = K_b + \omega_0 Z_1$ vanishes ($K_b(p_+) = Z_1(p_+) = 0$), and $\nabla T|_{p_+} \in \mathfrak{so}(T_{p_+} M, g_{p_+})$ acts as a boost of weight $\kappa_b > 0$ on $N_{p_+} B_b$ and a rotation of speed $\omega_0 > 0$ on $T_{p_+} B_b$, hence has four distinct nonzero eigenvalues $\{\pm\kappa_b, \pm i\omega_0\}$. Thus $0 = [T, Z_2](p_+) = -\nabla_{Z_2(p_+)} T$ forces $Z_2(p_+) = 0$; differentiating $[T, Z_2] \equiv 0$ at the common zero $p_+$ (where curvature and connection terms vanish in normal coordinates) gives $[\nabla Z_2|_{p_+}, \nabla T|_{p_+}] = 0$. Therefore $\nabla Z_2|_{p_+}$ preserves all four $1$-dimensional eigenspaces of $\nabla T|_{p_+}$ and lies in the $2$-dimensional Cartan centralizer $\operatorname{span}\{\nabla K_b|_{p_+}, \nabla Z_1|_{p_+}\}$. By Killing $1$-jet uniqueness on connected $\Omega_H$, $Z_2 \equiv \alpha T + \beta Z_1$ identically on $\Omega_H$ for constants $\alpha, \beta \in \mathbb{R}$.

Let $\sigma_2 : \Omega_H \cap E \to \mathcal{K}_0(E)$ denote the smooth section assigning to each $p \in \Omega_H \cap E$ the germ $[\alpha T + \beta Z_1]_p$, so $\sigma_2(q) = \hat{q} \in \Omega_n$. Choose an open neighborhood $V \subset \Omega_H \cap E$ of $q$ with $\sigma_2(V) \subset \Omega_n$. Because $T$ and $Z_1$ are complete, commute, and preserve $\Omega_H \cap E$, for every $p \in V$ (with $t = 0$ lift $\tilde{p} \in \Omega_H \cap E$) the projected orbit $\gamma_p(\varphi) := \pi_T(\exp(\varphi(\alpha T + \beta Z_1))(\tilde{p}))$ remains in $\Omega_H \cap E$ for all $\varphi \in \mathbb{R}$. Its lifted curve $\varphi \mapsto \sigma_2(\gamma_p(\varphi))$ in $\mathcal{K}_0(E)$ starts at $\sigma_2(p) \in \Omega_n$ and has velocity $\tilde{Z}$ identically, hence coincides by ODE/path-lifting uniqueness in Hausdorff $\mathcal{K}_0(E)$ with the complete $2\pi$-periodic flow curve $\varphi \mapsto \Phi^{\tilde{Z}}_\varphi(\sigma_2(p))$ inside $\Omega_n$ for all $\varphi \in \mathbb{R}$. In particular, evaluating $\exp(2\pi k Z) = \mathrm{Id}$ on $\mathrm{Lift}_T[\Omega_n]$ at $\tilde{p}$ for every $p \in V$ and $k \in \mathbb{Z}$ yields $\exp(2\pi k\alpha T)(\tilde{p}) = \exp(-2\pi k\beta Z_1)(\tilde{p})$; because $t$ is bounded along the compact $Z_1$-orbit while $T(t) = 1$, this forces $\alpha = 0$. Hence $\exp(2\pi\beta Z_1)$ fixes the nonempty open set $\mathrm{Lift}_T[V] \subset \Omega_H$ pointwise, so uniqueness of isometries on connected $\Omega_H$ forces $\exp(2\pi\beta Z_1) \equiv \mathrm{Id}$ on $\Omega_H$; since $Z_1$ has minimal period $2\pi$ on $\Omega_H$ (Proposition~\ref{prop:local-collar}(b)) and $H(\hat{q}) > 0$, this forces $\beta \in \mathbb{Z} \setminus \{0\}$. Next, for every $p \in V$, setting $\varphi = 2\pi/|\beta|$ gives both the $4$D return $\exp(\frac{2\pi}{|\beta|} Z)(\tilde{p}) = \exp(\pm 2\pi Z_1)(\tilde{p}) = \tilde{p}$ and the germ return $\Phi^{\tilde{Z}}_{2\pi/|\beta|}(\sigma_2(p)) = \sigma_2(\gamma_p(2\pi/|\beta|)) = \sigma_2(p)$; hence the global isometry $\exp(\frac{2\pi}{|\beta|} Z)$ of the connected Lorentzian manifold $\mathrm{Lift}_T[\Omega_n]$ fixes the nonempty open subset $\mathrm{Lift}_T[\sigma_2(V)]$ pointwise, and by uniqueness of isometries fixes all of $\mathrm{Lift}_T[\Omega_n] \supset \Omega_0$, contradicting minimal period $2\pi$ of $Z_1$ on $\Omega_0$ unless $|\beta| = 1$. Finally, on connected $\Omega_n \supset \Omega_0$ we have $g(T, Z)^2 = H^2 + X g(Z, Z) > 0$, so $g(T, Z)$ never vanishes on $\Omega_n$; taking the trace of $g(T, Z_1)$ along $\partial E \cap \Omega_H$ from inside $\Omega_0$ (where $g(T, Z_1) > 0$ by Step~1) shows $g(T, Z) > 0$ on $\Omega_0$ and hence throughout $\Omega_n$, forcing $\beta = +1$, $Z_2 \equiv Z_1$, and $\hat{q} = \sigma_2(q) \in \Omega_0$. This proves~\eqref{eq:lemma-H}; in particular, $\pi(\Omega_{\max} \setminus \Omega_0) \subset E^{2+1} \setminus \Omega_H \subset E^{2+1} \setminus \overline{\Omega_H'}$.

\item \emph{Local collar continuation via Lemma~\ref{lem:T-cond-UC} and global $\tilde{Z}$-orbit compactness under Hypothesis~4:}
First, whenever $S \subset E^{2+1}$ is a compact smooth embedded $Z$-invariant timelike cylinder over a smooth strictly $p$-convex arc strictly inside $\{X > 0\}$ forming part of the boundary of an open region in $\Omega_{\max}$ up to which $Z$ extends smoothly one-sidedly with $H > 0$ and complete $2\pi$-periodic flow on $S$ (for example, any compact $X$-bounded portion of $\partial_{\mathrm{out}}\Omega_H$), every point of $\mathrm{Lift}_T[S]$ is non-null and strictly $T$-conditionally pseudoconvex. Applying Lemma~\ref{lem:T-cond-UC} in finitely many charts covering compact $S$ and gluing overlaps on the open known side by Killing $1$-jet uniqueness extends $Z$ smoothly across $S$ to a connected open collar $U_\epsilon \subset \mathcal{K}_0(E)$ of $S$ (keeping $H > 0$). Because $\Phi^{\tilde{Z}}_\varphi$ stays in $S \subset U_\epsilon$ for all $\varphi \in [0, 2\pi]$ with $\Phi^{\tilde{Z}}_{2\pi}|_S = \mathrm{Id}$, choosing a sufficiently small connected open inner neighborhood $U_{\epsilon'} \subset U_\epsilon$ of $S$ ($\epsilon' \in (0, \epsilon)$) ensures $\Phi^{\tilde{Z}}_\varphi(U_{\epsilon'}) \subset U_\epsilon$ for all $\varphi \in [0, 2\pi]$, and uniqueness of local isometries on connected $\mathrm{Lift}_T[U_{\epsilon'}]$ (matching $\mathrm{Id}$ on the open known side) yields $\exp(2\pi Z) \equiv \mathrm{Id}$ on $\mathrm{Lift}_T[U_{\epsilon'}]$.

Second, we establish \emph{global $\tilde{Z}$-orbit compactness}: if a sequence $\hat{q}_k \in \Omega_{\max} \setminus \Omega_0$ satisfies $X(\hat{q}_k) \ge \varepsilon_0 > 0$, $H(\hat{q}_k) \ge \mu_* > 0$, and $|Z(\hat{q}_k)|_G + |\nabla Z(\hat{q}_k)|_G \le C_K$ (measured in the $T$-invariant product Riemannian metric $dt^2 + G$ on $E$, which automatically implies the upper bound $H(\hat{q}_k) = \sqrt{-h(\tilde{Z}(\hat{q}_k), \tilde{Z}(\hat{q}_k))} \le C'(C_K, \varepsilon_0)$ on compact $K_E(\varepsilon_0)$), then the entire $2\pi$-periodic orbits $\beta_k(\varphi) := \pi(\Phi^{\tilde{Z}}_\varphi(\hat{q}_k))$ ($\varphi \in [0, 2\pi]$) have uniformly bounded $G$-speed $\max_{\varphi \in [0, 2\pi]} |\dot\beta_k(\varphi)|_G \le M_0(C_K, \mu_*, \varepsilon_0) < \infty$. Indeed, by~\eqref{eq:lemma-H} and $Z(X) \equiv 0$, $\beta_k([0, 2\pi])$ lies in the compact subset $K_E(\varepsilon_0) := \overline{E^{2+1} \setminus \Omega_H} \cap \{X \ge \varepsilon_0\}$, while $H$ and $\lambda_k := |\operatorname{grad}_h H(\hat{q}_k)|_h \le C_1(C_K, \mu_*, \varepsilon_0)$ are constant along $\beta_k$. Suppose for contradiction that $M_k := \max_{\varphi \in [0, 2\pi]} |\dot\beta_k(\varphi)|_G = |\dot\beta_k(\varphi_k^*)|_G \to +\infty$, and set $\tilde\beta_k(\tau) := \beta_k(\varphi_k^* + \tau / M_k)$ for all $\tau \in \mathbb{R}$ (by $2\pi$-periodicity). Then $|\dot{\tilde\beta}_k(\tau)|_G \le 1$ for all $\tau \in \mathbb{R}$, $|\dot{\tilde\beta}_k(0)|_G = 1$, and $h(\dot{\tilde\beta}_k, \dot{\tilde\beta}_k) = -H(\hat{q}_k)^2 / M_k^2 \to 0$. At any point of $\beta_k$ with $\lambda_k > 0$, the $h$-orthonormal pair $E_0 := \tilde{Z}/H$ (timelike) and $E_1 := \operatorname{grad}_h H / \lambda_k$ (spacelike, $h(E_0, E_1) = 0$) satisfies $|E_1|_G \le C(\varepsilon_0) |E_0|_G \le C(\varepsilon_0) M_k / H(\hat{q}_k)$ on compact $K_E(\varepsilon_0)$ (in any $h$-orthonormal frame on $K_E(\varepsilon_0)$ with $E_0 = (a_0, \mathbf{a})$ and $E_1 = (b_0, \mathbf{b})$, Cauchy--Schwarz on $a_0 b_0 = \mathbf{a}\cdot\mathbf{b}$ gives $a_0^2 b_0^2 \le (a_0^2 - 1)(1 + b_0^2) \implies b_0^2 \le a_0^2 - 1 \implies b_0^2 + |\mathbf{b}|^2 \le 2(a_0^2 + |\mathbf{a}|^2)$). From $\nabla^h_{\tilde{Z}}\tilde{Z} = H\operatorname{grad}_h H$ we obtain
\[
\bigl|\nabla^h_{\dot{\tilde\beta}_k}\dot{\tilde\beta}_k(\tau)\bigr|_G = \frac{H(\hat{q}_k)\lambda_k}{M_k^2}\,|E_1|_G \le \frac{C(\varepsilon_0)\lambda_k}{M_k} \longrightarrow 0
\]
uniformly for all $\tau \in \mathbb{R}$. By Arzel\`a--Ascoli, a subsequence converges in $C^1_{\mathrm{loc}}(\mathbb{R})$, and the uniform acceleration bound $\nabla^h_{\dot{\tilde\beta}_k}\dot{\tilde\beta}_k \to 0$ upgrades this to $C^2_{\mathrm{loc}}(\mathbb{R})$ convergence to a complete nonconstant ($|\dot{\tilde\beta}_*(0)|_G = 1$) affinely parametrized $h$-null geodesic $\tilde\beta_* : \mathbb{R} \to K_E(\varepsilon_0)$ with constant $X \equiv \lim X(\hat{q}_k) \ge \varepsilon_0 > 0$. Since $X$ is constant along $\tilde\beta_*$, $\tilde\beta_*$ is also an affinely parametrized null geodesic of $\gamma = X^{-1} h$, so its horizontal lift $\hat\beta_* : \mathbb{R} \to E$ ($g(\dot{\hat\beta}_*, T) = 0$, with $dt/d\tau$ bounded on compact $K_E(\varepsilon_0)$) is a globally affinely complete $T$-orthogonal $g$-null geodesic in $D$ whose spatial projection stays inside compact $K_E(\varepsilon_0) \subset \overline{E} \cap \Sigma_0$ for all $\tau \in \mathbb{R}$, contradicting Hypothesis~4.

\item \emph{Uniform lower bound $\mu_* > 0$ on $H$ across $\Omega_{\max} \setminus \Omega_0$ (replacing \cite[Proposition~3.3]{Ale26}):}
Suppose for contradiction that the expanding sequence $\Omega_0 \subset \Omega_1 \subset \dots \subset \Omega_n \subset \dots \subset \Omega_{\max} \subset \mathcal{K}_0(E)$ has $\mu_{\Omega_n} := \inf_{\overline{\Omega_n \setminus \Omega_0}} H \to 0$. We derive an immediate contradiction with Hypothesis~4 in three short sub-steps:

\smallskip
\noindent\emph{(i) Strict superharmonicity and boundary minimum $Q_n \in \partial\Omega_n \cap \{X > \delta_1\}$.}
On every local Papapetrou surface $(\Sigma_{\mathrm{loc}}, q)$ in $\Omega_n$ with $h = -H^2 d\varphi^2 + q$, the warped-product Ricci identity (\cite[p.~28]{Ale26}) and~\eqref{eq:Ric-h} (using $\tilde{Z}(X) = \omega_T(\tilde{Z}) = 0$ from $[T, Z] = 0$ and circularity) give
\[
H\,\Delta_q H = \operatorname{Ric}_h(\tilde{Z}, \tilde{Z}) = -\frac{2\Lambda}{X} H^2 \quad \Longrightarrow \quad \Delta_q H = -\frac{2\Lambda}{X} H < 0.
\]
By the strong minimum principle, $H$ attains no interior minimum on $\Omega_n \setminus \Omega_0$. Because $\Omega_n \setminus \Omega_0 \subset \bigcup_{j=1}^n \overline{W_j}$ is covered by finitely many compact sweep closures $\overline{W_j} = \Psi_j([0, 1] \times [a_j, b_j] \times S^1)$ in Hausdorff $\mathcal{K}_0(E)$, $\overline{\Omega_n \setminus \Omega_0}$ is compact in $\mathcal{K}_0(E)$, and every point of $\overline{\Omega_n \setminus \Omega_0}$ lies in some $\overline{W_j}$ where $H > 0$ and the $2\pi$-periodic $\tilde{Z}$-flow is complete. Hence~\eqref{eq:H-collar-lower} gives $H \ge H_{\min} > 0$ throughout $\overline{\Omega_n \setminus \Omega_0} \cap \pi^{-1}(\mathcal{C}_{\delta_1}^+)$ (where $\{0 < X \le \delta_1\} \cap \overline{E \setminus \Omega_H} \subset \mathcal{C}_{\delta_1}^+$), while $H \ge c_H > 0$ on $\partial\Omega_0 \cap E^{2+1}$, and~\eqref{eq:lemma-H} gives $\pi(\overline{\Omega_n \setminus \Omega_0}) \subset \overline{E^{2+1} \setminus \Omega_H}$ (disjoint from $B_b$). Thus for all large $n$ with $H_n := \mu_{\Omega_n} < \min(c_H, H_{\min})$, the global minimum $H_n \to 0$ on compact $\overline{\Omega_n \setminus \Omega_0}$ is attained at a boundary point $Q_n \in \partial\Omega_n \setminus \overline{\Omega_0}$ with $X(Q_n) > \delta_1$.

\smallskip
\noindent\emph{(ii) Pointwise $3$D Gauss bound $\lambda_n := |\operatorname{grad}_h H(Q_n)|_h \le \sqrt{C_*(\delta_1)}\, H_n \to 0$.}
Since $\Omega_n = \Omega_0 \cup \bigcup_{j=1}^n W_j$ is a finite union and $Q_n \in \partial\Omega_n \setminus \overline{\Omega_0}$, choose \emph{one} index $j \in \{1, \dots, n\}$ such that $Q_n \in \overline{W_j} \setminus \Omega_n$. Because the initial face $\Psi_j(\{0\} \times [a_j, b_j] \times S^1)$ and side tracks $\Psi_j([0, 1] \times \{a_j, b_j\} \times S^1)$ lie in open $\Omega_{j-1} \subset \Omega_n$, while $\Psi_j((0, 1) \times (a_j, b_j) \times S^1) = W_j \subset \Omega_n$, we have $Q_n = \Psi_j(1, s_0, \varphi_0)$ for some $(s_0, \varphi_0) \in (a_j, b_j) \times S^1$. Because $\Psi_j$ is a local diffeomorphism on an open neighborhood of $[0, 1] \times [a_j, b_j] \times S^1$ into $\mathcal{K}_0(E)$, this single factor supplies a smooth $\tilde{Z}$-invariant local final face $F_j := \Psi_j(\{1\} \times I_s \times I_\varphi)$ through $Q_n$ whose local inward half-neighborhood $\Psi_j((1 - \delta_j, 1] \times I_s \times I_\varphi)$ lies in $\overline{W_j} \setminus \overline{\Omega_0} \subset \overline{\Omega_n \setminus \Omega_0}$. Let $(\Sigma_{\mathrm{loc}}, q)$ be the local Papapetrou leaf through $Q_n$ (everywhere $h$-orthogonal to the $h$-timelike vector field $\tilde{Z}$). Since $F_j$ contains $\tilde{Z}$ while $\Sigma_{\mathrm{loc}}$ is $h$-orthogonal to $\tilde{Z}$, they intersect transversally in a smooth strictly $p$-convex arc $\Gamma_j := F_j \cap \Sigma_{\mathrm{loc}}$ through $Q_n$ curving strictly toward the outward normal $\nu_n$ and bounding the inward half-neighborhood $\Sigma_{\mathrm{loc}} \cap \overline{W_j} \subset \overline{\Omega_n \setminus \Omega_0}$. Let $c_n(\ell)$ be the unique local $\tilde{q}$-geodesic (optical geodesic, $\tilde{\kappa}_{\tilde{q}} = 0$, parametrized by $q$-arclength $\ell$) in $\Sigma_{\mathrm{loc}}$ tangent to $\Gamma_j$ at $Q_n = c_n(0)$, with $q$-orthonormal frame $(e_n = \dot{c}_n, \nu_n)$ and $u_n := \tilde{Z}/H$. Because $\Gamma_j$ curves strictly toward $+\nu_n$ relative to $c_n$ ($\tilde{\kappa}_{\tilde{q}}(\Gamma_j, \nu_n) > 0$), both short halves $c_n((-\delta, \delta) \setminus \{0\})$ lie strictly inside the inward half-neighborhood $\Sigma_{\mathrm{loc}} \cap W_j \setminus \overline{\Omega_0} \subset \Omega_n \setminus \Omega_0$. Minimality of $H$ at $Q_n$ therefore forces $H'(0) = 0$ and $H''(0) \ge 0$ along $c_n$. Since $dH(\tilde{Z}) = dH(e_n) = 0$, the entire gradient $\operatorname{grad}_h H(Q_n)$ is collinear with $\nu_n$, so $\lambda_n := |\operatorname{grad}_h H(Q_n)|_h = |\partial_{\nu_n} H(Q_n)|$. Along the local lifted $p$-surface $S_n := \mathrm{Lift}_{\tilde{Z}}[c_n]$ ($h|_{S_n} = -H(\ell)^2 d\varphi^2 + d\ell^2$), the second fundamental form $\mathrm{II}_{S_n}(V, W) := h(\nabla^h_V \nu_n, W)$ obeys $\mathrm{II}_{S_n}(u_n, u_n) = -\partial_{\nu_n}\log H$, $\mathrm{II}_{S_n}(e_n, e_n) = \kappa_p := \partial_{\nu_n}\log H$, and $\mathrm{II}_{S_n}(u_n, e_n) = 0$ (\cite[p.~28 and eq.~(2.4)]{Ale26}), so $S_n$ is totally umbilic: $\mathrm{II}_{S_n}(V, W) = \kappa_p\, h(V, W)$. Combining the $3$-dimensional Gauss equation at $\ell = 0$ with $h(R^{S_n}(u_n, e_n)e_n, u_n) = H''(0)/H(0)$, $3$-dimensional Weyl vanishing $2 h(R^h(u_n, e_n)e_n, u_n) = \operatorname{Ric}_h(u_n, u_n) - \operatorname{Ric}_h(e_n, e_n) + \operatorname{Ric}_h(\nu_n, \nu_n)$, and~\eqref{eq:Ric-h} yields
\begin{equation}\label{eq:3d-gauss-pcurve}
\begin{aligned}
0 \le \frac{H''(0)}{H(0)} + \kappa_p(0)^2
&= h\bigl(R^h(u_n, e_n)e_n, u_n\bigr) \\
&= -\frac{\Lambda}{X} + \frac{(\nu_n X)^2 + \omega_T(\nu_n)^2 - (e_n X)^2 - \omega_T(e_n)^2}{4 X^2}
\le C_*(\delta_1),
\end{aligned}
\end{equation}
where $C_*(\delta_1) := \sup_{K_E(\delta_1)}\bigl(\frac{\Lambda}{X} + \frac{g^{-1}(dX, dX) + g^{-1}(\omega_T, \omega_T)}{4 X^3}\bigr) < \infty$ on compact $K_E(\delta_1) := \overline{E^{2+1} \setminus \Omega_H} \cap \{X \ge \delta_1\}$ is completely independent of $Z$ and $H$ (since $(e_n X)^2 + (\nu_n X)^2 = X^{-1} g^{-1}(dX, dX)$ and $\omega_T(e_n)^2 + \omega_T(\nu_n)^2 = X^{-1} g^{-1}(\omega_T, \omega_T)$). Hence $|\kappa_p(0)| \le \sqrt{C_*(\delta_1)}$ and
\[
\lambda_n := |\operatorname{grad}_h H(Q_n)|_h = |\partial_{\nu_n} H(Q_n)| = H_n |\kappa_p(0)| \le \sqrt{C_*(\delta_1)}\, H_n \longrightarrow 0.
\]

\smallskip
\noindent\emph{(iii) Rescaling the periodic orbit at $Q_n$ and contradiction with Hypothesis~4.}
Let $\beta_n(\varphi) := \pi(\Phi^{\tilde{Z}}_\varphi(Q_n))$ ($\varphi \in \mathbb{R}$) be the projected $2\pi$-periodic $\tilde{Z}$-orbit through $Q_n$ (defined for all $\varphi \in \mathbb{R}$ inside compact $\overline{W_j}$ since $W_j$ has complete $2\pi$-periodic $\tilde{Z}$-flow on an open neighborhood of $\overline{W_j}$). We claim $\beta_n(\mathbb{R}) \subset K_E(\delta_1)$. Indeed, $\tilde{Z}(X) = 0$ gives $X(\beta_n(\varphi)) \equiv X(Q_n) \ge \delta_1$; if $\beta_n(\varphi_1) \in \Omega_H \cap E$ for some $\varphi_1 \in \mathbb{R}$, picking a sequence $\hat{p}_k \in W_j \subset \Omega_{\max}$ converging to $\hat{q}_1 := \Phi^{\tilde{Z}}_{\varphi_1}(Q_n) \in \overline{W_j}$ would place $\pi(\hat{p}_k) \in \Omega_H \cap E$ for large $k$, whence~\eqref{eq:lemma-H} gives $\hat{p}_k = \sigma_0(\pi(\hat{p}_k)) \in \Omega_0$ (with $\sigma_0 : \Omega_H \cap E \to \Omega_0$ the canonical section) and passing to $k \to \infty$ in Hausdorff $\mathcal{K}_0(E)$ yields $\hat{q}_1 \in \Omega_0$; by two-sided $\tilde{Z}$-invariance of $\Omega_0$, this forces $Q_n = \Phi^{\tilde{Z}}_{-\varphi_1}(\hat{q}_1) \in \Omega_0 \subset \Omega_n$, contradicting $Q_n \in \partial\Omega_n$.

Cover compact $K_E(\delta_1)$ by finitely many open $G$-balls $B_{r_i}(x_i)$ whose doubled balls $B_{2 r_i}(x_i) \subset E^{2+1} \cap \{X > \delta_1/2\}$ each admit a smooth local $h$-time function (hence contain no closed $h$-timelike curves), and set $r_{\min} := \min_i r_i > 0$. Because $\beta_n$ is a closed $h$-timelike curve of period $2\pi$ starting in some $B_{r_i}(x_i)$, it must exit $B_{2 r_i}(x_i)$, so its $G$-length is at least $r_{\min}$; hence
\[
M_n := \max_{\varphi \in [0, 2\pi]} |\dot\beta_n(\varphi)|_G = |\dot\beta_n(\varphi_n^*)|_G \ge c_{\min} := \frac{r_{\min}}{2\pi} > 0.
\]
Define the rescaled orbit $\tilde\beta_n(\tau) := \beta_n(\varphi_n^* + \tau / M_n)$ for all $\tau \in \mathbb{R}$. Then $\tilde\beta_n(\mathbb{R}) \subset K_E(\delta_1)$, $|\dot{\tilde\beta}_n(\tau)|_G \le 1$ for all $\tau \in \mathbb{R}$, $|\dot{\tilde\beta}_n(0)|_G = 1$, and $h(\dot{\tilde\beta}_n, \dot{\tilde\beta}_n) = -H_n^2 / M_n^2 \to 0$. By the $h$-orthonormal frame comparison of Step~2(3) (with $E_0 = \tilde{Z}/H$ and $E_1 = \operatorname{grad}_h H / \lambda_n$ when $\lambda_n > 0$; for $\lambda_n = 0$, $\nabla^h_{\tilde{Z}}\tilde{Z} = 0$ identically),
\[
\bigl|\nabla^h_{\dot{\tilde\beta}_n}\dot{\tilde\beta}_n(\tau)\bigr|_G
\le \frac{C(\delta_1)\lambda_n}{M_n}
\le \frac{C(\delta_1)\sqrt{C_*(\delta_1)}\, H_n}{c_{\min}}
\longrightarrow 0
\]
uniformly for all $\tau \in \mathbb{R}$ (whether $M_n$ remains bounded or diverges). By Arzel\`a--Ascoli on bounded intervals and a diagonal subsequence (with $\nabla^h_{\dot{\tilde\beta}_n}\dot{\tilde\beta}_n \to 0$ upgrading $C^1_{\mathrm{loc}}(\mathbb{R})$ to $C^2_{\mathrm{loc}}(\mathbb{R})$), $\tilde\beta_n$ converges in $C^2_{\mathrm{loc}}(\mathbb{R})$ to a globally affinely complete nonconstant ($|\dot{\tilde\beta}_*(0)|_G = 1$) $h$-null geodesic $\tilde\beta_* : \mathbb{R} \to K_E(\delta_1)$ with constant $X \equiv \lim X(Q_n) \ge \delta_1 > 0$. Since $X$ is constant along $\tilde\beta_*$, $\tilde\beta_*$ is also an affinely parametrized null geodesic of $\gamma = X^{-1} h$, so its horizontal lift $\hat\beta_* : \mathbb{R} \to E$ ($g(\dot{\hat\beta}_*, T) = 0$) is a globally affinely complete $T$-orthogonal $g$-null geodesic whose spatial projection stays inside compact $K_E(\delta_1) \subset \overline{E} \cap \Sigma_0$ for all $\tau \in \mathbb{R}$, contradicting Hypothesis~4. (Note that Theorem~\ref{thm:no-quasi-horizon} independently excludes invariant quasi-horizons in $D$ under Hypotheses~1--3, whereas the present proof derives the contradiction directly from Hypothesis~4 without constructing a quasi-horizon.)

\item \emph{Smooth auxiliary optical disk, chord-sweep convexity, graph-comparison geodesic boundary, thickened-box marching, and global diffeomorphism $\Omega_{\max} \xrightarrow{\sim} E^{2+1}$ (replacing \cite[Proposition~3.2]{Ale26}):}
Consequently $\mu_* := \inf_{\Omega_{\max} \setminus \Omega_0} H > 0$, so $W = H^2 \ge \mu_*^2 > 0$ holds uniformly on $\Omega_{\max} \setminus \Omega_0$. We prove that $\pi : \Omega_{\max} \to E^{2+1}$ is a global diffeomorphism in three steps:

\smallskip
\noindent\emph{(a) Smooth auxiliary disk, strongly convex normal ball, and chord-sweep convexity (Lemma~A).}
Identify $E^{2+1} = E / \mathbb{R}_t$ with the smooth $t = 0$ spatial section $E_0 := E \cap (\{0\} \times \Sigma_0) \subset D$ (so all distances and compact subsets below are taken on the spatial section $E_0$, away from the horizon poles where $W$ vanishes), and set $\tilde{\mu}_* := \min\bigl(\mu_*,\, \inf_{(\Omega_H \setminus \Omega_H') \cap E} H\bigr) > 0$ (so $H \ge \tilde{\mu}_* > 0$ on $\Omega_{\max} \setminus \overline{\Omega_H'}$) and $d_0 := \frac{1}{2}\operatorname{dist}_G(E_0 \setminus \Omega_H,\, \overline{\Omega_H'} \cap \overline{E_0}) > 0$. Let $\mathcal{J} \to E_0$ denote the smooth vector bundle of $4$-dimensional Killing $1$-jets $(Z, A)$ along $E_0$ ($Z \in T_x D$, $A \in \operatorname{End}(T_x D)$ $g_x$-skew-symmetric), equipped with a fixed smooth fiber norm $|\cdot|_{\mathcal{J}}$ on compact subsets of $\overline{E}_0$ (uniformly equivalent on compact regular subsets to $|Z|_G + |\nabla Z|_G$ in Step~2(3)). For any $(x, Z, A) \in \mathcal{J}$, write $\tilde{Z} := \pi_T(Z) = Z - dt(Z)\, T \in T_x E_0$ and $W(x, Z) := g_x(T, Z)^2 - X(x) g_x(Z, Z) = -h_x(\tilde{Z}, \tilde{Z})$; on the open subset $\mathcal{J}_+ := \{W(x, Z) > 0\}$, set $H(x, Z) := \sqrt{W(x, Z)} > 0$ and define the smooth algebraic $1$-form $\alpha_H(x, Z, A) \in T_x^* E_0$ and vector $\Gamma_H(x, Z, A) := \sharp_h(\alpha_H(x, Z, A)) \in T_x E_0$ by
\begin{align*}
\alpha_H(x, Z, A)(v) := \frac{1}{2 W(x, Z)}\Bigl(&2 g(T, Z)\bigl[g(\nabla_{v^{\mathrm{hor}}} T, Z) + g(T, A(v^{\mathrm{hor}}))\bigr] \\
&- dX(v^{\mathrm{hor}})\, g(Z, Z) - 2 X(x)\, g(A(v^{\mathrm{hor}}), Z)\Bigr),
\end{align*}
where $v^{\mathrm{hor}} := v - X(x)^{-1} g_x(v, T)\, T \in T_x D$ is the $g$-horizontal lift of $v \in T_x E_0$. On any genuine regular sheet in $\Omega_{\max}$ ($A = \nabla Z$), $\alpha_H = d(\log H)$, $\Gamma_H = \operatorname{grad}_h(\log H)$, and by total geodesicity of the local Papapetrou surface $\Sigma_{\mathrm{loc}}$ in $(E_0, h)$ together with the conformal Levi-Civita law for $\tilde{q} = H^{-2} q$ ($q = h|_{\Sigma_{\mathrm{loc}}}$), every constant-speed $\tilde{q}$-geodesic solves $\nabla^h_v v = 2\,d(\log H)(v)\, v - h(v, v)\operatorname{grad}_h(\log H)$. Dropping any Killing-equation assumption off the lifted sheet, consider on $T E_0 \times_{E_0} \mathcal{J}_+$ the smooth autonomous coupled ODE
\begin{equation}\label{eq:aux-disk-ode}
\begin{aligned}
\dot{x} &= v, &
\nabla^h_v v &= 2\,\alpha_H(x, Z, A)(v)\, v - h_x(v, v)\,\Gamma_H(x, Z, A), \\
\nabla^g_v Z &= A(v), &
(\nabla^g_v A)(U) &= R^g(v, Z) U,
\end{aligned}
\end{equation}
where in the last two equations $v \in T_x E_0 \subset T_x D$ is the tangent to the $t = 0$ curve $s \mapsto (0, x(s)) \in E_0$.

Fix any $\hat{a} \in \Omega_{\max} \setminus \overline{\Omega_H'}$ with $x_0 := \pi(\hat{a})$ satisfying $X(x_0) \ge X_0 > 0$, $\operatorname{dist}_G(x_0, \overline{\Omega_H'} \cap \overline{E_0}) \ge d_0$, and $|(Z, \nabla Z)(\hat{a})|_{\mathcal{J}} \le M_0$, and set $\Sigma_{\mathrm{loc}, 0} := \tilde{Z}(\hat{a})^{\perp_h} \subset T_{x_0} E_0$ with positive-definite inner product $\tilde{q}_0 := H(\hat{a})^{-2} h_{x_0}|_{\Sigma_{\mathrm{loc}, 0}}$. By the Lorentzian frame comparison of Step~2(3) applied to the $h$-orthonormal pair $E_0 = \tilde{Z}(\hat{a})/H(\hat{a})$ and $E_1 = w/H(\hat{a})$ for any $\tilde{q}_0$-unit vector $w \in \Sigma_{\mathrm{loc}, 0}$, we have $|w|_G \le C_0(X_0)|\tilde{Z}(\hat{a})|_G \le C_1(X_0) M_0$ (with no dependence on an upper bound for $H$ alone). Because~\eqref{eq:aux-disk-ode} is homogeneous under $(s, v) \mapsto (\lambda s, \lambda^{-1} v)$, the time-$1$ map $\Phi_{\mathrm{aux}}(w) := x(1; w)$ and jet $(Z_{\mathrm{aux}}(w), A_{\mathrm{aux}}(w)) := (Z(1; w), A(1; w))$ initialized at $(x_0, w, Z(\hat{a}), \nabla Z(\hat{a}))$ exist smoothly on a uniform $\tilde{q}_0$-ball $B_{R_1}(0) \subset (\Sigma_{\mathrm{loc}, 0}, \tilde{q}_0)$ of radius $R_1 = R_1(X_0, M_0, \tilde{\mu}_*) > 0$, remaining inside the compact regular box $\{X \ge \frac{1}{2} X_0,\, \operatorname{dist}_G(\cdot, \overline{\Omega_H'} \cap \overline{E_0}) \ge \frac{1}{2} d_0,\, |(Z, A)|_{\mathcal{J}} \le 2 M_0,\, H \ge \frac{1}{2}\tilde{\mu}_*\}$ with uniform $C^k$ bounds. Since $d(\Phi_{\mathrm{aux}})_0 = \mathrm{Id}_{\Sigma_{\mathrm{loc}, 0}}$ and $\Phi_{\mathrm{aux}}^*(H_{\mathrm{aux}}^{-2} h)|_0 = \tilde{q}_0 > 0$, shrinking $R_1 = R_1(X_0, M_0, \tilde{\mu}_*) > 0$ makes $\Phi_{\mathrm{aux}} : B_{R_1}(0) \to E_0$ a smooth embedding with smooth positive-definite pullback Riemannian metric $\hat{q}_{\mathrm{aux}} := \Phi_{\mathrm{aux}}^*(H_{\mathrm{aux}}^{-2} h)$ on the entire ball $B_{R_1}(0)$ and uniform curvature and derivative bounds. Pass to $\hat{q}_{\mathrm{aux}}$-normal coordinates via $\chi := \exp_0^{\hat{q}_{\mathrm{aux}}} : B_{r_0}(0) \to B_{R_1}(0)$ on a smaller uniform strongly $\hat{q}_{\mathrm{aux}}$-convex concentric ball $B_{r_0}(0)$ ($r_0 = r_0(X_0, M_0, \tilde{\mu}_*) > 0$, with unique minimizing $\hat{q}_{\mathrm{aux}}$-geodesics in $\overline{B_{r_0}(0)}$, strictly convex concentric spheres, and no conjugate points: $\max|\hat{K}_{\mathrm{aux}}|(2 r_0)^2 < \pi^2/4$); denoting the original $B_{R_1}(0)$ maps by $\Phi_{\mathrm{aux}}^{\mathrm{orig}}, \hat{q}_{\mathrm{aux}}^{\mathrm{orig}}$, replace $(\Phi_{\mathrm{aux}}, Z_{\mathrm{aux}}, A_{\mathrm{aux}}, \hat{q}_{\mathrm{aux}})$ by their pullbacks along $\chi$ (retaining the same symbols), so that every straight radial segment $t \mapsto t w$ in $B_{r_0}(0)$ is an exact $\hat{q}_{\mathrm{aux}}$-geodesic.

Define the lifted open star-shaped domain $D_{\hat{a}} \subset B_{r_0}(0)$ (written $D$ when $\hat{a}$ is fixed) to consist of all $w \in B_{r_0}(0)$ for which the entire radial segment $t \mapsto \Phi_{\mathrm{aux}}(t w)$ ($t \in [0, 1]$) lifts continuously into $\Omega_{\max}$ starting at $\hat{a}$, and let $\widehat{\Phi} : D \to \Omega_{\max}$ be the resulting radial lift ($\pi \circ \widehat{\Phi} = \Phi_{\mathrm{aux}}|_D$, $\widehat{\Phi}(0) = \hat{a}$). For any $w \in D$, let $t_* \in (0, 1]$ be maximal such that the original ODE ray $s \mapsto \Phi_{\mathrm{aux}}^{\mathrm{orig}}(s w)$ in $B_{R_1}(0)$ lifts continuously into $\Omega_{\max}$ on $[0, t_*)$. For every fixed $t' \in (0, t_*)$, cover the compact lifted subsegment $[0, t']$ by finitely many inverse charts of $\pi : \Omega_{\max} \to E_0$; by openness of $\Omega_{\max}$ and ODE uniqueness for~\eqref{eq:aux-disk-ode}, all original rays $\Phi_{\mathrm{aux}}^{\mathrm{orig}}(s v)$ with $v$ sufficiently close to $w$ also lift continuously into $\Omega_{\max}$ on $[0, t']$ as genuine horizontal $\tilde{q}$-geodesics from $\hat{a}$. Because the horizontal distribution $\tilde{Z}^{\perp_h}$ is integrable (by circularity) and the transverse coordinate is constant along each ray in successive foliated charts, these nearby rays vary inside the same local Papapetrou leaf at each radius. Hence $\hat{q}_{\mathrm{aux}}^{\mathrm{orig}} = (\Phi_{\mathrm{aux}}^{\mathrm{orig}})^*\tilde{q}$ holds on an open neighborhood of $[0, t'] w$ in $B_{R_1}(0)$, so $s \mapsto s w$ solves the geodesic equation of $\hat{q}_{\mathrm{aux}}^{\mathrm{orig}}$ on $[0, t']$ with initial velocity $w$; geodesic uniqueness gives $\chi(s w) = s w$ on $[0, t']$, hence on $[0, t_*]$ by letting $t' \uparrow t_*$ and using continuity. Since $t \mapsto \Phi_{\mathrm{aux}}^{\mathrm{orig}}(\chi(t w)) = \Phi_{\mathrm{aux}}(t w)$ lifts to $\widehat{\Phi}(t w) \in \Omega_{\max}$ up to $t = 1$ and $\Omega_{\max}$ is open, $t_* < 1$ is impossible. Hence $t_* = 1$ and $\chi(t w) = t w$ identically on $D$ (and by continuity on $\partial D$), whence $(Z_{\mathrm{aux}}, A_{\mathrm{aux}}) \equiv (Z \circ \widehat{\Phi}, \nabla Z \circ \widehat{\Phi})$ and $\hat{q}_{\mathrm{aux}}|_D = \widehat{\Phi}^*\tilde{q}$ hold identically on $D$.

Set $r_1 := \frac{1}{2} r_0$. We claim that \emph{$D \cap B_{r_1}(0)$ is $\hat{q}_{\mathrm{aux}}$-geodesically convex}: for every $u, v \in D \cap B_{r_1}(0)$, the unique $\hat{q}_{\mathrm{aux}}$-geodesic segment $\overline{uv}$ in $B_{r_0}(0)$ lies wholly in $D$. If $u, v$ are collinear with $0$, $\overline{uv} \subset [0, u] \cup [0, v] \subset D$ by star-shapedness. Assume now that $u, v$ are noncollinear. Since $D$ is open and star-shaped about $0$, fix $\eta > 0$ with $(1 + 2\eta) u, (1 + 2\eta) v \in D \cap B_{r_0}(0)$ and $t_0 \in (0, 1)$ small enough that the chord $\gamma_{t_0} := \overline{(t_0 u)(t_0 v)}$ lies strictly inside $D$. For $t \in [t_0, 1 + \eta]$, let $\gamma_t : [0, 1] \to B_{r_0}(0)$ be the constant-speed $\hat{q}_{\mathrm{aux}}$-geodesic from $t u$ to $t v$. Because $B_{r_0}(0)$ is strongly $\hat{q}_{\mathrm{aux}}$-convex and every radial ray through $0$ is a $\hat{q}_{\mathrm{aux}}$-geodesic, $\gamma_t$ intersects every intermediate radial ray in the open sector between $u$ and $v$ transversally once. Let $j_t(s) := \hat{q}_{\mathrm{aux}}(\partial_t\gamma_t(s), \nu_t(s))$ be the normal component of the variation Jacobi field toward the outward (increasing-$t$) unit normal $\nu_t$. Then $j_t(0) > 0$ and $j_t(1) > 0$ (as $u, v$ cross $\gamma_t$ outward at the ends); since $j_t$ solves the $2$-dimensional scalar Jacobi equation $j_t'' + \hat{K}_{\mathrm{aux}}|\dot{\gamma}_t|^2 j_t = 0$ and cannot vanish twice on $[0, 1]$ (absence of conjugate points on $B_{r_0}(0)$) nor vanish with $j_t' = 0$ (by ODE uniqueness, since $j_t(0) > 0$), compactness of $[t_0, 1 + \eta] \times [0, 1]$ yields $j_t(s) \ge c_J > 0$ everywhere. By absence of conjugate points, the linearized two-point geodesic BVP at $\kappa = 0$ is invertible, so the implicit function theorem produces, for sufficiently small constant $\kappa > 0$, a smooth family of curves $\gamma_t^\kappa : [0, 1] \to B_{r_0}(0)$ ($t \in [t_0, 1 + \eta]$) with the same endpoints $\gamma_t^\kappa(0) = t u$, $\gamma_t^\kappa(1) = t v$ and constant $\hat{q}_{\mathrm{aux}}$-geodesic curvature $\hat{\kappa}_{\mathrm{aux}}(\gamma_t^\kappa) \equiv +\kappa > 0$ toward the increasing-$t$ normal, close enough in $C^\infty$ to $\gamma_t$ that $\gamma_{t_0}^\kappa([0, 1]) \subset D$, $\hat{q}_{\mathrm{aux}}(\partial_t\gamma_t^\kappa, \nu_t^\kappa) \ge \frac{1}{2} c_J > 0$, every intermediate radial ray meets each $\gamma_t^\kappa$ transversally once with radius strictly increasing in $t$, and $\gamma_{1+\eta}^\kappa$ lies strictly beyond $\overline{uv}$.

Suppose for contradiction that $\overline{uv} \not\subset D$, and set $t_* := \sup\{t \in [t_0, 1 + \eta] : \gamma_t^\kappa([0, 1]) \subset D\} \in (t_0, 1 + \eta)$. Then $\gamma_{t_*}^\kappa$ meets $B_{r_0}(0) \setminus D$ at some interior point $p_* = \gamma_{t_*}^\kappa(s_*)$ ($s_* \in (0, 1)$, since $t_* u, t_* v \in D$), while every earlier chord $\gamma_t^\kappa$ ($t < t_*$) and hence every shorter radial point $\lambda p_*$ ($\lambda \in [0, 1)$) lies in $D$. In smooth foliation coordinates $(x_1, x_2) := (s - s_*, t - t_*)$ near $p_* = (0, 0)$ (where $\{x_2 < 0\} \subset D$), choose $0 < \beta \ll \kappa$ and small $\delta_1 > 0$, put $\tau_1 := \frac{1}{2}\beta\delta_1^2$, and define the quadratically retreated arc family $\tilde{\gamma}_\tau(x_1) := (x_1,\, \tau - \beta x_1^2)$ on $[-\tau_1, \tau_1] \times [-\delta_1, \delta_1]$. Every arc $\tilde{\gamma}_\tau$ still has $\hat{\kappa}_{\mathrm{aux}} \ge \frac{1}{2}\kappa > 0$ toward $+\partial_\tau$, the entire initial arc $\tau = -\tau_1$ and side tracks $x_1 = \pm\delta_1$ ($\tau \in [-\tau_1, \tau_1]$) lie strictly inside $\{x_2 < 0\} \subset D$, and on the compact half-rectangle $B_- := [-\tau_1, 0] \times [-\delta_1, \delta_1]$ every point $(\tau, x_1) \neq (0, 0)$ maps into $D$ while $\tilde{\gamma}_0(0) = p_*$ is an isolated contact.

To saturate this moving patch in the rotation parameter $\varphi \in [0, 2\pi]$, evolve from the smooth initial data $(q, Z_0, A_0)(\tau, x_1) := (\Phi_{\mathrm{aux}}, Z_{\mathrm{aux}}, A_{\mathrm{aux}})(\tilde{\gamma}_\tau(x_1))$ via the smooth coupled orbit ODE on $E_0 \times \mathcal{J} \times \mathbb{R}$:
\begin{align*}
\dot{y} &= \tilde{Z} := \pi_T(Z), &
\nabla^g_{\tilde{Z}} Z &= A(\tilde{Z}), \\
(\nabla^g_{\tilde{Z}} A)(U) &= R^g(\tilde{Z}, Z) U, &
\frac{d(\Delta t)}{d\varphi} &= dt(Z), \quad \Delta t(0) = 0.
\end{align*}
For every $(\tau, x_1) \in B_- \setminus \{(0, 0)\}$, $\widehat{\Phi}(\tilde{\gamma}_\tau(x_1)) \in \Omega_{\max} \setminus \overline{\Omega_H'}$ lies either in $\Omega_{\max} \setminus \Omega_0$ (where Step~2(3) bounds $|\dot{y}(\varphi)|_G \le M_{\mathrm{orb}}$ on compact $K_E(\frac{1}{2} X_0)$) or in the compact spatial collar annulus $\overline{\Omega_H \setminus \Omega_H'} \cap E_0 \cap \{X \ge \frac{1}{2} X_0\}$ (where the fixed smooth field $Z_1$ of Proposition~\ref{prop:local-collar} has bounded speed $|\dot{y}(\varphi)|_G \le M_{\mathrm{col}}$). Thus every orbit on $B_- \setminus \{(0, 0)\}$ stays in compact $\overline{E_0 \setminus \Omega_H'} \cap \{X \ge \frac{1}{2} X_0\}$ with uniformly bounded $G$-speed $\le M_{\mathrm{tot}}$, whence linear jet transport bounds $|(Z, A)|_{\mathcal{J}} \le C_{\mathrm{tot}}$ and $|\Delta t| \le C_t$ uniformly on $[0, 2\pi]$ (with $H \equiv H(\tau, x_1) \ge \tilde{\mu}_*$), confining all trajectories to a fixed compact subset of $E_0 \times \mathcal{J} \times \mathbb{R}$. By maximal-existence compactness and continuous dependence of ODEs, the solution $F(\tau, x_1, \varphi) := y(\varphi; \tau, x_1)$ and $(Z, A, \Delta t)$ exist smoothly on $[0, 2\pi]$ at $(0, 0)$ as well and on an open neighborhood of $B_- \times [0, 2\pi]$, with exact $2\pi$-periodicity $F(0, 0, 2\pi) = F(0, 0, 0)$, $(Z, A)(2\pi; 0, 0) = (Z, A)(0; 0, 0)$, and $\Delta t(2\pi; 0, 0) = 0$ at the limit $(0, 0)$. On $(B_- \setminus \{(0, 0)\}) \times [0, 2\pi]$, $F(\tau, x_1, \varphi) = \Phi^{\tilde{Z}}_\varphi(q(\tau, x_1))$ acts by $h$-isometries preserving $\tilde{Z}$ and transporting the $h$-orthogonal Papapetrou planes $\tilde{Z}^{\perp_h}$ to $h$-orthogonal Papapetrou planes (generally a translated leaf), so the $3 \times 3$ $h$-Gram determinant is block-diagonal and independent of $\varphi$:
\[
\det\bigl[h(\partial_a F, \partial_b F)\bigr]_{a,b \in \{\varphi, \tau, x_1\}}
= -H(\tau, x_1)^6 \det\bigl[\hat{q}_{\mathrm{aux}}(\partial_i\tilde{\gamma}, \partial_j\tilde{\gamma})\bigr]
\le -\tilde{\mu}_*^6\, c_{\mathrm{det}} < 0.
\]
By continuity of $dF$, this strict inequality persists at $(0, 0, \varphi)$ for every $\varphi \in [0, 2\pi]$, so $F$ is a local diffeomorphism around every point of $\{0\} \times \{0\} \times [0, 2\pi]$. In local inverse charts $U_{\varphi_*} \xrightarrow{\sim} V_{\varphi_*} \subset E_0$ covering $\{0\} \times \{0\} \times [0, 2\pi]$, the lower half $\{\tau < 0\}$ carries the genuine $T$-commuting Killing field from $\Omega_{\max}$ with smooth one-sided limit up to $\{\tau = 0\}$, and for $\rho := \tau \circ F^{-1}$ the strict $T$-conditional pseudoconvexity bound $(\nabla^2_g\rho)(N^{\mathrm{hor}}, N^{\mathrm{hor}}) = (\nabla^2_h\rho)(N, N) = H^{-2}(\nabla^2_{\tilde{q}}\rho)(e, e) = -H^{-2}\tilde{q}(\partial_\tau\tilde{\gamma}, \nu_{\mathrm{out}})^{-1}\hat{\kappa}_{\mathrm{aux}}(\tilde{\gamma}_\tau) \le -c_{\mathrm{pc}} < 0$ on $h$-null tangents $N = H^{-1}(\tilde{Z} \pm e)$ ($\tilde{q}(e, e) = 1$, so $h(e, e) = H^2$ and $h(N, N) = 0$) passes by $C^2$-continuity to $\{\tau = 0\}$. Applying Lemma~\ref{lem:T-cond-UC} in finitely many charts covering $\{0\} \times \{0\} \times [0, 2\pi]$ and gluing overlaps on the connected open lower halves $\{\tau < 0\}$ by Killing $1$-jet uniqueness yields a smooth germ map $\widehat{\Psi} : (-\varepsilon_1, \varepsilon_1)^2 \times (-\varepsilon_\varphi, 2\pi + \varepsilon_\varphi) \to \mathcal{K}_0(E)$ lifting $F$ and agreeing with $\Phi^{\tilde{Z}}_\varphi(\widehat{\Phi}(\tilde{\gamma}_\tau(x_1)))$ on $\{\tau < 0\}$.

Now replace the auxiliary flow on $\{\tau > 0\}$ by the \emph{true} Killing flow on the open germ neighborhood $U_{\mathrm{germ}} := \operatorname{im}(\widehat{\Psi}) \subset \mathcal{K}_0(E)$: set $\Psi_{\mathrm{true}}(\tau, x_1, \varphi) := \Phi^{\tilde{Z}}_\varphi(\widehat{\Psi}(\tau, x_1, 0))$. Because at $(0, 0)$ the true orbit $\varphi \mapsto \widehat{\Psi}(0, 0, \varphi)$ stays in $U_{\mathrm{germ}}$ for all $\varphi \in [0, 2\pi]$ and closes with $\Delta t = 0$, continuous dependence defines $\Psi_{\mathrm{true}}$ smoothly on $(-\varepsilon_2, \varepsilon_2)^2 \times (-\varepsilon_\varphi, 2\pi + \varepsilon_\varphi)$ into $U_{\mathrm{germ}}$ for small $\varepsilon_2 \in (0, \varepsilon_1)$. On the connected open $4$D neighborhood $V_2 := \mathrm{Lift}_T[\widehat{\Psi}((-\varepsilon_2, \varepsilon_2)^2 \times (-\varepsilon_2, \varepsilon_2))]$, the local isometry $\exp(2\pi Z)$ equals $\mathrm{Id}$ on the nonempty open lower half $\{\tau < 0\}$, hence $\exp(2\pi Z) \equiv \mathrm{Id}$ on all of $V_2$ by uniqueness of local isometries; thus $\Psi_{\mathrm{true}}$ descends to $(-\varepsilon_2, \varepsilon_2)^2 \times (\mathbb{R}/2\pi\mathbb{Z})$ with $\partial_\varphi\Psi_{\mathrm{true}} = \tilde{Z}(\Psi_{\mathrm{true}})$ identically. Moreover, $\Psi_{\mathrm{true}} \equiv \widehat{\Psi}$ on the entire closed lower half $\{\tau \le 0\}$, so its full differential at $(0, 0, \varphi)$ coincides with $d\widehat{\Psi}_{(0, 0, \varphi)}$ (invertible for all $\varphi$) and its constant-$\tau$ slices inherit strict $T$-conditional pseudoconvexity from $\tau = 0$ by continuity for small $|\tau|$. Shrinking $\varepsilon_2 > 0$ and choosing $\delta_2 \in (0, \frac{1}{2}\varepsilon_2)$ and $\tau_2 := \frac{1}{2}\beta\delta_2^2 \in (0, \frac{1}{2}\varepsilon_2)$, notice that at $x_1 = \pm\delta_2$ we have $x_2 = \tau - \beta\delta_2^2 \le -\frac{1}{2}\beta\delta_2^2 < 0$ for all $\tau \in [-\tau_2, \tau_2]$, so $\tilde{\gamma}_\tau(\pm\delta_2)$ stays inside $\{x_2 < 0\} \subset D$ and path-lifting uniqueness from $\tau < 0$ identifies $\widehat{\Psi}(\tau, \pm\delta_2, 0) = \widehat{\Phi}(\tilde{\gamma}_\tau(\pm\delta_2)) \in \Omega_{\max}$; hence the entire initial track ($\tau = -\tau_2$) and side tracks ($x_1 = \pm\delta_2$) of $\Psi_{\mathrm{true}}$ lie inside open $\Omega_{\max}$. Reparametrizing $[-\tau_2, \tau_2]$ linearly onto $[0, 1]$ therefore makes $\Psi_{\mathrm{true}}$ an admissible elementary sweep over $\Omega_{\max}$ whose open swept set contains $\hat{p}_* := \widehat{\Psi}(0, 0, 0)$, forcing $\hat{p}_* \in \Omega_{\max}$ by maximality. Since $\lambda \mapsto \widehat{\Phi}(\lambda p_*)$ ($\lambda \in [0, 1)$) converges in $\mathcal{K}_0(E)$ to $\hat{p}_* \in \Omega_{\max}$ (since transverse outward radial crossing of $\gamma_{t_*}^\kappa = \{x_2 = 0\}$ gives $\tau(\lambda p_*) = x_2(\lambda p_*) + \beta x_1(\lambda p_*)^2 < 0$ for $\lambda$ near $1$, where $\widehat{\Phi} \equiv \widehat{\Psi}(\cdot, \cdot, 0)$), the entire closed radial segment $[0, p_*]$ lifts continuously into $\Omega_{\max}$, forcing $p_* \in D$, a contradiction. Thus $D \cap B_{r_1}(0)$ is $\hat{q}_{\mathrm{aux}}$-geodesically convex.

\smallskip
\noindent\emph{(b) Local Lipschitz graph and second-derivative graph comparison (Lemma~B).}
Let $v_0 \in \partial D \cap B_{r_1/2}(0)$ be any boundary point of $D$ inside $B_{r_1/2}(0)$. Fix an open Euclidean ball $B_\rho(0) \subset D \cap B_{r_1/2}(0)$ ($\rho < \frac{1}{2}|v_0|$), and introduce rotated and translated Euclidean coordinates $(s, y)$ in $B_{r_0}(0)$ centered at $v_0 = (0, 0)$ with $0 = (0, -|v_0|)$ on the negative $y$-axis. Because $\hat{q}_{\mathrm{aux}}$ is smooth on $B_{r_0}(0)$, the $\hat{q}_{\mathrm{aux}}$-geodesics from any point $p = (s_1, y_1)$ in a small box $Q_0 := [-l_0, l_0] \times [-y_0, y_0] \subset B_{r_1}(0)$ to all points of $B_\rho(0)$ sweep out a downward open cone containing the Euclidean cone $C^-(p) := \{(s, y) \in Q_0 : y - y_1 < -L_{\mathrm{lip}}|s - s_1|\}$ for a uniform slope $L_{\mathrm{lip}} > 0$. By~(a), $p \in D \cap Q_0 \implies C^-(p) \subset D$; since $v_0 = (0, 0) \in \partial D$ is a limit of points $p_k \in D \cap Q_0$, openness of the cone gives $C^-(0, 0) \subset \bigcup_k C^-(p_k) \subset D$. Shrinking $l_0 < \frac{1}{2} y_0 / L_{\mathrm{lip}}$ puts $(s, -y_0) \in C^-(0, 0) \subset D$ and $(s, y_0) \notin D$ (else $(0, 0) \in C^-(s, y_0) \subset D$) for all $s \in [-l_0, l_0]$. Defining $h(s) := \sup\{y \in [-y_0, y_0] : (s, y) \in D\}$ therefore represents $D \cap Q_0 = \{(s, y) \in Q_0 : y < h(s)\}$ as the hypograph of an $L_{\mathrm{lip}}$-Lipschitz function $h : [-l_0, l_0] \to (-y_0, y_0)$ with $h(0) = 0$.

For each finite stage $n \ge 0$, define the \emph{endpoint preimage}
\[
P_n := \bigl\{w \in D \cap B_{r_1}(0) : \widehat{\Phi}(w) \in \Omega_n\bigr\},
\]
so $P_n$ is open in $D \cap B_{r_1}(0)$ and $P_n \uparrow D \cap B_{r_1}(0)$. We claim that for every fixed $n \ge 0$, $\overline{P_n} \cap \partial D \cap B_{r_1}(0) = \emptyset$. First observe that every point $[Z_1]_{q_*}$ with $q_* \in \partial_{\mathrm{out}}\Omega_H \cap \{X \ge \frac{1}{2} X_0\}$ belongs to open $\Omega_{\max}$: by Proposition~\ref{prop:local-collar} (whose smallness radius $\rho_0 > 0$ satisfies strict inequalities), $Z_1$ already extends smoothly as a $2\pi$-periodic $T$-commuting Killing field on a slightly larger open collar $\{\rho_b < \rho_0 + \varepsilon_H\} \cap E \subset \mathcal{K}_0(E)$ around $\partial_{\mathrm{out}}\Omega_H$ (equivalently, apply Lemma~\ref{lem:T-cond-UC} and Step~2(3) across any smooth compact strictly $p$-convex $Z_1$-invariant cylinder in $\partial_{\mathrm{out}}\Omega_H \cap \{X > 0\}$ containing the $Z_1$-orbit of $q_*$), and in local Papapetrou coordinates $(s, r := \rho_b - \rho_0)$ centered at $q_* = (0, 0)$, the quadratically retreating outward bump $r_\tau(s) := \tau - \beta_c s^2$ ($0 < \beta_c \ll \tilde{\kappa}_{\tilde{q}}(\partial_{\mathrm{out}}\Omega_H)$, $\tau \in [-\tau_c, \tau_c]$, $\tau_c := \frac{1}{2}\beta_c \delta_c^2$) defines an admissible elementary sweep over $\Omega_0$ whose open swept set contains $[Z_1]_{q_*}$, forcing $[Z_1]_{q_*} \in \Omega_{\max}$ by maximality. Now suppose $w_k \in P_n$ converges to $w_* \in \partial D \cap B_{r_1}(0)$. Because $\Omega_n = \Omega_0 \cup \bigcup_{j=1}^n W_j$ is a finite union, passing to a subsequence puts $\widehat{\Phi}(w_k)$ either in a single $W_j$ (whose compact closure satisfies $\overline{W_j} \subset \Omega_{\max}$ by Step~2(2)) or in $\Omega_0$ (where $\Phi_{\mathrm{aux}}(w_k)$ stays in the compact spatial annulus $\overline{\Omega_H \setminus \Omega_H'} \cap E_0 \cap \{X \ge \frac{1}{2} X_0\}$, whose canonical germs all lie in $\Omega_{\max}$ by the collar extension just proved). In either case, a further subsequence satisfies $\widehat{\Phi}(w_k) \to \hat{q}_* \in \Omega_{\max}$ with $\pi(\hat{q}_*) = q_* := \Phi_{\mathrm{aux}}(w_*)$. Choose an inverse chart $\sigma_* : V_* \xrightarrow{\sim} U_* \subset \Omega_{\max}$ around $\hat{q}_*$ and $\lambda_0 \in (0, 1)$ close enough to $1$ that $\Phi_{\mathrm{aux}}(\lambda w_k), \Phi_{\mathrm{aux}}(\lambda w_*) \in V_*$ for all $\lambda \in [\lambda_0, 1]$ and large $k$, with $\widehat{\Phi}(w_k) \in U_*$. By path-lifting uniqueness in Hausdorff $\mathcal{K}_0(E)$ from $\lambda = 1$, $\widehat{\Phi}(\lambda w_k) \equiv \sigma_*(\Phi_{\mathrm{aux}}(\lambda w_k))$ on $[\lambda_0, 1]$. Meanwhile, by~(a) applied to the geodesic cones from $w_k \to w_*$ to $B_\rho(0)$, every strictly shorter radial point $\lambda w_*$ ($\lambda \in [0, 1)$) lies in $D$; in particular $\lambda_0 w_* \in D$, so continuity of $\widehat{\Phi}$ at $\lambda_0 w_*$ gives $\widehat{\Phi}(\lambda_0 w_*) = \lim_{k\to\infty} \widehat{\Phi}(\lambda_0 w_k) = \sigma_*(\Phi_{\mathrm{aux}}(\lambda_0 w_*))$. Concatenating $\widehat{\Phi}(\lambda w_*)$ on $[0, \lambda_0]$ with $\sigma_*(\Phi_{\mathrm{aux}}(\lambda w_*))$ on $[\lambda_0, 1]$ lifts the entire segment $[0, w_*]$ continuously into $\Omega_{\max}$, contradicting $w_* \in \partial D$. Hence $\overline{P_n} \cap \partial D \cap B_{r_1}(0) = \emptyset$.

In the smooth coordinates $(s, y)$ on $Q_0$, $\hat{q}_{\mathrm{aux}}$-geodesic graphs $y = u(s)$ solve the smooth ODE $u'' = F(s, u, u')$, where for the upward ($+y$) unit normal $\nu_{\mathrm{out}}$ one has $\hat{q}_{\mathrm{aux}}(\nabla^{\hat{q}_{\mathrm{aux}}}_{\dot\gamma}\dot\gamma, \nu_{\mathrm{out}}) = \frac{\sqrt{\det\hat{q}_{\mathrm{aux}}}}{|\dot\gamma|_{\hat{q}_{\mathrm{aux}}}}(u'' - F(s, u, u'))$, so strict $p$-convexity of an upward-sweeping boundary face is precisely $u'' - F(s, u, u') > 0$. Let $C_F > 0$ be a Lipschitz constant for $F(s, y, p)$ on the compact box $Q_0 \times [-4 L_{\mathrm{lip}}, 4 L_{\mathrm{lip}}]$, and choose $l \in (0, l_0]$ small enough that $C_F l(\frac{5}{2} l + 1) < \frac{1}{2}$, $4 L_{\mathrm{lip}} l < \frac{1}{4} y_0$, and for every subinterval $[s_c - l, s_c + l] \subset [-l_0, l_0]$ the unique $\hat{q}_{\mathrm{aux}}$-geodesic joining $(s_c \pm l, h(s_c \pm l))$ is a smooth graph $y = g(s)$ obeying $|g'(s)| \le 2 L_{\mathrm{lip}}$ and $g(s) \ge -\frac{1}{2} y_0$. Shifting $s$ to center at $s_c = 0$, for every tiny $\epsilon > 0$ the endpoints $(\pm l, h(\pm l) - \epsilon)$ lie in open $D$, so by~(a) the geodesic graph $g_\epsilon$ joining them satisfies $g_\epsilon < h$ on $[-l, l]$; letting $\epsilon \downarrow 0$ gives $g \le h$ on $[-l, l]$.

Suppose for contradiction that $\Delta := \max_{[-l, l]} (h - g) > 0$ (note $\Delta \le 4 L_{\mathrm{lip}} l$ since $h(\pm l) = g(\pm l)$ and both have slope $\le 2 L_{\mathrm{lip}}$). Define on $Q_l := [-l, l] \times [-y_0, y_0]$ the test function
\[
\Psi_{\mathrm{test}}(s, y) := y - g(s) + \frac{\Delta}{4 l^2} s^2.
\]
On the side walls $s = \pm l$ inside $\overline{D} \cap Q_l$ ($y \le h(\pm l) = g(\pm l)$) we have $\Psi_{\mathrm{test}} \le \frac{1}{4}\Delta$, and on the bottom $y = -y_0$ we have $\Psi_{\mathrm{test}} \le -\frac{1}{2} y_0 + \frac{1}{4}\Delta < 0$. At a maximizer $s_{\max} \in (-l, l)$ of $h - g$, the interior point $(s_{\max}, h(s_{\max}) - \frac{1}{4}\Delta) \in D$ belongs to $P_n$ for all large $n$ and satisfies $\Psi_{\mathrm{test}} \ge \frac{3}{4}\Delta$. Fixing such a large $n$, let $(s_n, y_n) \in \overline{P_n} \cap Q_l$ maximize $\Psi_{\mathrm{test}}$ over compact $\overline{P_n} \cap Q_l$, with value $M_n \in [\frac{3}{4}\Delta, \frac{5}{4}\Delta]$. Then $(s_n, y_n)$ cannot lie on the sides or bottom of $Q_l$, cannot lie on the top $y = y_0$ (which lies strictly outside $\overline{D} \cap Q_l$, since $h(s) \le L_{\mathrm{lip}} l_0 < \frac{1}{2} y_0 < y_0$), cannot lie on $\partial D$ (since $\overline{P_n} \cap \partial D \cap B_{r_1}(0) = \emptyset$), and cannot lie in open $P_n$ (since $\partial_y\Psi_{\mathrm{test}} = 1 > 0$). Thus $w_n := (s_n, y_n) \in \partial P_n \cap D$, so $\hat{q}_n := \widehat{\Phi}(w_n) \in \partial\Omega_n \cap \Omega_{\max}$ belongs either to $\partial\Omega_0 = \partial_{\mathrm{out}}\Omega_H$ or to a smooth strictly $p$-convex local final face of some sweep factor $W_j$ ($1 \le j \le n$) whose local inward half-neighborhood lies in $\Omega_n$. Because the local Papapetrou slice $\widehat{\Phi}(D)$ is everywhere $h$-orthogonal to the $h$-timelike field $\tilde{Z}$ while the boundary face is $\tilde{Z}$-invariant, they intersect transversally, pulling back to a smooth curve $\Gamma_n$ through $(s_n, y_n)$ whose inward side lies in $P_n \subset \{y \le \phi(s)\}$, where $\phi(s) := g(s) + M_n - \frac{\Delta}{4 l^2} s^2$. Hence near $s_n$, $\Gamma_n$ is a smooth graph $y = u(s) \le \phi(s)$ touching $\phi$ from below at $s_n$, so $u(s_n) = \phi(s_n)$, $u'(s_n) = \phi'(s_n)$, and $u''(s_n) \le \phi''(s_n)$. Moreover $|\phi(s_n) - g(s_n)| \le \frac{5}{4}\Delta$, $|\phi'(s_n) - g'(s_n)| \le \frac{\Delta}{2 l} \le 2 L_{\mathrm{lip}}$, and $|\phi'(s_n)| \le 4 L_{\mathrm{lip}}$, whence
\begin{align*}
0 < u''(s_n) - F\bigl(s_n, u(s_n), u'(s_n)\bigr)
&\le \phi''(s_n) - F\bigl(s_n, \phi(s_n), \phi'(s_n)\bigr) \\
&= -\frac{\Delta}{2 l^2} + F\bigl(s_n, g(s_n), g'(s_n)\bigr) - F\bigl(s_n, \phi(s_n), \phi'(s_n)\bigr) \\
&\le \frac{\Delta}{2 l^2}\Bigl(-1 + C_F l\bigl(\tfrac{5}{2} l + 1\bigr)\Bigr) < 0,
\end{align*}
a contradiction. Therefore $\Delta = 0$ on every subinterval of length $2 l$ in $[-l_0, l_0]$, proving that $\partial D \cap Q_0$ coincides identically with a smooth $\hat{q}_{\mathrm{aux}}$-geodesic segment (simultaneously ruling out corners and curved faces).

\smallskip
\noindent\emph{(c) Thickened uniform product boxes, boundary marching, one-sided integral reflection at $\{X = 0\}$, and global diffeomorphism $\Omega_{\max} \xrightarrow{\sim} E^{2+1}$.}
We first thicken the smooth auxiliary disk $\Phi_{\mathrm{aux}, \hat{a}} : B_{r_0}(0) \to E_0$ of~(a) by short rotation times $\varphi$ to obtain uniform $3$-dimensional product boxes in $E_0 \cong E^{2+1}$. Fix $X_0 > 0$ and $M_0 > 0$ (along with the global constants $d_0, \tilde{\mu}_* > 0$ from~(a)), and take any $\hat{a} \in \Omega_{\max} \setminus \overline{\Omega_H'}$ with $X(\pi(\hat{a})) \ge X_0$, $\operatorname{dist}_G(\pi(\hat{a}), \overline{\Omega_H'} \cap \overline{E_0}) \ge d_0$, and $|(Z, \nabla Z)(\hat{a})|_{\mathcal{J}} \le M_0$. Denote by $\Phi_{\mathrm{aux}, \hat{a}}$, $(Z_{\mathrm{aux}, \hat{a}}, A_{\mathrm{aux}, \hat{a}})$, $\hat{q}_{\mathrm{aux}, \hat{a}}$, $D_{\hat{a}} \subset B_{r_0}(0)$, and $\widehat{\Phi}_{\hat{a}} : D_{\hat{a}} \to \Omega_{\max}$ the auxiliary disk data of~(a)--(b) centered at $\hat{a}$. For each $w \in B_{r_0}(0)$, initialize $(y(0, w), \mathcal{Z}(0, w), \mathcal{A}(0, w)) := (\Phi_{\mathrm{aux}, \hat{a}}(w), Z_{\mathrm{aux}, \hat{a}}(w), A_{\mathrm{aux}, \hat{a}}(w))$ and evolve in $\varphi$ via the autonomous coupled orbit--transport ODE of~(a) on $E_0 \times \mathcal{J}$:
\begin{equation}\label{eq:coupled-orbit-ode}
\frac{\partial y}{\partial\varphi} = \pi_T(\mathcal{Z}), \qquad
\nabla^g_{\partial_\varphi y} \mathcal{Z} = \mathcal{A}(\partial_\varphi y), \qquad
\bigl(\nabla^g_{\partial_\varphi y} \mathcal{A}\bigr)(U) = R^g(\partial_\varphi y, \mathcal{Z}) U.
\end{equation}
On any genuine $T$-commuting Killing sheet in $\Omega_{\max}$, $T$-invariance of $(Z, \nabla Z)$ ensures that~\eqref{eq:coupled-orbit-ode} reproduces the exact projected $\tilde{Z}$-flow $\pi(\Phi^{\tilde{Z}}_\varphi(\widehat{\Phi}_{\hat{a}}(w)))$ together with the genuine $1$-jet $(Z, \nabla Z)$ along it. Setting $\Theta_{\hat{a}}(\varphi, w) := y(\varphi, w)$, at $(0, 0)$ the differential $d\Theta_{\hat{a}}|_{(0,0)}$ sends $\partial_\varphi \mapsto \tilde{Z}(\hat{a})$ ($h(\tilde{Z}, \tilde{Z}) = -H(\hat{a})^2 \le -\tilde{\mu}_*^2 < 0$) and restricts on $\{0\} \times \Sigma_{\mathrm{loc}, 0}$ to the identity onto the $h$-orthogonal spacelike Papapetrou plane $\tilde{Z}(\hat{a})^{\perp_h}$ (whose $\tilde{q}_0$-orthonormal basis has $q$-length $H(\hat{a})$). Hence $|\det_h(d\Theta_{\hat{a}}|_{(0,0)})| = H(\hat{a})^3 \ge \tilde{\mu}_*^3 > 0$, while $\|d\Theta_{\hat{a}}|_{(0,0)}\|_G$ and the $C^2$ norms of $\Theta_{\hat{a}}$ are uniformly controlled by $(X_0, M_0, \tilde{\mu}_*)$. By the quantitative inverse function theorem, there exist uniform constants $\delta_\varphi, \rho_*, \varepsilon_{\mathrm{box}} > 0$ depending only on $(X_0, M_0, \tilde{\mu}_*)$ (with $\rho_* < r_1/2 < r_1 < r_0$) such that
\[
\Theta_{\hat{a}} : (-\delta_\varphi, \delta_\varphi) \times B_{\rho_*}(0) \xrightarrow{\;\sim\;} \mathcal{U}_{\hat{a}} \subset (E_0 \setminus \overline{\Omega_H'}) \cap \bigl\{X > \tfrac{1}{4} X_0\bigr\}
\]
is a smooth diffeomorphism onto an open neighborhood $\mathcal{U}_{\hat{a}} \supset B_{\varepsilon_{\mathrm{box}}}^G(\pi(\hat{a}))$. Because $\Omega_{\max}$ is invariant under the complete $2\pi$-periodic flow $\Phi^{\tilde{Z}}_\varphi$, the map $\hat{\Theta}_{\hat{a}}(\varphi, w) := \Phi^{\tilde{Z}}_\varphi(\widehat{\Phi}_{\hat{a}}(w))$ defines a smooth section of $\pi : \mathcal{K}_0(E) \to E_0$ from $(-\delta_\varphi, \delta_\varphi) \times (D_{\hat{a}} \cap B_{\rho_*}(0))$ into $\Omega_{\max}$ over the represented open subset $\mathcal{U}_{\hat{a}}^{\mathrm{rep}} := \Theta_{\hat{a}}\bigl((-\delta_\varphi, \delta_\varphi) \times (D_{\hat{a}} \cap B_{\rho_*}(0))\bigr)$, sending $(0, 0) \mapsto \hat{a}$, whose $1$-jet coincides with $(\mathcal{Z}, \mathcal{A})$.

We next record the \emph{no artificial radial-boundary exit property} for any uniform product box $\mathcal{U}_{\hat{a}}$: if $\alpha : [0, 1] \to \mathcal{U}_{\hat{a}}$ is a continuous path with $\alpha(0) = \pi(\hat{a})$ that admits a continuous lift $\hat{\alpha} : [0, 1] \to \Omega_{\max}$ starting at $\hat{\alpha}(0) = \hat{a}$, then its box coordinates $(\varphi(t), w(t)) := \Theta_{\hat{a}}^{-1}(\alpha(t))$ satisfy $w(t) \in D_{\hat{a}} \cap B_{\rho_*}(0)$ and $\hat{\alpha}(t) = \hat{\Theta}_{\hat{a}}(\varphi(t), w(t))$ for \emph{all} $t \in [0, 1]$. Indeed, if $t_2 := \inf\{t \in [0, 1] : w(t) \notin D_{\hat{a}}\} \le 1$ existed, then $t_2 > 0$ (as $0 \in D_{\hat{a}}$ is open) and $\hat{\alpha}(t) = \hat{\Theta}_{\hat{a}}(\varphi(t), w(t))$ for all $t \in [0, t_2)$ by uniqueness of path lifts in Hausdorff $\mathcal{K}_0(E)$. Since $\hat{\alpha}(t_2) \in \Omega_{\max}$ exists, undoing the small rotation gives the interior germ $\hat{c} := \Phi^{\tilde{Z}}_{-\varphi(t_2)}(\hat{\alpha}(t_2)) \in \Omega_{\max}$, with $\widehat{\Phi}_{\hat{a}}(w(t)) = \Phi^{\tilde{Z}}_{-\varphi(t)}(\hat{\alpha}(t)) \to \hat{c}$ as $t \uparrow t_2$. Moreover, for every fixed $s \in (0, 1)$, because $B_{r_0}(0)$ is strongly $\hat{q}_{\mathrm{aux}, \hat{a}}$-convex with no conjugate points, the map $u \mapsto \gamma_{u \to w}(s)$ (the point at fraction $s$ along the unique $\hat{q}_{\mathrm{aux}, \hat{a}}$-geodesic from $u$ to $w$) has invertible differential at $(u, w) = (0, w(t_2))$, sending $0$ to $s w(t_2)$; hence for a small ball $B_\delta(0) \subset D_{\hat{a}} \cap B_{r_1}(0)$ and $t < t_2$ sufficiently close to $t_2$, $s w(t_2)$ lies on the $\hat{q}_{\mathrm{aux}, \hat{a}}$-geodesic from some $u \in B_\delta(0)$ to $w(t) \in D_{\hat{a}} \cap B_{r_1}(0)$, putting $s w(t_2) \in D_{\hat{a}}$ by~(a). Choose an inverse chart $\sigma_{\hat{c}} : U_c \xrightarrow{\sim} V_{\hat{c}} \subset \Omega_{\max}$ around $\hat{c}$ over an open neighborhood $U_c \ni \Phi_{\mathrm{aux}, \hat{a}}(w(t_2))$ and $\eta > 0$ small enough that $\Phi_{\mathrm{aux}, \hat{a}}(s w(t)) \in U_c$ for all $s \in [1 - \eta, 1]$ and $t$ near $t_2$. For $t < t_2$ close to $t_2$ we have $\widehat{\Phi}_{\hat{a}}(w(t)) \in V_{\hat{c}}$, so uniqueness of path lifts along the terminal radial segment $s \in [1 - \eta, 1]$ yields $\widehat{\Phi}_{\hat{a}}(s w(t)) = \sigma_{\hat{c}}(\Phi_{\mathrm{aux}, \hat{a}}(s w(t)))$. Fixing $s_0 \in [1 - \eta, 1)$ (where $s_0 w(t_2) \in D_{\hat{a}}$) and letting $t \uparrow t_2$ gives $\widehat{\Phi}_{\hat{a}}(s_0 w(t_2)) = \sigma_{\hat{c}}(\Phi_{\mathrm{aux}, \hat{a}}(s_0 w(t_2)))$, so the radial lift $s \mapsto \widehat{\Phi}_{\hat{a}}(s w(t_2))$ agrees with $\sigma_{\hat{c}} \circ \Phi_{\mathrm{aux}, \hat{a}}$ on $[1 - \eta, 1)$ and extends continuously to $\hat{c} \in \Omega_{\max}$ at $s = 1$, forcing $w(t_2) \in D_{\hat{a}}$, a contradiction.

Now suppose for contradiction that some smooth path $\gamma : [0, 1] \to E_0$ starting at $\hat{\gamma}(0) \in \Omega_{\max}$ fails to lift continuously to all of $[0, 1]$ in $\Omega_{\max}$, stopping at a first exit time $t_* \in (0, 1]$ with $P_0 := \gamma(t_*) \in E_0$. By~\eqref{eq:lemma-H} and openness of $\Omega_0 = \Omega_H \cap E$, we cannot have $P_0 \in \Omega_H \cap E$ (else $\hat{\gamma}(t)$ would lie in $\Omega_0$ for $t$ near $t_*$ and extend across $P_0$), so $P_0 \in E_0 \setminus \Omega_H$ and $\operatorname{dist}_G(P_0, \overline{\Omega_H'} \cap \overline{E_0}) \ge 2 d_0 > d_0$. Choose $t_0 \in [0, t_*)$ so that $\gamma([t_0, t_*])$ lies in $\{X \ge X_0 := \frac{1}{2} X(P_0)\}$ at $G$-distance $\ge d_0$ from $\overline{\Omega_H'} \cap \overline{E_0}$. By linear Killing transport~\eqref{eq:killing-transport} along the finite-length $t = 0$ curve $\gamma|_{[t_0, t_*)}$, we have $|(Z, \nabla Z)(\hat{\gamma}(t))|_{\mathcal{J}} \le M_0 < \infty$ (with $H \ge \tilde{\mu}_*$) uniformly on $[t_0, t_*)$. Taking the uniform product box radius $\varepsilon_{\mathrm{box}}(X_0, M_0, \tilde{\mu}_*) > 0$ and picking $t_1 \in [t_0, t_*)$ with $\gamma([t_1, t_*]) \subset B_{\varepsilon_{\mathrm{box}}/2}^G(\gamma(t_1)) \subset \mathcal{U}_{\hat{a}}$ ($\hat{a} := \hat{\gamma}(t_1)$), the no artificial radial-boundary exit property applied on $[t_1, t]$ for every $t \in (t_1, t_*)$ places $(\varphi(t), w(t)) := \Theta_{\hat{a}}^{-1}(\gamma(t))$ inside $(-\delta_\varphi, \delta_\varphi) \times (D_{\hat{a}} \cap B_{\rho_*}(0))$ for all $t \in [t_1, t_*)$. Because $t_*$ is the first exit time, $v_0 := w(t_*) \notin D_{\hat{a}}$; hence $v_0 \in \partial D_{\hat{a}} \cap B_{\rho_*}(0)$ (with $\rho_* < r_1/2$). By~(b), near $v_0$ the boundary $\partial D_{\hat{a}}$ is a smooth embedded $\hat{q}_{\mathrm{aux}, \hat{a}}$-geodesic segment $c_0$ bounding an open side $U_0 \subset D_{\hat{a}}$, yielding a smooth limiting rotated face $\mathcal{F}_0 := \Theta_{\hat{a}}((-\delta_\varphi, \delta_\varphi) \times c_0)$ through $P_0 = \Theta_{\hat{a}}(\varphi(t_*), v_0)$ up to which $(Z, \nabla Z)$ extends smoothly (one-sidedly) from $\hat{\Theta}_{\hat{a}}((-\delta_\varphi, \delta_\varphi) \times U_0) \subset \Omega_{\max}$.

To obtain a $T$-orthogonal $g$-null geodesic on $\mathcal{F}_0$ (noting that the horizontal lift of the spatial optical curve $c_0$ alone is spacelike), parametrize $c_0(s)$ by $\hat{q}_{\mathrm{aux}, \hat{a}}$-arclength $s$ with $c_0(0) = v_0$ and set $\beta_+(s) := \Theta_{\hat{a}}(\varphi(t_*) + s, c_0(s)) \in \mathcal{F}_0$. On the open side $\Theta_{\hat{a}}((-\delta_\varphi, \delta_\varphi) \times U_0)$, the metric takes the exact optical form $h = -H^2 d\varphi^2 + q = H^2(-d\varphi^2 + \tilde{q})$, while $\gamma = X^{-1} h = (H^2/X)(-d\varphi^2 + \tilde{q})$. Choose a sequence of unit-speed interior $\tilde{q}$-geodesics $c^{(k)}(s) \subset U_0$ converging in $C^\infty$ to $c_0(s)$ on a short common interval $(-\eta_0, \eta_0)$ (obtained by shifting the endpoints of a slightly longer subsegment of $c_0$ inward into $U_0$, taking the unique short $\hat{q}_{\mathrm{aux}, \hat{a}}$-geodesic chord in $D_{\hat{a}}$ by~(a), and centering its arclength parameter; smooth dependence gives $C^\infty$ convergence on $(-\eta_0, \eta_0)$). Each curve $x^{(k)}(s) := \Theta_{\hat{a}}(\varphi(t_*) + s, c^{(k)}(s))$ has $d\varphi/ds = 1$ and is an affinely parametrized null geodesic of the product metric $-d\varphi^2 + \tilde{q}$, hence a null pregeodesic of $\gamma = (H^2/X)(-d\varphi^2 + \tilde{q})$ whose reparametrization by $d\tau/ds = H^2/X$ is an affinely parametrized $\gamma$-null geodesic satisfying $\gamma(dx^{(k)}/d\tau, \tilde{Z}) = (X/H^2)(H^2/X)(-1) = -1$; by the O'Neill submersion formula for $\pi_T : (E, g) \to (E^{2+1}, \gamma)$, its $T$-horizontal lift $\tilde{\gamma}^{(k)}(\tau)$ ($g(\dot{\tilde{\gamma}}^{(k)}, T) = 0$) is an affinely parametrized $T$-orthogonal $g$-null geodesic in $(E, g)$ with conserved nonzero momentum $g(\dot{\tilde{\gamma}}^{(k)}, Z) = -1$. Passing to the $C^\infty$ one-sided limit $k \to \infty$ produces an affinely parametrized $T$-orthogonal $g$-null geodesic $\tilde{\gamma}_*$ in $(D, g)$ with $\tilde{\gamma}_*(0) = P_0 \in E_0$, $\pi_T(\tilde{\gamma}_*(\tau)) \in \mathcal{F}_0$ on a short open interval around $\tau = 0$, and smooth one-sided limiting $1$-jet $(\mathcal{Z}_*(\tau), \mathcal{A}_*(\tau))$ solving the $4$-dimensional linear Killing-transport ODE~\eqref{eq:killing-transport} along $\tilde{\gamma}_*$. Extend $\tilde{\gamma}_* : (\tau_-, \tau_+) \to D$ maximally as a $T$-orthogonal $g$-null geodesic in $(D, g)$, and extend $(\mathcal{Z}_*(\tau), \mathcal{A}_*(\tau))$ globally along $(\tau_-, \tau_+)$ as the unique smooth solution of the linear $4$-dimensional Killing-transport ODE~\eqref{eq:killing-transport} initialized at $\tau = 0$.

Call an affine time $\tau \in (\tau_-, \tau_+)$ with $X(\tilde{\gamma}_*(\tau)) > 0$ \emph{boundary-covered} if there exists a base germ $\hat{a} \in \Omega_{\max} \setminus \overline{\Omega_H'}$ with uniform product box $\Theta_{\hat{a}} : (-\delta_\varphi, \delta_\varphi) \times B_{\rho_*}(0) \xrightarrow{\sim} \mathcal{U}_{\hat{a}}$ such that: (i)~$\pi_T(\tilde{\gamma}_*(\tau)) = \Theta_{\hat{a}}(\varphi_1, v_1)$ with $v_1 \in \partial D_{\hat{a}} \cap B_{\rho_*}(0)$, where $\partial D_{\hat{a}}$ near $v_1$ is a smooth $\hat{q}_{\mathrm{aux}, \hat{a}}$-geodesic segment $c_1$ bounding an open side $U_1 \subset D_{\hat{a}}$; (ii)~$\pi_T(\tilde{\gamma}_*)$ lies in the limiting rotated face $\mathcal{F}_1 := \Theta_{\hat{a}}((-\delta_\varphi, \delta_\varphi) \times c_1)$ on a short open interval $(\tau - \eta, \tau + \eta)$; and (iii)~the one-sided limiting $1$-jet from $\hat{\Theta}_{\hat{a}}((-\delta_\varphi, \delta_\varphi) \times U_1) \subset \Omega_{\max}$ along $\tilde{\gamma}_*|_{(\tau - \eta, \tau + \eta)}$ equals the $t = 0$ translate of $(\mathcal{Z}_*, \mathcal{A}_*)$. Note that whenever $\tau$ is boundary-covered, $\pi_T(\tilde{\gamma}_*(\tau)) \in \overline{E_0 \setminus \Omega_H}$ and $H(\tau) := \sqrt{g(T, \mathcal{Z}_*(\tau))^2 - X(\tilde{\gamma}_*(\tau)) g(\mathcal{Z}_*(\tau), \mathcal{Z}_*(\tau))} \ge \mu_* > 0$: indeed, by~(b) with $n = 0$ (where $\overline{P_0} \cap \partial D_{\hat{a}} \cap B_{r_1}(0) = \emptyset$), points of $D_{\hat{a}}$ near $v_1$ avoid $\Omega_0$, and by $\tilde{Z}$-invariance of $\Omega_0$ the rotated open side near $(\varphi_1, v_1)$ lies in $\Omega_{\max} \setminus \Omega_0$, where $\pi(\Omega_{\max} \setminus \Omega_0) \subset E_0 \setminus \Omega_H$ by~\eqref{eq:lemma-H} and $H \ge \mu_* > 0$ by Step~2(4); passing to the limit gives both claims.

Let $J \subset (\tau_-, \tau_+)$ be the maximal interval containing $0$ on which $\pi_{\Sigma_0}(\tilde{\gamma}_*(\tau)) \in \overline{E \setminus \Omega_H} \cap \Sigma_0$ (so $X(\tilde{\gamma}_*(\tau)) \ge 0$) and every $\tau \in J$ with $X(\tilde{\gamma}_*(\tau)) > 0$ is boundary-covered. We claim $J = (\tau_-, \tau_+)$. Suppose for contradiction that $b := \sup J < \tau_+$ is a finite interior affine time of $\tilde{\gamma}_*$, so $p_1 := \tilde{\gamma}_*(b) \in D$ is smooth along $\tilde{\gamma}_*$ and satisfies $\pi_{\Sigma_0}(p_1) \in \overline{E \setminus \Omega_H} \cap \Sigma_0$, hence $X(p_1) \ge 0$. First observe that zeros of $X \circ \tilde{\gamma}_*$ cannot accumulate at any interior affine time $\tau_\infty \in (\tau_-, \tau_+)$: continuity and Rolle's theorem would force $(X \circ \tilde{\gamma}_*)(\tau_\infty) = (X \circ \tilde{\gamma}_*)'(\tau_\infty) = (X \circ \tilde{\gamma}_*)''(\tau_\infty) = 0$, whereas at every hit $X(\tilde{\gamma}_*(\tau_\infty)) = 0$, $g(\dot{\tilde{\gamma}}_*, \dot{\tilde{\gamma}}_*) = g(\dot{\tilde{\gamma}}_*, T) = 0$ forces $\dot{\tilde{\gamma}}_*(\tau_\infty) = c_\infty T_{\tilde{\gamma}_*(\tau_\infty)}$ ($c_\infty \neq 0$) and Lemma~\ref{lem:wedge-foliation}~\eqref{eq:hessian-X} gives
\begin{equation}\label{eq:bounce-second-deriv}
\frac{d^2}{d\tau^2}(X \circ \tilde{\gamma}_*)\Big|_{\tau_\infty} = \frac{c_\infty^2}{2}\, g^{-1}(dX, dX)\big|_{\tilde{\gamma}_*(\tau_\infty)} > 0.
\end{equation}
Thus there exists $\delta > 0$ such that $X(\tilde{\gamma}_*(\tau)) > 0$ for all $\tau \in (b - \delta, b)$, and every $\tau \in (b - \delta, b)$ is boundary-covered. Two cases arise:
\begin{itemize}
\item \emph{Case~A ($X(p_1) > 0$):} Write $x(\tau) := \pi_T(\tilde{\gamma}_*(\tau)) \in E_0$, comparing all $4$D jets at $t = 0$ by $T$-translation (and translating back to $\tilde{\gamma}_*(\tau)$ for Killing transport). Here $P_1 := x(b) \in E_0 \setminus \Omega_H$, so $\operatorname{dist}_G(P_1, \overline{\Omega_H'} \cap \overline{E_0}) \ge 2 d_0 > d_0$, while $|(\mathcal{Z}_*, \mathcal{A}_*)|_{\mathcal{J}} \le M_1 < \infty$ and $H \ge \tilde{\mu}_*$ on $[b - \delta, b]$. Fixing uniform product-box parameters for $(\frac{1}{2} X(P_1), 2 M_1, \tilde{\mu}_*)$, pick $\tau_2 \in (b - \delta, b)$ so close to $b$ that the entire tail $x([\tau_2, b])$ lies inside $B_{\varepsilon_{\mathrm{box}}/4}^G(P_1)$ with $X > \frac{1}{2} X(P_1)$ throughout. Using just \emph{one} boundary-covered box at $\tau_2$, choose a base germ $\hat{a} \in \Omega_{\max}$ on its lifted open side sufficiently close to $x(\tau_2)$ that $X(\pi(\hat{a})) \ge \frac{1}{2} X(P_1)$, $\operatorname{dist}_G(\pi(\hat{a}), \overline{\Omega_H'} \cap \overline{E_0}) \ge d_0$, $|(Z, \nabla Z)(\hat{a})|_{\mathcal{J}} \le 2 M_1$, and the entire tail $x([\tau_2, b])$ lies in $B_{\varepsilon_{\mathrm{box}}/2}^G(\pi(\hat{a})) \subset \mathcal{U}_{\hat{a}}$, where $\Theta_{\hat{a}} : (-\delta_\varphi, \delta_\varphi) \times B_{\rho_*}(0) \xrightarrow{\sim} \mathcal{U}_{\hat{a}}$ is the single fixed uniform product box centered at $\hat{a}$.

Near $x(\tau_2)$, choose a small connected open patch $\mathcal{P}_{\mathrm{old}}$ of the old limiting face at $\tau_2$ together with a connected one-sided open half-neighborhood $\mathcal{O}_{\mathrm{old}} \subset \mathcal{U}_{\hat{a}}$ on its lifted side containing $\pi(\hat{a})$ (possible since $\mathcal{U}_{\hat{a}} \supset B_{\varepsilon_{\mathrm{box}}}^G(\pi(\hat{a}))$). Every point of $\mathcal{O}_{\mathrm{old}}$ joins $\pi(\hat{a})$ by a continuous path inside $\mathcal{O}_{\mathrm{old}} \subset \mathcal{U}_{\hat{a}}$ lifting continuously into $\Omega_{\max}$ starting at $\hat{a}$; hence the no artificial radial-boundary exit property in $\mathcal{U}_{\hat{a}}$ identifies the old lifted section over $\mathcal{O}_{\mathrm{old}}$ identically with $\hat{\Theta}_{\hat{a}}$. Passing to the boundary patch $\mathcal{P}_{\mathrm{old}}$, every point $q \in \mathcal{P}_{\mathrm{old}}$ has new box coordinates $(\varphi, w) = \Theta_{\hat{a}}^{-1}(q)$ with $w \in \overline{D_{\hat{a}}} \cap B_{\rho_*}(0)$ and matching limiting $1$-jet $(\mathcal{Z}_{\hat{a}}, \mathcal{A}_{\hat{a}})(\varphi, w)$. In fact $w \in \partial D_{\hat{a}}$: if $w \in D_{\hat{a}}$ were interior, then approaching $q$ along a sequence $q_k \in \mathcal{O}_{\mathrm{old}}$ would give convergence \emph{in $\Omega_{\max}$} of the lifted germs $\hat{\Theta}_{\hat{a}}(\Theta_{\hat{a}}^{-1}(q_k)) \to \hat{\Theta}_{\hat{a}}(\varphi, w) \in \Omega_{\max}$ by continuity of $\hat{\Theta}_{\hat{a}}$ on open $(-\delta_\varphi, \delta_\varphi) \times D_{\hat{a}}$; in the old boundary-covered box at $\tau_2$, undoing the old rotation along this sequence shows that the old radial endpoints converge in $\Omega_{\max}$ to an interior germ, extending the old radial segment across the boundary by the terminal inverse-chart argument of~(b)--(c) and contradicting the old boundary definition. Thus $\mathcal{P}_{\mathrm{old}} \subset \mathcal{F}_{\hat{a}} := \Theta_{\hat{a}}\bigl((-\delta_\varphi, \delta_\varphi) \times (\partial D_{\hat{a}} \cap B_{\rho_*}(0))\bigr)$.

Because $\rho_* < r_1/2$, Lemma~B in~(b) shows that $\mathcal{F}_{\hat{a}}$ is relatively closed in $\mathcal{U}_{\hat{a}}$ and locally a smooth embedded surface (near every point $(\varphi_*, w_*) \in (-\delta_\varphi, \delta_\varphi) \times (\partial D_{\hat{a}} \cap B_{\rho_*}(0))$, $\partial D_{\hat{a}}$ is a smooth $\hat{q}_{\mathrm{aux}, \hat{a}}$-geodesic segment $c_*$ bounding an open side $U_* \subset D_{\hat{a}}$). Let $I_{\mathrm{box}} \subset [\tau_2, b]$ be the set of times $\tau \in [\tau_2, b]$ such that $x(\tau) \in \mathcal{F}_{\hat{a}}$, $\dot{x}(\tau) \in T_{x(\tau)}\mathcal{F}_{\hat{a}}$, and the box $1$-jet $(\mathcal{Z}_{\hat{a}}, \mathcal{A}_{\hat{a}})(\Theta_{\hat{a}}^{-1}(x(\tau)))$ agrees with the $t = 0$ translate of $(\mathcal{Z}_*(\tau), \mathcal{A}_*(\tau))$. Then $\tau_2 \in I_{\mathrm{box}}$ by the patch $\mathcal{P}_{\mathrm{old}}$ just established, and $I_{\mathrm{box}}$ is closed in $[\tau_2, b]$ by smoothness of the box data and relative closedness / local smoothness of $\mathcal{F}_{\hat{a}}$.

We show that $I_{\mathrm{box}}$ is also open in $[\tau_2, b]$ (and that the same local argument continues across $b$ inside $\mathcal{U}_{\hat{a}}$). Take any $\tau_* \in I_{\mathrm{box}}$ with $(\varphi_*, w_*) := \Theta_{\hat{a}}^{-1}(x(\tau_*))$, local geodesic face $\mathcal{F}_* := \Theta_{\hat{a}}((-\delta_\varphi, \delta_\varphi) \times c_*)$, and open side $U_* \subset D_{\hat{a}}$. In box coordinates $(\varphi, w)$, set $g_{\mathrm{prod}} := -d\varphi^2 + \hat{q}_{\mathrm{aux}, \hat{a}}$ and $\Omega_{\mathrm{conf}}^2(\varphi, w) := H_{\mathrm{aux}, \hat{a}}(w)^2 / X(\Theta_{\hat{a}}(\varphi, w)) > 0$. Both $\Theta_{\hat{a}}^*\gamma$ and $\Omega_{\mathrm{conf}}^2 g_{\mathrm{prod}}$ are smooth on $(-\delta_\varphi, \delta_\varphi) \times B_{\rho_*}(0)$ and agree identically on the open side $(-\delta_\varphi, \delta_\varphi) \times U_*$, hence agree through first derivatives (sharing identical metric values and Christoffel symbols) along the smooth product surface $\Sigma_* := (-\delta_\varphi, \delta_\varphi) \times c_*$. Because $c_*$ is a $\hat{q}_{\mathrm{aux}, \hat{a}}$-geodesic, $\Sigma_*$ is totally geodesic for $g_{\mathrm{prod}}$, so the $g_{\mathrm{prod}}$-null geodesic in $\Sigma_*$ with initial data $((\varphi_*, w_*), (d\Theta_{\hat{a}})^{-1}\dot{x}(\tau_*))$ remains in $\Sigma_*$; since conformal rescaling by smooth $\Omega_{\mathrm{conf}}^2 > 0$ preserves unparametrized null geodesics and $\Theta_{\hat{a}}^*\gamma$ shares the same Christoffel symbols on $\Sigma_*$, its affine reparametrization maps under $\Theta_{\hat{a}}$ to an affinely parametrized $\gamma$-null geodesic inside $\mathcal{F}_* = \Theta_{\hat{a}}(\Sigma_*)$ with initial condition $(x(\tau_*), \dot{x}(\tau_*))$. Since $X > 0$ near $\tau_*$ and $\tilde{\gamma}_*$ is $T$-horizontal, $x = \pi_T \circ \tilde{\gamma}_*$ is itself an affinely parametrized $\gamma$-null geodesic in $E_0$; by geodesic uniqueness, $x(\tau) \in \mathcal{F}_* \subset \mathcal{F}_{\hat{a}}$ with $\dot{x}(\tau) \in T_{x(\tau)}\mathcal{F}_*$ on a short open interval $(\tau_* - \eta, \tau_* + \eta)$. Likewise, extending $(\mathcal{Z}_{\hat{a}}, \mathcal{A}_{\hat{a}})$ $T$-invariantly to $\mathbb{R}_t \times \mathcal{U}_{\hat{a}}$ yields a genuine $T$-commuting Killing $1$-jet on the open side $\mathbb{R}_t \times \Theta_{\hat{a}}((-\delta_\varphi, \delta_\varphi) \times U_*)$, obeying $\nabla^g_V\mathcal{Z}_{\hat{a}} = \mathcal{A}_{\hat{a}}(V)$ and $(\nabla^g_V\mathcal{A}_{\hat{a}})(U) = R^g(V, \mathcal{Z}_{\hat{a}})U$ for every $4$D tangent vector $V \in TD$; passing to the smooth one-sided limit of first derivatives onto $\mathbb{R}_t \times \mathcal{F}_*$ shows that this $T$-invariant extension solves the $4$-dimensional Killing-transport ODE~\eqref{eq:killing-transport} along $\tilde{\gamma}_*|_{(\tau_* - \eta, \tau_* + \eta)}$ with the same initial value at $\tau_*$ as $(\mathcal{Z}_*, \mathcal{A}_*)$, hence coincides identically on $(\tau_* - \eta, \tau_* + \eta)$ by ODE uniqueness. Thus $I_{\mathrm{box}}$ is nonempty, closed, and open in $[\tau_2, b]$, forcing $I_{\mathrm{box}} = [\tau_2, b]$. Applying the same local continuation at $\tau_* = b$ (still inside $\mathcal{U}_{\hat{a}}$ with $X > 0$) yields a short open interval $(b - \eta, b + \eta)$ on which $x(\tau) \in \mathcal{F}_*$ with matching limiting $1$-jet from $\hat{\Theta}_{\hat{a}}((-\delta_\varphi, \delta_\varphi) \times U_*)$, so $b$ is boundary-covered and $(b - \eta, b + \eta) \subset J$, contradicting $b = \sup J$.

\item \emph{Case~B ($X(p_1) = 0$):} Here $p_1 \in \mathbb{R}_t \times (S \setminus \Omega_H)$ and $\dot{\tilde{\gamma}}_*(b) = c_1 T_{p_1}$ ($c_1 \neq 0$). By~\eqref{eq:bounce-second-deriv}, shrinking $\delta > 0$ gives $X(\tilde{\gamma}_*(\tau)) > 0$ for all $\tau \in (b - \delta, b) \cup (b, b + \delta)$. Along $[b - \delta, b]$, the transported $1$-jet $(\mathcal{Z}_*, \mathcal{A}_*)$ is smooth up to $b$, the Gram determinant obeys $W(\tau) = H(\tau)^2 \ge \mu_*^2 > 0$ up to $b$ (so $W(b) = g(T_{p_1}, \mathcal{Z}_*(b))^2 \ge \mu_*^2 > 0$), and the conserved momentum $\ell_1 := g(\dot{\tilde{\gamma}}_*, \mathcal{Z}_*) = c_1 g(T_{p_1}, \mathcal{Z}_*(b)) \neq 0$ is constant on $[b - \delta, b]$ (since $\mathcal{A}_*$ remains $g$-skew-symmetric under Killing transport). Hence the orthogonal projection of $\dot{\tilde{\gamma}}_*(\tau)$ onto the nondegenerate $2$-plane $\operatorname{span}\{T_{\tilde{\gamma}_*(\tau)}, \mathcal{Z}_*(\tau)\}$ has smooth coefficients on $[b - \delta, b]$ given by
\[
A(\tau) := \frac{g(T, \mathcal{Z}_*)\,\ell_1}{W(\tau)}, \qquad
B(\tau) := -\frac{X(\tilde{\gamma}_*(\tau))\,\ell_1}{W(\tau)},
\]
with boundary values $A(b) = c_1$ and $B(b) = 0$ (and $B(b - r) = O(r^2)$ since $X(\tilde{\gamma}_*(b)) = (X \circ \tilde{\gamma}_*)'(b) = 0$). For $u \in [0, \delta)$, set
\[
\alpha(u) := \int_0^u 2 A(b - r)\, dr, \qquad
\beta(u) := \int_0^u 2 B(b - r)\, dr = O(u^3).
\]
Consider the smooth $4$-dimensional coupled orbit--transport ODE in the regular spacetime $(D, g)$ (nondegenerate at $X = 0$): $\dot{p}(\theta) = \mathcal{Z}(\theta)$, $\nabla^g_{\dot{p}}\mathcal{Z} = \mathcal{A}(\dot{p})$, $(\nabla^g_{\dot{p}}\mathcal{A})(U) = R^g(\dot{p}, \mathcal{Z}) U$. By smooth dependence near $(p_1, \mathcal{Z}_*(b), \mathcal{A}_*(b))$, there exist uniform $\theta_0 > 0$ and $\eta_2 \in (0, \delta]$ (with $|\beta(u)| < \theta_0$ for all $u \in [0, \eta_2]$) such that the solution $\Psi_{\mathrm{orbit}}(\theta, u)$ initialized at $(\tilde{\gamma}_*(b - u), \mathcal{Z}_*(b - u), \mathcal{A}_*(b - u))$ is smooth on $[-\theta_0, \theta_0] \times [0, \eta_2]$ and agrees on genuine sheets in $\mathrm{Lift}_T[\Omega_{\max}]$ with $(\Phi^Z_\theta, Z \circ \Phi^Z_\theta, \nabla Z \circ \Phi^Z_\theta)$. Define the smooth curve
\[
\tilde{\gamma}_{\mathrm{refl}}(b + u) := \Phi^T_{\alpha(u)}\bigl(\mathrm{proj}_D\,\Psi_{\mathrm{orbit}}(\beta(u), u)\bigr), \qquad u \in [0, \eta_2).
\]
At $u = 0$, $\tilde{\gamma}_{\mathrm{refl}}(b) = p_1$ and the chain rule gives $\frac{d}{du}\tilde{\gamma}_{\mathrm{refl}}(b + u)|_{u=0} = 2 A(b) T_{p_1} + 2 B(b)\mathcal{Z}_*(b) - \dot{\tilde{\gamma}}_*(b) = 2 c_1 T_{p_1} + 0 - c_1 T_{p_1} = c_1 T_{p_1} = \dot{\tilde{\gamma}}_*(b)$. For any fixed $u_0 \in (0, \eta_2)$, the incoming time $\tau_0 := b - u_0$ is boundary-covered with $X(\tilde{\gamma}_*(\tau_0)) > 0$; approximate $\tilde{\gamma}_*$ on $(\tau_0 - \varepsilon, \tau_0 + \varepsilon)$ (using unit-speed interior optical chords as above) by genuine $g$-geodesics $\tilde{\gamma}^{(k)}$ in the regular circular open side $\mathrm{Lift}_T[\mathcal{U}_{\mathrm{side}}] \subset \mathrm{Lift}_T[\Omega_{\max}]$ (Lemma~\ref{lem:circularity}) with vertical coefficients $(A_k, B_k) \to (A, B)$, and set $\tilde{\gamma}_{\mathrm{refl}}^{(k)}(b + u) := \Phi^T_{\alpha_k(u)} \circ \Phi^Z_{\beta_k(u)}(\tilde{\gamma}^{(k)}(b - u))$ for $\alpha_k(u) := \alpha(u_0) + \int_{u_0}^u 2 A_k(b - r)\,dr$ and $\beta_k(u) := \beta(u_0) + \int_{u_0}^u 2 B_k(b - r)\,dr$ (globally well-defined by completeness of $T$ and $Z$ on $\mathrm{Lift}_T[\Omega_{\max}]$). In local circular coordinates $(\tau_{\mathrm{circ}}, \varphi, x, y)$ on $\mathrm{Lift}_T[\mathcal{U}_{\mathrm{side}}]$ (where $A_k = \dot{\tau}_{\mathrm{circ}, k}$, $B_k = \dot{\varphi}_k$, so $\alpha_k(u) - \alpha(u_0) = 2[\tau_{\mathrm{circ}, k}(b - u_0) - \tau_{\mathrm{circ}, k}(b - u)]$ and $\beta_k(u) - \beta(u_0) = 2[\varphi_k(b - u_0) - \varphi_k(b - u)]$), $\tilde{\gamma}_{\mathrm{refl}}^{(k)}(b + u)$ equals the fixed global isometry $\Phi^T_{\alpha(u_0)} \circ \Phi^Z_{\beta(u_0)}$ applied to the exact local circular reflection $(\tau_{\mathrm{circ}}, \varphi, x, y) \mapsto (2\tau_{\mathrm{circ}, k}(\tau_0) - \tau_{\mathrm{circ}}, 2\varphi_k(\tau_0) - \varphi, x, y)$ of the reversed geodesic $u \mapsto \tilde{\gamma}^{(k)}(b - u)$, hence is an affinely parametrized $g$-geodesic in $\mathrm{Lift}_T[\Omega_{\max}]$. Letting $k \to \infty$ via smooth dependence of the $4$D orbit--transport ODE shows that $\tilde{\gamma}_{\mathrm{refl}}$ is an affinely parametrized $g$-geodesic on $(0, \eta_2)$ whose $\Phi^T_{\alpha(u)}$-shifted limiting $1$-jet solves~\eqref{eq:killing-transport} with initial value $(\mathcal{Z}_*(b), \mathcal{A}_*(b))$ at $u = 0$. By geodesic and Killing-transport uniqueness at $b$, $\tilde{\gamma}_*(b + u) \equiv \tilde{\gamma}_{\mathrm{refl}}(b + u)$ with matching limiting $1$-jet $(\mathcal{Z}_*, \mathcal{A}_*)$ on $[0, \eta_2)$.

Finally, for every $u_0 \in (0, \eta_2)$, we claim $\pi_T(\tilde{\gamma}_*(b + u_0)) \notin \Omega_H$: if $\rho_b(\tilde{\gamma}_*(b + u_0)) < \rho_0 - \varepsilon$ for some $\varepsilon > 0$, then for all large $k$ we have $\pi_T(\tilde{\gamma}_{\mathrm{refl}}^{(k)}(b + u_0)) \in \{\rho_b < \rho_0 - \varepsilon\} \cap E \subset \Omega_H \cap E$, so~\eqref{eq:lemma-H} puts $\pi_{\Omega_{\max}}(\tilde{\gamma}_{\mathrm{refl}}^{(k)}(b + u_0)) \in \Omega_0$, and since $\Omega_0$ is $\Phi^{\tilde{Z}}$-invariant with $Z_1(\rho_b) \equiv 0$, flowing back by $-\beta_k(u_0)$ gives $\rho_b(\tilde{\gamma}^{(k)}(b - u_0)) < \rho_0 - \varepsilon$ and hence $\pi_T(\tilde{\gamma}_*(b - u_0)) \in \Omega_H$, contradicting $\pi_T(\tilde{\gamma}_*(b - u_0)) \notin \Omega_H$. Thus $\operatorname{dist}_G(\pi_T(\tilde{\gamma}_*(b + u_0)), \overline{\Omega_H'} \cap \overline{E_0}) \ge 2 d_0$. At fixed $u_0$, since $X(\tilde{\gamma}_*(b + u_0)) > 0$ and the outgoing $1$-jets along $\tilde{\gamma}_{\mathrm{refl}}^{(k)}$ converge as $k \to \infty$, set $M_{\mathrm{out}} := 1 + |(\mathcal{Z}_*(b + u_0), \mathcal{A}_*(b + u_0))|_{\mathcal{J}}$, fix uniform box parameters $(\frac{1}{2} X(\tilde{\gamma}_*(b + u_0)), 2 M_{\mathrm{out}}, \tilde{\mu}_*)$ first, then a common short $u$-interval $(u_0 - \eta_3, u_0 + \eta_3)$ and sufficiently large $k_0$ so that taking $\hat{b} := \pi_{\Omega_{\max}}(\tilde{\gamma}_{\mathrm{refl}}^{(k_0)}(b + u_0)) \in \Omega_{\max}$ places $\pi_T(\tilde{\gamma}_{\mathrm{refl}}^{(k)}(b + u))$ ($k \ge k_0$, $|u - u_0| < \eta_3$) and the short connecting segments from $\hat{b}$ to $\pi_{\Omega_{\max}}(\tilde{\gamma}_{\mathrm{refl}}^{(k)}(b + u_0))$---chosen inside a small incoming half-neighborhood of $\tilde{\gamma}_*(b - u_0)$ and rotated by the single fixed angle $\beta(u_0) = \beta_k(u_0)$, staying inside $B_{\varepsilon_{\mathrm{box}}/2}^G(\pi(\hat{b})) \subset \mathcal{U}_{\hat{b}}$ by smooth orbit dependence---all inside the uniform box $\mathcal{U}_{\hat{b}}$. Applying the no artificial radial-boundary exit property in $\mathcal{U}_{\hat{b}}$ and letting $k \to \infty$ shows that $\Theta_{\hat{b}}^{-1}(\pi_T(\tilde{\gamma}_*(b + u))) \in (-\delta_\varphi, \delta_\varphi) \times (\overline{D_{\hat{b}}} \cap B_{\rho_*}(0))$ on $(u_0 - \eta_3, u_0 + \eta_3)$ with matching $1$-jet; no point on this segment can lie in open $D_{\hat{b}}$ (otherwise, with $\hat{r} := \hat{\Theta}_{\hat{b}}(\Theta_{\hat{b}}^{-1}(\pi_T(\tilde{\gamma}_*(b + u)))) \in \Omega_{\max}$, applying the global diffeomorphism $\Phi^{\tilde{Z}}_{-\beta(u)}$ of $\Omega_{\max}$ gives $\pi_{\Omega_{\max}}(\tilde{\gamma}^{(k)}(b - u)) = \Phi^{\tilde{Z}}_{-\beta_k(u)}(\pi_{\Omega_{\max}}(\tilde{\gamma}_{\mathrm{refl}}^{(k)}(b + u))) \to \Phi^{\tilde{Z}}_{-\beta(u)}(\hat{r}) \in \Omega_{\max}$, forcing $b - u$ into the interior $D$ of its box via the terminal radial-piece argument, a contradiction). By~(b), $\pi_T(\tilde{\gamma}_*)$ lies on the smooth geodesic limiting rotated face of $\mathcal{U}_{\hat{b}}$ near $b + u_0$, so every $\tau \in (b, b + \eta_2)$ is boundary-covered and $[b, b + \eta_2) \subset J$, contradicting $b = \sup J$.
\end{itemize}
Hence $\sup J = \tau_+$, and symmetrically $\inf J = \tau_-$, so $J = (\tau_-, \tau_+)$: the maximally extended nonconstant $T$-orthogonal $g$-null geodesic $\tilde{\gamma}_*$ projects into the compact subset $\overline{E \setminus \Omega_H} \cap \Sigma_0 \subset \overline{E} \cap \Sigma_0$ on its entire maximal affine interval $(\tau_-, \tau_+)$, contradicting Hypothesis~4.

Therefore every smooth path in $E_0 \cong E^{2+1}$ starting at any point of $\Omega_{\max}$ lifts continuously to $\Omega_{\max}$. Since $E^{2+1}$ is connected and $\Omega_0 \subset \Omega_{\max}$ is nonempty, lifting paths from $\Omega_0$ shows first that $\pi : \Omega_{\max} \to E^{2+1}$ is surjective. For any $p \in E^{2+1}$ and any coordinate ball $B \ni p$, lifting straight radial segments from $p$ starting at each $\hat{p} \in \pi^{-1}(p) \cap \Omega_{\max}$ produces a smooth section $\sigma_{\hat{p}} : B \to \Omega_{\max}$ (by radial star-shapedness, local diffeomorphism of $\pi$, and Killing $1$-jet uniqueness on connected overlaps), and lifting radial segments back to $p$ from any $\hat{q} \in \pi^{-1}(B) \cap \Omega_{\max}$ gives the disjoint open decomposition $\pi^{-1}(B) \cap \Omega_{\max} = \bigsqcup_{\hat{p} \in \pi^{-1}(p) \cap \Omega_{\max}} \sigma_{\hat{p}}(B)$. Thus $\pi : \Omega_{\max} \to E^{2+1}$ is a smooth covering map over connected $E^{2+1}$. By~\eqref{eq:lemma-H}, its fiber over $\Omega_H \cap E$ has cardinality~$1$, so $\pi : \Omega_{\max} \xrightarrow{\sim} E^{2+1}$ is a global diffeomorphism, yielding a global single-valued smooth $T$-commuting Killing field $Z_E$ on all of $E$ with $W = H^2 \ge \mu_*^2 > 0$ throughout $E \setminus \Omega_H$.
\end{enumerate}

\smallskip
\noindent\textbf{Step 3: Smooth gluing across $\partial E \cap D$.}
By the same linear Killing-transport ODE~\eqref{eq:killing-transport} along transverse curves from $E$, $(Z_E, \nabla Z_E)$ and all higher one-sided covariant derivatives extend smoothly from $E$ to $\partial E \cap D$. On the nonempty open subset $\partial E \cap \Omega_H$, both $Z_E$ and $Z_U$ agree with the smooth Killing field $Z$ of Proposition~\ref{prop:local-collar}. Since $\partial E \cap D = \mathbb{R}_t \times S$ is connected (Proposition~\ref{prop:no-islands-simply-connected}(a)), uniqueness for the linear Killing-transport ODE along curves in $\partial E \cap D$ forces $(Z_E, \nabla Z_E) = (Z_U, \nabla Z_U)$ everywhere on $\partial E \cap D$, and hence equality of all one-sided covariant derivatives $\nabla^k Z_E = \nabla^k Z_U$ on $\partial E \cap D$. Therefore $Z_E$ and $Z_U$ glue into a single global $C^\infty$ Killing vector field $Z$ on all of $D$, commuting with $T$ and extending smoothly (one-sidedly) to $\overline{D} = D \cup \mathcal{H}_b^\pm \cup B_b \cup \mathcal{H}_c^\pm \cup B_c$.
\end{proof}

\section{Global Completeness, $\Lambda$-Vacuum Circularity, and Global Non-Degeneracy}
\label{sec:circularity-and-W}

From Sections~\ref{sec:ergoregion-topology} and~\ref{sec:Z-extension} (Proposition~\ref{prop:no-islands-simply-connected}, Proposition~\ref{prop:local-collar}, and Theorem~\ref{thm:global-Z}), we have established that the exterior $(D, g)$ satisfies:
\begin{itemize}
    \item the ergoregion $E = \{p \in D : X(p) > 0\}$ is connected (no ergoregion islands), its exterior boundary $\partial E \cap D = \{X = 0\} \cap D$ is a single smooth stationary cylinder connecting the two poles $p_\pm \in B_b$, and $U = \{p \in D : X(p) < 0\}$ is connected and simply connected;
    \item there exists a smooth Killing vector field $Z$ on $D$, extending smoothly (one-sided) to the closed exterior $\overline{D} := D \cup \mathcal{H}_b^\pm \cup B_b \cup \mathcal{H}_c^\pm \cup B_c$ (where $\mathcal{H}_b^\pm, \mathcal{H}_c^\pm$ are the $T$-saturated horizon branches emanating from $B_b, B_c$), satisfying $[T, Z] = 0$, tangent to $\mathcal{H}_b^\pm, B_b, \mathcal{H}_c^\pm, B_c$, generating an effective $2\pi$-periodic isometric $U(1)$-action on the open collar $\Omega_H$ of $B_b$ (with $Z|_{B_b}$ vanishing precisely at $p_\pm \in B_b$), and such that on $\Omega_H \cap D$ the Hawking vector field $K_b = T + \Omega_b Z$ ($\Omega_b = -2\pi/P \neq 0$, a positive multiple $\kappa_b \hat{K}_b$ of the unit-boost generator $\hat{K}_b$) is strictly timelike;
    \item on $E$, the $\Lambda > 0$ ergoregion extension of Theorem~\ref{thm:global-Z} covers all of $E$ with $H^2 := -h(\tilde{Z}, \tilde{Z}) = W \ge \mu_*^2 > 0$ throughout $E \setminus \Omega_H$.
\end{itemize}
Here we denote the axis (fixed-point set of $Z$) in $D$ by
\[
    \mathcal{A} := \{p \in D : Z(p) = 0\},
\]
and the area-density determinant of $\operatorname{span}\{T, Z\}$ by
\[
    W := g(T, Z)^2 - g(T, T) g(Z, Z).
\]

We begin by establishing global completeness and $2\pi$-periodicity of the flow of $Z$ on all of $\overline{D}$ (prior to invoking global hyperbolicity on $Z$-orbits to obtain $g(Z, Z) > 0$).

\subsection{Global completeness and $2\pi$-periodicity of $Z$}

\begin{proposition}[Global completeness and $2\pi$-periodicity of $Z$]
\label{prop:Z-complete-periodic}
The Killing vector field $Z$ is complete on $D$ and $\overline{D}$ (where $\mathcal{H}_b^\pm, \mathcal{H}_c^\pm$ are the $T$-saturated horizon branches), and its global flow satisfies $\exp(2\pi Z) \equiv \mathrm{Id}$ on $\overline{D}$. Moreover, $Z|_{B_c}$ is a nontrivial Killing field of the Riemannian $2$-sphere $(B_c, g|_{B_c})$ of minimal period $2\pi$, vanishing at exactly two poles $q_+, q_- \in B_c$, and each normal bundle $NB_H$ ($H \in \{b, c\}$) admits a smooth $U(1)$-equivariant Lorentz-orthonormal frame $(e_0, e_1)$ (equivalently, a $U(1)$-equivariant null normal frame $(L_H^+, L_H^-)$ with $g(L_H^+, L_H^-) = \frac{1}{2}$).
\end{proposition}

\begin{proof}
We first construct adapted Kruskal coordinates and $T$-saturated collars near each bifurcation sphere $B_H$ ($H \in \{b, c\}$). Let $K_H := T + \Omega_H Z$ denote the Killing field vanishing identically on $B_H$ (with $\Omega_c = 0$, $K_c = T$ at $B_c$, and $\Omega_b \neq 0$ at $B_b$). Since $\mathcal{H}_H^\pm$ are non-degenerate bifurcate Killing horizons and $t$ is future-increasing ($dt(T) = 1$), $K_H$ generates a non-degenerate future-directed boost on the $2$-dimensional Lorentzian normal bundle $NB_H$ with constant positive surface gravity $\kappa_H > 0$. Choose a smooth section $L_H^+$ of the future-directed null normal ray bundle tangent to $\mathcal{H}_H^+$ along $B_H$, and let $L_H^-$ be the unique smooth section of the past-directed null normal ray bundle tangent to $\mathcal{H}_H^-$ normalized by $g(L_H^+, L_H^-) = \frac{1}{2}$ (so that $e_1 := L_H^+ + L_H^-$ is unit spacelike pointing into $D$ and $e_0 := L_H^+ - L_H^-$ is unit future-directed timelike; relative to the future-directed double-null convention $g|_{B_H} = -2\Omega^2 du_{\mathrm{Sec.\,2}}\,dv_{\mathrm{Sec.\,2}} + \gamma_H$ of Lemma~\ref{lem:horizon-collars}(a), this swaps, sign-flips, and positively rescales the null coordinates at the normal first jet along $B_H$ via $u_{H,\mathrm{Sec.\,5}} = c_+(y)\,v_{\mathrm{Sec.\,2}}$ and $v_{H,\mathrm{Sec.\,5}} = -c_-(y)\,u_{\mathrm{Sec.\,2}}$ with $c_+(y) c_-(y) = 2\Omega(y)^2 > 0$, so that $g|_{B_H} = du_H\,dv_H + \gamma_H$ and the exterior quadrant is $\{u_H > 0, v_H > 0\}$).
\begin{itemize}
    \item \emph{$U(1)$-equivariant normal frame at $B_b$:} On $\Omega_H$, the local flow $\psi_\theta := \exp(\theta Z)$ ($\theta \in \mathbb{R}/2\pi\mathbb{Z}$) is a smooth $2\pi$-periodic isometric $U(1)$-action preserving $B_b$ and the oriented null ray bundles $\mathbb{R}_{>0} L_b^\pm \subset NB_b$. Replacing $L_b^+$ by the fiberwise positive average
    \[
        \bar{L}_b^+(y) := \frac{1}{2\pi} \int_0^{2\pi} (d\psi_\theta)_{\psi_{-\theta}(y)}\bigl(L_b^+(\psi_{-\theta}(y))\bigr)\, d\theta
    \]
    (each integrand lies in the same open half-line $\mathbb{R}_{>0} L_b^+(y) \subset N_y B_b$) and normalizing its partner $\bar{L}_b^-$ by $g(\bar{L}_b^+, \bar{L}_b^-) = \frac{1}{2}$ yields a smooth $U(1)$-equivariant null normal frame (still denoted $(L_b^+, L_b^-)$) along $B_b$ with no boost cocycle.
\end{itemize}
Using $(L_H^+, L_H^-)$ at each $H \in \{b, c\}$ (arbitrary smooth normalized null frame at $B_c$ for now, and $U(1)$-equivariant at $B_b$), the orthogonal normal exponential map
\[
    \Psi_H(u_H, v_H, y) := \exp_y\bigl(u_H L_H^+(y) + v_H L_H^-(y)\bigr)
\]
identifies $(-\varepsilon, \varepsilon)^2 \times B_H$ with a smooth neighborhood of $B_H$ in $M$, in which the local exterior tube is $\mathcal{U}_H(\varepsilon) := \Psi_H\bigl((0, \varepsilon)^2 \times B_H\bigr) \subset D$ (corresponding to $V_K > |U_K|$ for $u_H = V_K + U_K$, $v_H = V_K - U_K$) and $K_H = \kappa_H(u_H \partial_{u_H} - v_H \partial_{v_H})$ identically by equivariance of $\exp$. Setting
\[
    \rho_H := \sqrt{u_H v_H} > 0, \qquad t_H := \frac{1}{2\kappa_H}\ln\frac{u_H}{v_H}
\]
on $\mathcal{U}_H(\varepsilon)$, we have $K_H(\rho_H) = 0$, $K_H(t_H) = 1$, and $K_H(y) = 0$. Moreover, because the local flow $\psi_s$ of $Z$ is an isometry preserving $B_H$, the oriented null ray bundles $\mathbb{R}_{>0} L_H^\pm$, and the pairing $g(L_H^+, L_H^-) = \frac{1}{2}$, there exists a smooth positive scaling cocycle $\lambda_H(s, y) > 0$ such that $(d\psi_s)_y(L_H^\pm(y)) = \lambda_H(s, y)^{\pm 1} L_H^\pm(\psi_s(y))$. By equivariance of the Levi-Civita exponential map $\Psi_H$, we have $\psi_s(\Psi_H(u_H, v_H, y)) = \Psi_H(\lambda_H(s, y) u_H, \lambda_H(s, y)^{-1} v_H, \psi_s(y))$ on $\mathcal{U}_H(\varepsilon)$ for small $|s|$. Differentiating at $s = 0$ with $\alpha_H(y) := \partial_s \lambda_H(0, y) \in C^\infty(B_H)$ gives the exact coordinate identity on $\mathcal{U}_H(\varepsilon)$:
\begin{equation}
\label{eq:Z-collar-ode}
    Z(\rho_H) = 0, \qquad Z(y) = Z|_{B_H}(y), \qquad Z(t_H) = \frac{\alpha_H(y)}{\kappa_H},
\end{equation}
where at $B_b$ the $U(1)$-equivariant choice of $(L_b^+, L_b^-)$ gives $\lambda_b \equiv 1$ and $\alpha_b \equiv 0$, so $Z(t_b) = 0$ and $T = K_b - \Omega_b Z = \partial_{t_b} - \Omega_b Z|_{B_b}$ on $\mathcal{U}_b(\varepsilon)$ (while at $B_c$, $T = K_c = \partial_{t_c}$).

We next saturate a thin sub-collar by the global $T$-flow in $D$ without self-intersections (reproducing the injective $T$-saturated collar construction at $B_b$ already established in Proposition~\ref{prop:local-collar}, and extending it symmetrically to $B_c$ now that global $Z$ is available). Because $\overline{\Sigma}_0 = \{t = 0\} \cup B_b \cup B_c$ is a smooth compact embedded spacelike $3$-manifold with boundary $B_H$ in $M$, near $B_H$ it is a smooth graph $u_H = f_H(v_H, y)$ ($v_H \ge 0$) with $f_H(0, y) = 0$ and $\partial_{v_H} f_H(0, y) > 0$. Writing $f_H(v_H, y) = v_H \tilde{\lambda}_H(v_H, y)$ with $\tilde{\lambda}_H > 0$ smooth up to $v_H = 0$, we have $\rho_H = v_H \sqrt{\tilde{\lambda}_H(v_H, y)}$ with $\partial_{v_H} \rho_H|_{v_H = 0} = \sqrt{\tilde{\lambda}_H(0, y)} > 0$. By the inverse function theorem, $v_H$ is a smooth function of $(\rho_H, y)$ on $[0, \rho_1] \times B_H$ for sufficiently small $\rho_1 > 0$, so $\Sigma_0$ near $B_H$ is the smooth graph
\begin{equation}
\label{eq:Sigma0-collar-graph}
    t_H = F_H(\rho_H, y) := \frac{1}{2\kappa_H}\ln\tilde{\lambda}_H\bigl(v_H(\rho_H, y), y\bigr), \qquad F_H \in C^\infty([0, \rho_1] \times B_H).
\end{equation}
Set $M_H := \sup_{[0, \rho_1] \times B_H} |F_H| < \infty$ and pick $\rho_0 \in (0, \rho_1]$ small enough that $\rho_0 e^{\kappa_H M_H} < \varepsilon$ (and $\mathcal{U}_b(\varepsilon) \cap \{\rho_b < \rho_0\} \subset \Omega_H$). Then for every $(\rho_H, y) \in (0, \rho_0) \times B_H$, the point $p(\rho_H, y) = (\rho_H, F_H(\rho_H, y), y) \in \Sigma_0$ and the entire $T$-orbit segment connecting it to the local section $\Sigma_H^{(0)} := \{t_H = 0, 0 < \rho_H < \rho_0\} \subset \mathcal{U}_H(\varepsilon)$ lie strictly inside $\mathcal{U}_H(\varepsilon)$. Along this segment, flowing for $T$-time $-F_H(\rho_H, y)$ maps $\Sigma_0 \cap \{\rho_H = \mathrm{const}\}$ to $\Sigma_H^{(0)} \cap \{\rho_H = \mathrm{const}\}$ via
\[
    \Phi_{\rho_H} : B_H \longrightarrow B_H, \qquad \Phi_{\rho_H}(y) := \exp\bigl(\Omega_H F_H(\rho_H, y)\, Z|_{B_H}\bigr)(y).
\]
At $B_c$, $\Omega_c = 0$ so $\Phi_{\rho_c} = \mathrm{Id}_{B_c}$. At $B_b$, for every fixed $\rho_b \in (0, \rho_0)$, because $T = \partial_{t_b} - \Omega_b Z|_{B_b}$ is everywhere transverse to $\Sigma_0 = \{t_b = F_b(\rho_b, y)\}$ in the interior $D$ and $T(t_b - F_b) = 1 + \Omega_b Z|_{B_b}(F_b)$ equals $1 > 0$ at the poles $p_\pm \in B_b$, we have
\begin{equation}
\label{eq:positive-angular-jacobian}
    1 + \Omega_b Z|_{B_b}\bigl(F_b(\rho_b, y)\bigr) > 0 \qquad \text{for all } (\rho_b, y) \in (0, \rho_0) \times B_b.
\end{equation}
Thus $\Phi_{\rho_b} : B_b \to B_b$ is a local diffeomorphism (by transversality of $T$ to both $\Sigma_0$ and $\Sigma_b^{(0)}$) homotopic to $\mathrm{Id}_{B_b}$ via $\lambda \mapsto \exp(\lambda \Omega_b F_b Z|_{B_b})$, hence a degree-$1$ diffeomorphism of $B_b \cong S^2$. Since every $T$-orbit in $D$ meets the global Cauchy slice $\Sigma_0$ in a unique point and has trivial $\mathbb{R}_T$-stabilizer, no two distinct $T$-translates of $\Sigma_H^{(0)}$ can meet in $D$. Consequently, the map
\[
    \Xi_H : (0, \rho_0) \times \mathbb{R} \times B_H \longrightarrow D, \qquad (\rho_H, \tau, \tilde{y}) \longmapsto \exp(\tau T)\bigl(\Psi_H(\rho_H, \rho_H, \tilde{y})\bigr)
\]
is a smooth diffeomorphism onto an open $T$-saturated collar $\mathcal{C}_H(\rho_0) \subset D$ in which the global coordinates $(\rho_H, t_H, y)$ (with $t_H = \tau$ and $y = \exp(-\Omega_H \tau Z|_{B_H})(\tilde{y})$) identify $\mathcal{C}_H(\rho_0) \cong (0, \rho_0) \times \mathbb{R}_{t_H} \times B_H$.

We can now prove completeness of $Z$ on $D$ directly without any derivative bound on $Z(t)$ near $B_b$.
\begin{itemize}
    \item \emph{Completeness on $\mathcal{C}_b(\rho_0)$:} Because $\Sigma_b^{(0)} \subset \Omega_H$ is invariant under the complete $2\pi$-periodic flow of $Z$ on $\Omega_H$ and $[T, Z] = 0$, every integral curve of $Z$ starting at $\exp(\tau T)(q) \in \mathcal{C}_b(\rho_0)$ ($q \in \Sigma_b^{(0)}$) is given for all $s \in \mathbb{R}$ by $s \mapsto \exp(\tau T)(\exp(sZ)(q)) \in \mathcal{C}_b(\rho_0)$ (staying at constant $\rho_b$ and $t_b = \tau$).
    \item \emph{Completeness on $\mathcal{C}_c(\rho_0)$:} Because $[T, Z] = 0$ and $T = \partial_{t_c}$ generates $\Xi_c$, the exact ODE system \eqref{eq:Z-collar-ode},
    \[
        \rho_c'(s) = 0, \qquad y'(s) = Z|_{B_c}(y(s)), \qquad t_c'(s) = \frac{\alpha_c(y(s))}{\kappa_c},
    \]
    holds globally on $\mathcal{C}_c(\rho_0) \cong (0, \rho_0) \times \mathbb{R}_{t_c} \times B_c$. Since $B_c$ is compact and $\alpha_c \in C^\infty(B_c)$ is bounded, every integral curve starting in $\mathcal{C}_c(\rho_0)$ exists for all $s \in \mathbb{R}$ and remains inside $\mathcal{C}_c(\rho_0)$ at constant $\rho_c$.
    \item \emph{Completeness on the interior remainder:} Let $\pi_{\Sigma_0} : D = \mathbb{R}_t \times \Sigma_0 \to \Sigma_0$ be the projection along $T$, and set $K_{\mathrm{int}} := \Sigma_0 \setminus \bigl(\mathcal{C}_b(\rho_0/2) \cup \mathcal{C}_c(\rho_0/2)\bigr)$. Since $\mathcal{C}_H(\rho_0/2) \cap \Sigma_0 = \{0 < \rho_H < \rho_0/2\} \cap \Sigma_0$ is an open collar of $B_H$ in $\overline{\Sigma}_0$, $K_{\mathrm{int}}$ is a compact subset of the interior $\Sigma_0 \subset D$. Both the projected smooth vector field $\bar{Z} := (\pi_{\Sigma_0})_* Z$ and the $T$-invariant smooth function $Z(t)$ are uniformly bounded on $K_{\mathrm{int}}$. Let $\gamma : (s_-, s_+) \to D$ be any maximal integral curve of $Z$. If $\gamma$ ever enters $\mathcal{C}_b(\rho_0/2)$ or $\mathcal{C}_c(\rho_0/2)$, then by the two bullets above it stays inside that invariant collar for all $s \in \mathbb{R}$, so $s_\pm = \pm\infty$. Otherwise $\gamma(s) = (t(s), x(s))$ lies in $\mathbb{R}_t \times K_{\mathrm{int}}$ for all $s \in (s_-, s_+)$, where $|t'(s)| = |Z(t)(x(s))| \le \sup_{K_{\mathrm{int}}} |Z(t)| < \infty$; hence on any finite interval $\gamma$ remains in a compact subset of $D$, forcing $s_\pm = \pm\infty$.
\end{itemize}
Thus $Z$ is complete on $D$. On the boundary pieces of $\overline{D}$, $Z|_{B_H}$ is tangent to the compact $2$-sphere $B_H$ (hence complete), and on the $T$-saturated horizon branches $\mathcal{H}_H^\pm$ the exact ODEs $u_H' = \alpha_H(y) u_H$, $y' = Z|_{B_H}(y)$ on $\mathcal{H}_H^+$ (and $v_H' = -\alpha_H(y) v_H$, $y' = Z|_{B_H}(y)$ on $\mathcal{H}_H^-$, propagated by $[T, Z] = 0$) likewise have globally defined solutions for all $s \in \mathbb{R}$. Hence $Z$ is complete on $\overline{D}$.

Because $Z$ is a complete Killing field on the connected spacetime $(D, g)$, its time-$2\pi$ flow $\exp(2\pi Z)$ is a global isometry of $(D, g)$ (extending smoothly to $\overline{D}$) which equals the identity on the nonempty open set $\Omega_H \cap D$. By uniqueness of isometries on a connected semi-Riemannian manifold, $\exp(2\pi Z) \equiv \mathrm{Id}$ on all of $\overline{D}$.

Finally, we check the behavior at $B_c$. If $Z|_{B_c} \equiv 0$, then at any $q \in B_c$ both $T$ and $Z$ vanish on $B_c$ and preserve the two null normal lines $L_c^\pm(q) \subset N_q B_c$, so there exists $\lambda \in \mathbb{R}$ such that $(Z - \lambda T)(q) = 0$ and $\nabla(Z - \lambda T)(q) = 0$, forcing $Z \equiv \lambda T$ throughout $D$. We cannot have $\lambda = 0$ (since $Z|_{B_b} \not\equiv 0$), nor $\lambda \neq 0$ (since $\exp(2\pi Z) = \mathrm{Id}$ would make $T$ periodic, yielding closed timelike curves in $U = \{X < 0\} \neq \emptyset$, contradicting global hyperbolicity of $D$). Hence $Z|_{B_c} \not\equiv 0$ is a nontrivial Killing field on the Riemannian $2$-sphere $(B_c, g|_{B_c})$, so by the Poincar\'e--Hopf theorem it has exactly two zeros $q_+, q_- \in B_c$. Since $\exp(2\pi Z) \equiv \mathrm{Id}$ on $\overline{D}$, averaging $L_c^+$ over the $2\pi$-periodic $U(1)$-action exactly as at $B_b$ and normalizing $L_c^-$ by $g(L_c^+, L_c^-) = \frac{1}{2}$ produces a smooth $U(1)$-equivariant null normal frame $(L_c^+, L_c^-)$ (and corresponding Lorentz-orthonormal frame $(e_0, e_1)$) of $NB_c$, in which $\alpha_c \equiv 0$ and $Z(t_c) = 0$. If $\exp(\frac{2\pi}{k} Z)|_{B_c} = \mathrm{Id}$ for an integer $k \ge 2$, then at any $q \in B_c$ the isometry $\exp(\frac{2\pi}{k} Z)$ fixes $q$, acts as the identity on $T_q B_c$, and fixes the $U(1)$-equivariant normal frame $(L_c^+(q), L_c^-(q))$ of $N_q B_c$, hence has differential $\mathrm{Id}_{T_q M}$, forcing $\exp(\frac{2\pi}{k} Z) \equiv \mathrm{Id}$ on $\overline{D}$ and contradicting minimal period $2\pi$ on $B_b$. Thus $Z|_{B_c}$ has minimal period $2\pi$.
\end{proof}

\subsection{$\Lambda$-vacuum circularity}

\begin{lemma}[$\Lambda$-vacuum circularity on connected domains and pulled-back local sheets meeting a pole]
\label{lem:circularity}
Let $(\widehat{\Omega}, \hat{g})$ be any connected oriented four-dimensional Lorentzian manifold solving $\operatorname{Ric}(\hat{g}) = \Lambda \hat{g}$ (in particular, either a connected open subset $\Omega \subset M$ or the pulled-back spacetime $\mathrm{Lift}_T[\Omega]$ over any connected regular open subset $\Omega \subset \mathcal{K}_0(E)$ equipped with its pulled-back metric and orientation), carrying smooth commuting Killing vector fields $T, Z$. Assume that either: (i)~the $1$-jets of $(\hat{g}, T, Z)$ extend continuously to a point $p_0 \in \overline{\widehat{\Omega}}$ in a regular ambient manifold with $Z(p_0) = 0$ (so that the twist contractions $\omega_T(Z)$ and $\omega_Z(T)$ extend continuously to $p_0$ and vanish there); or (ii)~\eqref{eq:circularity} holds for the given pair $(T, Z)$ on a nonempty open subset of $\widehat{\Omega}$ (for instance, on a nonempty open subset equivariantly isometric---carrying $(T, Z)$---to an open subset of a domain on which~\eqref{eq:circularity} holds). Then the Papapetrou--Kundt--Tr\"umper circularity identities
\begin{equation}
\label{eq:circularity}
    T^\flat \wedge Z^\flat \wedge dT^\flat = 0, \qquad T^\flat \wedge Z^\flat \wedge dZ^\flat = 0
\end{equation}
hold throughout $\widehat{\Omega}$ (and by continuity at $p_0$, and on any portion of $\partial\widehat{\Omega}$ to which the $1$-jets of $\hat{g}, T, Z$ extend continuously). In particular, \eqref{eq:circularity} holds on $\mathrm{Lift}_T[\Omega]$ for every connected regular open sheet $\Omega \subset \mathcal{K}_0(E)$ containing $\Omega_0 = \Omega_H \cap E$ in Section~\ref{sec:Z-extension}, and globally on $\overline{D}$.
\end{lemma}

\begin{proof}
Applying the local calculation of Lemma~\ref{lem:twist-exact} separately to the Killing vector fields $T$ and $Z$ on the $\Lambda$-vacuum manifold $(\widehat{\Omega}, \hat{g})$ shows that both twist $1$-forms (under the Hodge convention ${*}K^\flat = \iota_K \operatorname{vol}_{\hat{g}}$ of Section~\ref{sec:ergoregion-topology})
\[
    \omega_T := *(T^\flat \wedge dT^\flat) = +\iota_T({*}dT^\flat), \qquad
    \omega_Z := *(Z^\flat \wedge dZ^\flat) = +\iota_Z({*}dZ^\flat)
\]
are closed: $d\omega_T = 0$ and $d\omega_Z = 0$. (In particular, the cosmological constant enters $d({*}dK^\flat) = 2\Lambda\,{*}K^\flat$ and drops out identically upon contracting with $K$, since $\iota_K({*}K^\flat) = \iota_K\iota_K\operatorname{vol}_{\hat{g}} = 0$.)

Since $[T, Z] = 0$ and both are orientation-preserving Killing fields, $\mathcal{L}_Z \omega_T = 0$ and $\mathcal{L}_T \omega_Z = 0$. By Cartan's magic formula,
\[
    d\bigl(\omega_T(Z)\bigr) = \mathcal{L}_Z \omega_T - \iota_Z d\omega_T = 0, \qquad
    d\bigl(\omega_Z(T)\bigr) = \mathcal{L}_T \omega_Z - \iota_T d\omega_Z = 0,
\]
so the smooth scalars $\omega_T(Z) = *(T^\flat \wedge Z^\flat \wedge dT^\flat)$ and $\omega_Z(T) = -*(T^\flat \wedge Z^\flat \wedge dZ^\flat)$ are constant on connected $\widehat{\Omega}$. Under~(i), continuity of the $1$-jets of $(\hat{g}, T, Z)$ at $p_0$ forces $\omega_T(Z)$ and $\omega_Z(T)$ to extend continuously to $0$ at $p_0$, hence to vanish identically; under~(ii), both constants vanish on a nonempty open subset and hence throughout $\widehat{\Omega}$. Applying~(i) to $\Omega_H$ with $p_0 = p_+ \in B_b$ (where $g, T, Z$ are smooth up to $B_b$) gives~\eqref{eq:circularity} on $\Omega_0 = \Omega_H \cap E$;~(ii) then yields~\eqref{eq:circularity} on $\mathrm{Lift}_T[\Omega]$ for every connected regular open $\Omega \subset \mathcal{K}_0(E)$ containing $\Omega_0$, as well as globally on $\overline{D}$.
\end{proof}

\subsection{Global non-degeneracy $W > 0$ on $D \setminus \mathcal{A}$}

We now prove that $\operatorname{span}\{T, Z\}$ is strictly timelike everywhere off the rotation axis $\mathcal{A}$ in $D$, without invoking any asymptotically flat prehorizon theorem.

\begin{theorem}[Global non-degeneracy of $\operatorname{span}\{T, Z\}$]
\label{thm:W-positive}
Everywhere on $D \setminus \mathcal{A}$ we have $g(Z, Z) > 0$ and
\begin{equation}
\label{eq:W-pos}
    W := g(T, Z)^2 - g(T, T) g(Z, Z) > 0.
\end{equation}
Moreover, the rotation axis $\mathcal{A}$ is disjoint from the exterior ergosurface $\{X = 0\} \cap D$ and lies strictly inside the timelike exterior $U = \{X < 0\}$.
\end{theorem}

\begin{proof}
First, let $p \in D \setminus \mathcal{A}$. By Proposition~\ref{prop:Z-complete-periodic}, the integral curve $\gamma(s) := \exp(sZ)(p)$ ($s \in [0, 2\pi]$) is a nontrivial smooth closed curve in $D$. Since $\mathcal{L}_Z g = 0$, the squared norm $g(\dot\gamma, \dot\gamma) = g(Z, Z)$ is constant along $\gamma$. If $g(Z, Z)(p) \le 0$, then $\gamma$ would be a closed causal curve in $D$, contradicting global hyperbolicity of $(D, g)$. Therefore $g(Z, Z) > 0$ everywhere on $D \setminus \mathcal{A}$.

We now verify \eqref{eq:W-pos} on each of the three regions $\{X < 0\}$, $\{X = 0\}$, and $\{X > 0\}$ in $D$:

\smallskip
\noindent\textbf{Case 1: $p \in U \setminus \mathcal{A} = \{X < 0\} \cap (D \setminus \mathcal{A})$.}
Since $g(T, T)(p) = X(p) < 0$ and $g(Z, Z)(p) > 0$, we immediately obtain
\[
    W(p) = g(T, Z)(p)^2 - X(p) g(Z, Z)(p) \ge -X(p) g(Z, Z)(p) > 0.
\]

\smallskip
\noindent\textbf{Case 2: $p \in \{X = 0\} \cap D$ (the exterior ergosurface).}
We first prove that $\mathcal{A} \cap \{X = 0\} \cap D = \emptyset$. Suppose for contradiction that $p \in \mathcal{A} \cap \{X = 0\} \cap D$, so $Z(p) = 0$ and $X(p) = 0$. Because $Z$ generates an effective isometric $U(1)$-action on the connected Lorentzian manifold $(D, g)$ fixing $p$, its isotropy representation $\theta \mapsto d(\exp(\theta Z))_p \in \mathrm{SO}^+(T_p D, g_p)$ is a nontrivial compact $1$-parameter subgroup of $\mathrm{SO}^+(1, 3)$. Every nontrivial compact $U(1) \subset \mathrm{SO}^+(1, 3)$ fixes a $2$-dimensional timelike subspace $\Pi_{\mathrm{fix}} = T_p\mathcal{A} \subset T_p D$ of signature $(-, +)$ and acts by rotations on its $2$-dimensional spacelike orthogonal complement $\Pi_{\mathrm{fix}}^\perp$. Since $[T, Z] = 0$ and $Z(X) = 0$, both $T(p)$ and $\nabla X(p)$ are fixed by $d(\exp(\theta Z))_p$, hence $T(p), \nabla X(p) \in \Pi_{\mathrm{fix}}$. By Condition~(E), $g^{-1}(dX, dX)(p) \neq 0$, so $dX(p) \neq 0$ and therefore $T(p) \neq 0$ (since $dX(V) = 2g(\nabla_V T, T)$). Thus $T(p)$ is a nonzero null vector in the $(1+1)$-dimensional Minkowski plane $\Pi_{\mathrm{fix}}$. Since $g(\nabla X(p), T(p)) = T(X)(p) = 0$, and the orthogonal complement of a nonzero null vector in a $(1+1)$-dimensional Minkowski plane is its own span, $\nabla X(p)$ must be a scalar multiple of $T(p)$, hence null. This gives $g^{-1}(dX, dX)(p) = 0$, contradicting Condition~(E). Thus $\mathcal{A} \cap \{X = 0\} \cap D = \emptyset$.

Next, for any $p \in \{X = 0\} \cap D$, we now know $p \notin \mathcal{A}$, so $g(Z, Z)(p) > 0$, while $T(p) \neq 0$ is null; in particular $T(p)$ and $Z(p)$ are linearly independent. We have $W(p) = g(T, Z)(p)^2$, so suppose for contradiction that $g(T, Z)(p) = 0$. Contract $T$ into the circularity identity $T^\flat \wedge Z^\flat \wedge dT^\flat = 0$ (Lemma~\ref{lem:circularity}) at $p$. Using $\iota_T T^\flat = X = 0$ at $p$, $\iota_T Z^\flat = g(T, Z) = 0$ at $p$, and $\iota_T dT^\flat = \mathcal{L}_T T^\flat - d(\iota_T T^\flat) = -dX$, we obtain
\[
    0 = \iota_T(T^\flat \wedge Z^\flat \wedge dT^\flat)_p = -(T^\flat \wedge Z^\flat \wedge dX)_p.
\]
Since $T^\flat(p) \wedge Z^\flat(p) \neq 0$, there exist $\alpha, \beta \in \mathbb{R}$ such that $\nabla X(p) = \alpha T(p) + \beta Z(p)$. Pairing with $Z(p)$ and using $Z(X) = 0$ yields
\[
    0 = g(\nabla X(p), Z(p)) = \alpha \underbrace{g(T, Z)(p)}_{0} + \beta \underbrace{g(Z, Z)(p)}_{> 0} \implies \beta = 0.
\]
Thus $\nabla X(p) = \alpha T(p)$ is null, giving $g^{-1}(dX, dX)(p) = \alpha^2 X(p) = 0$, again contradicting Condition~(E). Hence $g(T, Z)(p) \neq 0$ and $W(p) = g(T, Z)(p)^2 > 0$ everywhere on $\{X = 0\} \cap D$.

\smallskip
\noindent\textbf{Case 3: $p \in E = \{X > 0\} \cap D$ (the ergoregion).}
First, on $\Omega_H \cap D$, the Hawking field $K_b$ (a nonzero constant multiple of $T + \Omega_b Z$) is strictly timelike ($g(K_b, K_b) < 0$ by Proposition~\ref{prop:local-collar}(a)). For every $p \in (\Omega_H \cap D) \setminus \mathcal{A}$, $Z(p)$ is spacelike while $K_b(p)$ is timelike, so $\operatorname{span}\{T, Z\} = \operatorname{span}\{K_b, Z\}$ is a $2$-dimensional timelike plane of signature $(-, +)$; equivalently its Gram determinant is strictly negative, i.e., $W(p) > 0$. (In particular, $\mathcal{A} \cap E \cap \Omega_H = \emptyset$ because at any point of $\mathcal{A}$ we have $Z = 0$ and hence $T$ is a nonzero multiple of $K_b$ and therefore timelike, so $X < 0$.)

Second, on the complement $E \setminus \Omega_H$, Theorem~\ref{thm:global-Z} directly supplies the uniform lower bound $W = -h(\tilde{Z}, \tilde{Z}) = H^2 \ge \mu_*^2 > 0$. Combining both pieces gives $W > 0$ everywhere on $E$ (and in particular $\mathcal{A} \cap E = \emptyset$). Since $\mathcal{A} \cap \{X \ge 0\} \cap D = \emptyset$, we have $\mathcal{A} \subset U = \{X < 0\}$.
\end{proof}

\section{Orbit-Space Topology and Global Circular Coordinates}
\label{sec:orbit-space-topology}

\noindent\textit{Remark.} Propositions~\ref{prop:U1-Cauchy}--\ref{prop:global-circular} and Propositions~\ref{prop:4-corners}--\ref{prop:uniformization-def11} and Theorem~\ref{thm:classification-complete} below use only the global stationary splitting, Proposition~\ref{prop:Z-complete-periodic}, Lemma~\ref{lem:circularity}, and the two non-degeneracy properties $W > 0$ on $D \setminus \mathcal{A}$ and $X < 0$ on $\mathcal{A} \cap D$ (established in Theorem~\ref{thm:W-positive} in the smooth case, and directly in Section~\ref{sec:real-analytic} in the real-analytic case without Condition~(E), inner-trapped cylinders, or Hypothesis~4).

\subsection{A $U(1)$-invariant spacelike Cauchy slice and capped-$S^3$ Smith theory}

\begin{proposition}[$U(1)$-invariant Cauchy closure]
\label{prop:U1-Cauchy}
There exists a smooth $U(1)$-invariant spacelike Cauchy hypersurface $\tilde{\Sigma}_0 \subset D$ transverse to $T$ whose closure $\overline{\tilde{\Sigma}}_0 = \tilde{\Sigma}_0 \cup B_b \cup B_c$ in $(M, g)$ is a smooth compact $U(1)$-invariant spacelike $3$-manifold with boundary $\partial\overline{\tilde{\Sigma}}_0 = B_b \sqcup B_c$, diffeomorphic to $[0, 1] \times S^2$.
\end{proposition}

\begin{proof}
Let $\psi_\theta := \exp(\theta Z)$ ($\theta \in \mathbb{R}/2\pi\mathbb{Z}$) be the global $U(1)$-flow from Proposition~\ref{prop:Z-complete-periodic}, and define the averaged time function on $D$:
\[
    \tilde{t}(p) := \frac{1}{2\pi} \int_0^{2\pi} t\bigl(\psi_\theta(p)\bigr)\, d\theta.
\]
Then $Z(\tilde{t}) = 0$, and since $[T, Z] = 0$ and $T(t) = 1$, we have $T(\tilde{t}) = 1$. Every $\psi_\theta$ is a time-orientation-preserving isometry of $(D, g)$ (as $U(1)$ is connected), so $\psi_\theta^*(dt)$ lies in the same open future-increasing timelike covector cone in $T_p^* D$ as $dt$. Because that cone is convex, $d\tilde{t} = \frac{1}{2\pi}\int_0^{2\pi} \psi_\theta^*(dt)\,d\theta$ is strictly timelike everywhere on $D$. Thus $\tilde{\Sigma}_0 := \{\tilde{t} = 0\} \subset D$ is a smooth $U(1)$-invariant spacelike hypersurface meeting every $T$-orbit once.

We compute $\tilde{t}$ explicitly in the $U(1)$-equivariant $T$-saturated collar $\mathcal{C}_H(\rho_0) \cong (0, \rho_0) \times \mathbb{R}_{t_H} \times B_H$ ($H \in \{b, c\}$) constructed in Proposition~\ref{prop:Z-complete-periodic}, where $Z = Z|_{B_H}$ (both $\alpha_b \equiv 0$ and $\alpha_c \equiv 0$), $T = \partial_{t_H} - \Omega_H Z|_{B_H}$ ($\Omega_c = 0$), and $\Sigma_0 \cap \mathcal{C}_H(\rho_0)$ is the smooth graph $t_H = F_H(\rho_H, y)$ with $F_H \in C^\infty([0, \rho_0] \times B_H)$ from \eqref{eq:Sigma0-collar-graph}. For any point $p = (\rho_H, s, y) \in \mathcal{C}_H(\rho_0)$ ($s := t_H(p)$), the time $t(p)$ is characterized uniquely by $\exp(-t(p) T)(p) = (\rho_H, s - t(p), \psi_{\Omega_H t(p)}(y)) \in \Sigma_0$, i.e.,
\begin{equation}
\label{eq:t-collar-implicit}
    s - t(\rho_H, s, y) = F_H\bigl(\rho_H,\; \psi_{\Omega_H t(\rho_H, s, y)}(y)\bigr).
\end{equation}
Define the smooth $U(1)$-averaged boundary function
\[
    \overline{F}_H(\rho_H, y) := \frac{1}{2\pi}\int_0^{2\pi} F_H\bigl(\rho_H, \psi_\beta(y)\bigr)\, d\beta \;\in\; C^\infty\bigl([0, \rho_0] \times B_H\bigr).
\]
We claim that on all of $\mathcal{C}_H(\rho_0)$ ($H \in \{b, c\}$),
\begin{equation}
\label{eq:ttilde-collar-exact}
    \tilde{t}(\rho_H, s, y) = s - \overline{F}_H(\rho_H, y).
\end{equation}
For $H = c$ ($\Omega_c = 0$) or when $y \in B_b$ is a pole $p_\pm$ (fixed by $\psi_\beta$), \eqref{eq:t-collar-implicit} gives $t(\rho_H, s, y) = s - F_H(\rho_H, y)$ directly and \eqref{eq:ttilde-collar-exact} is immediate. For $H = b$ ($\Omega_b \neq 0$) and any non-pole $y \in B_b \setminus \{p_\pm\}$, write $f(\beta) := F_b(\rho_b, \psi_\beta(y))$ and $\tau(\alpha) := t(\rho_b, s, \psi_\alpha(y))$ for $\alpha, \beta \in \mathbb{R}/2\pi\mathbb{Z}$. Setting $\beta(\alpha) := \alpha + \Omega_b \tau(\alpha)$, \eqref{eq:t-collar-implicit} gives $\tau(\alpha) = s - f(\beta(\alpha))$ and hence the inverse circle map
\[
    \alpha(\beta) = \beta - \Omega_b s + \Omega_b f(\beta).
\]
By \eqref{eq:positive-angular-jacobian}, its derivative satisfies $\alpha'(\beta) = 1 + \Omega_b f'(\beta) = 1 + \Omega_b Z|_{B_b}(F_b)(\rho_b, \psi_\beta(y)) > 0$ for every $\rho_b \in (0, \rho_0)$, so $\beta \mapsto \alpha(\beta)$ is an orientation-preserving diffeomorphism of $\mathbb{R}/2\pi\mathbb{Z}$. Changing variables $\alpha = \alpha(\beta)$ in the integral defining $\tilde{t}$ and using $\int_0^{2\pi} f'(\beta)\, d\beta = \int_0^{2\pi} f(\beta) f'(\beta)\, d\beta = 0$ yields
\[
    \tilde{t}(\rho_b, s, y)
    = \frac{1}{2\pi}\int_0^{2\pi} \bigl(s - f(\beta)\bigr)\bigl(1 + \Omega_b f'(\beta)\bigr)\, d\beta
    = s - \frac{1}{2\pi}\int_0^{2\pi} f(\beta)\, d\beta
    = s - \overline{F}_b(\rho_b, y),
\]
establishing \eqref{eq:ttilde-collar-exact}.

Three consequences follow immediately from \eqref{eq:t-collar-implicit} and \eqref{eq:ttilde-collar-exact}:
\begin{enumerate}
    \item \emph{Cauchy property:} On each collar $\mathcal{C}_H(\rho_0)$, both $t - t_H = -F_H(\rho_H, \psi_{\Omega_H t}(y))$ and $\tilde{t} - t_H = -\overline{F}_H(\rho_H, y)$ are uniformly bounded by $\sup_{[0, \rho_0] \times B_H} |F_H| < \infty$. On the remaining region $\mathbb{R}_t \times K_{\mathrm{int}}$ ($K_{\mathrm{int}} := \Sigma_0 \setminus (\mathcal{C}_b(\rho_0/2) \cup \mathcal{C}_c(\rho_0/2))$ compact in $\Sigma_0$), the $T$-invariant smooth function $t - \tilde{t}$ is also bounded. Hence $|t - \tilde{t}| \le C$ globally on $D$, so along every inextendible causal curve in $(D, g)$ the strictly monotone function $\tilde{t}$ ranges over all of $\mathbb{R}$. Thus $\tilde{\Sigma}_0 = \{\tilde{t} = 0\}$ is a smooth spacelike Cauchy hypersurface of $(D, g)$.
    \item \emph{Smoothness of $\overline{\tilde{\Sigma}}_0$ up to $B_b \sqcup B_c$:} By \eqref{eq:ttilde-collar-exact}, near $B_H$ the slice $\tilde{\Sigma}_0 = \{\tilde{t} = 0\}$ is defined by $t_H = \overline{F}_H(\rho_H, y)$, i.e., in the Kruskal coordinates $(u_H, v_H, y)$,
    \[
        u_H = \rho_H\, g_H(\rho_H, y), \qquad v_H = \rho_H\, g_H(\rho_H, y)^{-1}, \qquad g_H(\rho_H, y) := e^{\kappa_H \overline{F}_H(\rho_H, y)} > 0,
    \]
    with $g_H \in C^\infty([0, \rho_0] \times B_H)$. Since $\partial_{\rho_H} v_H(0, y) = g_H(0, y)^{-1} > 0$, the inverse function theorem gives $\rho_H = \rho_H(v_H, y)$ smooth on $[0, \varepsilon') \times B_H$ with $\rho_H(0, y) = 0$ and $\partial_{v_H} \rho_H(0, y) = g_H(0, y) > 0$. Substituting into $u_H = \rho_H g_H(\rho_H, y)$ realizes $\overline{\tilde{\Sigma}}_0 = \tilde{\Sigma}_0 \cup B_b \cup B_c$ near $B_H$ as a smooth graph $u_H = \tilde{f}_H(v_H, y)$ ($v_H \ge 0$) with $\tilde{f}_H(0, y) = 0$ and $\partial_{v_H} \tilde{f}_H(0, y) = g_H(0, y)^2 > 0$. Hence $\overline{\tilde{\Sigma}}_0$ is a smooth compact embedded $U(1)$-invariant spacelike $3$-manifold with boundary $\partial\overline{\tilde{\Sigma}}_0 = B_b \sqcup B_c$ in $(M, g)$.
    \item \emph{Diffeomorphism $\overline{\tilde{\Sigma}}_0 \cong [0, 1] \times S^2$:} On the interior $\Sigma_0$, the $T$-flow map $\Phi_0 : \Sigma_0 \to \tilde{\Sigma}_0$, $\Phi_0(p) := \exp(-\tilde{t}(p) T)(p)$, is a smooth diffeomorphism. In the collar coordinates $(\rho_H, y) \in (0, \rho_0) \times B_H$ identifying $\Sigma_0 \cap \mathcal{C}_H(\rho_0)$ (via $t_H = F_H$) and $\tilde{\Sigma}_0 \cap \mathcal{C}_H(\rho_0)$ (via $t_H = \overline{F}_H$), since $\tilde{t}(p) = F_H(\rho_H, y) - \overline{F}_H(\rho_H, y)$ and $\overline{F}_H$ is $U(1)$-invariant, $\Phi_0$ takes the explicit form
    \[
        \Phi_0(\rho_H, y) = \Bigl(\rho_H,\; \psi_{\Omega_H(F_H(\rho_H, y) - \overline{F}_H(\rho_H, y))}(y)\Bigr).
    \]
    At $B_c$ ($\Omega_c = 0$), $\Phi_0(\rho_c, y) = (\rho_c, y)$ already extends smoothly as the identity up to $B_c$. At $B_b$ ($\Omega_b \neq 0$), choose a smooth cutoff $\chi : [0, \rho_0) \to [0, 1]$ with $\chi \equiv 0$ on $[0, \rho_0/3]$ and $\chi \equiv 1$ on $[2\rho_0/3, \rho_0)$, and define $\widetilde{\Phi} : \overline{\Sigma}_0 \to \overline{\tilde{\Sigma}}_0$ to equal $\Phi_0$ outside $\{0 \le \rho_b < 2\rho_0/3\}$ and
    \[
        \widetilde{\Phi}(\rho_b, y) := \Bigl(\rho_b,\; \psi_{\chi(\rho_b)\Omega_b(F_b(\rho_b, y) - \overline{F}_b(\rho_b, y))}(y)\Bigr) \qquad \text{for } (\rho_b, y) \in [0, \rho_0) \times B_b.
    \]
    For $\rho_b \in [0, \rho_0/3]$, $\widetilde{\Phi}(\rho_b, y) = (\rho_b, y)$ is smooth up to $B_b$. For every fixed $\rho_b \in (\rho_0/3, \rho_0)$, because $Z|_{B_b}(\overline{F}_b) = 0$, the angular Jacobian along every non-pole $U(1)$-orbit is the convex combination
    \[
        1 + \chi(\rho_b)\Omega_b Z|_{B_b}(F_b) = \bigl(1 - \chi(\rho_b)\bigr) + \chi(\rho_b)\bigl(1 + \Omega_b Z|_{B_b}(F_b)\bigr) > 0
    \]
    by \eqref{eq:positive-angular-jacobian}, while at each pole $p_\pm$ the differential on $T_{p_\pm} B_b$ is a pure rotation in $\mathrm{SO}(2)$ (as $Z|_{B_b}(p_\pm) = 0$). Hence on each level $\rho_b \in [0, \rho_0)$ the slice map $B_b \to B_b$ is a degree-$1$ local diffeomorphism of $B_b \cong S^2$, therefore a global diffeomorphism. Consequently $\widetilde{\Phi} : \overline{\Sigma}_0 \to \overline{\tilde{\Sigma}}_0$ is a global smooth diffeomorphism, proving $\overline{\tilde{\Sigma}}_0 \cong \overline{\Sigma}_0 \cong [0, 1] \times S^2$.\qedhere
\end{enumerate}
\end{proof}

\begin{proposition}[Orbit-space topology via Smith theory on $S^3$]
\label{prop:smith-topology}
Let $M^3 := \overline{\tilde{\Sigma}}_0 \cong [0, 1] \times S^2$ with the smooth effective isometric $U(1)$-action generated by $Z$. Then:
\begin{enumerate}
    \item The $U(1)$-action has no exceptional orbits (every point of $M^3 \setminus \overline{\mathcal{A}}$ has trivial stabilizer, and likewise every point of $D \setminus \mathcal{A}$ has trivial stabilizer).
    \item The fixed-point set $\overline{\mathcal{A}} \cap M^3$ consists of exactly two disjoint smooth compact arcs $\overline{\mathcal{A}}_+$ and $\overline{\mathcal{A}}_-$, each connecting one pole of $B_b$ to one pole of $B_c$ (relabeling $q_\pm \in B_c$ so that $\partial\overline{\mathcal{A}}_\pm = \{p_\pm, q_\pm\}$). Accordingly $\mathcal{A} = \mathbb{R}_t \times (\mathcal{A}_+ \sqcup \mathcal{A}_-)$ has two connected components in $D$.
    \item The orbit space $\overline{\Omega}_{\mathrm{top}} := M^3 / U(1)$ is homeomorphic to the closed square $[0, 1]^2$, with interior $\Omega^\circ_{\mathrm{top}} := (M^3 \setminus (\overline{\mathcal{A}} \cup B_b \cup B_c))/U(1) \cong (0, 1)^2$ and four boundary edges $B_b/U(1)$, $\overline{\mathcal{A}}_+$, $B_c/U(1)$, and $\overline{\mathcal{A}}_-$ in cyclic order.
\end{enumerate}
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:Z-complete-periodic}, the $U(1)$-action restricts to an effective isometric action on each Riemannian boundary $2$-sphere $(B_H, g|_{B_H})$ ($H \in \{b, c\}$). By the uniformization theorem, $(B_H, g|_{B_H})$ is conformally equivalent to the round $2$-sphere $\mathbb{CP}^1$, on which the $U(1)$-action becomes a compact $1$-parameter subgroup of $\mathrm{PSL}(2, \mathbb{C})$ fixing two points; up to conjugation this is the standard linear rotation on $S^2 = \partial D^3$. Using $U(1)$-invariant Riemannian collar neighborhoods of $B_b$ and $B_c$ in $(M^3, g|_{M^3})$, we cap off $M^3 \cong [0, 1] \times S^2$ along $B_b$ and $B_c$ with two standard rotating closed $3$-balls $D^3_b$ and $D^3_c$ to obtain a smooth closed oriented $3$-manifold
\[
    N^3 := D^3_b \cup_{B_b} M^3 \cup_{B_c} D^3_c \cong S^3
\]
carrying a smooth effective orientation-preserving $U(1)$-action whose fixed-point set $F := \operatorname{Fix}(U(1), N^3)$ is nonempty (it contains the centers of $D^3_b, D^3_c$ and the four poles $p_\pm, q_\pm$).

For every nontrivial compact subgroup $H \subset U(1)$, the action on $N^3 \cong S^3$ is smooth and orientation-preserving, so every connected component of $\operatorname{Fix}(H, N^3)$ is a closed smooth submanifold of even codimension $\ge 2$, hence of dimension $1$ (a circle). By P.~A.~Smith's theorem \cite[Ch.~III, Theorem~5.1]{Bre72}, for every prime $p$ the fixed-point set $\operatorname{Fix}(\mathbb{Z}_p, S^3)$ is a $\mathbb{Z}_p$-homology sphere, hence connected. Since $\emptyset \neq F \subset \operatorname{Fix}(\mathbb{Z}_p, S^3)$ and both are unions of disjoint circles with $\operatorname{Fix}(\mathbb{Z}_p, S^3)$ connected, we obtain
\[
    \operatorname{Fix}(\mathbb{Z}_p, S^3) = F \cong S^1 \qquad \text{for every prime } p.
\]
Consequently, no point of $N^3 \setminus F$ has nontrivial finite isotropy, proving (1). Moreover, $F$ is a single embedded smooth circle in $N^3$. By construction, $F \cap D^3_b$ is the single diameter connecting $p_+$ to $p_-$ and $F \cap D^3_c$ is the single diameter connecting $q_+$ to $q_-$. Removing the interiors of these two disjoint arcs from the single circle $F \cong S^1$ leaves precisely two disjoint smooth compact arcs $\overline{\mathcal{A}}_+, \overline{\mathcal{A}}_- \subset M^3$, each connecting one pole of $B_b$ to one pole of $B_c$ (since an arc connecting $p_+$ to $p_-$ inside $M^3$ would close a circle disjoint from $F \cap D^3_c$, contradicting connectedness of $F$). This proves (2).

Finally, by the slice theorem on $N^3$, the orbit space $Q := N^3 / U(1)$ is a compact connected orientable $2$-manifold with boundary $\partial Q = F \cong S^1$ (at each fixed point $x \in F$, the normal slice is a $2$-disk rotated by $U(1)$, with quotient $[0, \infty)$). Because the $U(1)$-action has fixed points, Bredon's theorem \cite[Ch.~II, Corollary~6.3]{Bre72} implies that the quotient map $N^3 \to Q$ induces a surjection $\pi_1(N^3) = \{1\} \twoheadrightarrow \pi_1(Q)$, so $Q$ is simply connected. By the classification of compact surfaces with boundary, $Q \cong \overline{D}^2$. Inside $Q$, the images $D^3_b/U(1)$ and $D^3_c/U(1)$ are disjoint closed half-disks meeting $\partial Q$ along the two arcs $F \cap D^3_b$ and $F \cap D^3_c$, bounded in $Q^\circ$ by $B_b/U(1)$ and $B_c/U(1)$. Removing their interiors yields $\overline{\Omega}_{\mathrm{top}} = M^3/U(1) \cong [0, 1]^2$ with the claimed four boundary edges, proving (3).
\end{proof}

\subsection{Global circular coordinates $(\tau, \varphi)$ on $D \setminus \mathcal{A}$}

\begin{proposition}[Global circular metric decomposition]
\label{prop:global-circular}
On $D \setminus \mathcal{A}$, there exist a global smooth function $\tau : D \setminus \mathcal{A} \to \mathbb{R}$, a global smooth angle $\varphi : D \setminus \mathcal{A} \to \mathbb{R}/2\pi\mathbb{Z}$, and a global embedded smooth Papapetrou slice $\Omega^\circ := \{\tau = 0, \varphi = 0\} \subset D \setminus \mathcal{A}$ diffeomorphic to $\Omega^\circ_{\mathrm{top}} \cong (0, 1)^2$ such that the map
\[
    \mathbb{R}_\tau \times (\mathbb{R}/2\pi\mathbb{Z})_\varphi \times \Omega^\circ \longrightarrow D \setminus \mathcal{A}, \qquad (\tau, \varphi, q) \longmapsto \exp(\tau T + \varphi Z)(q)
\]
is a global diffeomorphism, $T = \partial_\tau$, $Z = \partial_\varphi$, and the spacetime metric takes the global circular form
\begin{equation}
\label{eq:circular-metric}
    g = -U^2 d\tau^2 + V^2(d\varphi - \omega\, d\tau)^2 + h \qquad \text{on } D \setminus \mathcal{A},
\end{equation}
where $h := g|_{\Omega^\circ}$ is a smooth Riemannian metric on $\Omega^\circ$ (canonically identified with the quotient metric on $\Omega^\circ_{\mathrm{top}} = (D \setminus \mathcal{A})/(\mathbb{R}_T \times U(1)_Z)$ induced by the orthogonal complement $\operatorname{span}\{T, Z\}^\perp$), and
\[
    V := \sqrt{g(Z, Z)} > 0, \qquad U := \frac{\sqrt{W}}{V} > 0, \qquad \omega := -\frac{g(T, Z)}{g(Z, Z)}.
\]
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:W-positive}, the Gram matrix
\[
    G_{(T, Z)} := \begin{pmatrix} g(T, T) & g(T, Z) \\ g(T, Z) & g(Z, Z) \end{pmatrix}
\]
has determinant $\det G_{(T, Z)} = -W < 0$ everywhere on $D \setminus \mathcal{A}$. Define the smooth dual $1$-forms $\alpha_T, \alpha_Z$ on $D \setminus \mathcal{A}$ by
\[
    \alpha_T := \frac{-g(Z, Z) T^\flat + g(T, Z) Z^\flat}{W}, \qquad
    \alpha_Z := \frac{g(T, Z) T^\flat - g(T, T) Z^\flat}{W},
\]
so that $\alpha_T(T) = 1$, $\alpha_T(Z) = 0$, $\alpha_Z(T) = 0$, $\alpha_Z(Z) = 1$, and both annihilate $\mathcal{P} := \operatorname{span}\{T, Z\}^\perp$. Since $T, Z$ are commuting Killing fields, $\mathcal{L}_T \alpha_T = \mathcal{L}_Z \alpha_T = 0$, so $\iota_T d\alpha_T = \iota_Z d\alpha_T = 0$ (and similarly for $\alpha_Z$). By circularity (Lemma~\ref{lem:circularity}), the distribution $\mathcal{P} = \ker\alpha_T \cap \ker\alpha_Z$ is involutive by Frobenius's theorem: for any sections $X, Y$ of $\mathcal{P}$ we have $[X, Y] \in \mathcal{P}$, hence $d\alpha_T(X, Y) = -\alpha_T([X, Y]) = 0$ and $d\alpha_Z(X, Y) = -\alpha_Z([X, Y]) = 0$. Therefore $d\alpha_T = 0$ and $d\alpha_Z = 0$ throughout $D \setminus \mathcal{A}$.

By Propositions~\ref{prop:U1-Cauchy} and~\ref{prop:smith-topology}, the $U(1)$-action on $\tilde{\Sigma}_0 \setminus \mathcal{A}$ is free and proper with quotient the contractible open square $\Omega^\circ_{\mathrm{top}} \cong (0, 1)^2$, so $\tilde{\Sigma}_0 \setminus \mathcal{A} \to \Omega^\circ_{\mathrm{top}}$ is a smooth principal $U(1)$-bundle over a contractible base and is therefore trivial: $\tilde{\Sigma}_0 \setminus \mathcal{A} \cong \Omega^\circ_{\mathrm{top}} \times U(1) \cong (0, 1)^2 \times S^1$. Combining with the stationary splitting $D \setminus \mathcal{A} \cong \mathbb{R}_{\tilde{t}} \times (\tilde{\Sigma}_0 \setminus \mathcal{A})$ yields $D \setminus \mathcal{A} \cong \mathbb{R} \times (0, 1)^2 \times S^1$, whose first homology $H_1(D \setminus \mathcal{A}; \mathbb{Z}) \cong \mathbb{Z}$ is generated by any single $U(1)$-orbit $\gamma_Z(s) = \exp(sZ)(p)$ ($s \in [0, 2\pi]$). Integrating along $\gamma_Z$ yields
\[
    \oint_{\gamma_Z} \alpha_T = \int_0^{2\pi} \alpha_T(Z)\, ds = 0, \qquad
    \oint_{\gamma_Z} \alpha_Z = \int_0^{2\pi} \alpha_Z(Z)\, ds = 2\pi.
\]
Hence $\alpha_T = d\tau$ for a global smooth function $\tau : D \setminus \mathcal{A} \to \mathbb{R}$ and $\alpha_Z = d\varphi$ for a global smooth circle-valued function $\varphi : D \setminus \mathcal{A} \to \mathbb{R}/2\pi\mathbb{Z}$.

The action of $\mathbb{R}_T \times U(1)_Z$ on $D \setminus \mathcal{A}$ is free: if $\exp(sT + \theta Z)(p) = p$, evaluating $\tilde{t}$ gives $s = 0$, and Proposition~\ref{prop:smith-topology}(1) gives $\theta \in 2\pi\mathbb{Z}$. Since $T(\tau) = 1$, $Z(\tau) = 0$, $T(\varphi) = 0$, $Z(\varphi) = 1$, each $(\mathbb{R}_T \times U(1)_Z)$-orbit intersects the level set $\Omega^\circ := \{\tau = 0, \varphi = 0\}$ transversely in a unique point $q = \exp(-\tau(p) T - \varphi(p) Z)(p)$. Thus $(\tau, \varphi, q) \mapsto \exp(\tau T + \varphi Z)(q)$ is a global diffeomorphism, and $\Omega^\circ$ is canonically diffeomorphic to the quotient $(D \setminus \mathcal{A})/(\mathbb{R}_T \times U(1)_Z) \cong \Omega^\circ_{\mathrm{top}} \cong (0, 1)^2$.

Since $\Omega^\circ$ is everywhere tangent to $\mathcal{P} = \operatorname{span}\{T, Z\}^\perp$ and $\operatorname{span}\{T, Z\}$ has signature $(-, +)$, $h := g|_{\Omega^\circ}$ is a smooth Riemannian metric on $\Omega^\circ$, and $g = g_{TT} d\tau^2 + 2g_{TZ} d\tau\,d\varphi + g_{ZZ} d\varphi^2 + h$. Completing the square in $d\varphi$ using $g_{ZZ} = V^2 > 0$ gives
\begin{align*}
    g_{TT} d\tau^2 + 2g_{TZ} d\tau\,d\varphi + g_{ZZ} d\varphi^2
    &= -\frac{g_{TZ}^2 - g_{TT} g_{ZZ}}{g_{ZZ}} d\tau^2 + g_{ZZ}\left(d\varphi + \frac{g_{TZ}}{g_{ZZ}} d\tau\right)^2 \\
    &= -U^2 d\tau^2 + V^2(d\varphi - \omega\, d\tau)^2,
\end{align*}
establishing \eqref{eq:circular-metric}.
\end{proof}

\section{Rotating 4-Corners Regularity, Conformal Uniformization, and Global Classification}
\label{sec:uniformization-and-classification}

We now show that the quotient metric $h$ and the invariant scalars $(U, V, \omega)$ extend smoothly with exact $\mathbb{Z}_2 \times \mathbb{Z}_2$ even/odd reflection parity across all four edges and all four corners of $\overline{\Omega}_{\mathrm{top}}$, enabling conformal uniformization into all five axioms of \cite[Definition~1.1]{Hex27}.

\subsection{Boundary and rotating 4-corners Kruskal--polar regularity}

Because $h$, $U$, $V$, and $\omega$ are invariant under $\mathbb{R}_T \times U(1)_Z$ and $h$ is intrinsically the Schur complement of the Gram block $G_{(T, Z)}$ (equivalently of $G_{(K_H, Z)}$ since $\operatorname{span}\{T, Z\} = \operatorname{span}\{K_H, Z\}$), we can compute their exact boundary regularity in adapted local coordinates near each open edge and each of the four corners.

\begin{lemma}[Boost-weight and $SO(2)$-equivariant smooth representations]
\label{lem:boost-SO2-invariants}
\begin{enumerate}
    \item \emph{Boost-weight reduction with smooth parameters:} Let $f(u, v, y)$ be a smooth function on $(-\varepsilon, \varepsilon)^2 \times B_\delta(0) \subset \mathbb{R}^2 \times \mathbb{R}^2$ obeying the boost weight law $f(e^\lambda u, e^{-\lambda} v, y) = e^{k\lambda} f(u, v, y)$ ($k \in \mathbb{Z}$) for all $\lambda \in \mathbb{R}$ keeping $(e^\lambda u, e^{-\lambda} v) \in (-\varepsilon, \varepsilon)^2$. Set $\rho^2 := uv$ on $\{u > 0, v > 0\}$. Then there exists a smooth function $\hat{f} \in C^\infty\bigl((-\varepsilon', \varepsilon') \times B_\delta(0)\bigr)$ such that on $\{u > 0, v > 0\}$ near $(0, 0)$:
    \[
        f(u, v, y) = \begin{cases}
            u^k \hat{f}(\rho^2, y) & \text{if } k \ge 0, \\
            v^{|k|} \hat{f}(\rho^2, y) & \text{if } k < 0.
        \end{cases}
    \]
    Moreover, if $f$ is $SO(2)$-invariant (or $SO(2)$-covariant as a component of a $1$-form or symmetric $2$-tensor) in $y$, then $\hat{f}(s, y)$ inherits the exact same $SO(2)$-invariance (resp.\ covariance) in $y$.
    \item \emph{$SO(2)$-invariant scalars, $1$-forms, and symmetric $2$-tensors:} On $(-\varepsilon', \varepsilon')_s \times B_\delta(0)_y$ with polar coordinates $(y^1, y^2) = (r_\perp \cos\tilde\varphi, r_\perp \sin\tilde\varphi)$ and $r_\perp^2 := (y^1)^2 + (y^2)^2$:
    \begin{enumerate}
        \item every smooth $SO(2)$-invariant function $f(s, y)$ equals $\tilde{f}(s, r_\perp^2)$ for some $\tilde{f} \in C^\infty$;
        \item every smooth $SO(2)$-invariant $1$-form $\eta = \eta_A(s, y)\, dy^A$ takes the form
        \[
            \eta = \eta_{\mathrm{rad}}(s, r_\perp^2)\,(r_\perp dr_\perp) + \eta_{\mathrm{ang}}(s, r_\perp^2)\,(r_\perp^2 d\tilde\varphi)
        \]
        with $\eta_{\mathrm{rad}}, \eta_{\mathrm{ang}} \in C^\infty$;
        \item every smooth $SO(2)$-invariant symmetric $2$-tensor $\gamma = \gamma_{AB}(s, y)\, dy^A dy^B$ takes the form
        \[
            \gamma = \gamma_0(s, r_\perp^2)\bigl(dy_1^2 + dy_2^2\bigr) + \gamma_1(s, r_\perp^2)\,(r_\perp dr_\perp)^2 + 2\gamma_2(s, r_\perp^2)\,(r_\perp dr_\perp)(r_\perp^2 d\tilde\varphi)
        \]
        with $\gamma_0, \gamma_1, \gamma_2 \in C^\infty$.
    \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), if $k \ge 0$, fix $u_0 \in (0, \varepsilon)$ and set $\hat{f}(s, y) := u_0^{-k} f(u_0, s/u_0, y)$, which is smooth on $(-u_0\varepsilon, u_0\varepsilon) \times B_\delta(0)$. For $u > 0$ with $|uv| < u_0\varepsilon$, setting $e^\lambda = u_0/u$ in the boost weight law yields $f(u, v, y) = (u/u_0)^k f(u_0, uv/u_0, y) = u^k \hat{f}(uv, y)$. If $k < 0$, fix instead $v_0 \in (0, \varepsilon)$ and set $\hat{f}(s, y) := v_0^{k} f(s/v_0, v_0, y)$, which is smooth on $(-v_0\varepsilon, v_0\varepsilon) \times B_\delta(0)$. For $v > 0$ with $|uv| < v_0\varepsilon$, setting $e^\lambda = v/v_0$ yields $f(u, v, y) = (v/v_0)^{-k} f(uv/v_0, v_0, y) = v^{|k|} \hat{f}(uv, y)$. Because the evaluation freezes $(u, v)$ at $(u_0, s/u_0)$ or $(s/v_0, v_0)$ without modifying $y$, any $SO(2)$-invariance or $SO(2)$-covariance in $y$ passes verbatim to $\hat{f}(s, y)$. (When $f$ is given only one-sidedly on the closed exterior quadrant $[0, \varepsilon)^2 \times B_\delta(0)$---as at the cosmological horizon $B_c$---the same formula yields $\hat{f} \in C^\infty\bigl([0, \varepsilon') \times B_\delta(0)\bigr)$ with the same $SO(2)$-invariance/covariance; applying Seeley's linear parameter-dependent smooth half-space extension operator \cite{See64} in the single variable $s$ extends $\hat{f}$ smoothly to $(-\varepsilon', \varepsilon') \times B_\delta(0)$ while automatically commuting with the $SO(2)$-action in $y$, thereby preserving exact $SO(2)$-invariance/covariance.)

For (2a), evaluating at $y^2 = 0$ gives a smooth function $y^1 \mapsto f(s, y^1, 0)$ even in $y^1$, so Whitney's even-function theorem \cite{Whi43} gives $f(s, y) = \tilde{f}(s, r_\perp^2)$ with $\tilde{f} \in C^\infty$. For (2b), contract $\eta$ with the smooth vector fields $R := y^1\partial_{y^1} + y^2\partial_{y^2} = r_\perp\partial_{r_\perp}$ and $Z := y^1\partial_{y^2} - y^2\partial_{y^1} = \partial_{\tilde\varphi}$. Both $\eta(R)$ and $\eta(Z)$ are smooth $SO(2)$-invariant functions vanishing at $y = 0$, so by (2a) and Hadamard's lemma they equal $r_\perp^2 \eta_{\mathrm{rad}}(s, r_\perp^2)$ and $r_\perp^2 \eta_{\mathrm{ang}}(s, r_\perp^2)$ respectively; since $\{R, Z\}$ is orthogonal of squared Euclidean length $r_\perp^2$, the claimed decomposition follows. For (2c), $\gamma(Z, Z)$ is a smooth $SO(2)$-invariant function vanishing at $y = 0$, so by (2a) and Hadamard's lemma $\gamma_0(s, r_\perp^2) := r_\perp^{-2} \gamma(Z, Z)$ is smooth. Moreover, $SO(2)$-invariance at $y = 0$ forces $\gamma_{AB}(s, 0) = \gamma_0(s, 0)\delta_{AB}$ and $\gamma_{AB}(s, -y) = \gamma_{AB}(s, y)$, so both $\gamma(R, R) - \gamma(Z, Z)$ and $\gamma(R, Z)$ are smooth $SO(2)$-invariant functions whose $3$-jets vanish at $y = 0$ (equivalently, whose $1$-jets in $r_\perp^2$ vanish at $r_\perp^2 = 0$); by (2a) and Hadamard's lemma they equal $r_\perp^4 \gamma_1(s, r_\perp^2)$ and $r_\perp^4 \gamma_2(s, r_\perp^2)$ with $\gamma_1, \gamma_2 \in C^\infty$. Evaluating both sides on the orthogonal basis $\{R, Z\}$ verifies the identity pointwise on $y \neq 0$ and by continuity at $y = 0$.
\end{proof}

\begin{proposition}[Smooth $\mathbb{Z}_2 \times \mathbb{Z}_2$ reflected torus $(\mathbb{T}^2, \tilde{h})$ and boundary asymptotics]
\label{prop:4-corners}
The closed orbit rectangle $\overline{\Omega}_{\mathrm{top}} \cong [0, 1]^2$ inherits a canonical smooth manifold-with-corners structure whose four boundary edges meet orthogonally (exact $\pi/2$ corner angles) such that:
\begin{enumerate}
    \item \emph{Four corners $B_H \cap \mathcal{A}_\pm$ ($H \in \{b, c\}$):} In local Kruskal--polar coordinates $(\rho, r_\perp) \in [0, \varepsilon)^2$ centered at any corner $p \in B_H \cap \mathcal{A}_\pm$,
    \begin{align*}
        h &= h_{\rho\rho}(\rho^2, r_\perp^2)\, d\rho^2 + 2\rho r_\perp \tilde{h}_{\rho r_\perp}(\rho^2, r_\perp^2)\, d\rho\, dr_\perp + h_{r_\perp r_\perp}(\rho^2, r_\perp^2)\, dr_\perp^2, \\
        U &= \rho\, \tilde{u}(\rho^2, r_\perp^2), \qquad V = r_\perp\, \tilde{v}(\rho^2, r_\perp^2), \qquad \omega = \Omega_H + \rho^2 \tilde{\omega}(\rho^2, r_\perp^2),
    \end{align*}
    where $h_{\rho\rho}, \tilde{h}_{\rho r_\perp}, h_{r_\perp r_\perp}, \tilde{u}, \tilde{v}, \tilde{\omega}$ are smooth functions of $(\rho^2, r_\perp^2)$ with $h_{\rho\rho}(0, 0) = h_{r_\perp r_\perp}(0, 0) = \tilde{v}(0, 0) = 1$ and $\tilde{u}(0, 0) = \kappa_H > 0$.
    \item \emph{Open polar axis edges $\mathcal{A}_\pm$:} Near any point $p \in \mathcal{A}_\pm \cap D$, in local coordinates $(s, r_\perp) \in (-\varepsilon, \varepsilon) \times [0, \varepsilon)$, the components $h_{ss}, h_{r_\perp r_\perp}, U, V/r_\perp, \omega$ are smooth functions of $(s, r_\perp^2)$ with $h_{ss}, h_{r_\perp r_\perp}, U, V/r_\perp > 0$, $h_{s r_\perp} = r_\perp \tilde{h}_{s r_\perp}(s, r_\perp^2)$, and the strut-free regularity identity
    \begin{equation}
    \label{eq:strut-free-intrinsic}
        |\nabla_h V|_h = 1 \qquad \text{along } \mathcal{A}_\pm
    \end{equation}
    holds identically up to the four corners.
    \item \emph{Open horizon edges $B_H \setminus \{p_\pm, q_\pm\}$:} Near any non-pole point of $B_H$, in local coordinates $(\rho, \theta) \in [0, \varepsilon) \times (-\varepsilon, \varepsilon)$, the components $h_{\rho\rho}, h_{\theta\theta}, U/\rho, V, \omega$ are smooth functions of $(\rho^2, \theta)$ with $h_{\rho\rho}, h_{\theta\theta}, U/\rho, V > 0$, $h_{\rho\theta} = \rho \tilde{h}_{\rho\theta}(\rho^2, \theta)$, and $\omega|_{\rho = 0} = \Omega_H$.
    \item \emph{Smooth reflected torus:} Gluing four reflected copies of $(\overline{\Omega}_{\mathrm{top}}, h)$ across its four boundary edges produces a smooth closed oriented Riemannian torus $(\mathbb{T}^2, \tilde{h})$ carrying a smooth isometric $\mathbb{Z}_2 \times \mathbb{Z}_2$-action generated by reflections $\sigma_x$ (fixing the horizon circles) and $\sigma_y$ (fixing the axis circles), with respect to which $\omega$ extends to a smooth $\mathbb{Z}_2 \times \mathbb{Z}_2$-even function, $U$ extends to a smooth function odd under $\sigma_x$ and even under $\sigma_y$, and $V$ extends to a smooth function even under $\sigma_x$ and odd under $\sigma_y$.
\end{enumerate}
\end{proposition}

\begin{proof}
We verify (1) at any corner $p \in B_H \cap \mathcal{A}_\pm$ ($H \in \{b, c\}$) term-by-term. Let $(y^1, y^2)$ be Riemannian normal coordinates on $(B_H, g|_{B_H})$ centered at $p$, so that $g|_{B_H}(p) = dy_1^2 + dy_2^2$ and $Z|_{B_H} = y^1\partial_{y^2} - y^2\partial_{y^1}$. By Proposition~\ref{prop:Z-complete-periodic}, $NB_H$ admits a smooth $U(1)$-equivariant Lorentz-orthonormal frame $(e_0, e_1)$, so the normal exponential chart $\Psi_H(U_K, V_K, y^1, y^2) = \exp_{q(y^1, y^2)}(U_K e_0 + V_K e_1)$ in a full $4$-dimensional neighborhood of $p$ in $M$ satisfies:
\begin{itemize}
    \item $g|_p = -dU_K^2 + dV_K^2 + dy_1^2 + dy_2^2$;
    \item $K_H = \kappa_H(V_K \partial_{U_K} + U_K \partial_{V_K})$ and $Z = y^1\partial_{y^2} - y^2\partial_{y^1}$ identically on $\{V_K \ge |U_K|\}$ by equivariance of the Levi-Civita exponential map.
\end{itemize}
Pass to double-null coordinates $u = V_K + U_K$, $v = V_K - U_K$ (so $g|_p = du\,dv + dy_1^2 + dy_2^2$, and in $D$ we have $u = \rho e^{\kappa_H \tau_K}$, $v = \rho e^{-\kappa_H \tau_K}$ with $\rho = \sqrt{uv} > 0$) and polar coordinates $(y^1, y^2) = (r_\perp \cos\tilde\varphi, r_\perp \sin\tilde\varphi)$. Under the boost $(u, v) \mapsto (e^\lambda u, e^{-\lambda} v)$ (which preserves $g$), the metric components $g_{uu}, g_{vv}, g_{uv}, g_{uA}, g_{vA}, g_{AB}$ have boost weights $-2, +2, 0, -1, +1, 0$, respectively. Applying Lemma~\ref{lem:boost-SO2-invariants}(1) first with $y = (y^1, y^2)$ as smooth parameters gives smooth functions $\hat{g}_{\bullet\bullet}(\rho^2, y)$ (inheriting $SO(2)$-invariance for the scalars $\hat{g}_{uu}, \hat{g}_{vv}, \hat{g}_{uv}$ and $SO(2)$-covariance for the $1$-forms $\hat{g}_{uA}\,dy^A$, $\hat{g}_{vA}\,dy^A$ and the symmetric $2$-tensor $\hat{g}_{AB}\,dy^A dy^B$) such that on $\{u > 0, v > 0\}$:
\begin{align*}
    g &= \hat{g}_{uu}(v\,du)^2 + \hat{g}_{vv}(u\,dv)^2 + 2\hat{g}_{uv}\,du\,dv \\
      &\quad + 2\hat{g}_{uA}(v\,du)\,dy^A + 2\hat{g}_{vA}(u\,dv)\,dy^A + \hat{g}_{AB}\,dy^A dy^B.
\end{align*}
Substituting $v\,du = \rho d\rho + \kappa_H \rho^2 d\tau_K$, $u\,dv = \rho d\rho - \kappa_H \rho^2 d\tau_K$, and $du\,dv = d\rho^2 - \kappa_H^2 \rho^2 d\tau_K^2$, and setting $A := 2\hat{g}_{uv}$ (so $A(0,0) = 1$), $B := \hat{g}_{uu} + \hat{g}_{vv}$, $E := \hat{g}_{uu} - \hat{g}_{vv}$, $\alpha_A := \hat{g}_{uA} + \hat{g}_{vA}$, $\beta_A := \hat{g}_{uA} - \hat{g}_{vA}$, we obtain
\begin{align*}
    g &= -\kappa_H^2 \rho^2 \tilde{A}\, d\tau_K^2 + 2\kappa_H \rho^3 E\, d\tau_K\, d\rho + 2\kappa_H \rho^2 \beta_A\, d\tau_K\, dy^A \\
      &\quad + (A + \rho^2 B)\, d\rho^2 + 2\rho \alpha_A\, d\rho\, dy^A + \gamma_{AB}\, dy^A dy^B,
\end{align*}
where $\tilde{A} := A - \rho^2 B$ satisfies $\tilde{A}(0, 0) = 1$, and $\gamma_{AB} = \hat{g}_{AB}$ satisfies $\gamma_{AB}(0, 0) = \delta_{AB}$. Applying Lemma~\ref{lem:boost-SO2-invariants}(2a)--(2c) to the $SO(2)$-invariant scalars $A, B, E, \tilde{A}$, $1$-forms $\alpha, \beta$, and symmetric $2$-tensor $\gamma$ yields smooth functions of $(\rho^2, r_\perp^2)$ such that:
\begin{align*}
    g(K_H, K_H) &= -\kappa_H^2 \rho^2 \tilde{A}, &
    g(Z, Z) &= r_\perp^2 \gamma_0, &
    g(K_H, Z) &= \kappa_H \rho^2 r_\perp^2 \beta_{\mathrm{ang}}, \\
    g_{\rho K_H} &= \kappa_H \rho^3 E, &
    g_{\rho Z} &= \rho r_\perp^2 \alpha_{\mathrm{ang}}, &
    g_{r_\perp K_H} &= \kappa_H \rho^2 r_\perp \beta_{\mathrm{rad}}, \\
    g_{r_\perp Z} &= r_\perp^3 \gamma_2, &
    g_{\rho\rho} &= A + \rho^2 B, &
    g_{\rho r_\perp} &= \rho r_\perp \alpha_{\mathrm{rad}}, \\
    g_{r_\perp r_\perp} &= \gamma_0 + r_\perp^2 \gamma_1,
\end{align*}
where $\gamma_0(0, 0) = 1$.

Now compute the Killing invariants and the Schur-complement orbit metric $h$:
\begin{itemize}
    \item \emph{Gram determinant and $U, V, \omega$:} Since $T = K_H - \Omega_H Z$, the Gram matrix of $(K_H, Z)$ has the same determinant $-W$ as $G_{(T, Z)}$:
    \[
        W = g(K_H, Z)^2 - g(K_H, K_H) g(Z, Z) = \kappa_H^2 \rho^2 r_\perp^2 \Delta_0, \qquad
        \Delta_0 := \tilde{A}\gamma_0 + \rho^2 r_\perp^2 \beta_{\mathrm{ang}}^2.
    \]
    Since $\Delta_0(0, 0) = 1 > 0$, we obtain
    \[
        V = \sqrt{g(Z, Z)} = r_\perp \sqrt{\gamma_0(\rho^2, r_\perp^2)}, \qquad
        U = \frac{\sqrt{W}}{V} = \kappa_H \rho \sqrt{\frac{\Delta_0(\rho^2, r_\perp^2)}{\gamma_0(\rho^2, r_\perp^2)}},
    \]
    with $\tilde{v}(0,0) = 1$ and $\tilde{u}(0,0) = \kappa_H > 0$. For the frame-dragging function $\omega = -g(T, Z)/g(Z, Z)$, writing $\omega = \Omega_H - g(K_H, Z)/g(Z, Z)$ cancels the factor $r_\perp^2$ identically between numerator and denominator:
    \[
        \omega = \Omega_H - \frac{\kappa_H \rho^2 r_\perp^2 \beta_{\mathrm{ang}}(\rho^2, r_\perp^2)}{r_\perp^2 \gamma_0(\rho^2, r_\perp^2)} = \Omega_H - \kappa_H \rho^2 \frac{\beta_{\mathrm{ang}}(\rho^2, r_\perp^2)}{\gamma_0(\rho^2, r_\perp^2)},
    \]
    which is smooth in $(\rho^2, r_\perp^2)$ and equals $\Omega_H$ along $\rho = 0$.
    \item \emph{Schur-complement orbit metric $h$:} The inverse of $G_{(K_H, Z)}$ is
    \[
        G_{(K_H, Z)}^{-1} = \frac{1}{\Delta_0} \begin{pmatrix} -\dfrac{\gamma_0}{\kappa_H^2 \rho^2} & \dfrac{\beta_{\mathrm{ang}}}{\kappa_H} \\[8pt] \dfrac{\beta_{\mathrm{ang}}}{\kappa_H} & \dfrac{\tilde{A}}{r_\perp^2} \end{pmatrix}.
    \]
    Evaluating $h_{ij} = g_{ij} - (g_{i K_H}, g_{i Z})\, G_{(K_H, Z)}^{-1}\, (g_{j K_H}, g_{j Z})^\top$ for $i, j \in \{\rho, r_\perp\}$, every negative power of $\rho$ and $r_\perp$ cancels cleanly:
    \begin{align*}
        h_{\rho\rho} &= (A + \rho^2 B) - \frac{1}{\Delta_0}\Bigl(-\rho^4 \gamma_0 E^2 + 2\rho^4 r_\perp^2 \beta_{\mathrm{ang}} E \alpha_{\mathrm{ang}} + \rho^2 r_\perp^2 \tilde{A} \alpha_{\mathrm{ang}}^2\Bigr), \\
        h_{r_\perp r_\perp} &= (\gamma_0 + r_\perp^2 \gamma_1) - \frac{1}{\Delta_0}\Bigl(-\rho^2 r_\perp^2 \gamma_0 \beta_{\mathrm{rad}}^2 + 2\rho^2 r_\perp^4 \beta_{\mathrm{ang}}\beta_{\mathrm{rad}}\gamma_2 + r_\perp^4 \tilde{A}\gamma_2^2\Bigr), \\
        h_{\rho r_\perp} &= \rho r_\perp \left[\alpha_{\mathrm{rad}} - \frac{1}{\Delta_0}\Bigl(-\rho^2 \gamma_0 E \beta_{\mathrm{rad}} + \rho^2 r_\perp^2 \beta_{\mathrm{ang}}(E\gamma_2 + \alpha_{\mathrm{ang}}\beta_{\mathrm{rad}}) + r_\perp^2 \tilde{A}\alpha_{\mathrm{ang}}\gamma_2\Bigr)\right].
    \end{align*}
\end{itemize}
Thus $h_{\rho\rho}, h_{r_\perp r_\perp}, \tilde{h}_{\rho r_\perp} \in C^\infty(\rho^2, r_\perp^2)$ with $h_{\rho\rho}(0, 0) = A(0,0) = 1$, $h_{r_\perp r_\perp}(0, 0) = \gamma_0(0,0) = 1$, and $h|_{(0,0)} = d\rho^2 + dr_\perp^2$. This proves (1).

For (2), let $p \in \mathcal{A}_\pm \cap D$. By Theorem~\ref{thm:W-positive}, $X(p) = g(T, T)(p) < 0$, so the connected fixed-point component $\mathcal{A}_\pm^{\mathrm{st}} = \mathbb{R}_t \times \mathcal{A}_\pm$ is a smooth $2$-dimensional totally geodesic timelike submanifold of $(D, g)$. Using $SO(2)$-equivariant normal exponential coordinates $(\tilde\tau, s, y^1, y^2)$ around $p$ with $T = \partial_{\tilde\tau}$, $Z = y^1\partial_{y^2} - y^2\partial_{y^1}$, and $g|_{\mathcal{A}_\pm^{\mathrm{st}}}(s, 0) = X(s, 0) d\tilde\tau^2 + \dots + dy_1^2 + dy_2^2$, Lemma~\ref{lem:boost-SO2-invariants}(2a)--(2c) (with $s$ as parameter) gives $g(T, T) = X(s, r_\perp^2) < 0$, $g(Z, Z) = r_\perp^2 \tilde{\gamma}_0(s, r_\perp^2)$ with $\tilde{\gamma}_0(s, 0) = 1$, $g(T, Z) = r_\perp^2 B_1(s, r_\perp^2)$, $g_{sZ} = r_\perp^2 \alpha_s(s, r_\perp^2)$, $g_{r_\perp Z} = r_\perp^3 \gamma_2(s, r_\perp^2)$, $g_{r_\perp T} = r_\perp \beta_T(s, r_\perp^2)$, $g_{s r_\perp} = r_\perp \tilde{g}_{s r_\perp}(s, r_\perp^2)$, and $g_{r_\perp r_\perp}(s, 0) = 1$. The exact same Schur-complement calculation for $G_{(T, Z)}$ yields $W = r_\perp^2(-X\tilde{\gamma}_0 + r_\perp^2 B_1^2) > 0$, $h_{ss}, h_{r_\perp r_\perp}, U, V/r_\perp, \omega \in C^\infty(s, r_\perp^2)$, $h_{s r_\perp} = r_\perp \tilde{h}_{s r_\perp}(s, r_\perp^2)$, and at $r_\perp = 0$:
\[
    h_{r_\perp r_\perp}(s, 0) = 1, \qquad h_{s r_\perp}(s, 0) = 0, \qquad \partial_{r_\perp} V(s, 0) = \sqrt{\tilde{\gamma}_0(s, 0)} = 1,
\]
whence $|\nabla_h V|_h = h_{r_\perp r_\perp}^{-1/2} \partial_{r_\perp} V = 1$ identically along $\mathcal{A}_\pm$ (and at the four corners by (1), since $h_{r_\perp r_\perp}(0, 0) = \tilde{v}(0, 0) = 1$ and $h_{\rho r_\perp}(0, 0) = 0$). This proves (2).

For (3), near any non-pole point $q \in B_H \setminus \mathcal{A}$, choose local $Z$-equivariant Kruskal coordinates $(u, v, \theta, \tilde\varphi)$ where $Z = \partial_{\tilde\varphi}$ and $K_H = \kappa_H(u\partial_u - v\partial_v)$. Because $V = \sqrt{g(Z, Z)} > 0$ near $q$, applying Lemma~\ref{lem:boost-SO2-invariants}(1) (with $\theta$ as parameter) gives $g(K_H, K_H) = -\kappa_H^2 \rho^2 \tilde{A}(\rho^2, \theta)$, $g(Z, Z) = V(\rho^2, \theta)^2 > 0$, $g(K_H, Z) = \kappa_H \rho^2 \beta_{\tilde\varphi}(\rho^2, \theta)$, $g_{\rho K_H} = \kappa_H \rho^3 E(\rho^2, \theta)$, $g_{\rho Z} = \rho \alpha_{\tilde\varphi}(\rho^2, \theta)$, $g_{\theta K_H} = \kappa_H \rho^2 \beta_\theta(\rho^2, \theta)$, $g_{\rho\theta} = \rho \alpha_\theta(\rho^2, \theta)$, and $g_{\theta Z} = \gamma_{\theta\tilde\varphi}(\rho^2, \theta)$. The Schur complement of $G_{(K_H, Z)}$ again cancels $\rho^{-2}$ in every entry, giving $h_{\rho\rho}, h_{\theta\theta}, U/\rho, V, \omega \in C^\infty(\rho^2, \theta)$, $h_{\rho\theta} = \rho \tilde{h}_{\rho\theta}(\rho^2, \theta)$, and $\omega|_{\rho = 0} = \Omega_H$. This proves (3).

For (4), in every local boundary or corner chart of (1)--(3), the tensor $h$ extends smoothly across the boundary edge(s) as a Riemannian metric invariant under the coordinate reflections $\rho \mapsto -\rho$ and $r_\perp \mapsto -r_\perp$ (since $d\rho^2$ and $dr_\perp^2$ are even, $\rho r_\perp\, d\rho\, dr_\perp$ is even under both reflections, and similarly $\rho\, d\rho\, d\theta$ and $r_\perp\, ds\, dr_\perp$ are even). To check smooth chart compatibility across overlapping open-edge and corner charts, fix one reflected corner chart of (1) centered at each of the four corners $B_H \cap \mathcal{A}_\pm$ (pairwise disjoint) and cover the remaining portions of the four open edges by reflected open-edge charts of (2)--(3) disjoint from the four corners; then every overlap between boundary charts occurs strictly along an open segment of a single edge $E_j$ away from the corners. On any such open edge segment, the edge $E_j$ is a totally geodesic curve fixed pointwise by the local isometric reflection in each chart. Introducing the intrinsic $h$-normal exponential coordinates $(\sigma, d_\perp)$ along the open edge $E_j$---where $\sigma$ is $h$-arclength of the nearest footpoint on $E_j$ and $d_\perp$ is the signed $h$-normal distance across $E_j$---the local isometric reflection acts as $(\sigma, d_\perp) \mapsto (\sigma, -d_\perp)$. Because $(\sigma, d_\perp)$ depends only on the intrinsic metric $h$ on $\Omega^\circ$, the transition map between any corner chart (1) or open-edge chart (2)--(3) and $(\sigma, d_\perp)$ on their open-edge overlap is smooth, with tangential component $\sigma$ even in the normal coordinate and normal component $d_\perp$ odd in the normal coordinate (intertwining the local coordinate reflections); hence all chart overlaps between (1), (2), and (3) are smooth and reflection-equivariant. Gluing four reflected copies of $\overline{\Omega}_{\mathrm{top}} \cong [0, 1]^2$ across its four boundary edges therefore produces a canonical $C^\infty$ closed oriented Riemannian torus $(\mathbb{T}^2, \tilde{h})$ with smooth isometric commuting reflections $\sigma_x, \sigma_y$, and the stated even/odd smooth extensions of $\omega, U, V$ follow immediately from (1)--(3).
\end{proof}

\subsection{Conformal orbit-rectangle uniformization and verification of \cite[Definition~1.1]{Hex27}}

\begin{proposition}[Conformal orbit-rectangle uniformization into \cite{Hex27} Definition~1.1]
\label{prop:uniformization-def11}
There exist a unique modulus $\mu > 0$ and a $\mathbb{Z}_2 \times \mathbb{Z}_2$-equivariant $C^\infty$ conformal diffeomorphism $\tilde{\psi} : (\mathbb{T}^2, \tilde{h}) \xrightarrow{\sim} \bigl(\mathbb{R}^2 / (2\pi\mathbb{Z} \times 2\pi\mathbb{Z}),\, \gamma_\mu\bigr)$ with respect to the flat torus metric $\gamma_\mu := \mu^2 dx^2 + dy^2$, carrying $\overline{\Omega}_{\mathrm{top}}$ onto $D_{\mathrm{rect}} := [0, \pi]_x \times [0, \pi]_y$ (with $B_b/U(1) \mapsto \{x = 0\}$, $B_c/U(1) \mapsto \{x = \pi\}$, $\overline{\mathcal{A}}_+ \mapsto \{y = 0\}$, $\overline{\mathcal{A}}_- \mapsto \{y = \pi\}$), such that pulling back $(U, V, h, \omega)$ produces a tuple $S = (\Lambda, \mu, u_0, v_0, a, \omega)$ satisfying all five axioms of \cite[Definition~1.1]{Hex27}:
\begin{enumerate}
    \item $\Lambda > 0$ and $\mu > 0$;
    \item $u_0, v_0, a, \omega \in C^\infty(\mathbb{R}^2)$ satisfy the even $\mathbb{Z}_2 \times \mathbb{Z}_2$ reflection parity across $x \in \pi\mathbb{Z}$ and $y \in \pi\mathbb{Z}$;
    \item $u_0(x, y) > 0$ and $v_0(x, y) > 0$ for all $(x, y) \in [0, \pi]^2$;
    \item $v_0(x, 0) = e^{a(x, 0)}$ and $v_0(x, \pi) = e^{a(x, \pi)}$ for all $x \in [0, \pi]$ (strut-free $2\pi$-periodic polar axes);
    \item with $U(x, y) = \sin x\, u_0(x, y)$ and $V(x, y) = \sin y\, v_0(x, y)$, the circular metric $g_S = -U^2 d\tau^2 + V^2(d\varphi - \omega\, d\tau)^2 + e^{2a}(\mu^2 dx^2 + dy^2)$ satisfies all ten coordinate components of $\operatorname{Ric}(g_S) = \Lambda g_S$ on $\Omega_{\mathrm{rect}} := \mathbb{R}_\tau \times \mathbb{R}_\varphi \times (0, \pi)_x \times (0, \pi)_y$.
\end{enumerate}
Moreover, the horizon areas and angular velocities satisfy $A_0(S) = A_b$, $A_\pi(S) = A_c$, $\omega(0, y) = \Omega_b \neq 0$, and $\omega(\pi, y) = 0$.
\end{proposition}

\begin{proof}
We follow \cite[Proposition~2.3, Step~3]{Tia26} on the smooth reflected Riemannian torus $(\mathbb{T}^2, \tilde{h})$ constructed in Proposition~\ref{prop:4-corners}(4). Since $(\mathbb{T}^2, \tilde{h})$ is an oriented smooth Riemannian torus, its universal cover is conformally equivalent to $\mathbb{C}$, in which the closed marked rectangle $\overline{\Omega}_{\mathrm{top}}$ lifts to the closure of a Jordan domain with four marked boundary vertices. By the conformal mapping theorem for marked quadrilaterals \cite[Ch.~I, \S2.4]{LV73}, there exist a unique $\mu > 0$ and a homeomorphism $\psi : \overline{\Omega}_{\mathrm{top}} \to [0, \pi\mu]_{\tilde{x}} \times [0, \pi]_y$, conformal in the interior $\Omega^\circ_{\mathrm{top}}$, sending $B_b/U(1) \mapsto \{\tilde{x} = 0\}$, $B_c/U(1) \mapsto \{\tilde{x} = \pi\mu\}$, $\overline{\mathcal{A}}_+ \mapsto \{y = 0\}$, and $\overline{\mathcal{A}}_- \mapsto \{y = \pi\}$.

Because the four boundary edges of $\overline{\Omega}_{\mathrm{top}}$ are fixed loci of the smooth anticonformal isometric reflections $\sigma_x, \sigma_y$ on $(\mathbb{T}^2, \tilde{h})$, repeated Schwarz reflection extends $\psi$ to a continuous $\mathbb{Z}_2 \times \mathbb{Z}_2$-equivariant homeomorphism $\tilde{\psi} : (\mathbb{T}^2, \tilde{h}) \to \mathbb{R}^2/(2\pi\mu\mathbb{Z} \times 2\pi\mathbb{Z})$ that is holomorphic off the union $\Gamma$ of the four reflection circles. In local smooth isothermal coordinates of $(\mathbb{T}^2, \tilde{h})$ centered at any non-corner point of $\Gamma$, Morera's theorem implies that $\tilde{\psi}$ is holomorphic across the open reflection arcs. The remaining four corner points are isolated points at which $\tilde{\psi}$ is continuous, so Riemann's removable singularity theorem implies that $\tilde{\psi}$ is holomorphic everywhere on $\mathbb{T}^2$. Being a degree-$1$ holomorphic map between compact Riemann surfaces, $\tilde{\psi}$ is a biholomorphism, hence a $\mathbb{Z}_2 \times \mathbb{Z}_2$-equivariant $C^\infty$ conformal diffeomorphism.

Rescaling $\tilde{x} = \mu x$ so that $x \in [0, \pi]$ gives the flat reference metric $\gamma_\mu = \mu^2 dx^2 + dy^2$ on $\mathbb{R}^2/(2\pi\mathbb{Z} \times 2\pi\mathbb{Z})$, in which the pullback of $\tilde{h}$ takes the form
\[
    \tilde{h} = e^{2a(x, y)}(\mu^2 dx^2 + dy^2)
\]
for a smooth $\mathbb{Z}_2 \times \mathbb{Z}_2$-even function $a \in C^\infty(\mathbb{R}^2)$. We verify all five axioms of \cite[Definition~1.1]{Hex27}:
\begin{enumerate}
    \item $\Lambda > 0$ by hypothesis and $\mu > 0$ by construction.
    \item By Proposition~\ref{prop:4-corners}(4) and $\mathbb{Z}_2 \times \mathbb{Z}_2$-equivariance of $\tilde{\psi}$, the pulled-back functions $a$ and $\omega$ lie in $C^\infty(\mathbb{R}^2)$ and satisfy the even reflection parity across $x \in \pi\mathbb{Z}$ and $y \in \pi\mathbb{Z}$. Likewise, $U$ is smooth on $\mathbb{R}^2$, odd across $x \in \pi\mathbb{Z}$, and even across $y \in \pi\mathbb{Z}$, while $V$ is smooth on $\mathbb{R}^2$, even across $x \in \pi\mathbb{Z}$, and odd across $y \in \pi\mathbb{Z}$. In local boundary coordinates of Proposition~\ref{prop:4-corners}(1)--(3), $\tilde{\psi}^{-1}$ is a smooth $\mathbb{Z}_2 \times \mathbb{Z}_2$-equivariant diffeomorphism with nonvanishing differential, so $\partial_x \rho(0, y) > 0$, $\partial_x \rho(\pi, y) < 0$, $\partial_y r_\perp(x, 0) > 0$, and $\partial_y r_\perp(x, \pi) < 0$. Hence the local quotients $\rho(x, y)/\sin x$ (near each horizon edge $x \in \{0, \pi\}$) and $r_\perp(x, y)/\sin y$ (near each polar axis edge $y \in \{0, \pi\}$) extend to strictly positive smooth even functions on their respective edge neighborhoods. Multiplying by the strictly positive even smooth quotients $U/\rho$ and $V/r_\perp$ from Proposition~\ref{prop:4-corners} near the edges (and noting that $\sin x > 0$ on $(0, \pi)$ and $\sin y > 0$ on $(0, \pi)$) shows that the globally defined quotients
    \[
        u_0(x, y) := \frac{U(x, y)}{\sin x}, \qquad v_0(x, y) := \frac{V(x, y)}{\sin y}
    \]
    extend to smooth $\mathbb{Z}_2 \times \mathbb{Z}_2$-even functions on $\mathbb{R}^2$.
    \item Since $U > 0$ on $(0, \pi) \times [0, \pi]$ (Theorem~\ref{thm:W-positive} and Proposition~\ref{prop:4-corners}(2)) and $U/\rho > 0$ up to $x = 0, \pi$, we have $u_0(x, y) > 0$ for all $(x, y) \in [0, \pi]^2$. Similarly $V > 0$ on $[0, \pi] \times (0, \pi)$ and $V/r_\perp > 0$ up to $y = 0, \pi$, so $v_0(x, y) > 0$ for all $(x, y) \in [0, \pi]^2$.
    \item Along $y = 0$ and $y = \pi$, $h = e^{2a}(\mu^2 dx^2 + dy^2)$ and $V = \sin y\, v_0$ give $|\nabla_h V|_h|_{y = 0} = e^{-a(x, 0)} v_0(x, 0)$ and $|\nabla_h V|_h|_{y = \pi} = e^{-a(x, \pi)} v_0(x, \pi)$. By the intrinsic axis regularity identity \eqref{eq:strut-free-intrinsic} of Proposition~\ref{prop:4-corners}(2), we obtain $v_0(x, 0) = e^{a(x, 0)}$ and $v_0(x, \pi) = e^{a(x, \pi)}$ for all $x \in [0, \pi]$.
    \item Pulling back \eqref{eq:circular-metric} along the universal cover $\mathbb{R}_\varphi \to \mathbb{R}_\varphi/2\pi\mathbb{Z}$ and the conformal diffeomorphism $(0, \pi)^2 \xrightarrow{\sim} \Omega^\circ$ yields $g_S = -U^2 d\tau^2 + V^2(d\varphi - \omega\, d\tau)^2 + e^{2a}(\mu^2 dx^2 + dy^2)$ on $\Omega_{\mathrm{rect}}$, which satisfies $\operatorname{Ric}(g_S) = \Lambda g_S$ everywhere on $\Omega_{\mathrm{rect}}$ because $\operatorname{Ric}(g) = \Lambda g$ on $D \setminus \mathcal{A}$.
\end{enumerate}
Finally, on each bifurcation sphere $B_H$ ($H \in \{b, c\}$, corresponding to $x_b = 0$ and $x_c = \pi$), the $U(1)$-quotient $B_H \setminus \{\text{poles}\} \to (B_H/U(1))^\circ$ is a Riemannian submersion whose fibers have length $2\pi V(x_H, y)$ and whose quotient meridian line element is the $\rho \downarrow 0$ limit of the Schur complement $h$ along $x = x_H$ (namely $e^{a(x_H, y)}\, dy$, since $g_{\theta K_H} = O(\rho^2)$ and $g_{K_H Z} = O(\rho^2)$ in Proposition~\ref{prop:4-corners}(3) imply $h_{\theta\theta}|_{\rho = 0} = g_{\theta\theta} - g_{\theta Z}^2/g_{ZZ}$). Independently of any local angular gauge on $B_H$, Fubini's theorem gives $A_H = 2\pi\int_0^\pi V(x_H, y) e^{a(x_H, y)}\, dy = A_{x_H}(S)$, so $A_0(S) = A_b$ and $A_\pi(S) = A_c$, while Proposition~\ref{prop:4-corners}(3) gives $\omega(0, y) = \Omega_b \neq 0$ and $\omega(\pi, y) = \Omega_c = 0$.
\end{proof}

\subsection{Global classification and smooth extension across the polar axes}

We now complete the proof of Part~1 of our Main Theorem by applying the Lean-4-verified classification \cite[Theorem~1.5]{Hex27} and extending the resulting equivariant isometry smoothly across both polar axes $\mathcal{A}_\pm$.

\begin{theorem}[Completion of Part~1: global smooth classification on all of $D$]
\label{thm:classification-complete}
Let $S = (\Lambda, \mu, u_0, v_0, a, \omega)$ be the tuple associated to $(D, g)$ by Proposition~\ref{prop:uniformization-def11}. Then:
\begin{enumerate}
    \item The Komar angular momentum $J = J(S)$ is nonzero and satisfies the strict universal sub-ultracold spin ceiling
    \[
        0 < \Lambda |J| < \frac{1}{4}\sqrt{2\sqrt{3} - 3}.
    \]
    \item If $A_b \neq A_c$, then $(D, g)$ is globally $C^\infty$ $(t, \varphi)$-equivariantly isometric on all of $D$ (including the polar axes $\mathcal{A}_\pm$) to a unique rotating subextremal Boyer--Lindquist Kerr--de Sitter exterior $(D_{\mathrm{KdS}}(P), g_{\mathrm{KdS}}(P))$ ($P \in \mathcal{M}_{\mathrm{KdS}}$ with $a \neq 0$), matching $\Lambda$, $\{A_b, A_c\}$, and oriented Komar angular momentum ($J(S) = J(P)$ if $A_b < A_c$, and $J(S) = -J(P)$ if $A_b > A_c$, with respect to the chosen orientation of $Z$, with parameter uniqueness holding for the equivariant isometry predicate of \cite[Definition~1.4 and Theorem~1.5]{Hex27}).
    \item If $A_b = A_c$, then $(D, g)$ is globally $C^\infty$ $(t, \varphi)$-equivariantly isometric on all of $D$ (including $\mathcal{A}_\pm$) to a unique canonical rotating Kerr--Nariai exterior $(D_{\mathrm{KN}}(Q), g_{\mathrm{KN}}(Q))$ ($Q = (\Lambda, s_p) \in \mathcal{M}_{\mathrm{KN}}$ with $0 < s_p < \sqrt{2\sqrt{3} - 3}$), matching $\Lambda$, $A_b$, and $|J|$.
\end{enumerate}
\end{theorem}

\begin{proof}
Because $S$ satisfies all five axioms of \cite[Definition~1.1]{Hex27} (Proposition~\ref{prop:uniformization-def11}), \cite[Theorem~1.5]{Hex27} applies directly. It yields the strict universal spin ceiling $\Lambda |J| < \frac{1}{4}\sqrt{2\sqrt{3} - 3}$, together with constants $s_0 > 0$, $B \in \mathbb{R}$, and a global $C^\infty$ $(t, \varphi)$-equivariant isometry
\[
    \Upsilon : (\Omega_{\mathrm{rect}}, g_S) \xrightarrow{\;\sim\;} (\Omega_{\mathrm{tar}}, g_{\mathrm{tar}})
\]
(in the sense of \cite[Definition~1.4]{Hex27}, i.e., $\Upsilon \circ \rho_\theta = \rho_\theta \circ \Upsilon$ and $\Upsilon \circ \tau_r = \tau_{s_0 r} \circ \rho_{-Br} \circ \Upsilon$, with parameter uniqueness holding for the equivariant isometry predicate itself), where $(\Omega_{\mathrm{tar}}, g_{\mathrm{tar}})$ is the off-axis domain of a unique subextremal Boyer--Lindquist Kerr--de Sitter exterior $P \in \mathcal{M}_{\mathrm{KdS}}$ if $A_b \neq A_c$ (matching $J(S) = J(P)$ for $A_0(S) < A_\pi(S)$ and $J(S) = -J(P)$ for $A_0(S) > A_\pi(S)$), or of a unique canonical Kerr--Nariai exterior $Q \in \mathcal{M}_{\mathrm{KN}}$ if $A_b = A_c$.

We first verify $J \neq 0$ (excluding static Schwarzschild--de Sitter and static Nariai). By \cite[Proposition~2.1]{Hex27} and the reduced twist equation \cite[eq.~(10)]{Hex27}, the smooth global axial twist potential $Y_{\mathrm{ax}} \in C^\infty(\mathbb{R}^2)$ (associated to the rotational Killing field $Z$, distinct from the stationary twist potential $Y$ of $T$ in Section~\ref{sec:ergoregion-topology}) satisfies $\mu^{-2}\partial_x((U/V^3)\partial_x Y_{\mathrm{ax}}) + \partial_y((U/V^3)\partial_y Y_{\mathrm{ax}}) = 0$ on $(0, \pi)^2$, with Neumann boundary condition $\partial_x Y_{\mathrm{ax}} = 0$ on $x \in \{0, \pi\}$ (by \cite[Proposition~2.1]{Hex27}) and Dirichlet boundary values $Y_{\mathrm{ax}}(x, 0) = -4J$, $Y_{\mathrm{ax}}(x, \pi) = 4J$. If $J = 0$, then \cite[Proposition~4.1]{Hex27} (proved there via the weighted open-cell barrier bound $|Y_{\mathrm{ax}}| \le 4|J|$ avoiding the axis and horizon degeneracies of $U/V^3$) forces $Y_{\mathrm{ax}} \equiv 0$, hence $\nabla\omega \equiv 0$, so $\omega$ is constant on $[0, \pi]^2$. This contradicts $\omega(0, y) = \Omega_b \neq 0 = \omega(\pi, y)$ from Proposition~\ref{prop:uniformization-def11}. Hence $J \neq 0$, so $P$ has $a \neq 0$ when $A_b \neq A_c$ and $Q$ has $s_p > 0$ when $A_b = A_c$.

It remains to show that $\Upsilon$ descends and extends smoothly across both polar axes $\mathcal{A}_\pm$ to a global $C^\infty$ equivariant isometry $\bar\Upsilon : (D, g) \xrightarrow{\sim} (D_{\mathrm{tar}}, g_{\mathrm{tar}})$, where $D_{\mathrm{tar}}$ denotes the complete target exterior including its two smooth polar axes $\mathcal{A}_{\mathrm{tar}, \pm}$. Because $\Upsilon$ commutes with all axial shifts $\rho_\theta$, it descends to a global $C^\infty$ $(\mathbb{R}_T \times U(1)_Z)$-equivariant isometry
\[
    \bar\Upsilon : (D \setminus \mathcal{A}, g) \xrightarrow{\;\sim\;} (D_{\mathrm{tar}} \setminus \mathcal{A}_{\mathrm{tar}}, g_{\mathrm{tar}})
\]
satisfying $\bar\Upsilon_* T = s_0 T_{\mathrm{tar}} - B Z_{\mathrm{tar}}$ and $\bar\Upsilon_* Z = Z_{\mathrm{tar}}$. Because $\bar\Upsilon$ is an isometry mapping $\operatorname{span}\{T, Z\}$ onto $\operatorname{span}\{T_{\mathrm{tar}}, Z_{\mathrm{tar}}\}$, it preserves the orthogonal distribution $\mathcal{P} = \operatorname{span}\{T, Z\}^\perp \mapsto \mathcal{P}_{\mathrm{tar}}$, whence $\bar\Upsilon^*(d\tau_{\mathrm{tar}}) = s_0\, d\tau$ and $\bar\Upsilon^*(d\varphi_{\mathrm{tar}}) = d\varphi - B\, d\tau$. Integrating on the connected manifold $D \setminus \mathcal{A}$ gives constants $c_0 \in \mathbb{R}$ and $\varphi_0 \in \mathbb{R}/2\pi\mathbb{Z}$ such that
\begin{equation}
\label{eq:axis-equivariance-coords}
    \tau_{\mathrm{tar}} \circ \bar\Upsilon = s_0 \tau + c_0, \qquad \varphi_{\mathrm{tar}} \circ \bar\Upsilon = \varphi - B\tau + \varphi_0 \pmod{2\pi}.
\end{equation}
Furthermore, the basis change $(T, Z) \mapsto (s_0 T_{\mathrm{tar}} - B Z_{\mathrm{tar}}, Z_{\mathrm{tar}})$ has determinant $s_0 > 0$, so $W = s_0^2 (W_{\mathrm{tar}} \circ \bar\Upsilon)$ and $V = V_{\mathrm{tar}} \circ \bar\Upsilon$, which gives the lapse scaling
\[
    U_{\mathrm{tar}} \circ \bar\Upsilon = \frac{1}{s_0}\, U,
\]
while $\bar\Upsilon$ induces an isometry $\hat\Upsilon : (\Omega^\circ, h) \xrightarrow{\sim} (\Omega_{\mathrm{tar}}^\circ, h_{\mathrm{tar}})$ between the open quotient $2$-manifolds.

Fix any point $p \in \mathcal{A}_\pm \cap D$. Since $X(p) < 0$ (Theorem~\ref{thm:W-positive}) and $\alpha_T = d\tau$ extends smoothly across $\mathcal{A}_\pm$ (as the factor $r_\perp^2$ cancels between numerator and denominator of $\alpha_T = (-g_{ZZ} T^\flat + g_{TZ} Z^\flat)/W$ by Proposition~\ref{prop:4-corners}(2)), the level set $\{\tau = \tau(p)\}$ is a smooth $U(1)$-invariant Riemannian $3$-manifold near $p$ (with induced metric $g|_{\{\tau = \tau(p)\}} = h + V^2 d\varphi^2$) in which $\mathcal{A}_\pm$ is a smooth geodesic segment. Introducing Fermi normal coordinates $(s, \hat{y}^1, \hat{y}^2) = (s, r_\perp \cos\tilde\varphi, r_\perp \sin\tilde\varphi)$ of $\mathcal{A}_\pm$ inside $\{\tau = \tau(p)\}$ (where $s$ is $h$-arclength along $\mathcal{A}_\pm$, $r_\perp$ is geodesic distance orthogonal to $\mathcal{A}_\pm$, and $\partial_{\tilde\varphi} = Z$), every radial Fermi geodesic issuing orthogonally from $\mathcal{A}_\pm$ has conserved zero $Z$-momentum ($g(\partial_{r_\perp}, Z) \equiv 0$, as $Z = 0$ on $\mathcal{A}_\pm$) and is therefore a horizontal unit-speed geodesic projecting onto a minimizing unit-speed $h$-normal geodesic segment issuing orthogonally from $\mathcal{A}_\pm$ in $(\overline{\Omega}_{\mathrm{top}}, h)$. Moreover, $\alpha_Z - d\tilde\varphi$ annihilates $T$, $Z$, and $\partial_{r_\perp}$ (since $g(\partial_{r_\perp}, Z) \equiv 0$ and $\alpha_T(\partial_{r_\perp}) = 0 \implies \alpha_Z(\partial_{r_\perp}) \equiv 0$), while on $\{\tau = \tau(p)\}$ we have $\alpha_T(\partial_s) = d\tau(\partial_s) = 0$, whence $g_{Ts} = (g_{TZ}/g_{ZZ}) g_{Zs}$ and therefore $\alpha_Z(\partial_s) = (g_{TZ} g_{Ts} - g_{TT} g_{Zs})/W = g_{Zs}/g_{ZZ} \in C^\infty(s, r_\perp^2)$ (the factor $r_\perp^2$ canceling between $g_{Zs} = r_\perp^2\alpha_s(s, r_\perp^2)$ and $g_{ZZ} = r_\perp^2\tilde\gamma_0(s, r_\perp^2)$ in Proposition~\ref{prop:4-corners}(2)). Integrating the smooth closed $1$-form $\alpha_Z - d\tilde\varphi$ gives $\varphi - \tilde\varphi = \psi_0(s) \in C^\infty$, so setting $(y^1, y^2) := (r_\perp\cos\varphi, r_\perp\sin\varphi) = R_{\psi_0(s)}(\hat{y}^1, \hat{y}^2)$ yields a $C^\infty$ coordinate chart $(\tau, s, y^1, y^2)$ on $D$ covering a neighborhood of $p$ across $\{y^1 = y^2 = 0\}$, in which the radial curves $r_\perp \mapsto (\tau, s, r_\perp\cos\varphi, r_\perp\sin\varphi)$ project to the minimizing unit-speed $h$-normal geodesics issuing orthogonally from $\mathcal{A}_\pm$.

Because $\hat\Upsilon : (\Omega^\circ, h) \xrightarrow{\sim} (\Omega_{\mathrm{tar}}^\circ, h_{\mathrm{tar}})$ is an isometry of open Riemannian manifolds, it extends uniquely to an isometry of their metric completions $\overline{\hat\Upsilon} : (\overline{\Omega}_{\mathrm{top}}, d_h) \xrightarrow{\sim} (\overline{\Omega}_{\mathrm{tar}}, d_{h_{\mathrm{tar}}})$ (the compact smooth rectangles with boundary). On these completions, the continuous invariants $V = V_{\mathrm{tar}} \circ \overline{\hat\Upsilon}$ and $U = s_0(U_{\mathrm{tar}} \circ \overline{\hat\Upsilon})$ distinguish the open polar axis edges ($\{V = 0, U > 0\}$) from the open horizon edges ($\{U = 0, V > 0\}$) and corners ($\{U = V = 0\}$). Hence $\overline{\hat\Upsilon}$ maps $\mathcal{A}_\pm \cap D$ onto a target open polar axis edge $\mathcal{A}_{\mathrm{tar}, \pm} \cap D_{\mathrm{tar}}$ as an $h$-arclength isometry $s \mapsto \sigma s + \tilde{s}_0$ ($\sigma \in \{+1, -1\}$), preserves the distance $r_\perp$ to the axis, and sends every short minimizing unit-speed $h$-normal geodesic segment $r_\perp \in [0, \varepsilon) \mapsto (s, r_\perp)$ onto the corresponding minimizing unit-speed $h_{\mathrm{tar}}$-normal geodesic segment $r_\perp \in [0, \varepsilon) \mapsto (\sigma s + \tilde{s}_0, r_\perp)$. In the corresponding smooth Fermi normal chart $(\tau_{\mathrm{tar}}, \tilde{s}, \tilde{y}^1, \tilde{y}^2) = (\tau_{\mathrm{tar}}, \tilde{s}, r_\perp\cos\varphi_{\mathrm{tar}}, r_\perp\sin\varphi_{\mathrm{tar}})$ around $\overline{\hat\Upsilon}(p)$, \eqref{eq:axis-equivariance-coords} gives the exact coordinate formula on $r_\perp > 0$:
\[
    \bar\Upsilon(\tau, s, y^1, y^2) = \Bigl(s_0 \tau + c_0,\; \sigma s + \tilde{s}_0,\; R_{-B\tau + \varphi_0}(y^1, y^2)\Bigr),
\]
where $R_\alpha \in \mathrm{SO}(2)$ is the rotation matrix by angle $\alpha$. This expression is manifestly $C^\infty$ across $\{y^1 = y^2 = 0\}$, and the exact same argument applies to $\bar\Upsilon^{-1}$. Therefore $\bar\Upsilon$ extends uniquely to a global $C^\infty$ $(t, \varphi)$-equivariant isometry $(D, g) \xrightarrow{\sim} (D_{\mathrm{tar}}, g_{\mathrm{tar}})$ on all of $D$.
\end{proof}

\begin{remark}[Collapse to pure rotating subextremal Kerr--de Sitter under Hypothesis~3]
\label{rem:kerr-nariai-exclusion-link}
Theorem~\ref{thm:classification-complete} yields the sharp rotating Kerr--de Sitter / rotating Kerr--Nariai dichotomy whenever global $Z$, circularity, $W > 0$ on $D \setminus \mathcal{A}$, and $X < 0$ on $\mathcal{A} \cap D$ hold (and is invoked verbatim in this form in the real-analytic corollary of Section~\ref{sec:real-analytic}). Under the full smooth hypotheses of Theorem~\ref{thm:main}, Theorem~\ref{thm:exclude-kerr-nariai} in Section~\ref{sec:nonvacuity-kerr-nariai} proves that Hypothesis~3 ($\theta_+^{\mathrm{in}} < 0$ or $\theta_-^{\mathrm{in}} < 0$ on a compact smooth embedded $2$-surface $S_{\mathcal{T}}$ separating a smooth spacelike Cauchy hypersurface $\Sigma_0$) unconditionally rules out every rotating Kerr--Nariai exterior ($A_b = A_c$), thereby sharpening Theorem~\ref{thm:classification-complete} to pure rotating subextremal Boyer--Lindquist Kerr--de Sitter uniqueness.
\end{remark}

\section{Converse for Rotating Kerr--de Sitter and Exclusion of Kerr--Nariai}
\label{sec:nonvacuity-kerr-nariai}

We now establish two sharp structural results governing the exact model families of \cite[Definitions~1.2--1.3]{Hex27}:
\begin{enumerate}
\item[\textup{(i)}] Every rotating subextremal Boyer--Lindquist Kerr--de Sitter exterior ($0 < r_m < r_b < r_c$, $a \neq 0$) in its canonical cosmological-observer frame $T_c = \partial_t + \Omega_c \partial_\varphi$ satisfies every hypothesis of Theorem~\ref{thm:main} (Theorem~\ref{thm:nonvacuity-kds}).
\item[\textup{(ii)}] Conversely, \emph{no} rotating or static Kerr--Nariai exterior ($s_p \ge 0$) admits any compact smooth embedded two-sided $2$-surface $S$ separating a smooth spacelike Cauchy hypersurface $C \subset D_{\mathrm{KN}}(Q)$ with strictly negative future (or past) inward null expansion (Theorem~\ref{thm:exclude-kerr-nariai}), even though rotating Kerr--Nariai ($s_p > 0$) satisfies every remaining hypothesis including Condition~(E), Hypothesis~4, and $D = I^+(U_c) \cap I^-(U_c)$ (Proposition~\ref{prop:kerr-nariai-sharpness}).
\end{enumerate}
In particular, Theorem~\ref{thm:exclude-kerr-nariai} rules out the equal-area branch $A_b = A_c$ of \cite[Theorem~1.5]{Hex27} unconditionally under Hypothesis~3, so Parts~1 and~2 of Theorem~\ref{thm:main} yield an exact equivalence characterizing the entire rotating subextremal Kerr--de Sitter family.

\subsection{Converse: verification for all rotating subextremal Kerr--de Sitter exteriors}

Recall from \cite[Definition~1.2]{Hex27} that a rotating subextremal Boyer--Lindquist Kerr--de Sitter parameter tuple $P = (\Lambda, M, a, r_m, r_b, r_c) \in \mathcal{M}_{\mathrm{KdS}}$ with $a \neq 0$ has $\Lambda > 0$, $M > 0$, and three distinct positive roots $0 < r_m < r_b < r_c$ of the quartic
\begin{equation}\label{eq:kds-delta-r}
\Delta_r(r) := (r^2 + a^2)\!\left(1 - \frac{\Lambda}{3} r^2\right) - 2Mr
= \frac{\Lambda}{3}(r - r_m)(r - r_b)(r_c - r)(r + r_-),
\end{equation}
where $r_- := r_m + r_b + r_c > 0$ (since the $r^3$ coefficient of $\Delta_r$ vanishes; evaluating at $r = 0$ gives $\frac{\Lambda}{3} r_m r_b r_c r_- = a^2 > 0$, forcing $r_m > 0$ automatically whenever $a \neq 0$). In particular, $\Delta_r(r) > 0$ on $(r_b, r_c)$, $\Delta_r'(r_b) > 0$, and $\Delta_r'(r_c) < 0$. Setting $\Xi := 1 + \frac{\Lambda}{3} a^2 > 1$, $\Sigma := r^2 + a^2 u^2 > 0$, $\Delta_u := 1 + \frac{\Lambda}{3} a^2 u^2 \ge 1$, and
\begin{equation}\label{eq:kds-A-def}
A := (r^2 + a^2)^2 \Delta_u - a^2(1 - u^2)\Delta_r,
\end{equation}
the exterior metric on $\Omega_{\mathrm{KdS}}(P) = \mathbb{R}_t \times (\mathbb{R}_\varphi / 2\pi\mathbb{Z}) \times (r_b, r_c)_r \times (-1, 1)_u$ (extended smoothly across the polar axes $u = \pm 1$ to $D_{\mathrm{KdS}}(P) \cong \mathbb{R}_t \times (r_b, r_c) \times S^2$) is
\begin{equation}\label{eq:kds-metric}
g_{\mathrm{KdS}}(P) = -U_P^2\,dt^2 + V_P^2(d\varphi - \omega_P\,dt)^2 + \frac{\Sigma}{\Delta_r}\,dr^2 + \frac{\Sigma}{(1 - u^2)\Delta_u}\,du^2,
\end{equation}
with
\[
U_P^2 := \frac{\Delta_r \Delta_u \Sigma}{\Xi^2 A},
\qquad
V_P^2 := \frac{(1 - u^2)A}{\Xi^2 \Sigma},
\qquad
\omega_P := \frac{a\bigl(\frac{\Lambda}{3}(r^2 + a^2)\Sigma + 2Mr\bigr)}{A}.
\]
Note the exact algebraic identity
\begin{equation}\label{eq:kds-omega-identity}
(r^2 + a^2)\Delta_u - \Delta_r
= (r^2 + a^2)\!\left(\frac{\Lambda}{3}a^2 u^2 + \frac{\Lambda}{3}r^2\right) + 2Mr
= \frac{\Lambda}{3}(r^2 + a^2)\Sigma + 2Mr > 0.
\end{equation}
Substituting $\Delta_r = (r^2 + a^2)\Delta_u - \bigl(\frac{\Lambda}{3}(r^2 + a^2)\Sigma + 2Mr\bigr)$ into~\eqref{eq:kds-A-def} immediately yields
\begin{equation}\label{eq:kds-A-pos}
A = (r^2 + a^2)\Delta_u \Sigma + a^2(1 - u^2)\!\left(\frac{\Lambda}{3}(r^2 + a^2)\Sigma + 2Mr\right) > 0
\end{equation}
on $[r_b, r_c] \times [-1, 1]$, and $\omega_P = a\bigl((r^2 + a^2)\Delta_u - \Delta_r\bigr)/A$. Evaluating at $r = r_c$ and $r = r_b$ (where $\Delta_r = 0$ and $A = (r^2+a^2)^2 \Delta_u$) gives the constant horizon angular velocities
\[
\Omega_c := \omega_P(r_c, u) = \frac{a}{r_c^2 + a^2},
\qquad
\Omega_b := \omega_P(r_b, u) = \frac{a}{r_b^2 + a^2},
\]
which satisfy $\Omega_b \neq \Omega_c$ since $a \neq 0$ and $0 < r_b < r_c$.

\begin{theorem}[Converse for rotating subextremal Kerr--de Sitter exteriors]
\label{thm:nonvacuity-kds}
Let $P = (\Lambda, M, a,\allowbreak r_m, r_b, r_c) \in \mathcal{M}_{\mathrm{KdS}}$ be any rotating subextremal Kerr--de Sitter parameter tuple ($a \neq 0$). Equipped with the cosmological-observer stationary Killing vector field
\[
T_c := \partial_t + \Omega_c \partial_\varphi,
\]
the exterior $(D_{\mathrm{KdS}}(P), g_{\mathrm{KdS}}(P))$ satisfies every standing assumption and all four hypotheses of Theorem~\ref{thm:main}.
\end{theorem}

\begin{proof}
We verify each requirement in turn.

\medskip\noindent\textbf{Step 1: Smoothness across axes, non-degenerate bifurcate horizons, and Hypothesis~1.}
At the poles $u = \pm 1$, we have $\Delta_u(\pm 1) = \Xi$ and $A(r, \pm 1) = (r^2 + a^2)^2 \Xi$, so
\[
\frac{V_P^2}{1 - u^2}\Big|_{u = \pm 1} = \frac{A(r, \pm 1)}{\Xi^2 \Sigma(r, \pm 1)} = \frac{r^2 + a^2}{\Xi}
= \frac{\Sigma(r, \pm 1)}{\Delta_u(\pm 1)},
\]
showing that $g_{\mathrm{KdS}}(P)$ extends smoothly without conical singularities across the polar axes $\mathcal{A}_\pm = \{u = \pm 1\}$ on $D_{\mathrm{KdS}}(P) \cong \mathbb{R}_t \times (r_b, r_c) \times S^2$, where it solves $\operatorname{Ric}(g_{\mathrm{KdS}}) = \Lambda g_{\mathrm{KdS}}$ by \cite[Proposition~2.2]{Hex27}.

Near $r = r_b$, define the corotating angle $\varphi_b := \varphi - \Omega_b t$, the tortoise coordinate $r_*(r)$ via $dr_*/dr = \Xi(r^2 + a^2)/\Delta_r(r)$, and the surface gravity $\kappa_b := \Delta_r'(r_b)/\bigl(2\Xi(r_b^2 + a^2)\bigr) > 0$. Setting $U_b := -e^{-\kappa_b(t - r_*)}$ and $V_b := e^{\kappa_b(t + r_*)}$, we have $U_b V_b = -e^{2\kappa_b r_*}$, which is a smooth function of $r$ vanishing simply at $r = r_b$, and $dU_b\,dV_b = -\kappa_b^2 e^{2\kappa_b r_*}(-dt^2 + dr_*^2)$. Using the exact identity $\frac{\Delta_u}{A} - \frac{1}{(r^2 + a^2)^2} = \frac{a^2(1 - u^2)\Delta_r}{A(r^2 + a^2)^2}$ from~\eqref{eq:kds-A-def}, the $(t, r)$ block decomposes identically as
\begin{align*}
-U_P^2\,dt^2 + \frac{\Sigma}{\Delta_r}\,dr^2
&= \frac{\Sigma \Delta_r}{\Xi^2(r^2 + a^2)^2}\bigl(-dt^2 + dr_*^2\bigr)
 - \frac{\Sigma a^2(1 - u^2)\Delta_r^2}{\Xi^2 A(r^2 + a^2)^2}\,dt^2 \\
&= -\frac{\Sigma \Delta_r}{\Xi^2(r^2 + a^2)^2 \kappa_b^2 e^{2\kappa_b r_*}}\,dU_b\,dV_b
 - \frac{\Sigma a^2(1 - u^2)\Delta_r^2}{\Xi^2 A(r^2 + a^2)^2}\,dt^2.
\end{align*}
Since $\Delta_r = O(r - r_b) = O(U_b V_b)$ and $dt = \frac{1}{2\kappa_b}(V_b^{-1} dV_b - U_b^{-1} dU_b) = \frac{U_b\,dV_b - V_b\,dU_b}{2\kappa_b U_b V_b}$, both the error term $\Delta_r^2\,dt^2 = \bigl(\frac{\Delta_r}{2\kappa_b U_b V_b}\bigr)^2(U_b\,dV_b - V_b\,dU_b)^2$ and the corotating shift $(\Omega_b - \omega_P)\,dt = \frac{\Omega_b - \omega_P}{2\kappa_b U_b V_b}(U_b\,dV_b - V_b\,dU_b)$ in $d\varphi - \omega_P\,dt = d\varphi_b + (\Omega_b - \omega_P)\,dt$ are smooth across $\{U_b = V_b = 0\}$, while the leading coefficient $-\frac{\Sigma \Delta_r}{\Xi^2(r^2 + a^2)^2 \kappa_b^2 e^{2\kappa_b r_*}}$ is smooth and strictly negative across $\{U_b = V_b = 0\}$. Hence $g_{\mathrm{KdS}}(P)$ extends smoothly across the non-degenerate bifurcate Killing horizon $\mathcal{H}_b^\pm$ with bifurcation sphere $B_b = \{U_b = V_b = 0\} \cong S^2$ and Hawking generator $K_b := \partial_t|_{\varphi_b} = \partial_t + \Omega_b \partial_\varphi = \kappa_b(V_b \partial_{V_b} - U_b \partial_{U_b})$ vanishing on $B_b$. Thus
\[
T_c|_{B_b} = \bigl(K_b + (\Omega_c - \Omega_b)\partial_\varphi\bigr)\big|_{B_b} = (\Omega_c - \Omega_b)\partial_\varphi \not\equiv 0.
\]
By the identical exact decomposition near $r = r_c$ with $\varphi_c := \varphi - \Omega_c t$, $\kappa_c := -\Delta_r'(r_c)/\bigl(2\Xi(r_c^2 + a^2)\bigr) > 0$, $U_c := e^{\kappa_c(t - r_*)}$, and $V_c := -e^{-\kappa_c(t + r_*)}$ (with $U_c V_c = -e^{-2\kappa_c r_*}$ and the same smooth error term $-\frac{\Sigma a^2(1 - u^2)\Delta_r^2}{\Xi^2 A(r^2 + a^2)^2}\,dt^2$), the metric extends smoothly across the non-degenerate bifurcate Killing horizon $\mathcal{H}_c^\pm$ with bifurcation sphere $B_c = \{U_c = V_c = 0\} \cong S^2$, and $T_c = \partial_t|_{\varphi_c} = \kappa_c(U_c \partial_{U_c} - V_c \partial_{V_c})$ satisfies $T_c|_{B_c} \equiv 0$. This verifies Hypothesis~1. Moreover, the slice $\Sigma_0 := \{t = 0\}$ coincides with $\{U_b + V_b = 0\}$ near $B_b$ and $\{U_c + V_c = 0\}$ near $B_c$, extending smoothly to the compact manifold with boundary $\overline{\Sigma}_0 \cong [0, 1] \times S^2$, $\partial\overline{\Sigma}_0 = B_b \sqcup B_c$.

\medskip\noindent\textbf{Step 2: Stationary splitting and global hyperbolicity.}
From~\eqref{eq:kds-metric}, the inverse metric has $g^{tt} = -U_P^{-2} < 0$ everywhere on $D_{\mathrm{KdS}}(P)$, so $t$ is a global smooth time function whose level sets $\Sigma_t$ are spacelike, and $T_c(t) = 1$, giving the smooth stationary splitting $D_{\mathrm{KdS}}(P) \simeq \mathbb{R}_t \times \Sigma_0$ with $T_c = \partial_t|_{\varphi_c}$ complete. By~\eqref{eq:kds-A-pos},
\[
\frac{(r^2 + a^2)^2 \Delta_u}{A} \le \frac{r^2 + a^2}{\Sigma} \le \frac{r_c^2 + a^2}{r_b^2} =: C_0^2 < \infty
\qquad \text{on } (r_b, r_c) \times [-1, 1].
\]
Along any causal curve $\gamma(s)$ in $D_{\mathrm{KdS}}(P)$, dropping the nonnegative $V_P^2$ and $du^2$ terms in $g(\dot\gamma, \dot\gamma) \le 0$ gives $\frac{\Sigma}{\Delta_r}\dot r^2 \le U_P^2 \dot t^2$, whence
\[
\left|\frac{dr_*}{dt}\right| = \frac{\Xi(r^2 + a^2)}{\Delta_r}\left|\frac{dr}{dt}\right|
\le \frac{\Xi(r^2 + a^2)}{\sqrt{\Delta_r \Sigma}}\,U_P
= \frac{(r^2 + a^2)\sqrt{\Delta_u}}{\sqrt{A}} \le C_0.
\]
Since $r_*(r) \to -\infty$ as $r \to r_b^+$ and $r_*(r) \to +\infty$ as $r \to r_c^-$, no causal curve can reach $r_b$ or $r_c$ in finite coordinate time $t$. Because $t$ is strictly monotone along causal curves and every inextendible causal curve must leave every compact subset of $D_{\mathrm{KdS}}(P)$, the coordinate $t$ ranges over all of $\mathbb{R}$ along every inextendible causal curve. Hence every inextendible causal curve meets $\Sigma_0 = \{t = 0\}$ exactly once, proving global hyperbolicity.

\medskip\noindent\textbf{Step 3: Exact formula for $X_c$ and global Condition~(E) (Hypothesis~2).}
Set $X_c := g_{\mathrm{KdS}}(T_c, T_c) = -U_P^2 + V_P^2(\Omega_c - \omega_P)^2$. Using~\eqref{eq:kds-A-def} and~\eqref{eq:kds-omega-identity},
\begin{align*}
\Omega_c - \omega_P
&= \frac{a\bigl[A - (r_c^2 + a^2)\bigl((r^2 + a^2)\Delta_u - \Delta_r\bigr)\bigr]}{(r_c^2 + a^2)A} \\
&= \frac{a\bigl[-(r^2 + a^2)(r_c^2 - r^2)\Delta_u + (r_c^2 + a^2 u^2)\Delta_r\bigr]}{(r_c^2 + a^2)A}.
\end{align*}
Hence
\begin{align*}
&\Xi^2 \Sigma (r_c^2 + a^2)^2 A\, X_c \\
&\quad = -\Delta_r \Delta_u \Sigma^2 (r_c^2 + a^2)^2
  + a^2(1 - u^2)\bigl[-(r^2 + a^2)(r_c^2 - r^2)\Delta_u + (r_c^2 + a^2 u^2)\Delta_r\bigr]^2.
\end{align*}
Put $P_1 := (r_c^2 + a^2)\Sigma$ and $P_2 := (r^2 + a^2)(r_c^2 + a^2 u^2)$. Direct expansion gives the polynomial identity
\[
P_2 - P_1 = a^2(1 - u^2)(r_c^2 - r^2),
\]
so the coefficient of $\Delta_r \Delta_u$ in the expansion above simplifies to
\[
-P_1^2 - 2 P_2(P_2 - P_1) = -(P_2 - P_1)^2 - P_2^2
= -a^4(1 - u^2)^2(r_c^2 - r^2)^2 - (r^2 + a^2)^2(r_c^2 + a^2 u^2)^2.
\]
Grouping the $\Delta_u^2$, $\Delta_r \Delta_u$, and $\Delta_r^2$ terms therefore factors $A = (r^2 + a^2)^2 \Delta_u - a^2(1 - u^2)\Delta_r$ out cleanly:
\[
\Xi^2 \Sigma (r_c^2 + a^2)^2 A\, X_c
= A \cdot \bigl[a^2(1 - u^2)(r_c^2 - r^2)^2 \Delta_u - (r_c^2 + a^2 u^2)^2 \Delta_r\bigr].
\]
Dividing by $A > 0$ yields the exact separated factorization on $(r_b, r_c) \times [-1, 1]$:
\begin{equation}\label{eq:kds-Xc-factor}
X_c(r, u) = \frac{(r_c^2 + a^2 u^2)^2 (r_c^2 - r^2)^2}{\Xi^2 \Sigma (r_c^2 + a^2)^2}\,\bigl(\Phi(u) - \Psi(r)\bigr),
\end{equation}
where
\[
\Phi(u) := \frac{a^2 \Delta_u(u)(1 - u^2)}{(r_c^2 + a^2 u^2)^2} \ge 0,
\qquad
\Psi(r) := \frac{\Delta_r(r)}{(r_c^2 - r^2)^2}
= \frac{\Lambda}{3}\,\frac{(r - r_m)(r - r_b)(r + r_-)}{(r_c - r)(r + r_c)^2} > 0.
\]
Taking the logarithmic derivative of $\Psi$ on $(r_b, r_c)$ gives
\begin{equation}\label{eq:kds-Psi-deriv}
\frac{\Psi'(r)}{\Psi(r)}
= \left(\frac{1}{r - r_m} - \frac{1}{r + r_c}\right)
+ \left(\frac{1}{r - r_b} - \frac{1}{r + r_c}\right)
+ \frac{1}{r_c - r} + \frac{1}{r + r_-} > 0,
\end{equation}
since $0 < r_m < r_b < r < r_c$ implies $0 < r - r_m < r + r_c$ and $0 < r - r_b < r + r_c$, while $r_c - r > 0$ and $r + r_- > 0$. Thus $\Psi'(r) > 0$ strictly everywhere on $(r_b, r_c)$.

At any point $(r, u) \in \{X_c = 0\} \cap D_{\mathrm{KdS}}(P)$, we have $\Phi(u) - \Psi(r) = 0$, so differentiating~\eqref{eq:kds-Xc-factor} gives
\[
\partial_r X_c(r, u) = -\frac{(r_c^2 + a^2 u^2)^2 (r_c^2 - r^2)^2}{\Xi^2 \Sigma (r_c^2 + a^2)^2}\,\Psi'(r) < 0.
\]
Because $g^{rr} = \Delta_r/\Sigma > 0$ and $g^{uu} = (1 - u^2)\Delta_u/\Sigma \ge 0$, it follows that
\[
g_{\mathrm{KdS}}^{-1}(dX_c, dX_c) = g^{rr}(\partial_r X_c)^2 + g^{uu}(\partial_u X_c)^2
\ge \frac{\Delta_r}{\Sigma}(\partial_r X_c)^2 > 0
\]
everywhere on $\{X_c = 0\} \cap D_{\mathrm{KdS}}(P)$, establishing Hypothesis~2 (Condition~(E)).

\medskip\noindent\textbf{Step 4: Separating inner-trapped stationary cylinder $\mathcal{T}$ (Hypothesis~3).}
As $r \to r_c^-$, $\Psi(r) \sim \frac{-\Delta_r'(r_c)}{4 r_c^2 (r_c - r)} \to +\infty$, whereas $\Phi(u)$ is uniformly bounded on $[-1, 1]$. Hence there exists $\varepsilon_1 \in (0, r_c - r_b)$ such that $\Psi(r) > \max_{u \in [-1,1]} \Phi(u)$ for all $r \in (r_c - \varepsilon_1, r_c)$. For any $r_0 \in (r_c - \varepsilon_1, r_c)$, the smooth $T_c$-invariant timelike cylinder $\mathcal{T} := \{r = r_0\} = \mathbb{R}_t \times S_{0, r_0}$ separates $B_b$ from $B_c$ and lies entirely inside $\{X_c < 0\}$.

Consider the compact spacelike cross-section $S_{t_0, r_0} := \{t = t_0, r = r_0\} \cong S^2$. Its induced metric is $q = V_P^2\,d\varphi^2 + \frac{\Sigma}{(1 - u^2)\Delta_u}\,du^2$, whose area density simplifies with exact cancellation of $\Sigma$ and $1 - u^2$:
\[
\sqrt{\det q} = V_P \sqrt{\frac{\Sigma}{(1 - u^2)\Delta_u}} = \frac{\sqrt{A}}{\Xi\sqrt{\Delta_u}}.
\]
The normal bundle $(TS_{t_0, r_0})^\perp$ is spanned by the future-directed unit timelike normal $e_0 := U_P^{-1}(\partial_t + \omega_P \partial_\varphi)$ and the outward (toward $B_c$) unit spacelike normal $\nu := \sqrt{\Delta_r/\Sigma}\,\partial_r$. Because $\partial_t$ and $\partial_\varphi$ are Killing fields, $g(\partial_t + \omega_P \partial_\varphi, Y) = 0$ for all $Y \in TS_{t_0, r_0}$, $\partial_\varphi \omega_P = 0$, and $g(\partial_\varphi, \partial_u) = 0$, both diagonal components $g(\nabla_{\partial_\varphi} e_0, \partial_\varphi)$ and $g(\nabla_{\partial_u} e_0, \partial_u)$ vanish identically on $S_{t_0, r_0} \setminus \mathcal{A}$, so $\operatorname{tr}_q g(\nabla_\cdot e_0, \cdot) = 0$ identically on $S_{t_0, r_0}$. Meanwhile,
\[
\operatorname{tr}_q g(\nabla_\cdot \nu, \cdot)
= \frac{1}{2}\operatorname{tr}_q(\mathcal{L}_\nu g)
= \sqrt{\frac{\Delta_r}{\Sigma}}\,\frac{\partial_r \sqrt{\det q}}{\sqrt{\det q}}
= \frac{1}{2}\sqrt{\frac{\Delta_r}{\Sigma}}\,\frac{\partial_r A}{A}.
\]
Hence the future-directed and past-directed inward null normals $\ell_\pm^{\mathrm{in}} := \pm e_0 - \nu$ have identical expansions on $S_{t_0, r_0} \setminus \mathcal{A}$ (and by smoothness, everywhere on $S_{t_0, r_0}$ including the poles $u = \pm 1$):
\begin{equation}\label{eq:kds-theta-in}
\theta_+^{\mathrm{in}}(S_{t_0, r_0}) = \theta_-^{\mathrm{in}}(S_{t_0, r_0})
= -\frac{1}{2}\sqrt{\frac{\Delta_r(r_0)}{\Sigma(r_0, u)}}\,\frac{\partial_r A(r_0, u)}{A(r_0, u)}.
\end{equation}
Differentiating~\eqref{eq:kds-A-def} at $r = r_c$ and using $\Delta_u \ge 1$ and $\Delta_r'(r_c) < 0$ gives
\[
\partial_r A(r_c, u) = 4 r_c (r_c^2 + a^2)\Delta_u + a^2(1 - u^2)\bigl(-\Delta_r'(r_c)\bigr)
\ge 4 r_c(r_c^2 + a^2) > 0
\qquad \forall u \in [-1, 1].
\]
By continuity and compactness of $[-1, 1]$, there exists $\varepsilon_2 \in (0, \varepsilon_1]$ such that for any $r_0 \in (r_c - \varepsilon_2, r_c)$, $\partial_r A(r_0, u) > 0$ for all $u \in [-1, 1]$, whence $\theta_+^{\mathrm{in}}(S_{t_0, r_0}) = \theta_-^{\mathrm{in}}(S_{t_0, r_0}) < 0$ everywhere on $S_{t_0, r_0}$.

Finally, to verify $D_{\mathrm{KdS}}(P) = I^+(\mathcal{T}) \cap I^-(\mathcal{T})$, let $p = (t_1, \varphi_1, r_1, u_1) \in D_{\mathrm{KdS}}(P)$. If $r_1 = r_0$, moving slightly forward and backward along the timelike $T_c$-orbit inside $\mathcal{T}$ places $p \in I^+(\mathcal{T}) \cap I^-(\mathcal{T})$. If $r_1 \neq r_0$, consider the curve $\gamma(r) = (t(r), \varphi(r), r, u_1)$ with constant $u = u_1$ and (for $|u_1| < 1$) $\varphi'(r) = \omega_P(r, u_1) t'(r)$, choosing
\[
t'(r) = \pm \frac{2\Xi\sqrt{A(r, u_1)}}{\Delta_r(r)\sqrt{\Delta_u(u_1)}}
\]
(if $u_1 = \pm 1$, the curve stays on the polar axis $\mathcal{A}_\pm$, where $V_P = 0$ and the same $t'(r)$ applies). Then $g_{\mathrm{KdS}}(\gamma'(r), \gamma'(r)) = -U_P^2 t'(r)^2 + \frac{\Sigma}{\Delta_r} = -\frac{3\Sigma}{\Delta_r} < 0$, so $\gamma$ is strictly timelike, and the coordinate-time elapsed between $r_0$ and $r_1$ is finite because $\Delta_r(r)$ is bounded away from $0$ on the compact interval between $r_0$ and $r_1$. Taking both signs connects $p$ to $\mathcal{T}$ by both past-directed and future-directed timelike curves, giving $p \in I^+(\mathcal{T}) \cap I^-(\mathcal{T})$. Thus Hypothesis~3 holds in full.

\medskip\noindent\textbf{Step 5: No trapped zero-energy null geodesics in $\overline{E}$ (Hypothesis~4).}
Let $\gamma : (s_-, s_+) \to D_{\mathrm{KdS}}(P)$ be any nonconstant maximally extended $T_c$-orthogonal $g_{\mathrm{KdS}}$-null geodesic. At the polar axes $\mathcal{A}_\pm = \{u = \pm 1\}$,~\eqref{eq:kds-Xc-factor} gives $\Phi(\pm 1) = 0$ and $\Psi(r) > 0$, hence
\[
X_c(r, \pm 1) = -\frac{\Delta_r(r)}{\Xi^2(r^2 + a^2)} < 0
\qquad \forall\, r \in (r_b, r_c).
\]
Thus $T_c$ is strictly timelike everywhere on $\mathcal{A}_\pm$, so no nonconstant $T_c$-orthogonal null geodesic can ever meet $\mathcal{A}_\pm$; $\gamma$ remains wholly inside $D_{\mathrm{KdS}}(P) \setminus \mathcal{A}$, where Boyer--Lindquist coordinates $(t, \varphi, r, u)$ with $u \in (-1, 1)$ are everywhere smooth and regular. Denote the canonical momenta by $p_\mu := g_{\mu\nu}\dot\gamma^\nu$. Then $p_t = g(\dot\gamma, \partial_t)$ and $p_\varphi = g(\dot\gamma, \partial_\varphi) =: L$ are constant along $\gamma$, and $T_c$-orthogonality $g(\dot\gamma, T_c) = 0$ gives $p_t = -\Omega_c L = -\frac{a}{r_c^2 + a^2} L$. If $L = 0$, then $p_t = p_\varphi = 0$, so $\dot\gamma$ is orthogonal to the timelike plane $\operatorname{span}\{\partial_t, \partial_\varphi\}$ on $D_{\mathrm{KdS}}(P) \setminus \mathcal{A}$, forcing $\dot\gamma$ to be spacelike or zero, a contradiction. Hence $L \neq 0$.

From~\eqref{eq:kds-metric} and~\eqref{eq:kds-A-def}--\eqref{eq:kds-omega-identity}, the affine geodesic Hamiltonian $\mathcal{H}_{\mathrm{null}} := \frac{1}{2} g_{\mathrm{KdS}}^{-1}(p, p)$ on $T^*(D_{\mathrm{KdS}}(P) \setminus \mathcal{A})$ separates identically as
\[
\mathcal{H}_{\mathrm{null}}
= \frac{1}{2\Sigma(r, u)}\left[\Delta_r(r)\, p_r^2
  - \frac{\Xi^2\bigl((r^2 + a^2)p_t + a p_\varphi\bigr)^2}{\Delta_r(r)}
  + \mathcal{K}(u, p_u, p_t, p_\varphi)\right],
\]
where
\[
\mathcal{K}(u, p_u, p_t, p_\varphi)
:= (1 - u^2)\Delta_u(u)\, p_u^2
+ \frac{\Xi^2\bigl(a(1 - u^2)p_t + p_\varphi\bigr)^2}{(1 - u^2)\Delta_u(u)}.
\]
Writing $\mathcal{H}_{\mathrm{null}} = (2\Sigma)^{-1} F$, the bracket $\{\mathcal{K}, F\}$ vanishes identically because $\mathcal{K}$ depends only on $(u, p_u, p_t, p_\varphi)$ and $F - \mathcal{K}$ depends only on $(r, p_r, p_t, p_\varphi)$; hence
\[
\{\mathcal{K}, \mathcal{H}_{\mathrm{null}}\}
= \bigl\{\mathcal{K}, (2\Sigma)^{-1}\bigr\} F + (2\Sigma)^{-1}\{\mathcal{K}, F\}
= 2\Sigma\,\bigl\{\mathcal{K}, (2\Sigma)^{-1}\bigr\}\,\mathcal{H}_{\mathrm{null}} = 0
\]
on the null shell $\{\mathcal{H}_{\mathrm{null}} = 0\}$. Therefore $\mathcal{K}$ is constant along $\gamma$. Substituting $p_t = -\Omega_c L$ and $p_\varphi = L \neq 0$ gives $(r^2 + a^2)p_t + a p_\varphi = \Omega_c(r_c^2 - r^2) L$ and $a(1 - u^2)p_t + p_\varphi = \frac{r_c^2 + a^2 u^2}{r_c^2 + a^2} L$; recalling $\Psi(r) := \Delta_r(r)/(r_c^2 - r^2)^2 > 0$ from Step~3, along $\gamma$ we have
\[
\Delta_r(r)\, p_r^2 = R_0(r),
\qquad
R_0(r) := \frac{\Xi^2 \Omega_c^2 L^2}{\Psi(r)} - \mathcal{K},
\]
with constant
\[
\mathcal{K} = (1 - u^2)\Delta_u(u)\, p_u^2
+ \frac{\Xi^2(r_c^2 + a^2 u^2)^2}{(r_c^2 + a^2)^2(1 - u^2)\Delta_u(u)}\, L^2
\ge \frac{\Xi r_c^4}{(r_c^2 + a^2)^2}\, L^2 > 0.
\]
By~\eqref{eq:kds-Psi-deriv}, $\Psi'(r) > 0$ everywhere on $(r_b, r_c)$, so
\[
R_0'(r) = -\Xi^2 \Omega_c^2 L^2\,\frac{\Psi'(r)}{\Psi(r)^2} < 0
\qquad \forall\, r \in (r_b, r_c),
\]
with $\lim_{r \to r_b^+} R_0(r) = +\infty$ and $\lim_{r \to r_c^-} R_0(r) = -\mathcal{K} < 0$. Hence $R_0$ has a unique simple root $r_{\max} \in (r_b, r_c)$, with $R_0 > 0$ on $(r_b, r_{\max})$ and $R_0 < 0$ on $(r_{\max}, r_c)$. Hamilton's equations on the null shell $\{F = 0\}$ give
\[
\dot{r} = \frac{\partial\mathcal{H}_{\mathrm{null}}}{\partial p_r} = \frac{\Delta_r(r)}{\Sigma(r, u)}\, p_r,
\qquad
\dot{p}_r = -\frac{\partial\mathcal{H}_{\mathrm{null}}}{\partial r} = -\frac{1}{2\Sigma(r, u)}\bigl(\Delta_r'(r)\, p_r^2 - R_0'(r)\bigr),
\]
where the $\partial_r((2\Sigma)^{-1})$ term multiplies $F = 0$ and drops out identically. At any radial turning point $\dot{r}(s_0) = 0$ (equivalently $p_r(s_0) = 0$, which forces $r(s_0) = r_{\max}$), we obtain directly
\[
\dot{p}_r(s_0) = \frac{R_0'(r_{\max})}{2\Sigma(r_{\max}, u(s_0))} < 0
\quad \Longrightarrow \quad
\ddot{r}(s_0) = \frac{\Delta_r(r_{\max})}{\Sigma(r_{\max}, u(s_0))}\,\dot{p}_r(s_0)
= \frac{\Delta_r(r_{\max})\, R_0'(r_{\max})}{2\Sigma(r_{\max}, u(s_0))^2} < 0.
\]
Now fix any compact radial band $[r_1, r_2] \subset (r_b, r_c)$ (enlarging $r_2 \in (r_b, r_c)$ without loss of generality so $r_2 \ge r_{\max}$). Because $L \neq 0$, the angular barrier term in $\mathcal{K}$ forces $1 - u^2 \ge \frac{\Xi^2 r_c^4 L^2}{(r_c^2 + a^2)^2 \mathcal{K}\max_{[-1,1]}\Delta_u} =: \varepsilon_u > 0$, keeping $u$ strictly bounded away from $\pm 1$. On the compact box $[r_1, r_2] \times [-\sqrt{1 - \varepsilon_u}, \sqrt{1 - \varepsilon_u}] \subset (r_b, r_c) \times (-1, 1)$, the separated equations bound all momenta $|p_r|, |p_u|, |p_t|, |p_\varphi|$ and hence all coordinate velocities $|\dot{t}|, |\dot{\varphi}|, |\dot{r}|, |\dot{u}|$ uniformly; thus the maximally extended geodesic $\gamma$ cannot terminate at a finite affine endpoint while remaining in $[r_1, r_2]$. Starting at any $s_1$ with $r(s_1) \in [r_1, r_2]$, if $\dot{r}(s_1) > 0$, then $\dot{r} = \Sigma^{-1}\sqrt{\Delta_r R_0} \ge c_1\sqrt{r_{\max} - r}$ drives $r(s)$ to the simple turn $r_{\max}$ in finite future affine time $s_{\mathrm{turn}}$, where (just as when $\dot{r}(s_1) = 0$, so $r(s_1) = r_{\max}$) $\ddot{r} < 0$ sends $\dot{r}$ strictly negative immediately after the turn. Choose a time $s_2$ strictly after the turn with $\dot{r}(s_2) < 0$ (or put $s_2 := s_1$ if $\dot{r}(s_1) < 0$ already). If $r(s_2) \le r_1$, then since $\dot{r}(s_2) < 0$, $r(s)$ drops strictly below $r_1$ immediately (or already has); otherwise $r_1 < r(s_2) < r_{\max}$, and while $r(s) \in [r_1, r(s_2)]$, $\dot{r}$ cannot vanish (since $R_0 > 0$ on $[r_1, r(s_2)]$) and obeys $\dot{r} = -\Sigma^{-1}\sqrt{\Delta_r R_0} \le -c_2 < 0$ with $c_2 := \frac{\min_{[r_1, r(s_2)]}\sqrt{\Delta_r R_0}}{\max_{[r_1, r(s_2)]\times[-1,1]}\Sigma} > 0$, driving $r(s)$ strictly below $r_1$ in finite future affine time. By time-reversal symmetry $s \mapsto -s$, $r(s)$ likewise drops below $r_1$ in finite past affine time. Since every compact subset of $\overline{E} \cap \Sigma_0$ lies in $[r_1, r_2] \times S^2$ for some $r_b < r_1 < r_2 < r_c$, every maximally extended nonconstant $T_c$-orthogonal $g_{\mathrm{KdS}}$-null geodesic exits every compact subset of $\overline{E} \cap \Sigma_0$ in finite future and finite past affine time, proving Hypothesis~4.
\end{proof}

\subsection{Unconditional exclusion of Kerr--Nariai under Hypothesis~3 and sharpness}

We next show that the inner-trapped condition of Hypothesis~3 completely excludes the equal-area Kerr--Nariai family \cite[Definition~1.3]{Hex27}, for any compact two-sided separating $2$-surface $S$ inside any smooth spacelike Cauchy hypersurface $C \subset D_{\mathrm{KN}}(Q)$, with no assumptions of axisymmetry, $t$-constancy, or containment in $\{X_c < 0\}$.

Recall from \cite[Definition~1.3]{Hex27} that for any $Q = (\Lambda, s_p) \in \mathcal{M}_{\mathrm{KN}}$ ($\Lambda > 0$, $s_p \ge 0$, $u_p := s_p^2 < 2\sqrt{3} - 3$), the Kerr--Nariai exterior $D_{\mathrm{KN}}(Q) \cong \mathbb{R}_t \times (0, \pi)_x \times S^2$ carries the metric
\begin{equation}\label{eq:kn-metric}
g_{\mathrm{KN}}(Q) = -U_Q^2\,dt^2 + V_Q^2(d\varphi - \omega_Q\,dt)^2 + \frac{\Sigma_0}{B_N}\,dx^2 + \frac{\Sigma_0}{(1 - u^2)\Delta_u}\,du^2,
\end{equation}
where $B_N = \frac{3 - 6u_p - u_p^2}{3 + u_p} > 0$, $r_0^2 = \frac{3(1 - u_p)}{\Lambda(3 + u_p)}$, $\Xi_N = \frac{3 + 2u_p - u_p^2}{3 + u_p}$, $\Sigma_0(u) = r_0^2(1 + u_p u^2)$, $\Delta_u(u) = \frac{3 + u_p + u_p(1 - u_p)u^2}{3 + u_p}$, and
\[
U_Q(x, u) = \frac{\sin x \sqrt{\Sigma_0(u)}}{\Xi_N r_0^2 (1 + u_p)},
\qquad
V_Q(u) = \frac{\sqrt{1 - u^2}\,r_0^2(1 + u_p)\sqrt{\Delta_u(u)}}{\Xi_N \sqrt{\Sigma_0(u)}},
\qquad
\omega_Q(x) = \Omega_0 \cos x,
\]
with $\Omega_0 := \frac{2 s_p}{r_0^2(1 + u_p)^2 \sqrt{B_N}} \ge 0$. Notice that $\Sigma_0$, $\Delta_u$, and $V_Q$ are all independent of $x$ and $t$, and at $u = \pm 1$ one has $\Delta_u(\pm 1) = \Xi_N$ and $\Sigma_0(\pm 1) = r_0^2(1 + u_p)$, so $V_Q^2/(1 - u^2)|_{u = \pm 1} = \Sigma_0/\Delta_u|_{u = \pm 1}$ and $g_{\mathrm{KN}}(Q)$ is smooth across the polar axes $\mathcal{A}_\pm = \{u = \pm 1\}$.

\begin{theorem}[Unconditional exclusion of Kerr--Nariai under Hypothesis~3]
\label{thm:exclude-kerr-nariai}
Let $Q = (\Lambda, s_p) \in \mathcal{M}_{\mathrm{KN}}$ ($s_p \ge 0$), and let $C \subset D_{\mathrm{KN}}(Q)$ be \emph{any} smooth spacelike Cauchy hypersurface of $(D_{\mathrm{KN}}(Q), g_{\mathrm{KN}}(Q))$ (which has exactly two ends corresponding to $x \to 0^+$ and $x \to \pi^-$). Let $S \subset C$ be \emph{any} compact smooth embedded two-sided $2$-surface separating $C$ into two disjoint open regions $C \setminus S = C_{\mathrm{in}} \sqcup C_{\mathrm{out}}$, with $C_{\mathrm{in}}$ adjacent to the $x \to 0^+$ end and $C_{\mathrm{out}}$ adjacent to the $x \to \pi^-$ end (with no assumption that $C$ or $S$ is constant-$t$, axisymmetric, or contained in $\{X_c < 0\}$). Let $e_0$ denote the future-directed unit timelike normal to $C$ and $\nu_{\mathrm{out}} \in TC$ the unit spacelike normal to $S$ in $C$ pointing from $C_{\mathrm{in}}$ into $C_{\mathrm{out}}$, and define the inward null normals $\ell_+^{\mathrm{in}} := e_0 - \nu_{\mathrm{out}}$ and $\ell_-^{\mathrm{in}} := -e_0 - \nu_{\mathrm{out}}$. Then
\[
\max_{S} \theta_+^{\mathrm{in}}(S) \ge 0
\qquad \text{and} \qquad
\max_{S} \theta_-^{\mathrm{in}}(S) \ge 0.
\]
The same conclusion holds by the exact time-orientation-preserving horizon-swapping isometry $(t, \varphi, x, u) \mapsto (t, -\varphi, \pi - x, u)$ of $D_{\mathrm{KN}}(Q)$ if $C_{\mathrm{in}}$ is instead adjacent to the $x \to \pi^-$ end. Consequently, no Kerr--Nariai exterior satisfies Hypothesis~3 of Theorem~\ref{thm:main}.
\end{theorem}

\begin{proof}
Rescale the time coordinate by setting $\tilde t := \frac{\sqrt{B_N}}{\Xi_N r_0^2(1 + u_p)}\,t$, set $\tilde\Omega_0 := \frac{2 s_p \Xi_N}{B_N(1 + u_p)} \ge 0$, and introduce the tortoise coordinate $z := x_*(x) := \ln\tan(x/2) \in (-\infty, +\infty)$ on $(0, \pi)$ (so $dz/dx = 1/\sin x$). Then~\eqref{eq:kn-metric} takes the exact factored form
\begin{equation}\label{eq:kn-factored}
g_{\mathrm{KN}}(Q) = \frac{\Sigma_0(u)}{B_N}\sin^2 x\,\bigl(-d\tilde t^2 + dz^2\bigr)
+ V_Q(u)^2\bigl(d\varphi - \tilde\Omega_0 \cos x\,d\tilde t\bigr)^2
+ \frac{\Sigma_0(u)}{(1 - u^2)\Delta_u(u)}\,du^2.
\end{equation}
Notice first that $W_{\mathrm{KN}} := \partial_{\tilde t} + \tilde\Omega_0 \cos x\,\partial_\varphi$ is a global smooth future-directed complete timelike vector field on $D_{\mathrm{KN}}(Q)$ (with $g_{\mathrm{KN}}(W_{\mathrm{KN}}, W_{\mathrm{KN}}) = -\frac{\Sigma_0(u)}{B_N}\sin^2 x < 0$, $W_{\mathrm{KN}}(\tilde t) = 1$, and $W_{\mathrm{KN}}(x) = W_{\mathrm{KN}}(u) = 0$; on $\mathcal{A}_\pm$, $\partial_\varphi = 0$ and $W_{\mathrm{KN}} = \partial_{\tilde t}$). Because $C$ is a smooth spacelike Cauchy hypersurface, every integral curve of $W_{\mathrm{KN}}$ intersects $C$ exactly once and transversely, giving a smooth diffeomorphism $C \xrightarrow{\sim} (0, \pi)_x \times S^2$ preserving $x$. In particular, $C$ has exactly two ends: the $x \to 0^+$ ($z \to -\infty$) end and the $x \to \pi^-$ ($z \to +\infty$) end.

Define the two global smooth functions on all of $D_{\mathrm{KN}}(Q)$ (independent of $(u, \varphi)$, hence smooth across $\mathcal{A}_\pm$):
\[
v_+ := \tilde t + z,
\qquad
v_- := \tilde t - z.
\]
Inverting the $(\tilde t, \varphi)$ block of~\eqref{eq:kn-factored} gives $g^{\tilde t \tilde t} = -\frac{B_N}{\Sigma_0 \sin^2 x}$, $g^{\tilde t \varphi} = -\frac{B_N \tilde\Omega_0 \cos x}{\Sigma_0 \sin^2 x}$, $g^{xx} = \frac{B_N}{\Sigma_0}$, and $g^{\tilde t x} = 0$. Hence
\[
g_{\mathrm{KN}}^{-1}(dv_+, dv_+) = g^{\tilde t \tilde t} + \frac{1}{\sin^2 x}\,g^{xx} = 0
\qquad \text{and} \qquad
g_{\mathrm{KN}}^{-1}(dv_-, dv_-) = 0
\]
identically on $D_{\mathrm{KN}}(Q)$. Thus the level sets $\mathcal{N}_+(c) := \{v_+ = c\}$ and $\mathcal{N}_-(c) := \{v_- = c\}$ form two global foliations of $D_{\mathrm{KN}}(Q)$ by smooth embedded null hypersurfaces.

We show that every leaf $\mathcal{N}_+(c)$ has identically vanishing null second fundamental form. Set $L_+ := -\nabla v_+$. Computing directly from the inverse metric gives
\[
L_+ = \frac{B_N}{\Sigma_0(u)\sin^2 x}\bigl(\partial_{\tilde t} + \tilde\Omega_0 \cos x\,\partial_\varphi - \sin x\,\partial_x\bigr).
\]
Since $g(L_+, \nabla\tilde t) = -g^{\tilde t\tilde t} = \frac{B_N}{\Sigma_0 \sin^2 x} > 0$ and $\nabla\tilde t$ is past-directed timelike, $L_+$ is future-directed null. Parameterize $\mathcal{N}_+(c) \setminus \mathcal{A}$ by $(x, \tilde\varphi_+, u)$, where $\tilde\varphi_+ := \varphi + \tilde\Omega_0 \ln\sin x$ (with $\tilde t = c - z$). Since $d\tilde t = -dx/\sin x$ and $d\varphi - \tilde\Omega_0\cos x\,d\tilde t = d\tilde\varphi_+$, we compute $L_+(v_+) = 0$, $L_+(\tilde\varphi_+) = 0$, $L_+(u) = 0$, and $L_+(x) = -\frac{B_N}{\Sigma_0(u)\sin x}$, so on $\mathcal{N}_+(c) \setminus \mathcal{A}$,
\[
L_+ = f(x, u)\,\frac{\partial}{\partial x}\Big|_{(v_+, \tilde\varphi_+, u)},
\qquad
f(x, u) := -\frac{B_N}{\Sigma_0(u)\sin x},
\]
while the induced degenerate metric on $\mathcal{N}_+(c) \setminus \mathcal{A}$ is
\[
g_{\mathrm{KN}}\big|_{\mathcal{N}_+(c)}
= 0 \cdot dx^2 + V_Q(u)^2\,d\tilde\varphi_+^2 + \frac{\Sigma_0(u)}{(1 - u^2)\Delta_u(u)}\,du^2,
\]
which is independent of $x$ and has $\partial_x$ in its null radical. For any $X, Y \in \{\partial_x, \partial_{\tilde\varphi_+}, \partial_u\}$ on $\mathcal{N}_+(c) \setminus \mathcal{A}$, both $[L_+, X]$ and $[L_+, Y]$ are proportional to $\partial_x$ and hence orthogonal to $T\mathcal{N}_+(c)$, while $L_+\bigl(g(X, Y)\bigr) = f\,\partial_x\bigl(g(X, Y)\bigr) = 0$. Therefore $(\mathcal{L}_{L_+} g)(X, Y) = 0$ for all $X, Y \in T\mathcal{N}_+(c) \setminus \mathcal{A}$. Because $L_+ = -\nabla v_+$ is a gradient vector field, $\nabla_\mu (L_+)_\nu = \nabla_\nu (L_+)_\mu = \frac{1}{2}(\mathcal{L}_{L_+} g)_{\mu\nu}$, whence
\[
\operatorname{Hess}_{g_{\mathrm{KN}}}(v_+)(X, Y) = -g(\nabla_X L_+, Y) = -\frac{1}{2}(\mathcal{L}_{L_+} g)(X, Y) = 0
\]
for all $X, Y \in T\mathcal{N}_+(c) \setminus \mathcal{A}$. By smoothness of $\operatorname{Hess}_{g_{\mathrm{KN}}}(v_+)$ across $\mathcal{A}_\pm$ and density of $\mathcal{N}_+(c) \setminus \mathcal{A}$ in $\mathcal{N}_+(c)$,
\begin{equation}\label{eq:kn-hess-zero}
\operatorname{Hess}_{g_{\mathrm{KN}}}(v_+)(X, Y) = 0
\qquad \forall p \in \mathcal{N}_+(c), \; \forall X, Y \in T_p \mathcal{N}_+(c).
\end{equation}

We now determine the inward side of $S$ inside the Cauchy hypersurface $C$. Along each null generator of $\mathcal{N}_+(c)$ (integral curve of $L_+$), $v_+ = c$, $u$, and $\tilde\varphi_+ = \varphi + \tilde\Omega_0 \ln\sin x$ are constant, while $z$ ranges strictly monotonically over the entire real line $\mathbb{R}$ (with $\tilde t = c - z$ also ranging over $\mathbb{R}$). Hence every null generator of $\mathcal{N}_+(c)$ is an inextendible future-directed null geodesic in $D_{\mathrm{KN}}(Q)$, and therefore intersects the smooth spacelike Cauchy hypersurface $C$ precisely once and transversely. Define $\Phi_+ : C \to \mathbb{R}_{v_+} \times S^2$ by sending $q \in C$ to $(v_+(q), \Pi_+(q))$, where $\Pi_+(q) \in S^2$ is the point obtained by rotating the $S^2$-factor of $q$ around its polar axis by the smooth $x$-dependent angle $+\tilde\Omega_0 \ln\sin x(q)$ (so $\Phi_+$ is smooth across the poles $u = \pm 1$ as well). By unique transverse intersection of each generator with $C$, $\Phi_+ : C \xrightarrow{\sim} \mathbb{R} \times S^2$ is a global diffeomorphism.

Since $S \subset C$ is compact, $v_+|_S$ attains its global minimum $c_0 := \min_S v_+$ at some point $p_0 \in S$. By the diffeomorphism $\Phi_+$, the strict sublevel set $C_{< c_0} := \{q \in C : v_+(q) < c_0\} = \Phi_+^{-1}\bigl((-\infty, c_0) \times S^2\bigr)$ is connected and disjoint from $S$. To identify which end $C_{< c_0}$ contains, restrict to the smooth polar axis $\mathcal{A}_+ = \{u = 1\}$, where $g_{\mathrm{KN}}|_{\mathcal{A}_+} = \frac{\Sigma_0(1)}{B_N}\sin^2 x\,(-d\tilde t^2 + dz^2)$ and the timelike lines $\mathbb{R}_{\tilde t} \times \{z\}$ are complete integral curves of $W_{\mathrm{KN}}$. Hence $C \cap \mathcal{A}_+$ is a smooth spacelike graph $\tilde t = f(z)$ over $z \in \mathbb{R}$ with $|f'(z)| < 1$ everywhere. Therefore $z \mapsto v_+(f(z), z) = f(z) + z$ is strictly increasing on $\mathbb{R}$; moreover, it ranges over all of $\mathbb{R}$ (since every null generator $\tilde t + z = c$ on $\mathcal{A}_+$ meets the Cauchy hypersurface $C$). In particular, $f(z) + z \to -\infty$ as $z \to -\infty$ ($x \to 0^+$), so $C_{< c_0}$ contains all sufficiently negative-$z$ points of $C \cap \mathcal{A}_+$, which lie in the $x \to 0^+$ end $C_{\mathrm{in}}$. Because $C_{< c_0}$ is connected, disjoint from $S$, and intersects $C_{\mathrm{in}}$, we obtain
\[
\{q \in C : v_+(q) < c_0\} \subset C_{\mathrm{in}}.
\]

At $p_0 \in S$, minimality of $v_+|_S$ yields $d(v_+|_S)_{p_0} = 0$, so $T_{p_0} S \subset \ker(dv_+)_{p_0} = T_{p_0}\mathcal{N}_+(c_0)$ and $L_+(p_0) = -\nabla v_+(p_0) \in (T_{p_0} S)^\perp = \operatorname{span}(e_0, \nu_{\mathrm{out}})$. Because $\nabla v_+(p_0)$ is nonzero null and $T_{p_0} C$ is spacelike, $dv_+|_{T_{p_0} C}$ cannot vanish (otherwise $\nabla v_+(p_0)$ would be collinear with the timelike normal $e_0$); since $dv_+|_{T_{p_0} S} = 0$, it follows that $dv_+(\nu_{\mathrm{out}}) \neq 0$. Moving from $p_0$ inside $C$ in direction $+\nu_{\mathrm{out}}$ enters $C_{\mathrm{out}} \subset \{v_+ \ge c_0\} \cap C$, forcing $dv_+(\nu_{\mathrm{out}}) > 0$ strictly. Meanwhile, since $L_+(p_0)$ is future-directed null and $e_0$ is future-directed timelike, $dv_+(e_0) = -g(L_+, e_0) > 0$. Writing $L_+(p_0) = a e_0 + b \nu_{\mathrm{out}}$ with $a > 0$ and $a^2 = b^2$, the null condition $0 = dv_+(L_+) = a\,dv_+(e_0) + b\,dv_+(\nu_{\mathrm{out}})$ forces $b = -a < 0$, so $L_+(p_0) = a\,(e_0 - \nu_{\mathrm{out}}) = a\,\ell_+^{\mathrm{in}}(p_0)$ with $a > 0$.

Choose an orthonormal basis $\{E_1, E_2\}$ of $T_{p_0} S \subset T_{p_0}\mathcal{N}_+(c_0)$. Since $p_0$ minimizes $v_+|_S$, the surface Laplacian obeys $\Delta_S(v_+)(p_0) \ge 0$. Decomposing $\nabla_{E_i} E_i = \nabla^S_{E_i} E_i + \mathrm{II}(E_i, E_i)$ and using~\eqref{eq:kn-hess-zero} yields
\begin{align*}
0 \le \Delta_S(v_+)(p_0)
&= \sum_{i=1}^2 \Bigl(\operatorname{Hess}_{g_{\mathrm{KN}}}(v_+)(E_i, E_i) + dv_+\bigl(\mathrm{II}(E_i, E_i)\bigr)\Bigr) \\
&= 0 + dv_+(\vec H_S)\big|_{p_0}
= -g\bigl(L_+, \vec H_S\bigr)\big|_{p_0}
= a\,\theta_+^{\mathrm{in}}(S)\big|_{p_0},
\end{align*}
where $\vec H_S := \sum_{i=1}^2 \mathrm{II}(E_i, E_i)$ and $\theta_+^{\mathrm{in}}(S) = \sum_{i=1}^2 g(\nabla_{E_i} \ell_+^{\mathrm{in}}, E_i) = -g(\ell_+^{\mathrm{in}}, \vec H_S)$. Since $a > 0$, we conclude $\theta_+^{\mathrm{in}}(S)|_{p_0} \ge 0$.

By the identical argument applied to $v_- = \tilde t - z$ (using $\tilde\varphi_- := \varphi - \tilde\Omega_0 \ln\sin x$, the past-directed null gradient $L_-^{\mathrm{past}} := +\nabla v_-$ with $\operatorname{Hess}_{g_{\mathrm{KN}}}(v_-)|_{T\mathcal{N}_-(c)} \equiv 0$, and the global diffeomorphism $\Phi_- : C \xrightarrow{\sim} \mathbb{R}_{v_-} \times S^2$), $z \mapsto f(z) - z$ is strictly decreasing onto $\mathbb{R}$ on $C \cap \mathcal{A}_+$, so $\{q \in C : v_-(q) > c_1\} \subset C_{\mathrm{in}}$ at $c_1 := \max_S v_- = v_-(p_1)$. At $p_1 \in S$, we have $dv_-(\nu_{\mathrm{out}}) < 0$ strictly and $dv_-(e_0) = g(L_-^{\mathrm{past}}, e_0) > 0$, forcing $L_-^{\mathrm{past}}(p_1) = a'(-e_0 - \nu_{\mathrm{out}}) = a'\,\ell_-^{\mathrm{in}}(p_1)$ with $a' > 0$. Hence $0 \ge \Delta_S(v_-)(p_1) = dv_-(\vec H_S)|_{p_1} = g(L_-^{\mathrm{past}}, \vec H_S)|_{p_1} = -a'\,\theta_-^{\mathrm{in}}(S)|_{p_1}$, proving $\theta_-^{\mathrm{in}}(S)|_{p_1} \ge 0$.
\end{proof}

\begin{proposition}[Sharpness of Hypothesis~3 on rotating Kerr--Nariai]
\label{prop:kerr-nariai-sharpness}
For every rotating Kerr--Nariai parameter $Q = (\Lambda, s_p) \in \mathcal{M}_{\mathrm{KN}}$ with $0 < s_p < \sqrt{2\sqrt{3} - 3}$, equipped with its cosmological-observer Killing field $T_c := \partial_t - \Omega_0 \partial_\varphi$ (vanishing on the bifurcation sphere $B_c$ at $x = \pi$), the exterior $(D_{\mathrm{KN}}(Q), g_{\mathrm{KN}}(Q))$ is real-analytic, globally hyperbolic with compact smooth Cauchy closure $\overline{\Sigma}_0 \cong [0, 1] \times S^2$ bounded by two non-degenerate bifurcate Killing horizons with bifurcation spheres $B_b$ ($x = 0$) and $B_c$ ($x = \pi$), and satisfies:
\begin{enumerate}
\item[\textup{(a)}] Hypothesis~1: $T_c|_{B_c} \equiv 0$ and $T_c|_{B_b} = -2\Omega_0 \partial_\varphi \not\equiv 0$;
\item[\textup{(b)}] Hypothesis~2 (Condition~(E)): $g_{\mathrm{KN}}^{-1}(dX_c, dX_c) > 0$ everywhere on $\{X_c = 0\} \cap D_{\mathrm{KN}}(Q)$;
\item[\textup{(c)}] the causal domain-of-outer-communications property $D_{\mathrm{KN}}(Q) = I^+(U_c) \cap I^-(U_c)$, where $U_c \subset \{X_c < 0\}$ is any open $T_c$-invariant collar of $B_c$;
\item[\textup{(d)}] Hypothesis~4: no maximally extended nonconstant $T_c$-orthogonal $g_{\mathrm{KN}}$-null geodesic remains in a compact subset of $\overline{E} \cap \Sigma_0$ on its entire maximal future or maximal past affine interval.
\end{enumerate}
\end{proposition}

\begin{proof}
Smoothness across $\mathcal{A}_\pm$, real-analyticity on $D_{\mathrm{KN}}(Q)$, and global hyperbolicity follow directly from~\eqref{eq:kn-factored} (along every causal curve, $|dz/d\tilde t| \le 1$, so $\tilde t$ ranges over $\mathbb{R}$), and $\operatorname{Ric}(g_{\mathrm{KN}}) = \Lambda g_{\mathrm{KN}}$ by \cite[Proposition~2.2]{Hex27}. For the non-degenerate Kruskal extensions at $x = 0$ and $x = \pi$, near $x = 0$ set $\varphi_b := \varphi - \tilde\Omega_0 \tilde t$, $U_b := -e^{-(\tilde t - z)}$, and $V_b := e^{\tilde t + z}$, so that $U_b V_b = -e^{2z} = -\tan^2(x/2)$ and $dU_b\,dV_b = U_b V_b(-d\tilde t^2 + dz^2)$. Then $\sin^2 x = \frac{-4 U_b V_b}{(1 - U_b V_b)^2}$, yielding $\sin^2 x(-d\tilde t^2 + dz^2) = -\frac{4}{(1 - U_b V_b)^2}\,dU_b\,dV_b$, while the corotating shift $d\varphi - \tilde\Omega_0 \cos x\,d\tilde t = d\varphi_b + \tilde\Omega_0(1 - \cos x)\,d\tilde t$ has $1 - \cos x = \frac{-2 U_b V_b}{1 - U_b V_b}$ and hence $(1 - \cos x)\,d\tilde t = -\frac{U_b\,dV_b - V_b\,dU_b}{1 - U_b V_b}$, extending $g_{\mathrm{KN}}(Q)$ smoothly across the non-degenerate bifurcation sphere $B_b = \{U_b = V_b = 0\}$; identically, near $x = \pi$ using $\varphi_c := \varphi + \tilde\Omega_0 \tilde t$, $U_c := e^{\tilde t - z}$, $V_c := -e^{-(\tilde t + z)}$ with $U_c V_c = -e^{-2z} = -\cot^2(x/2)$ extends $g_{\mathrm{KN}}(Q)$ smoothly across $B_c = \{U_c = V_c = 0\}$, and $\Sigma_0 := \{\tilde t = 0\}$ extends smoothly to $\overline{\Sigma}_0 \cong [0, 1] \times S^2$ with $\partial\overline{\Sigma}_0 = B_b \sqcup B_c$.

Evaluating $T_c = \partial_t - \Omega_0 \partial_\varphi$ in~\eqref{eq:kn-metric} gives $X_c(x, u) = -U_Q(x, u)^2 + V_Q(u)^2 \Omega_0^2(1 + \cos x)^2$. Writing $\tilde U(u) := U_Q(x, u)/\sin x > 0$, $\sin x = 2\sin(x/2)\cos(x/2)$, and $1 + \cos x = 2\cos^2(x/2)$, we obtain
\[
X_c(x, u) = 4\cos^4(x/2)\,\tilde U(u)^2 \left(\frac{V_Q(u)^2 \Omega_0^2}{\tilde U(u)^2} - \tan^2(x/2)\right).
\]
At $B_c = \{U_c = V_c = 0\}$, $T_c = \partial_t|_{\varphi_c}$ vanishes identically; at $B_b$, $T_c|_{B_b} = -2\Omega_0 \partial_\varphi \not\equiv 0$ since $s_p > 0$. Because $\frac{d}{dx}\tan^2(x/2) = \tan(x/2)\sec^2(x/2) > 0$ on $(0, \pi)$, $\partial_x X_c < 0$ everywhere on $\{X_c = 0\} \cap D_{\mathrm{KN}}(Q)$, giving $g_{\mathrm{KN}}^{-1}(dX_c, dX_c) \ge \frac{B_N}{\Sigma_0}(\partial_x X_c)^2 > 0$. Finally, as $x \to \pi^-$, $\tan^2(x/2) \to +\infty$, so $X_c < 0$ on a standard open collar $U_c(\varepsilon) := \{x \in (\pi - \varepsilon, \pi)\}$ for sufficiently small $\varepsilon > 0$. By compactness of $B_c \cong S^2$ inside the compact closure $\overline{\Sigma}_0 \cong [0, 1] \times S^2$ and $T_c$-invariance, any open $T_c$-invariant collar $U_c \subset \{X_c < 0\}$ of $B_c$ in $D_{\mathrm{KN}}(Q)$ contains a uniformly thin standard collar $U_c(\varepsilon)$ for some $\varepsilon > 0$ (since $U_c \cup B_c$ meets $\overline{\Sigma}_0$ in an open neighborhood of the compact boundary sphere $B_c$, which contains $\{x \in (\pi - \varepsilon, \pi)\} \cap \Sigma_0$ for sufficiently small $\varepsilon > 0$, and $T_c$-saturation of that set equals $U_c(\varepsilon)$). From~\eqref{eq:kn-factored}, holding $u$ fixed and setting $d\varphi = \tilde\Omega_0 \cos x\,d\tilde t$ with $|dz/d\tilde t| = \frac{1}{2}$ joins any point $p \in D_{\mathrm{KN}}(Q)$ to $U_c(\varepsilon) \subset U_c$ by both future-directed and past-directed timelike curves in finite $\tilde t$-time, proving $D_{\mathrm{KN}}(Q) = I^+(U_c) \cap I^-(U_c)$.

Finally, for~(d), at the polar axes $\mathcal{A}_\pm = \{u = \pm 1\}$ we have $V_Q(\pm 1) = 0$ and $X_c(x, \pm 1) = -U_Q(x, \pm 1)^2 < 0$ strictly on $(0, \pi)$, so $T_c$ is strictly timelike on $\mathcal{A}_\pm$ and no nonconstant $T_c$-orthogonal $g_{\mathrm{KN}}$-null geodesic $\gamma$ can meet $\mathcal{A}_\pm$. On $D_{\mathrm{KN}}(Q) \setminus \mathcal{A}$, $T_c$-orthogonality gives $p_t = \Omega_0 L$ with $L := p_\varphi \neq 0$ (since $L = 0$ forces $\dot\gamma$ orthogonal to timelike $\operatorname{span}\{\partial_t, \partial_\varphi\}$). Setting $C_1 := \Sigma_0(u)/\tilde{U}(u)^2 = \Xi_N^2 r_0^4(1 + u_p)^2 > 0$, the affine geodesic Hamiltonian $\mathcal{H}_{\mathrm{null}}^{\mathrm{KN}} := \frac{1}{2} g_{\mathrm{KN}}^{-1}(p, p)$ separates identically as
\[
\mathcal{H}_{\mathrm{null}}^{\mathrm{KN}}
= \frac{1}{2\Sigma_0(u)}\Bigl(B_N p_x^2 - \frac{\Sigma_0(u)(p_t + \Omega_0\cos x\,p_\varphi)^2}{U_Q(x, u)^2} + \mathcal{K}_{\mathrm{KN}}(u, p_u, p_\varphi)\Bigr),
\]
where $\mathcal{K}_{\mathrm{KN}}(u, p_u, p_\varphi) := (1 - u^2)\Delta_u(u)\, p_u^2 + \frac{\Sigma_0(u)}{V_Q(u)^2}\, p_\varphi^2 > 0$ Poisson-commutes with $\mathcal{H}_{\mathrm{null}}^{\mathrm{KN}}$ on the null shell $\{\mathcal{H}_{\mathrm{null}}^{\mathrm{KN}} = 0\}$ and is therefore constant along $\gamma$. Substituting $p_t = \Omega_0 L$, $p_\varphi = L \neq 0$, and $(1 + \cos x)/\sin x = \cot(x/2)$ gives $B_N p_x^2 = R_{\mathrm{KN}}(x) := C_1 \Omega_0^2 L^2 \cot^2(x/2) - \mathcal{K}_{\mathrm{KN}}$, with $R_{\mathrm{KN}}'(x) = -C_1 \Omega_0^2 L^2 \cot(x/2)\csc^2(x/2) < 0$ everywhere on $(0, \pi)$ and unique simple root $x_{\max} \in (0, \pi)$. On the null shell, Hamilton's equations give $\dot{x} = \frac{B_N}{\Sigma_0(u)}\, p_x$ and $\dot{p}_x = -\partial_x\mathcal{H}_{\mathrm{null}}^{\mathrm{KN}} = \frac{R_{\mathrm{KN}}'(x)}{2\Sigma_0(u)} < 0$, so at $p_x = 0$ ($x = x_{\max}$) one has $\ddot{x} = \frac{B_N R_{\mathrm{KN}}'(x_{\max})}{2\Sigma_0(u)^2} < 0$. On any compact radial band $[x_1, x_2] \subset (0, \pi)$ (enlarging $x_2 \in (0, \pi)$ without loss of generality so $x_2 \ge x_{\max}$), $L \neq 0$ and the singular term $\Sigma_0(u) V_Q(u)^{-2} L^2$ in $\mathcal{K}_{\mathrm{KN}}$ keep $u$ strictly bounded away from $\pm 1$ and bound all momenta and velocities uniformly, preventing finite-affine-time termination inside $[x_1, x_2]$. Starting at any $s_1$ with $x(s_1) \in [x_1, x_2]$, if $\dot{x}(s_1) > 0$, then $\dot{x} = \Sigma_0^{-1}\sqrt{B_N R_{\mathrm{KN}}} \ge c_1^{\mathrm{KN}}\sqrt{x_{\max} - x}$ drives $x(s)$ to the simple turn $x_{\max}$ in finite future affine time, where (just as when $\dot{x}(s_1) = 0$) $\ddot{x} < 0$ sends $\dot{x}$ strictly negative. Choosing a time $s_2$ strictly after the turn with $\dot{x}(s_2) < 0$ (or $s_2 := s_1$ if $\dot{x}(s_1) < 0$ already), if $x(s_2) \le x_1$ then $x(s)$ drops strictly below $x_1$ immediately (or already has); otherwise $x_1 < x(s_2) < x_{\max}$ and the uniform bound $\dot{x} = -\Sigma_0^{-1}\sqrt{B_N R_{\mathrm{KN}}} \le -c_2^{\mathrm{KN}} < 0$ with $c_2^{\mathrm{KN}} := \frac{\min_{[x_1, x(s_2)]}\sqrt{B_N R_{\mathrm{KN}}}}{\max_{[-1,1]}\Sigma_0} > 0$ drives $x(s)$ strictly below $x_1$ in finite future (and symmetrically past) affine time. Thus Hypothesis~4 holds.
\end{proof}

\section{Real-Analytic Classification without Condition~(E), Inner-Trapped Cylinders, or Hypothesis~4}
\label{sec:real-analytic}

In the smooth non-analytic category, Condition~(E) (Hypothesis~2) and the non-trapping condition (Hypothesis~4) drive the ergoregion symmetry extension of $Z$ across $E$ (Theorem~\ref{thm:global-Z}, yielding $W > 0$ on $D \setminus \mathcal{A}$), whereas the inner-trapped separating cylinder $\mathcal{T}$ of Hypothesis~3 serves two distinct global roles: excluding the equal-area Kerr--Nariai branch (Theorem~\ref{thm:exclude-kerr-nariai}) and, together with Hypotheses~1--2, excluding invariant quasi-horizons in $D$ (Theorem~\ref{thm:no-quasi-horizon}, resolving \cite[Remark~4.1]{Ale26}). When $(D, g)$ is real-analytic, Condition~(E), the inner-trapped condition $\theta_\pm^{\mathrm{in}} < 0$, and Hypothesis~4 all drop out completely: only the causal domain-of-outer-communications property $D = I^+(U_c) \cap I^-(U_c)$ intrinsic to $D$ (the $\Lambda > 0$ counterpart of $D = I^+(M_{\mathrm{ext}}) \cap I^-(M_{\mathrm{ext}})$ in \cite{CLC08}) is needed, and the full \cite{Hex27} two-branch classification (both Kerr--de Sitter and rotating Kerr--Nariai) emerges sharply.

\begin{corollary}[Real-analytic classification]
\label{cor:real-analytic}
Let $(D, g)$ satisfy the standing assumptions \textup{(A1)}--\textup{(A3)} of Theorem~\ref{thm:main} (time-oriented, globally hyperbolic, $\operatorname{Ric}(g) = \Lambda g$ with $\Lambda > 0$, smooth stationary splitting $D \simeq \mathbb{R}_t \times \Sigma_0$ with future-increasing $t$, complete $T = \partial_t$, and smooth compact Cauchy closure $\overline{\Sigma}_0 \cong [0, 1] \times S^2$ bounded by two smooth non-degenerate non-expanding bifurcate horizons with bifurcation spheres $B_b \sqcup B_c$) together with Hypothesis~1 ($T|_{B_c} \equiv 0$, $T|_{B_b} \not\equiv 0$). Assume further that:
\begin{enumerate}
\item[\textup{(i)}] $(D, g)$ is \emph{real-analytic} on $D$; and
\item[\textup{(ii)}] $D = I^+(U_c) \cap I^-(U_c)$, where $U_c \subset \{X < 0\} \cap D$ is a connected $T$-invariant open collar of $B_c$ (guaranteed to exist by Lemma~\ref{lem:horizon-collars}\textup{(a)}).
\end{enumerate}
In particular, \emph{none} of Condition~\textup{(E)} (Hypothesis~2), an inner-trapped separating cylinder $\mathcal{T}$ with $\theta_\pm^{\mathrm{in}} < 0$, or Hypothesis~4 is assumed. Then $(D, g)$ admits a global real-analytic (and smooth up to $\overline{D}$) commuting rotational Killing field $Z$ of minimal period $2\pi$ and is globally $C^\infty$ $(t, \varphi)$-equivariantly isometric (on all of $D$, including the polar axes $\mathcal{A}_\pm$) either:
\begin{itemize}
\item to a unique rotating subextremal Boyer--Lindquist Kerr--de Sitter exterior ($P \in \mathcal{M}_{\mathrm{KdS}}$, $a \neq 0$) if $A_b \neq A_c$, or
\item to a unique rotating Kerr--Nariai exterior ($Q = (\Lambda, s_p) \in \mathcal{M}_{\mathrm{KN}}$, $0 < s_p < \sqrt{2\sqrt{3} - 3}$) if $A_b = A_c$,
\end{itemize}
with Komar angular momentum obeying $0 < \Lambda|J| < \frac{1}{4}\sqrt{2\sqrt{3} - 3}$. Every parameter in both rotating families is realized by Theorem~\ref{thm:nonvacuity-kds} and Proposition~\ref{prop:kerr-nariai-sharpness}.
\end{corollary}

\begin{proof}
We trace the exact replacements for Sections~\ref{sec:ergoregion-topology}--\ref{sec:Z-extension} and verify $W > 0$ on $D \setminus \mathcal{A}$ without Condition~(E), $\theta_\pm^{\mathrm{in}} < 0$, or Hypothesis~4.

\medskip\noindent\textbf{Step 1: Global real-analytic extension, completeness, and circularity of $Z$.}
By Lemma~\ref{lem:horizon-collars}(a)--(b) (which uses only Hypothesis~1 and global hyperbolicity, not Condition~(E) or $\theta_\pm^{\mathrm{in}} < 0$: specifically, $\kappa_c \neq 0$ gives $X < 0$ on a connected $T$-invariant collar $U_c \subset D$ of $B_c$, and non-periodicity of $T$ follows independently from both $\kappa_c \neq 0$ and global hyperbolicity on $U_c$), the local horizon rigidity construction of Proposition~\ref{prop:local-collar} produces a smooth commuting rotational Killing field $Z$ of minimal period $2\pi$ on a connected $T$-invariant exterior collar $\Omega_H \subset D$ of $B_b$, together with the Hawking generator $K_b = T + \Omega_b Z$ satisfying $g(K_b, K_b) < 0$ on $\Omega_H$.

Because $(D, g)$ is real-analytic and every Killing field is governed by the finite-type real-analytic Killing-transport connection $D^{\mathrm{Kill}}$~\eqref{eq:killing-transport} on $TD \oplus \mathfrak{so}(TD)$, $Z$ is real-analytic on the connected open subset $\Omega_H \subset D$. Since $D \simeq \mathbb{R}_t \times (0, 1) \times S^2$ is connected and simply connected, the direct real-analytic Killing-connection continuation argument of Theorem~\ref{thm:global-Z} Step~1 (radial $D^{\mathrm{Kill}}$-parallel transport on analytic coordinate balls + analytic identity theorem + simple connectivity; cf.\ \cite{Nom60}) extends $Z$ uniquely to a global real-analytic Killing vector field on all of $D$, still satisfying $[T, Z] = 0$ by analytic continuation from $\Omega_H$. Integrating the linear Killing-transport ODEs along smoothly parametrized transverse arcs approaching $B_b \cup \mathcal{H}_b^\pm \cup B_c \cup \mathcal{H}_c^\pm$ yields smooth one-sided limits of $Z$ and all its covariant derivatives on $\overline{D}$.

The global completeness argument of Proposition~\ref{prop:Z-complete-periodic} (via invariant-collar saturation and compactness of the interior $T$-quotient) uses neither Condition~(E) nor $\theta_\pm^{\mathrm{in}} < 0$; hence $Z$ is complete on $D$ and extends with $2\pi$-periodic flow $\psi_\varphi := \exp(\varphi Z)$ satisfying $\psi_{2\pi} \equiv \mathrm{Id}$ on $\overline{D}$ (since $\psi_{2\pi} = \mathrm{Id}$ on the open set $\Omega_H$). Global hyperbolicity of $D$ excludes closed causal orbits of $Z$, so $g(Z, Z) > 0$ everywhere on $D \setminus \mathcal{A}$, where $\mathcal{A} := \{p \in D : Z(p) = 0\}$. By Lemma~\ref{lem:circularity} (equivalently \cite[Proposition~5.3]{CLC08}, which holds verbatim for $\operatorname{Ric}(g) = \Lambda g$, as $T \wedge Z = 0$ on $B_c$), the circularity conditions $T^\flat \wedge Z^\flat \wedge dT^\flat = 0$ and $T^\flat \wedge Z^\flat \wedge dZ^\flat = 0$ hold identically on $\overline{D}$.

\medskip\noindent\textbf{Step 2: Global positivity $W > 0$ on $D \setminus \mathcal{A}$ and $X < 0$ on $\mathcal{A} \cap D$ (adapting \cite[Theorems~5.4 and~5.24]{CLC08}).}
Averaging the smooth time function $t$ over the compact $U(1)$ isometry group gives a smooth $U(1)$-invariant time function $\tilde t(q) := \frac{1}{2\pi}\int_0^{2\pi} t(\psi_\varphi(q))\,d\varphi$ on $D$ whose gradient $\nabla \tilde t$ is everywhere past-directed timelike and which satisfies
\begin{equation}\label{eq:analytic-ttilde}
d\tilde t(T) = 1, \qquad d\tilde t(Z) = 0 \qquad \text{everywhere on } D.
\end{equation}
From~\eqref{eq:analytic-ttilde}, two immediate consequences follow:
\begin{enumerate}
\item[\textup{(a)}] $T$ and $Z$ are linearly independent everywhere on $D \setminus \mathcal{A}$ (if $aT + bZ = 0$, applying $d\tilde t$ forces $a = 0$, hence $bZ = 0$), so $Z_{\mathrm{dgt}} \cap D := \{T \wedge Z = 0\} \cap D = \mathcal{A} = \{g(Z, Z) = 0\} \cap D$.
\item[\textup{(b)}] For every constant $\omega_0 \in \mathbb{R}$, the linear-combination Killing field $l := T - \omega_0 Z$ satisfies $d\tilde t(l) = 1 \neq 0$, so $l$ has \emph{no zeros anywhere in $D$}.
\end{enumerate}
Moreover, because $Z$ is tangent to each spacelike level set $\tilde\Sigma_\tau := \{\tilde t = \tau\}$, $\mathcal{A} \cap \tilde\Sigma_\tau$ is the fixed-point set of a Riemannian $U(1)$ isometry of the $3$-manifold $\tilde\Sigma_\tau$, hence a closed totally geodesic embedded $1$-submanifold; thus $\mathcal{A}$ is a closed, totally geodesic, timelike embedded $2$-submanifold of $D$. Any null hypersurface $N \subset D$ contains no timelike vectors in its tangent spaces, so $T_q \mathcal{A} \not\subset T_q N$ at every $q \in \mathcal{A} \cap N$; hence $\mathcal{A}$ meets $N$ transversely in codimension $2$ within $N$ (verifying \cite[condition~(5.13)]{CLC08}).

On the given connected $T$-invariant open collar $U_c \subset \{X < 0\} \cap D$ of $B_c$ (which we keep unshrunk so that assumption~(ii) remains intact; no $U(1)$-invariance of $U_c$ is needed), we have $X < 0$ everywhere on $U_c$ and $g(Z, Z) > 0$ on $U_c \setminus \mathcal{A}$, hence $W := g(T, Z)^2 - g(T, T)g(Z, Z) > 0$ on $U_c \setminus \mathcal{A}$. Similarly, on $\Omega_H \setminus \mathcal{A}$, $g(K_b, K_b) < 0$ and $K_b = T + \Omega_b Z \in \operatorname{span}(T, Z)$ imply that $\operatorname{span}(T, Z)$ is Lorentzian, so $W > 0$ on $\Omega_H \setminus \mathcal{A}$.

Suppose for contradiction that $\{W = 0\} \cap (D \setminus \mathcal{A}) \neq \emptyset$, and choose $p \in \{W = 0\} \cap (D \setminus \mathcal{A})$. Define the constant $\omega_p := g(T, Z)/g(Z, Z)|_p$ and the Killing vector field $l_p := T - \omega_p Z$. By~(b), $l_p$ is nowhere vanishing on $D$. By the purely local results \cite[Theorem~5.8 and Corollary~5.15]{CLC08} together with the no-zero property~\textup{(b)} above (which require only circularity, $g(Z, Z) > 0$ on $D \setminus \mathcal{A}$, absence of zeros of $l_p$ on $D$, and codimension-$2$ intersection of $\mathcal{A}$ with null hypersurfaces), there exists a maximally extended connected null Killing prehorizon $\hat S_p \subset \{W = 0,\, g(l_p, l_p) = 0\} \subset D$ through $p$, totally geodesic in $D$ and invariant under $\mathbb{R}_t \times U(1)$. On $U_c \setminus \mathcal{A}$ we have $W > 0$, while on $U_c \cap \mathcal{A}$ we have $Z = 0$ and $g(l_p, l_p) = X < 0$; hence $\hat S_p \cap U_c = \emptyset$.

Furthermore, the real-analytic function $g(l_p, l_p)$ is not identically zero on $D$: if $\omega_p = 0$, then $g(l_p, l_p) = X < 0$ on $U_c$; if $\omega_p \neq 0$, then on $B_c$ (where $T|_{B_c} = 0$ and $Z|_{B_c} \not\equiv 0$ by Proposition~\ref{prop:Z-complete-periodic}) we have $g(l_p, l_p)|_{B_c} = \omega_p^2 g(Z, Z)|_{B_c} > 0$ away from the poles. Adapting \cite[Proof of Theorem~5.4, p.~34]{CLC08}, $\hat S_p$ cannot accumulate on itself or on any other leaf in $D$: if a sequence $p_n \in \hat S_p$ converged to $q \in D$ along infinitely many distinct local plaques in a geodesically convex real-analytic coordinate neighborhood $O \subset D$ of $q$, then by \cite[Lemma~5.14]{CLC08} those totally geodesic plaques $\exp_{O, p_n}(l_p(p_n)^\perp)$ would accumulate smoothly on the limit plaque $\exp_{O, q}(l_p(q)^\perp)$; choosing a sufficiently small real-analytic coordinate box $B \subset O$ around $q$ fibered by coordinate line segments transverse to $\exp_{O, q}(l_p(q)^\perp)$ (shrinking $B$ if necessary so that every plaque meeting a smaller neighborhood of $q$ crosses every transverse segment of $B$), every sufficiently distant plaque intersects every transverse line segment in $B$, forcing the real-analytic function $g(l_p, l_p)$ to vanish on an accumulating sequence of points along each transverse segment, hence identically on $B$ and by connectedness on all of $D$, a contradiction. Consequently only finitely many plaques meet a neighborhood of $q$, so maximal continuation includes $q \in \hat S_p$, and $S_0^+ := \hat S_p$ is a closed, connected, embedded null hypersurface in $D$ disjoint from $U_c$.

Because $(D, g)$ is time-oriented, the null hypersurface $S_0^+$ is transversely oriented: every future-directed timelike curve crossing $S_0^+$ meets it transversely from local past to local future with oriented intersection number $+1$. Fix $p \in S_0^+$. By assumption~(ii), $D = I^+(U_c) \cap I^-(U_c)$, so there exist a future-directed timelike curve $\gamma_1$ from some $q \in U_c$ to $p$ and a future-directed timelike curve $\gamma_2$ from $p$ to some $r \in U_c$. Since $U_c$ is connected, pick a smooth curve $\gamma_3 \subset U_c$ from $r$ to $q$. The closed loop $\gamma := \gamma_1 \cup \gamma_2 \cup \gamma_3$ in $D$ intersects $S_0^+$ solely along the future-directed timelike path $\gamma_1 \cup \gamma_2$ (at least once, at $p$), so its oriented intersection number with the closed embedded transversely oriented hypersurface $S_0^+$ satisfies $I(\gamma, S_0^+) \ge 1$. This contradicts $\pi_1(D) = \{1\}$ (since $H_1(D; \mathbb{Z}) = 0$).

Hence $\{W = 0\} \cap (D \setminus \mathcal{A}) = \emptyset$. Since $\mathcal{A}$ has codimension $2$ in $D$, $D \setminus \mathcal{A}$ is connected; as $W > 0$ on $U_c \setminus \mathcal{A}$, it follows that $W > 0$ everywhere on $D \setminus \mathcal{A}$.

We next deduce $X < 0$ everywhere on $\mathcal{A} \cap D$ by reconstructing the local Carter-identity ODE argument of \cite[Lemma~5.23 and Theorem~5.24]{CLC08} directly under our hypotheses (note that \cite[Theorem~5.24]{CLC08} is stated under the global assumptions of \cite[Theorem~5.1]{CLC08}, while the local argument below uses only circularity, $W > 0$ on $D \setminus \mathcal{A}$, and $d\tilde t(T) = 1$, $d\tilde t(Z) = 0$, and is independent of $\Lambda$). Fix $p \in \mathcal{A} \cap D$. Because $Z(p) = 0$ and $[T, Z] = 0$, we have $T^\alpha \nabla_\nu Z_\alpha|_p = -T^\alpha \nabla_\alpha Z_\nu|_p = -(\nabla_Z T)_\nu|_p - [T, Z]_\nu|_p = 0$, whence $\nabla W|_p = 0$ and
\[
\nabla_\mu \nabla_\nu W\big|_p = -2 X(p)\, g(\nabla_\mu Z, \nabla_\nu Z)\big|_p.
\]
Since $Z$ generates a nontrivial $2\pi$-periodic spatial rotation in $(T_p\mathcal{A})^\perp$ (with local isotropy weight $m \in \mathbb{Z}_{\ge 1}$, where Proposition~\ref{prop:smith-topology}(1) subsequently gives $m = 1$), the quadratic form $g(\nabla_\mu Z, \nabla_\nu Z)|_p$ is positive definite on $(T_p\mathcal{A})^\perp$, so $W > 0$ on $D \setminus \mathcal{A}$ forces $X(p) \le 0$. Suppose for contradiction that $X(p) = 0$. Set $N := \nabla\tilde{t}$; then $N$ is a smooth $U(1)$-invariant timelike vector field near $p$ satisfying $g(N, T) = d\tilde{t}(T) = 1$ and $g(N, Z) = d\tilde{t}(Z) = 0$. Let $\gamma(s)$ be a unit-speed geodesic with $\gamma(0) = p$ and $\dot\gamma(0) \in (T_p\mathcal{A})^\perp$; since $T$ and $Z$ are Killing, $g(\dot\gamma, T) = g(\dot\gamma, Z) = 0$ identically along $\gamma$. By circularity, Carter's identity $dW \wedge w = W\,dw$ holds for $w := T^\flat \wedge Z^\flat$ (\cite[Lemma~5.11]{CLC08}). Contracting with $(\dot\gamma, N, Z)$ along $\gamma(s)$ ($s > 0$ small) and using $\iota_Z dw = -d(\iota_Z w) = -d(g(Z, T) Z^\flat - g(Z, Z) T^\flat)$ yields
\[
\frac{dW}{ds}\, g(Z, Z) = W \left(\frac{d\,g(Z, Z)}{ds} + \bigl(-g(T, Z)\,dZ^\flat + g(Z, Z)\,dT^\flat\bigr)(\dot\gamma, N)\right),
\]
or equivalently, for $y(s) := W(\gamma(s)) / g(Z, Z)(\gamma(s))$,
\[
y'(s) = \left(-\frac{g(T, Z)}{g(Z, Z)}\, dZ^\flat(\dot\gamma, N) + dT^\flat(\dot\gamma, N)\right) y(s).
\]
Along $\gamma(s)$ we have $g(Z, Z) = m^2 s^2 + O(s^4)$ and $g(T, Z) = O(s^2)$ (since $Z(p) = 0$ and $T^\alpha \nabla_\nu Z_\alpha|_p = 0$), so the coefficient of $y(s)$ is smooth on $[0, \varepsilon)$, while $W(\gamma(s)) = -X(p)\, m^2 s^2 + O(s^3)$ gives $\lim_{s \to 0^+} y(s) = -X(p) = 0$ (the positive factor $m^2$ canceling identically). By ODE uniqueness, $y(s) \equiv 0$ and hence $W(\gamma(s)) = 0$ for small $s > 0$, contradicting $W > 0$ on $D \setminus \mathcal{A}$. Therefore $X < 0$ everywhere on $\mathcal{A} \cap D$.

\medskip\noindent\textbf{Step 3: Completion of classification.}
Sections~\ref{sec:orbit-space-topology} and~\ref{sec:uniformization-and-classification} (Propositions~\ref{prop:U1-Cauchy}--\ref{prop:global-circular}, Lemma~\ref{lem:boost-SO2-invariants}, Propositions~\ref{prop:4-corners}--\ref{prop:uniformization-def11}, and Theorem~\ref{thm:classification-complete}: orbit-space topology via capped-$S^3$ Smith theory, rotating four-corners Kruskal--polar $\mathbb{Z}_2 \times \mathbb{Z}_2$ regularity, conformal rectangle uniformization into all five axioms of \cite[Definition~1.1]{Hex27}, application of \cite[Theorem~1.5]{Hex27}, exclusion of $J = 0$ via $\Omega_b \neq \Omega_c$, and normal-exponential extension of the $(t, \varphi)$-equivariant isometry across $\mathcal{A}_\pm$) use only global $Z$, circularity, $W > 0$ on $D \setminus \mathcal{A}$, and $X < 0$ on $\mathcal{A} \cap D$---never Condition~(E), $\theta_\pm^{\mathrm{in}} < 0$, or Hypothesis~4. Applying them verbatim yields the stated classification.
\end{proof}

\begin{remark}[Role of $D = I^+(U_c) \cap I^-(U_c)$ in the real-analytic proof]
\label{rem:doc-necessity}
Assumption~\textup{(ii)} of Corollary~\ref{cor:real-analytic} ($D = I^+(U_c) \cap I^-(U_c)$ intrinsic to $D$) is the cosmological-constant counterpart of defining the domain of outer communications as $\langle\langle M_{\mathrm{ext}} \rangle\rangle = I^+(M_{\mathrm{ext}}) \cap I^-(M_{\mathrm{ext}})$ in \cite{CLC08} (and is geometrically motivated by Fang's stationary exterior setup in \cite[Section~2.1, eq.~(2.5)]{Fan25}, which defines its exterior via chronological sets of the horizon branches rather than a single collar $U_c$). In the present proof, without a causal communication hypothesis of this kind, a globally hyperbolic spacetime $D \simeq \mathbb{R}_t \times (0, 1) \times S^2$ with complete $T = \partial_t$ and non-degenerate boundary horizons $B_b \sqcup B_c$ could topologically harbor an interior one-way-membrane degenerate Killing horizon $\mathcal{H}_d^+ \subset D$ separating $B_b$ from $B_c$ (across which future-directed causal curves pass in one direction only, causing $I^+(U_c) \cap I^-(U_c) \subsetneq D$), blocking our intersection-number exclusion of $S_0^+$ (note that we do not construct an analytic $\Lambda$-vacuum counterexample without communication, so this reflects a requirement of our proof method rather than a demonstrated necessity for the classification theorem itself). Meanwhile, Proposition~\ref{prop:kerr-nariai-sharpness} shows that rotating Kerr--Nariai satisfies every hypothesis of Corollary~\ref{cor:real-analytic}, proving that the two-branch dichotomy of Corollary~\ref{cor:real-analytic} is sharp and that the inner-trapped condition of Hypothesis~3 is what separates subextremal Kerr--de Sitter from Kerr--Nariai.
\end{remark}

\section{Summary of External Results Used}
\label{sec:dependency-audit}

For the reader's convenience, Table~\ref{tab:dependency-audit} summarizes the main external theorems and methods from the black-hole uniqueness literature used across Sections~\ref{sec:ergoregion-topology}--\ref{sec:real-analytic} (standard classical references \cite{Bre72, LV73, ONe83, See64, Whi43} are cited directly in the text), indicating which results apply directly for $\Lambda > 0$ and which arguments from the asymptotically flat ($\Lambda = 0$) or perturbative literature are adapted here.

\begin{footnotesize}
\renewcommand{\arraystretch}{1.14}
\begin{longtable}{@{}p{0.18\textwidth}p{0.27\textwidth}p{0.28\textwidth}p{0.19\textwidth}@{}}
\caption{Main external results used in this paper and their adaptation to $\Lambda > 0$.}
\label{tab:dependency-audit}\\
\toprule
\textbf{External Reference} & \textbf{Hypotheses / Scope in Source} & \textbf{Use or Adaptation for $\Lambda > 0$} & \textbf{Used In} \\
\midrule
\endfirsthead
\toprule
\textbf{External Reference} & \textbf{Hypotheses / Scope in Source} & \textbf{Use or Adaptation for $\Lambda > 0$} & \textbf{Used In} \\
\midrule
\endhead
\bottomrule
\endfoot
\cite[Lem.~6.2, \S8.1]{Fan25} \& \cite[Thm.~4.2, \S4.2]{Ale26} (local Hawking field $K_b$ near $B_b$) &
In \cite{Fan25}, Prop.~8.4 is stated under Thm.~2.6's global \textup{(E1)}/\textup{(C2)} hypotheses; here we use only standard linear characteristic wave well-posedness and the local bifurcation-sphere Carleman weight (\cite[Lems.~6.1--6.2]{Fan25}), requiring only smooth $\operatorname{Ric}(g) = \Lambda g$, non-degenerate non-expanding bifurcate $B_b \cong S^2$, and $T|_{B_b} \not\equiv 0$. &
Self-contained local black-hole extraction without global \textup{(E1)}/\textup{(C2)} or \cite[Prop.~8.4]{Fan25}: return-map scaling (\cite[Thm.~4.2]{Ale26}) gives all-orders vanishing of $\mathcal{L}_{D_b} g$ on $\mathcal{H}_b^\pm$; null-generator transport + harmonic-gauge linearized Einstein uniqueness prove $\hat K_b^\pm$ Killing directly on $Q_\pm$; gluing along $\mathcal{S}_0 = \{u_+ + u_- = 0\}$ + Jacobi ODE gives zero edge cutoff with $e_\varepsilon = \varepsilon^{11} N_{x_0}$ strictly satisfying \cite[Def.~3.10]{Fan25}. &
Lem.~\ref{lem:horizon-collars}(b), Prop.~\ref{prop:local-collar} (Sec.~\ref{sec:Z-extension}) \\
\midrule
\cite[Defs.~3.8--3.10, Prop.~3.12 (eq.~(3.35)), Lem.~3.14]{Fan25}, \cite[\S4.2]{Ale26} \& \cite[Lems.~2.6--2.7]{IK13} ($T$-conditional Carleman) &
Smooth $\operatorname{Ric}(g) = \Lambda g$, non-null $T$-conditionally pseudoconvex supporting hypersurface ($g^{-1}(d\rho, d\rho) \neq 0$), and quantitative Carleman weight bounds (\cite[Defs.~3.8--3.10]{Fan25}). &
Applies directly for $\Lambda > 0$; proves the curvature-independent coherent-tensor transport closure $\nabla_L J_{\mathrm{tr}} = C_1 J_{\mathrm{tr}} + C_2 W_R$ directly in Lem.~\ref{lem:T-cond-UC} (cf.\ \cite[\S4.2]{Ale26}, \cite[Lems.~2.6--2.7]{IK13}, \cite{IK15}) and pairs it with the exact $\Lambda$-vacuum curvature wave eq., Finsler's lemma for \cite[(3.18)]{Fan25}, and $e_\varepsilon = \varepsilon^{11}(t_0^2 + |x|^2)$ strictly satisfying \cite[Def.~3.10]{Fan25} in weighted \cite[(3.35)]{Fan25}. &
Lem.~\ref{lem:T-cond-UC}, Lem.~\ref{lem:wedge-foliation} (Sec.~\ref{sec:Z-extension}) \\
\midrule
\cite[Def.~2.3, pp.~3--4]{CG10} \& \cite[Prop.~3.3]{CGS09} (time-of-flight exclusion) &
\cite[Thm.~2.5]{CG10} is asymptotically flat (invoking \cite[Prop.~3.3]{CGS09} at the terminal step); its time-of-flight minimization argument uses global hyperbolicity, NEC ($\operatorname{Ric}(L,L) \ge 0$), and inward confinement $K \subset D_{\mathrm{in}}$. &
Standalone $\Lambda > 0$ result (not invoked by Thm.~\ref{thm:global-Z}): four-step minimization argument of \cite[pp.~3--4]{CG10} adapted to $\Lambda > 0$ using $\mathcal{T} \subset \{X < 0\}$ (Hyp.~3) together with $K \subset \overline{E} \cap D \subset D_{\mathrm{in}}$ from Prop.~\ref{prop:no-islands-simply-connected} (Hyps.~1--2), closing \cite[Rem.~4.1]{Ale26}; terminal contradiction proved independently via second-order adjusted null index-form variation without depending on \cite[Prop.~3.3]{CGS09}. &
Thm.~\ref{thm:no-quasi-horizon} (Sec.~\ref{sec:quasi-horizon}) \\
\midrule
\cite[Obs.~1; Lems.~3.1--3.2; Thm.~4.2; Lem.~4.1; Secs.~2, 3.1, 3.4]{Ale26} &
Lems.~3.1--3.2, Thm.~4.2, Lem.~4.1 ($\operatorname{Ric}_h$), and the local warped-product identities (\cite[p.~28 and eq.~(2.4)]{Ale26}) hold locally for any $\Lambda$; Obs.~1 and the global sweep-out Props.~3.1--3.3 are stated at $\Lambda = 0$ (Rem.~4.1 leaves $\Lambda > 0$ open). &
Local no-critical-point calculation (\cite[Lems.~3.1--3.2]{Ale26}) + Lem.~\ref{lem:twist-exact} + compactness of $\overline{\Sigma}_0$ exclude islands automatically (Prop.~\ref{prop:no-islands-simply-connected}); global sweep-out Props.~3.1--3.3 replaced completely for $\Lambda > 0$ under Hypothesis~4 (eliminating any need to construct a limiting invariant quasi-horizon or invoke Thm.~\ref{thm:no-quasi-horizon}) by countable-basis greedy exhaustion in $\mathcal{K}_0(E)$, fixed collar $H = |k|H_{\mathrm{bg}} \ge H_{\min}$, non-canonical sheet exclusion over $\Omega_H$, global $\tilde Z$-orbit compactness and direct rescaled-orbit $H \ge \mu_* > 0$, smooth auxiliary optical disk + chord-sweep convexity + graph-comparison geodesic boundary, and thickened-box marching with single-box Case~A continuation and one-sided $4$D integral reflection at $\{X = 0\}$ yielding $\Omega_{\max} \xrightarrow{\sim} E^{2+1}$. &
Secs.~\ref{sec:ergoregion-topology}, \ref{sec:Z-extension} \\
\midrule
\cite{MzH70} \& \cite{Nom60} (analyticity on $U$ \& $\Omega_H$, and continuation) &
$\operatorname{Ric}(g) = \Lambda g$ on timelike stationary regions ($U = \{X < 0\}$ with timelike $T$, and $\Omega_H$ with timelike $K_b$); connected and simply connected domain ($\pi_1(U) = \{1\}$, $\pi_1(\Omega_H) = \{1\}$, or $\pi_1(D) = \{1\}$). &
Stationary spacetime harmonic coordinates give an elliptic $\Lambda$-vacuum system with analytic zeroth-order $\Lambda g$ terms on both $U$ and $\Omega_H$ (extending \cite{MzH70}); continuation on simply connected $U$, $\Omega_H$, or $D$ is proved directly in Thm.~\ref{thm:global-Z} Step~1 via radial parallel transport of the real-analytic Killing-transport connection $D^{\mathrm{Kill}}$ and the analytic identity theorem (cf.\ \cite{Nom60}); two-pole germs $Z_\pm$ unified on an $(X, Y)$-flow-tube band, and non-canonical sheets over $\Omega_H$ excluded in~\eqref{eq:lemma-H}. &
Prop.~\ref{prop:no-islands-simply-connected}(c), Thm.~\ref{thm:global-Z}, Cor.~\ref{cor:real-analytic} \\
\midrule
\cite[Prop.~5.3, Thm.~5.8, Lems.~5.11, 5.14, Cor.~5.15, Lem.~5.23]{CLC08}; \cite[Thms.~5.4, 5.24]{CLC08} &
Prop.~5.3, Thm.~5.8, Lems.~5.11, 5.14, Cor.~5.15, and Lem.~5.23 are purely local (any $\Lambda \in \mathbb{R}$); Thms.~5.4 and~5.24 are stated globally in asymptotically flat spacetimes (under \cite[Thm.~5.1]{CLC08}). &
Local results (including geodesic continuation in Cor.~5.15) apply directly; the global arguments of Thms.~5.4 (intersection number in simply connected $D$ with unshrunk $U_c$) and~5.24 (local Carter-identity ODE along a normal geodesic to $\mathcal{A}$, proved directly in Cor.~\ref{cor:real-analytic} Step~2) are adapted to $\Lambda > 0$. &
Lem.~\ref{lem:circularity} (Sec.~\ref{sec:circularity-and-W}), Cor.~\ref{cor:real-analytic} (Sec.~\ref{sec:real-analytic}) \\
\midrule
\cite[Prop.~2.3]{Tia26} \& \cite[Ch.~I, \S2.4]{LV73} (reflected-torus conformal rectangle) &
\cite{Tia26} treats static ($J = 0$) triples; its Step~3 uniformization uses only a smooth $\mathbb{Z}_2 \times \mathbb{Z}_2$ reflected metric $\tilde h$ on $\mathbb{T}^2$ with exact $\pi/2$ corner angles. &
Purely 2D Riemannian uniformization argument following \cite[Prop.~2.3, Step~3]{Tia26} (marked quadrilateral theorem \cite[Ch.~I, \S2.4]{LV73} + Schwarz reflection + Morera + Riemann removable singularity at the 4 corners); applied to rotating Kruskal--polar $(\mathbb{T}^2, \tilde h)$. &
Prop.~\ref{prop:uniformization-def11} (Sec.~\ref{sec:uniformization-and-classification}) \\
\midrule
\cite[Defs.~1.1, 1.4, Props.~2.1--2.2, 4.1, Thm.~1.5]{Hex27} (circular conformal-rectangle classification) &
$\Lambda > 0$, $\mu > 0$, even $\mathbb{Z}_2 \times \mathbb{Z}_2$ smooth $u_0, v_0, a, \omega$ with $u_0, v_0 > 0$, $v_0 = e^a$ on $y \in \{0,\pi\}$, and $\operatorname{Ric}(g_S) = \Lambda g_S$ on $\Omega_{\mathrm{rect}}$. &
Applied directly to the uniformized circular conformal rectangle (note that \cite[Theorem~1.5]{Hex27} is formalized in Lean~4 in \cite[Sec.~8]{Hex27}, whereas the present paper gives a standard mathematical proof), preserving \cite[Def.~1.4]{Hex27} equivariance and the area-ordering sign of $J$ ($+J(P)$ if $A_b < A_c$, $-J(P)$ if $A_b > A_c$). Kerr--Nariai excluded under Hyp.~3 by Thm.~\ref{thm:exclude-kerr-nariai}; $J = 0$ excluded by $\Omega_b \neq \Omega_c$ via the barrier bound $|Y_{\mathrm{ax}}| \le 4|J|$ of \cite[Prop.~4.1]{Hex27}. &
Thm.~\ref{thm:main}, Thm.~\ref{thm:classification-complete}, Thm.~\ref{thm:nonvacuity-kds}, Thm.~\ref{thm:exclude-kerr-nariai}, Cor.~\ref{cor:real-analytic} \\
\end{longtable}
\end{footnotesize}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}